\documentclass[reqno,12pt]{amsart}
\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools}
\usepackage{mathrsfs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[
  setpagesize=false,
  bookmarks=true,
  bookmarksdepth=section,
  bookmarksnumbered=true,
  colorlinks=false,
  hidelinks,
  pdftitle={Harder's congruence in level one},
  pdfauthor={Weijia Wang}
]{hyperref}

\allowdisplaybreaks
\makeatletter
\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}
\renewcommand{\@bibtitlestyle}{%
  \@startsection{section}{\@M}{\z@}{.7\linespacing\@plus\linespacing}%
    {.5\linespacing}{\normalfont\scshape\centering}{\refname}}
\makeatother

\title{Harder's congruence in level one}
\author[W. Wang]{Weijia WANG}
\address[Weijia Wang]{School of Mathematics, Shandong University,\newline
  Jinan, Shandong 250100, P.~R.~China}
\email{\href{mailto:weijiawang@sdu.edu.cn}{weijiawang@sdu.edu.cn}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{conjecture}{Conjecture}
\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\frakp}{\mathfrak p}
\newcommand{\frakP}{\mathfrak P}
\newcommand{\OO}{{\mathcal O_{\frakP}}}
\newcommand{\mm}{\mathfrak m}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\Frob}{\mathrm{Frob}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\calS}{\mathcal S}
\newcommand{\U}{\mathrm U}
\newcommand{\Her}{\mathrm{Her}}
\newcommand{\Lift}{\mathrm{Lift}}
\newcommand{\GG}{\Gamma}
\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\FL}{\mathrm{FL}}
\newcommand{\Sel}{\mathrm{Sel}}
\newcommand{\ad}{\operatorname{ad}}
\DeclareMathOperator{\tr}{Tr}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\len}{\operatorname{length}}
\newcommand{\HT}{\mathrm{HT}}
\newcommand{\alg}{\mathrm{alg}}
\newcommand{\kk}{{\kappa_{\frakP}}}
\newcommand{\ssr}{ss}
\numberwithin{equation}{section}
\begin{document}
\begin{abstract}
Harder predicted a congruence between a primitive elliptic
cusp form $f$ of weight $2k+j-2$ and a Siegel cusp eigenform
of degree two and weight ${\det}^k\Sym^j$ at a prime
$\frakp$ dividing $L^{\alg}(k+j,f)$. Katsurada and Takeda
\cite{KT} proved the congruence for the spinor $L$-polynomials
under additional hypotheses on $f$, $\frakp$ and an auxiliary
imaginary quadratic field.
We propose a proof of Harder's conjecture in level one by removing
their hypotheses. We assume geometric reciprocity for
general linear groups \cite{gln} and the rank-zero case
of OpenAI's Birch--Swinnerton-Dyer formula \cite{BSD}.

Applying the latter to finite
twists of modular abelian varieties gives a cyclotomic
determinant in weight two, which we transfer to the weight
of $f$. Reciprocity bounds deformations as the tame level
varies. A torus action on the deformation ring detects
extensions and rules out support on reducible lifts alone.
For $k=3$ an ordinary Selmer group measures the contribution
of monodromy.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Harder's conjecture in level one}\label{sec:conjecture}

Let $f=\sum_{m=1}^\infty a(m;f)q^m\in S_n(\SL_2(\Z))$ be a primitive
elliptic cusp form of even weight $n$, with completed $L$-function
\[
 \Lambda(f,t)=\frac{\Gamma(t)}{(2\pi)^t}L(t,f).
\]
Harder \cite[pp.~252--255, 260--262]{Harder} predicted a congruence on
the Siegel modular threefold at primes dividing a critical value of
$\Lambda(f,t)$. In van der Geer's formulation
\cite[Section 26, Conjecture 3]{vdG}, let $\frakp$ be a large prime
ideal of $\Q(f)$ dividing the quotient of $\Lambda(f,t)$ by the period
of the matching parity, and in the vector-valued range set
\[
 n/2+2\le t\le n-1,\qquad j=2t-n-2,\qquad k=n-t+2.
\]
Write $\calS_{{\det}^k\Sym^j}(\Sp_2)$ for the space of
degree-two Siegel cusp forms of weight $\det^k\Sym^j$ and
$T(\ell)$ for the standard Siegel Hecke operator at $\ell$.
Harder's prediction is that there exist a Hecke cusp eigenform
$F$ in this space and a prime ideal $\frakP$ of $\Q(f)\Q(F)$
above $\frakp$ such that
\begin{equation}\label{eq:original}
 \lambda_F(T(\ell))\equiv
 a(\ell;f)+\ell^{\,n-t}+\ell^{\,t-1}\pmod{\frakP}
 \qquad\text{for every prime }\ell.
\end{equation}

Harder's original formulation leaves the general lower bound
on the prime and the choice of integral period open
\cite[Remark 3.8]{HI}. In the residually reducible case the
choice affects divisibility. Harder adjusts the period in the
presence of an Eisenstein congruence \cite[pp.~252--253]{Harder}.

We now specify the period and the prime bound for the congruence
of spinor $L$-polynomials.

Following the normalisations of Katsurada and Takeda
\cite[Sections 2.3--2.4]{KT}, put
\[
 n=2k+j-2,\quad t=k+j,\quad
 a=k-2,\quad b=k+j-1,\quad d=b-a=j+1,\quad w=a+b=n-1.
\]
Throughout, $k\ge3$ and $j\ge2$ is even. Write $p=p_\frakp$ for the
rational prime below $\frakp$. Our two hypotheses on $\frakp$ are
\begin{equation}\label{eq:harderdata}
 p_\frakp>2k+j-2,\qquad \frakp\mid L^{\alg}(k+j,f),
\end{equation}
so that $1\le a<b<w\le p-2$, $d\ge3$ and $p\ge13$.

For the integral periods $\Omega^\pm(f)$ we use the images of
the integral Kuga--Sato lattices in the $f$-quotient, as in
\cite[Section 7]{HII} and Section~\ref{sec:parabolic} below.
Choose generators $\gamma_f^\pm$ of the localised Betti
lattices $T_f^\pm$ and $\omega_f$ of the de Rham lattice $D_f$
in the corresponding $\Q(f)$-spaces, as justified in
Section~\ref{sec:parabolic}. Kato's period map gives
\[
 (2\pi i)^{1-n}\operatorname{per}_f(\omega_f)^\mp
                      =\Omega^\pm(f)\gamma_f^\mp,\qquad
 L^{\alg}(s,f)=\frac{L(s,f)}{(2\pi i)^s\Omega^{(-1)^s}(f)}.
\]
Up to sign, the real period is $\Omega^+(f)$ for even $s$ and
$i\Omega^-(f)$ for odd $s$, so $\Lambda(f,s)$ divided by this period
differs from $L^{\alg}(s,f)$ by $\pm(s-1)!$, a $\frakp$-unit for
$1\le s\le n-1$.

Write $L_\ell(X,F,\Spin)$ for the local spinor $L$-polynomial with
constant term $1$, and set
\[
                  L_\ell(X,f)=1-a(\ell;f)X+\ell^{2k+j-3}X^2.
\]
The following formulation uses the spinor $L$-polynomials, as in
Atobe, Chida, Ibukiyama, Katsurada and Yamauchi
\cite[Conjecture 3.7]{HI}.

\begin{conjecture}[{Harder's conjecture in level one \cite[Conjecture 2.7]{KT}}]
Let $k\ge3$, let $j\ge2$ be even, and let
$f\in S_{2k+j-2}(\SL_2(\Z))$ be a primitive elliptic cusp form.
Suppose that a prime ideal $\frakp$ of $\Q(f)$ satisfies
\eqref{eq:harderdata}. Then there exist a Hecke cusp eigenform
$F\in\calS_{{\det}^k\Sym^j}(\Sp_2)$ and a prime ideal $\frakP$
of $\Q(f)\Q(F)$ above $\frakp$ such that
\begin{equation}\label{eq:harder}
 L_\ell(X,F,\Spin)\equiv
 L_\ell(X,f)(1-\ell^{k-2}X)(1-\ell^{k+j-1}X)
                                      \pmod{\frakP}
\end{equation}
for every prime $\ell$, including $p$.
\end{conjecture}

The coefficient of $X$
on the left is $-\lambda_F(T(\ell))$. Since $a=n-t$ and
$b=t-1$, the linear terms give the Hecke-eigenvalue form
\eqref{eq:original}. The congruence also determines the
coefficient of $X^2$ modulo $\frakP$, namely
$2\ell^w+a(\ell;f)(\ell^a+\ell^b)$.

\subsection{The theorem of Katsurada and Takeda}

Katsurada and Takeda prove \eqref{eq:harder} under additional
hypotheses \cite[Theorems 1.1, 5.11 and A.3]{KT}. They work
over an imaginary quadratic field $E$ with the quasi-split
unitary group $\U_{2,2}$. For
\[
 \tau_{k,j}={\det}^{j/2+2}\Sym^{k-3}
                    \boxtimes{\det}^{j/2+2}\Sym^{k-3}
\]
they obtain a Hermitian Hecke cusp eigenform
$G\in\calS_{\tau_{k,j}}(\U_{2,2})$ such that
\[
                     G\equiv_{ev}[f]^2_{j+4}\pmod{\frakP}.
\]
Here $[f]^2_{j+4}$ is the Hermitian Klingen--Eisenstein lift
of $f$, and $\equiv_{ev}$ means congruence of all finite
Hecke eigenvalues. The descent amounts to showing that
$G=\Lift_E(F)$, the Hermitian spin lift of a Siegel form $F$.

They prove absolute irreducibility and conjugate invariance
of the representation $R_G^\natural$ of $\Gal_E$. Selmer
vanishing rules out extensions that could obstruct conjugate
invariance. Cyclic base change and the endoscopic classification
then give $F$. By \cite[Theorem 3.8]{KT} the congruence
\eqref{eq:harder} holds also at $p$. Their Theorem 1.1 treats $k\ge4$, and Appendix A
treats $k=3$.

Fix a sufficiently large finite Galois extension $K/\Q(f)$
and a prime ideal $\frakP$ of $K$ above $\frakp$. Conditions
(1) and (5) of their Theorem 1.1 are \eqref{eq:harderdata}.
In their numbering the remaining conditions are as follows.
\begin{enumerate}
\item[(2)] After extension of scalars to $K_\frakP$ and a
choice of $\Gal_\Q$-stable lattice, the image of
$\Gal_{\Q(\zeta_{p^\infty})}$ under $\rho_f$ contains
$\SL_2(\Z_p)$.
\item[(3)] No other primitive elliptic cusp form in
$S_{2k+j-2}(\SL_2(\Z))$ is congruent to $f$ modulo $\frakp$.
\item[(4)] The prime $\frakP$ does not divide
$\zeta(-j-1)=-B_{j+2}/(j+2)$.
\item[(6)] A single imaginary quadratic field $E$ must satisfy
all four conditions below. Denote its discriminant, class
number and quadratic character by $D_E,h_E$ and $\chi_E$.
\begin{enumerate}
\item[(a)] For some $\gamma_0\in\mathcal G_0^{(2)}$ and
$S_0\in\Her_2(E)_{>0}$ the normalised Fourier coefficient
satisfies
\[
  v_\frakp\!\left(L^{\alg}(k+j,f)
         A_{[f]^2_{j+4}}(\gamma_0,S_0)\right)=0
\]
in the coefficient lattice of \cite[Section 3.3]{KT}.
\item[(b)] We have $p\nmid D_Eh_E$.
\item[(c)] We have $\frakP\nmid L(-j,\chi_E)$.
\item[(d)] The prime $\frakP$ divides neither
$L^{\alg}(k+j,f\otimes\chi_E)$ nor
$L^{\alg}(k+j-1,f\otimes\chi_E)$.
\end{enumerate}
\end{enumerate}
For a primitive Dirichlet character $\eta$ with Gauss sum
$G(\eta)$ the normalisation is
\[
 L^{\alg}(s,f\otimes\eta)=
 \frac{L(s,f\otimes\eta)}
      {(2\pi i)^sG(\eta)\Omega^{(-1)^s\eta(-1)}(f)}.
\]

Katsurada and Takeda \cite[Corollary 5.12]{KT} deduce
\[
                   H^1_f(\Q,\overline\rho_f(k-2))\ne0
\]
from their congruence. When $\overline\rho_f$ is absolutely irreducible
we proceed in the opposite order, constructing a Selmer class directly from
the critical value and using it to build a symplectic deformation over
$\Q$ without choosing a field satisfying (6).

\subsection{Two recent breakthroughs}\label{sec:breakthroughs}

We assume the following two results throughout.
\begin{enumerate}
\item We use the mathematical statement of
\texttt{galois\_to\_automorphic} in \cite{gln}. In the direction
we use, geometric reciprocity attaches a cuspidal representation
of $\GL_h$ to a continuous absolutely irreducible $p$-adic
representation that is unramified outside finitely many places
and de Rham above $p$. We need $h=2,4$ over $\Q$, $h=2$ over
real quadratic fields and $h=3$ over imaginary quadratic fields.
For the regular representations used here we assume purity,
the prescribed weights at infinity
and local Langlands compatibility at every finite place with
the Frobenius semisimplification of the Weil--Deligne
representation, including monodromy. In the crystalline case
the polynomial at $p$ is therefore the unramified Euler
polynomial. We specify the algebraic and unitary normalisations
where we use them. All global representations to which we
apply reciprocity are absolutely irreducible. At a finite
place Frobenius semisimplification retains the monodromy
operator.
\item We assume the rank-zero case of OpenAI's
Birch--Swinnerton-Dyer formula \cite[Theorem 1.1]{BSD}. For an abelian
variety $D/\Q$ with good reduction outside $p$ and $L(D,1)\ne0$, we use
the vanishing of the rank, the finiteness of the Tate--Shafarevich group
and the $p$-part of the leading coefficient formula, applied only to the
products $D=B_0\times B_0^\vee$ of Proposition~\ref{prop:weight2}.
\end{enumerate}
We take these two results as given in the forms just stated.
In the notation of \cite{gln}, the cuspidal assertion for an
irreducible representation is the one-constituent case of
\texttt{IsAutomorphic.series}. We use the finite-place and
Hodge--Tate clauses of \texttt{IsCompatible} to determine the
local parameters.

\begin{theorem}\label{thm:proposed}
Assume geometric reciprocity \cite{gln} and the rank-zero
Birch--Swinnerton-Dyer formula \cite[Theorem 1.1]{BSD}
as specified above. Let $k\ge3$, let $j\ge2$ be even and let
$f\in S_{2k+j-2}(\SL_2(\Z))$ be a primitive elliptic cusp form.
If a prime ideal $\frakp$ of $\Q(f)$ satisfies
\eqref{eq:harderdata}, there exist a Hecke cusp eigenform
$F\in\calS_{{\det}^k\Sym^j}(\Sp_2)$ and a prime ideal
$\frakP$ of $\Q(f)\Q(F)$ above $\frakp$ such that the
Harder-type congruence \eqref{eq:harder} holds for every
prime $\ell$.
\end{theorem}

\begin{corollary}\label{cor:harder}
Assume geometric reciprocity and the rank-zero
Birch--Swinnerton-Dyer formula as in Theorem~\ref{thm:proposed}.
Let $f\in S_n(\SL_2(\Z))$ be
a primitive elliptic cusp form, let $n/2+2\le t\le n-1$ be an integer,
and suppose $\frakp$ is a prime ideal of $\Q(f)$ with $p_\frakp>n$ and
$\frakp\mid L^{\alg}(t,f)$. Then there exist a Hecke cusp eigenform
\[
    F\in\calS_{{\det}^{n-t+2}\Sym^{2t-n-2}}(\Sp_2)
\]
and a prime ideal $\frakP$ of $\Q(f)\Q(F)$ above $\frakp$
such that \eqref{eq:original} holds for every prime $\ell$.
\end{corollary}

We prove Corollary~\ref{cor:harder} at the end of
Section~\ref{sec:result}.

As in \cite[Conjecture 2.7]{KT}, we allow
$p\mid\operatorname{num}(B_{j+2})$, and we impose no hypothesis on the
residual image, the adjoint Selmer group or the number of eigenforms
congruent to $f$ modulo $\frakp$.

\subsection{Outline of the proof}\label{sec:outline}

We first translate \eqref{eq:harder} into a lifting problem.
Enlarge $K$ and extend $\frakP$ as needed, using the same symbol
for its contraction. Write $\OO,\varpi,\kk$ for the valuation
ring of $K_\frakP$, a uniformiser and the residue field. Let
$\Gal_L$ denote the absolute Galois group of $L$ and $\GG$ the
Galois group of the maximal extension of $\Q$ unramified outside
$p$ and infinity.

Following \cite[Sections 3.3 and 4.1]{KT}, we use geometric
Frobenius $\Frob_\ell$ on the cohomological representations
$\rho_f,\rho_F$ on $V_f,V_F$. For $\ell\ne p$ their polynomials
$\det(1-X\rho(\Frob_\ell))$ are $L_\ell(X,f)$ and
$L_\ell(X,F,\Spin)$, respectively. Write $\omega$ for the
$p$-adic cyclotomic character and $\overline\omega$ for its
reduction. With $\HT(\omega)=\{1\}$ and
$\omega(\Frob_\ell)=\ell^{-1}$ the weights of $V_f,V_F$ are
$\{-w,0\}$ and $\{-w,-b,-a,0\}$. We deform the duals and use
arithmetic Frobenius $F_q=\Frob_q^{-1}$, so that
$F_q\tau F_q^{-1}=\tau^q$ on tame inertia. On $V_f^\vee$ the
determinant is $\omega^w$ and $F_\ell$ has trace $a(\ell;f)$.

In the deformation argument we allow any stable lattice in
$V_f$, specifying the choice when it matters. For such a lattice $T_f\subset V_f$ write
$\overline T=T/\frakP T$ and let $\overline\rho_f$ act on
$\overline T_f$. Put
\[
 M=\overline{T_f^\vee},\qquad A=\kk(a),\qquad B=\kk(b),
 \qquad L_\frakp=v_\varpi(L^{\alg}(b+1,f)).
\]
Since $\det\rho_f=\omega^{-w}$, the class
\[
 \mathcal B_f=\overline\rho_f^{\ssr}
             +\overline\omega^{-k+2}+\overline\omega^{-k-j+1}
\]
has dual $A\oplus M^{\ssr}\oplus B$ with multiplier
$\overline\omega^w$. We seek an absolutely irreducible symplectic representation
with multiplier $\omega^w$ and residual class $\mathcal B_f^\vee$,
unramified outside $p$ and crystalline at $p$ with weights
$0,a,b,w$. Here $\Sp_r$ and $\GSp_r$ act on $2r$ coordinates.
Write $R$ for such a lift. In unitary normalisation the
cuspidal representation $\Pi$ of $\GL_4(\mathbb A_\Q)$
attached to $R^\vee$ has finite parameters
\[
   \phi_q=\mathrm{WD}_q(R^\vee)^{\mathrm{F\text{-}ss}}
                      \otimes|\cdot|^{w/2},
       \qquad |\Frob_q|=q^{-1}.
\]
The twist is on the complex Weil--Deligne parameter.
It cancels the multiplier $\omega^{-w}$, so $\Pi$ has
trivial central character and is self-dual by strong
multiplicity one. Its parameter at infinity is
\[
 I_w\oplus I_d,\qquad
 I_m=\mathrm{Ind}_{W_{\mathbb C}}^{W_{\mathbb R}}
                           (z/|z|)^m .
\]
The indices $w,d$ are odd and distinct. Each summand admits
an alternating form and no invariant symmetric form. The
summands cannot pair with each other. An orthogonal global
sign would therefore contradict local factorisation at infinity
by \cite[Definition 2.5.2 and Theorem 2.6.1]{GT} for the trivial
similitude character.
Thus $\Pi$ is symplectic.\footnote{For the local intertwining relations in the classification
used here see \cite[Sections 0.2--0.3]{AGIKMS}. The two
weighted fundamental lemmas required in Section~0.4 there
are treated in \cite[Theorems 1.1 and 1.4, Section 1.14]{HD}.
For the global stabilisation it suffices to have them
outside a finite set of places, which may include the
excluded residue characteristics.}
At full level the precise transfer
is the bijection of \cite[Chapter IX, Proposition 1.4(ii),(iii)]{ChL}
for the weights $\{\pm w/2,\pm d/2\}$, valid for even $j>0$
and $k\ge3$.

We also need this argument with ramification at the auxiliary
places of Section~\ref{sec:lower}. First, $\Pi$ is algebraic.
Subtracting the half-sum of the positive roots of $\GL_4$
from its infinitesimal character gives
\[
 \left(\frac{w-3}{2},\frac{d-1}{2},
       \frac{1-d}{2},\frac{3-w}{2}\right),
\]
which is integral and dominant since $w-d=2a\ge2$.

In particular $\Pi_q$ is tempered at every finite $q$.
Indeed choose an imaginary quadratic field split at $q$
and ramified at a second prime where $\Pi$ is unramified.
Such a field is obtained by weak approximation, prescribing
a negative number that is a square at $q$ and has valuation
one at the second prime.
A self-twist by its quadratic character is impossible at
that prime. Cyclic base change is therefore cuspidal
\cite[Chapter III, Theorems 4.2(a) and 5.1]{AC} and agrees locally
with $\Pi_q$ at either place above $q$
\cite[Section 2.3]{BCGP}. The base change is conjugate
self-dual and cohomological by the weight calculation.
Apply \cite[Corollary 5.9]{Caraiani} at a split place.

The simple parameter
$\Pi[1]$ for $\mathrm{GSpin}_5\simeq\GSp_2$ has trivial
component group modulo the centre. Since the symplectic
sign gives a pole of the partial exterior square $L$-function
at one, \cite[Theorem 12.1(iii)(a),(iv)]{GSpLL} supplies a
globally generic cuspidal member with parameters $\phi_q$.
The endoscopic packets agree with the Gan--Takeda packets
at these tempered finite parameters by the Chan--Gan
theorem \cite[Section 2.8, Theorem 2.8.1]{GT}. Keep the
spherical members at unramified places and the generic
members described in Section~\ref{sec:lower} at the
auxiliary places. For these fixed finite components either
discrete series at infinity occurs with multiplicity one
and the resulting representation is cuspidal
\cite[Theorem 2.9.3]{BCGP}. This is the simple-parameter
case of \cite[Definition 2.5.5 and Theorem 7.4.1]{GT}, with
cuspidality following from temperedness at infinity
\cite[Theorem 4.3]{Wallach}. The holomorphic member has
Harish--Chandra parameter $((w+d)/2,(w-d)/2)=(b,a)$ and
lowest weight $(b+1,a+2)=(j+k,k)$
\cite[Section 3.3]{SS}. At full level this gives $F$ with
$\rho_F\simeq R^\vee$ by comparison at unramified primes
and Chebotarev--Brauer--Nesbitt.

Away from $p$ the polynomial of $\rho_F(\Frob_\ell)$ equals
that of $\rho_F^\vee(F_\ell)$, giving \eqref{eq:harder}.
Conversely, if a full-level holomorphic form satisfies the
congruence at almost all primes, Chebotarev and Brauer--Nesbitt
give
\[
 \overline\rho_F^{\ssr}\simeq
 \overline\rho_f^{\ssr}\oplus\kk(-a)\oplus\kk(-b).
\]
In either case we must compare the polynomials at $p$.
For a full-level $F$ the unitary spin transfer $\Pi_F^{\Spin}$
is cuspidal by \cite[Chapter IX, Proposition 1.4(ii)]{ChL}.
Put $u=(3-w)/2=3-k-j/2$. As in the discussion before
\cite[Lemma 3.9]{KT}, the pair
\[
 \bigl(\Pi_F^{\Spin}\otimes|\det|^u,\ |\cdot|^{2u}\bigr)
\]
is regular algebraic and essentially self-dual. Its weight
in \cite{BLGGT} is $(w-3,b-2,a-1,0)$, with distinct shifted
entries $(w,b,a,0)$. The associated semisimple representation
is $\rho_F$ by Chebotarev--Brauer--Nesbitt, since the extra
local twist $|\det|^{-3/2}$ gives total exponent $-w/2$.

Use the first assertion of \cite[Corollary 1.2]{BLGGT}.
Even when $a=1$, where Shin-regularity fails, the relation
$\prec$ identifies the semisimplifications and bounds each
largest monodromy block by its counterpart on the unramified
automorphic side. All blocks thus have size one. The finite
inertia image of the Weil representation is trivial since
its semisimplification is trivial on inertia. This proves
crystallinity and identifies the Frobenius polynomial with
$L_p(X,F,\Spin)$. The usual elliptic comparison gives $L_p(X,f)$.

Both $\rho_f$ and $\rho_F$ are short
crystalline in the sense of \cite[Definition 4.2]{KT}, with
weights in $[-(p-2),0]$. Frobenius preserves their strongly
divisible lattices with filtration jumps in $[0,w]$, so the
crystalline polynomials are integral. Restrict to $\Gal_{\Q_p}$
and semisimplify locally. By \cite[Lemma 3.9]{KT} the reduced
polynomials are those of geometric Frobenius on the inertia
invariants of these local semisimplifications. The two extra
characters have no inertia invariants since $0<a<b<p-1$.
Thus both extra factors in \eqref{eq:harder} reduce to one.
We contract $\frakP$ to $\Q(f)\Q(F)$.

The key Selmer group is
\[
                U=H^1_{\FL}(\Q,M(-b)).
\]
It classifies extensions of $B$ by $M$ that are unramified
outside $p$ and short at $p$. We call objects and subquotients
in the dual Fontaine--Laffaille category of weights $[0,w]$
\emph{short}, specifying the graded pieces before twisting.
The determinant pairing gives $M(-b)\simeq\overline\rho_f(a)$,
since $w-b=a$. We keep the lattice reduction $M$ itself when
forming extensions and write $H^1_f$ for the Bloch--Kato
Selmer group.

Deforming a nonsplit extension together with its symplectic
dual leaves an obstruction in the corner entry. The special
fibre can then have positive dimension even if all traces
are constant. We deform the split representation, fixing a
basis up to the diagonal symplectic torus. Invariants control
semisimple traces, while nonzero weights detect extensions.
A Koszul complex ensures that a chosen weight survives in
characteristic zero. We must then exclude support entirely
on infinitesimal extensions of proper direct sums.

Suppose first that $M$ is absolutely irreducible. To deduce $U\ne0$
from $L_\frakp>0$, we adapt OpenAI's argument with primitive cyclotomic
twists of elliptic curves \cite[Section 17]{Artin} to modular abelian
varieties, transferring the resulting cyclotomic determinant from weight
two to weight $n$ in Sections~\ref{sec:arith}--\ref{sec:moment}.
Differentiating in tame characters produces maps $H^1\to H^2$ which span
the full matrix space as the conductor varies. Their maximal minors
recover the reduction of the inverse determinant.

For the deformation problem of Section~\ref{sec:weighted} we
need the special fibre of the invariant ring to be Artinian.
If the trace varies on an absolutely irreducible arc, the
first and second derivatives will give geometric lifts whose
Hecke eigenvalues violate an integral bound. We first fix a
precision detecting a varying trace and the level at the
exceptional places. The number of auxiliary primes and the
valuations of the Frobenius eigenvalue differences are then
bounded along the sequence of lifts. This makes the Hecke
bound uniform along that sequence.
Starting from the bound in Section~\ref{sec:bern}, we use
the trace field of Section~\ref{sec:dense} and the
construction in Section~\ref{sec:control} to lift an
absolutely irreducible point in
positive characteristic, even when the representation at
the original closed point has several constituents.

One could try to estimate matrices of truncated deformation
relations using OpenAI's arithmetic tensor geometry \cite{ATG}
and the adelic comparison theorem for tensors \cite{Adelic}.
Such a comparison requires archimedean bounds on the entries
which the $p$-adic deformation problem alone does not give.
The Hecke estimate avoids this extra hypothesis.

When $M$ is absolutely irreducible we study weight one for a
one-dimensional torus. The two remaining characters may lift
together to an elliptic cusp representation. Tame derivatives
at the rational points show that direct sums of this kind
cannot account for the entire support of weight one. We
remove the auxiliary level by means of middle cohomology in
Section~\ref{sec:lower}.

If $M$ is reducible after extending the coefficient field, its two
characters are $1,\overline\omega^w$. We now vary the two weights of
a two-dimensional torus independently. For $a\ge2$ we use
$3e_1+e_2$. For $a=1$ we need a saturated submodule of
weight $2e_1$. If no system of full level exists, we obtain
\[
       \len_\OO\Sel_{\rm ord}((V_f^\vee/T_f^\vee)(-b))
                       \le v_\varpi(\alpha_f-1)
\]
for a suitable lattice $T_f^\vee$, where $\alpha_f$ is the unit root of
$f$. In Sections~\ref{sec:parabolic}--\ref{sec:oddperiod}
we compute the integral periods and identify the left-hand
side with $v_\varpi(\alpha_f-1)+L_\frakp$. This contradicts
$L_\frakp>0$. We conclude the proof in Section~\ref{sec:result}.

\medskip
\noindent\begin{minipage}{\linewidth}
\noindent\textbf{AI Disclosure}\quad
The author's three contributions to this work were
\begin{enumerate}
\item asking the AI to use the recent work on $\GL_n$ reciprocity
posted on GitHub \cite{gln} to remove the additional hypotheses
in the theorem of Katsurada and Takeda \cite{KT},
\item insisting that the AI use OpenAI's breakthrough on the
Birch--Swinnerton-Dyer conjecture \cite{BSD} to remove the
Selmer group hypotheses, and
\item paying the LLM providers and pressing the button.
\end{enumerate}
The subsequent work, from recasting the conjecture in terms
of Galois deformations to developing the proposed arguments
and drafting the manuscript, was carried out through discussions
with ChatGPT Astra 6.3.
So far, the author has checked only the workflow. The verification
of the mathematical arguments, the Lean formalization, and
the serious writing will be completed in future revisions.

\end{minipage}\par

\section{The cyclotomic determinant and the Selmer group}

\subsection{The rank-zero formula in weight two}\label{sec:arith}

We use OpenAI's rank-zero formula \cite[Theorem 1.1]{BSD}
only in the weight-two argument. Adapting the primitive-character argument in
OpenAI's proof of Kato's cyclotomic main conjecture for elliptic curves
\cite[Section 17]{Artin} to a weight-two newform controls a sum over all
places of its Hecke field above $p$. To isolate a single place we also
need an integral inequality at every place, including residually
reducible ones.

\subsubsection{The determinant line}

For any $p$-adic lattice $T$ unramified outside $p$, put
\[
 C^+(T)=\operatorname{fib}\bigl(
 R\Gamma(\GG,T)\longrightarrow R\Gamma(\mathbb R,T)\bigr),\qquad
 \mathcal D(T)=\det\nolimits^{-1}C^+(T),
\]
and write $T^\pm$ for the eigenspaces of complex conjugation. Since $p$
is odd, $R\Gamma(\mathbb R,T)$ is concentrated in degree zero as $T^+$,
giving a real boundary map $j:T^+\to H^1C^+(T)$.

We shall also use these complexes over power series rings and
their group rings for finite abelian $p$-groups. Let $A$ be such a
complete Noetherian local ring and let $T$ be finite free over $A$.
For $G=G_{\Q,S}$ with $p,\infty\in S$ or $G=G_{\Q_v}$, the
finiteness condition (F) of \cite[Proposition 4.2.9]{Nek} holds
and $\operatorname{cd}_p G\le 2$. Hence $R\Gamma(G,T)$ is perfect
of amplitude in $[0,2]$. For a quotient $B$ of $A$ we have
\[
 R\Gamma(G,T)\otimes_A^{\mathbf L}B
              \simeq R\Gamma(G,T\otimes_A B).
\]
Indeed, truncate a resolution of $B$ by finite free $A$-modules
after degree $-m$. For the resulting bounded complex the comparison
holds term by term. On both sides the extra kernel in degree $-m$
contributes only in degrees at most $2-m$, by perfect amplitude on
the left and cohomological dimension on the right. Letting $m$
increase proves the assertion even for the augmentation of a group
ring. The real summand is a direct summand of $T$, so the same
base change holds for $C^+(T)$ and its determinant. We may then
localise and complete the perfect complexes by flat base change.
For coefficients in $\kk[[X]]$, inverting $X$ also agrees with
taking continuous cochains over $\kk((X))$, since each continuous
cochain on a compact domain has bounded denominators.

\begin{lemma}\label{lem:bsdline}
Let $D=B_0\times B_0^\vee$ for an abelian variety $B_0/\Q$ with good
reduction outside $p$ and $L(D,1)\ne0$, and put $T=T_pD$. Equip $T$ with
the perfect alternating $\Z_p(1)$-valued pairing induced by exchange
self-duality. Choose an integral basis $Y$ of the plus part of Betti
homology and let $X$ be the minus projections of the dual vectors.
Suppose that $\dim D$ classes $Z_i\in H^1(\GG,T[1/p])$ have algebraic
dual exponentials with minus Betti coordinates
\[
             (-2\pi i)^{-1} X C,\qquad
                 \det C=\pm L^{\{p\}}(D,1),
\]
where the superscript omits the Euler factor at $p$.
Then the wedge of $j(Y)$ and any lifts of $Z_i$ generates
$\mathcal D(T)$ over $\Z_p$.
\end{lemma}
\begin{proof}
Let $L_p(D,1)$ be the local $L$-factor and $c_p$ the
Tamagawa number. Put $b=\#D(\Q)[p^\infty]$,
$b_p=\#D(\Q_p)[p^\infty]$ and
$J=H^1(\Q_p,T)/H^1_f(\Q_p,T)$. Kummer theory, Poitou--Tate
duality and the rank-zero formula give the exact sequence
\[
\begin{split}
0\longrightarrow D(\Q)[p^\infty]\longrightarrow H^1(\GG,T)
 &\longrightarrow J\longrightarrow
 \mathrm{Sha}(D/\Q)[p^\infty]^\vee\\
 &\longrightarrow H^2(\GG,T)\longrightarrow
 D(\Q_p)[p^\infty]^\vee\longrightarrow
 D(\Q)[p^\infty]^\vee\longrightarrow0 .
\end{split}
\]
Here the duals of finite groups are Pontryagin duals. At
primes of good reduction away from $p$ the unramified
condition suffices. The first term is the torsion subgroup of
$H^1(\GG,T)$, and $C^+(T)[1/p]$ has cohomology only in degree
one. The valuation of the wedge relative to $\mathcal D(T)$ is
therefore
\begin{equation}\label{eq:bd}
 v_p[J:\operatorname{loc}_p Z]
 -v_p\bigl(\#\mathrm{Sha}(D/\Q)[p^\infty]\bigr)-v_p(b_p)+2v_p(b).
\end{equation}
To obtain the index on free $H^1$, divide
$[J:\operatorname{loc}_p Z]$ by the index of the global image
in $J$. By exactness, dividing
$\#\mathrm{Sha}(D/\Q)[p^\infty]\,b_p/b$ by the same index gives
the order of $H^2$. The two divisors cancel in the determinant.
Torsion in $H^1$ contributes the second factor of $b$. We
interpret indices of commensurable lattices as ratios.

Choose a $\Z$-basis of the Lie algebra of the global
N\'eron model of $D$, and use its $\Z_p$-base change as
the basis of the Lie lattice $L_0$. Via the
exchange pairing its dual gives coordinates for the dual
exponentials of the $Z_i$. Let $H$ be their matrix. Local
duality and the compatibility of the dual exponential with
the logarithm identify $J$ with the lattice dual to
$\log D(\Q_p)$.

Since $p$ is odd, the logarithm maps the kernel of reduction
onto $pL_0$. The quotient of $D(\Q_p)$ by this kernel has
order $c_p\#\mathcal D^0_{\F_p}(\F_p)=c_p p^{\dim D}/L_p(D,1)$, where
$\mathcal D^0_{\F_p}$ is the connected special fibre of the
N\'eron model. The equality follows by counting the points of
its toric, abelian and unipotent parts. The $p$-primary part
of the kernel of the logarithm has order $b_p$. Hence
\begin{align*}
 v_p[L_0:\log D(\Q_p)]&=v_p(b_p)-v_p(c_p/L_p(D,1)),\\
 v_p[J:\operatorname{loc}_p Z]&=v_p(\det H)-v_p(c_p/L_p(D,1))+v_p(b_p).
\end{align*}

Let $P$ be the period matrix of the dual basis on $Y$. The Tate period
cancels in the Betti pairing, so ${}^tPH=\pm C$. Since $|\det P|$ agrees
with the real period of $D$ up to a power of $2$, $\det H$ is rational
up to sign and the rank-zero formula gives
\[
 v_p(\det H)=v_p(c_p/L_p(D,1))
      +v_p\bigl(\#\mathrm{Sha}(D/\Q)[p^\infty]\bigr)-2v_p(b).
\]
Substituting into \eqref{eq:bd} gives zero. Because the plus Betti
lattice is primitive Lagrangian and $p$ is odd, the minus projections
form a basis of $T^-$, introducing no further index at infinity.
\end{proof}

We use this calculation with a different lattice. Keep
$V=T_pD[1/p]$ from Lemma~\ref{lem:bsdline}. Fix the linear
map $Z:V^-\to H^1(\GG,V)$ sending the minus basis to the
classes there. Their lifts together with the real boundary
give a nonzero top wedge, independent of the choice of lifts.
For any stable lattice $T$ in $V$ the valuation of
$j(T^+)\wedge Z(T^-)$ relative to $\mathcal D(T)$
is independent of $T$. Replacing $T$ by a sublattice
$T'$ of index $p^h$ changes the wedge by the same index.
The global Euler characteristic of $T/T'$ in lengths is
$-\len_{\Z_p}(T/T')^-$. Subtracting the real term gives $-h$
for $C^+(T/T')$. Thus the inverse determinant also changes
by index $p^h$, and we may use the canonical lattice of each
newform separately.

\subsubsection{The determinant of a weight-two newform}

Let $g$ be a normalised non-CM newform of weight two and level $p$ with
nontrivial nebentypus. Its local representation at $p$ is a principal
series induced from an unramified character and a character of conductor
$p$, so $g$ has potentially good reduction. For each place $\lambda\mid p$
of the Hecke field of $g$, let $T_\lambda$ be the canonical cohomological
$\mathcal O_\lambda$-lattice of \cite[Section 8.3]{Kato}. Decompose
\[
 \Gal(\Q(\mu_{p^\infty})/\Q)=\Delta\times(1+p\Z_p),\qquad
 \Delta=\F_p^\times,
\]
and fix $\tau\in\widehat\Delta$ and a topological generator $\gamma_1$
of $1+p\Z_p$. Over $R_\lambda=\mathcal O_\lambda[[U]]$, let $\mathbb T$
be $T_\lambda(1)\otimes_{\mathcal O_\lambda}R_\lambda$ twisted by the
character sending $\Delta$ via $\tau$ and $\gamma_1$ to $1+U$.

Taking the wedge of the real boundary image of a generator of
$\mathbb T^+$ and Kato's cyclotomic zeta class on a generator of
$\mathbb T^-$ (evaluated on the untwisted Betti class of sign
$\tau(-1)$ with the Tate twist restored) produces a coordinate
$F_{\lambda,\tau}(U)$ in an integral basis of $\mathcal D(\mathbb T)$,
well defined up to a unit of $R_\lambda$. In ordinary cohomology the
Iwasawa variable acts inversely, so Kato's variable $X=[\gamma_1]-1$
transforms by the integral isomorphism
\[
 1+X\longmapsto\omega(\gamma_1)^{-1}(1+U)^{-1}
\]
on the branch $(\omega|_\Delta)^{-1}\tau^{-1}$. Cancelling the
real boundary gives the order of $F_{\lambda,\tau}$ at every
height-one prime as
\begin{equation}\label{eq:orders}
 \len(\mathbf H^1/Z(g,T_\lambda))-\len(\mathbf H^2).
\end{equation}
Here $\mathbf H^i$ denotes Kato's Iwasawa cohomology, $Z$ his
zeta submodule and the lengths are taken on the indicated
branch after localisation. Over the resulting discrete
valuation ring $H^1$ is free of rank one and $H^2$ is torsion.
The inverse determinant gives \eqref{eq:orders}, where the
first length is a fractional index if necessary. Shapiro's
lemma at each finite layer and passage to the inverse limit
give the cohomological identification. There is no correction
factor at a bad prime away from $p$.

We give the comparison with the \'etale cohomology in
\cite[Sections 8.2, 12.2 and 13.8]{Kato}. Over a number field
$L$, invert a finite set of primes containing those above
$p$. For finite $p$-primary local systems, the comparison
with Galois cohomology unramified outside these primes is
an isomorphism through degree two. Indeed, on passing to
finite \'etale covers we may trivialise the coefficients
and adjoin $\mu_p$. Degree-one classes die on their torsors.
For degree two it suffices by d\'evissage to treat $\mu_p$.
By Kummer theory the Brauer image has local invariants
supported at the inverted primes. A sufficiently deep
cyclotomic layer kills them all. At primes above $p$ the
local degrees are unbounded, and elsewhere the residue
cardinality has infinite order in $\Z_p^\times$. The
remaining class comes from the ideal class group of the
ring of integers with the indicated primes inverted, modulo
$p$. Represent it by an ideal $\mathfrak a$ of $p$-power
order in that group. If $\mathfrak a^{p^j}=(\alpha)$,
adjoining a $p^j$-th root of $\alpha$ makes $\mathfrak a$
principal. At every prime still on the base the valuation
of $\alpha$ is divisible by $p^j$. Locally we need only
adjoin a $p^j$-th root of a unit, which is unramified
since the residue characteristic differs from $p$.

Cartan--Leray now gives the claimed comparison. Finiteness
at finite precision gives passage to lattices. In the tower
the inverse limit is exact on the compact cohomology groups,
since any finite set of the successive lifting equations for
$1-\mathrm{shift}$ has a solution. For an auxiliary conductor
we first invert its prime divisors, so trace on the resulting
cover agrees with corestriction.

\begin{lemma}\label{lem:positive}
For every $\lambda$ and $\tau$, $F_{\lambda,\tau}$ is a nonzero element
of $R_\lambda$.
\end{lemma}
\begin{proof}
At horizontal primes use \cite[Theorems 12.4 and 12.5(2),(3)]{Kato}.
Potential good reduction excludes (12.5.1). In the local
argument of \cite[Section 13.13]{Kato}, a cyclotomic quotient
of exponent $r$ over a finite cyclotomic layer has crystalline
period $t^{-r}$. Since $\varphi(t)=pt$ and the layer is
totally ramified, the Frobenius eigenvalue is $p^{-r}$.
Thus the comparison of absolute values is $p^{-r}=p^{1/2}$
in weight two, or $-2r=1$, impossible for $r\in\{0,-1\}$.

At the vertical prime, the integral classes of
\cite[Theorem 12.6]{Kato} generate the zeta
submodule up to finite index, hence after localisation.

If $\overline T_\lambda$ is absolutely irreducible, the vertical
inequality follows from Proposition~\ref{prop:verticaldirect}
below. Its proof uses the integral Euler systems of
\cite[Example 13.3]{Kato} and is independent of the present lemma.

Otherwise extend the residue field until the constituents are
characters. They are unramified outside $p$, hence powers of
$\overline\omega$ by class field theory. On the full cyclotomic tower
each character has residual Iwasawa $H^2$ of rank zero over
the residue power series ring. To see this, first take
$\F_p(1)$. At each layer the Kummer sequence identifies $H^2$
with the $p$-class group modulo $p$ after inverting the prime
above $p$. The Brauer term vanishes since the set contains
only one finite prime and there are no real places. Successive
layers are totally ramified at $p$ and hence disjoint over
the lower layer from its Hilbert class field. Class field
theory therefore makes the norms on class groups surjective.
Let $X_{\rm cyc}$ be the inverse limit of their $p$-primary parts.
This is a finitely generated torsion module over
$\Z_p[[Y]]$ for the cyclotomic $\Z_p$-extension of
$\Q(\mu_p)$. By Ferrero--Washington \cite{FW} its
localisation at $(p)$ has length $\mu=0$. A common
annihilator outside $(p)$ therefore reduces to a nonzero
power series killing $X_{\rm cyc}/pX_{\rm cyc}$. Thus $X_{\rm cyc}/pX_{\rm cyc}$ is
finite dimensional over $\F_p$, and each of the groups modulo $p$
above is a quotient of it.
Twisting permutes the $\Delta$-components, and the long exact
sequence gives rank zero for the residual extension as well.
Reducing the Iwasawa complex and applying Nakayama's lemma
at the vertical prime gives $\mathbf H^2_{(\lambda)}=0$.
The integrality in Theorem 12.6 now suffices.

All height-one orders are therefore nonnegative, so
$F_{\lambda,\tau}\in R_\lambda$ by normality.
\end{proof}

\begin{proposition}\label{prop:weight2}
Assume the rank-zero formula of Section~\ref{sec:breakthroughs}.
Every $F_{\lambda,\tau}$ is a unit. In particular the cyclotomic
main conjecture of \cite[Conjecture 12.10]{Kato} holds for $g$ at
every place over $p$, with the canonical lattice.
\end{proposition}
\begin{proof}
Fix $\delta\in\{1,-1\}$. For $m\ge1$, let $\zeta$ have order $p^m$ and
form the free integral lattice
\[
 W=\Z[\Delta]/([-1]-\delta)\otimes_\Z\Z[\zeta],
\]
with regular $\Delta$-action on the first factor and $\gamma_1$ acting
by $\zeta$ on the second. Let $A_g$ be the rational newform
quotient of $J_1(p)$ and put $B_g=A_g^\vee$. The rational
cuspidal Hecke projector identifies $H^1(A_g)$ with the
cohomological quotient for $g$ in the Betti, de Rham and
\'etale realisations. Indeed the boundary is Eisenstein,
and multiplicity one identifies the cuspidal summand with
the quotient, with each embedding occurring once. The
duality $H_1(A_g^\vee)=H^1(A_g)(1)$ respects the period
maps. These identifications are rational, as permitted by
the lattice comparison above. Put
\[
 B_0=W\otimes B_g,\qquad D=B_0\times B_0^\vee.
\]
The finite Galois action on $W$ gives descent data on a power
of $B_g$ by integral matrices of determinant $\pm1$. The
resulting varieties have good reduction outside $p$. A rational
polarisation identifies $B_g^\vee$ with $B_g$ up to isogeny
in all realisations. We transport classes on the dual factor
by this same isogeny in Betti, de Rham and \'etale cohomology.
The two summands of $D$ correspond to $W$ and $W^\vee$.
Over $\mathbb C$ each contains precisely
once every character $\nu$ with $\nu(-1)=\delta$ and
$\nu(\gamma_1)$ of exact order $p^m$ in its twisting factor.
By Rohrlich's theorem \cite[Theorem 13.5(2)]{Kato} with
$S=\{p\}$, the central values of each conjugate of $g$ are
nonzero outside a finite set of primitive twists of $p$-power
conductor. Take the union of these exceptional sets over the
embeddings. Since $\nu(\gamma_1)$ has order $p^m$, every
character above has conductor $p^{m+1}$ for $m\ge1$. Both inducing characters
are then ramified after twisting, so the omitted Euler factor
at $p$ is one. Thus for all sufficiently large $m$ every factor is nonzero and
$L(D,1)\ne0$.

To apply Lemma~\ref{lem:bsdline}, take $K=\Q(\mu_{p^{m+1}})$,
which splits $W$. Put $F=\Q(g)$. For $x\in V_F(g)^\delta$
specialise Kato's class over $K$ after twisting by one. We
explain why its dual exponentials at the places $\lambda\mid p$
come from one element $D_x\in S(g)\otimes_\Q K$.

For each $\lambda$, \cite[Theorem 12.5(1)]{Kato} gives an
element of this rational space. Its character sums of parity
$\delta$, after applying the period map and projecting onto
the $\delta$-line, are independent of $\lambda$. The other
character sums vanish. Indeed, Kato's identity
$z^{(p)}_{\iota_\infty x}=-\sigma_{-1}z^{(p)}_x$, where
$\iota_\infty$ is complex conjugation, acquires a second
minus sign under the Tate twist. Projection onto either
Betti sign is injective on the holomorphic line for each
embedding, since real Frobenius carries this line to the
opposite Hodge type. Fixing one embedding $F\hookrightarrow
\mathbb C$, the scalar extension of $S(g)\otimes_\Q K$ over
$F$ is a direct sum indexed by \emph{all} embeddings of $K$,
even when $F\cap K\ne\Q$. Fourier inversion recovers every
component. Faithful scalar extension therefore identifies
the elements for all $\lambda$.

The comparison also commutes with transport from $g$ to
$g^\iota$ for an embedding $\iota$ of $F$. The modular symbols
and the classes before projection are defined on the same
modular curve. Transport of the Hecke quotient commutes with
both projections. In \cite[Lemma 13.10(2)]{Kato} choose the
smoothing integers greater than one and congruent to one
modulo $p$. The smoothing product is nonzero on every branch
and cancels by torsion-freeness in \cite[Theorem 12.4(2)]{Kato}.
Since the symbols span, transport respects the zeta morphism
and hence its specialisations.

Let $z$ be this class after twisting by one at the layer
$K$, and put $G=\Gal(K/\Q)$. For $b$ in $W$ or $W^\vee$
we use $\operatorname{cor}_{K/\Q}(z\otimes b)$. To see the
normalisation, in the induced module of \cite[Section 13.8, p.~228]{Kato}
the action on the group ring is $\gamma[s]=[s\bar\gamma^{-1}]$,
where $\bar\gamma$ is the image of $\gamma$ in $G$.
The equivariant map $[s]\mapsto s^{-1}b$ gives corestriction
under Shapiro's lemma. On restriction to $K$ the Shapiro
class has components $\sum_{s\in G}sz\otimes[s^{-1}]$,
which map to $\sum_{s\in G}sz\otimes sb$. These classes
correspond to the minus part of the homology of $D$.
The $\nu$-component of the dual exponential is therefore
\[
       \left(\sum_{\sigma\in\Gal(K/\Q)}
                    \nu(\sigma)\,\sigma D_x\right)\otimes e_\nu b .
\]
Here $e_\nu$ is the character projector in characteristic zero.
The sum has no factor $[K:\Q]^{-1}$. By
\cite[Theorem 12.5(1)]{Kato} in weight two at the critical
integer one, the Betti comparison on the line for the embedding
$\iota$ multiplies by $L^{\{p\}}((g^\iota)^*,\nu,1)$, with
a further factor $(-2\pi i)^{-1}$ up to sign from the Tate
twist. Passing to dual newforms permutes the embeddings, and
inverting the characters permutes the twists. After removing
the Tate factors, the product is $\pm L^{\{p\}}(D,1)$. These
scalars are eigenvalues of a single operator on the minus
homology. Its determinant therefore introduces no factor from
a character table or a field discriminant. This proves the
period identity required in Lemma~\ref{lem:bsdline}.

By the lattice independence proved after that lemma, we may
use $\bigoplus_{\lambda\mid p}T_\lambda(1)$ both for $B_g$
and for its dual under the rational identification. The
$p$-adic lattice of $W$ splits into one copy of $\Z_p[\zeta]$
for each $\tau$ with $\tau(-1)=\delta$. For the dual we choose
a generator of the inverse different for the trace pairing,
which gives the inverse character. In either case
the coefficient algebra is
\[
       R_{\lambda,m}=\mathcal O_\lambda\otimes_{\Z_p}\Z_p[\zeta]
         =R_\lambda/(\Phi_{p^m}(1+U)).
\]
This algebra is free over $\Z_p$. Derived base change of
$C^+$ specialises the determinant integrally. One can
take the cone of multiplication by $\Phi_{p^m}(1+U)$ on the
coefficients and then apply cochains. Under Shapiro's lemma
the projection on coefficients is the transfer with $b$
described above. By the rank-zero calculation the rational
specialisations have cohomology only in degree one. Hence
at each characteristic-zero factor we may split off an
invertible maximal minor in degree two and specialise the
wedge. Kato's zeta class is defined after inverting $p$ by
\cite[Theorem 12.5]{Kato}.

Use the same $\Z_p$-basis of $R_{\lambda,m}$ in both columns
of the domain and in every term of the free complex.
After restriction of scalars the contribution to the
valuation of the wedge is
\[
 v_p\det\nolimits_{\Z_p}\bigl(
   F_{\lambda,\tau}(\zeta-1): R_{\lambda,m}\to R_{\lambda,m}\bigr).
\]
The determinant is that of multiplication. This argument
also applies when $R_{\lambda,m}$ is not integrally closed.
Inversion of characters in the dual summand reindexes the sum. Lemma~\ref{lem:bsdline} gives zero
for the total sum and Lemma~\ref{lem:positive} gives nonnegativity for
each term, so every determinant is a unit. Modulo $\lambda$,
$\Phi_{p^m}(1+U)$ is a power of $U$, so any $F_{\lambda,\tau}$ in
$(\lambda,U)$ would map into the maximal ideal of $R_{\lambda,m}$ and
have non-unit determinant. This holds for both signs $\delta$, and
\eqref{eq:orders} yields the main conjecture.
\end{proof}

\subsection{The vertical prime of the cyclotomic algebra}\label{sec:twkato}

We establish the vertical inequality of Lemma~\ref{lem:positive}
without bounding residual cyclotomic cohomology. The same
calculation determines the reduction of the determinant
coordinate used in Section~\ref{sec:moment}.

\subsubsection{A calculation with maximal minors}

Let $\mathcal V$ be a complete discrete valuation ring with uniformiser
$\pi$ and residue field $K_1$ of characteristic $p$. For $h\ge1$, put
\[
 S=\mathcal V[[Y_1,\ldots,Y_{h(h+1)}]],\quad
 \mathfrak n=(\pi,Y_1,\ldots,Y_{h(h+1)}),\quad
 S_\nu=S/\bigl((1+Y_i)^{p^\nu}-1\bigr)_i,
\]
and write $\operatorname{aug}$ for evaluation at $Y=0$. For an
$h\times(h+1)$ matrix $A$, let $D(A)$ be the column of signed maximal
minors. View $A$ as a differential in degrees one and two.
Choose the signs so that the canonical map from the inverse
determinant line to $\ker A$ sends its basis to $D(A)$.
Over a field this map is an isomorphism when $A$ has full row rank.

\begin{lemma}\label{lem:twrow}
Let $A:S_\nu^{h+1}\to S_\nu^h$ satisfy $Az=0$. Suppose the entries of
$\bar A$ have zero constant terms and linearly independent linear terms
in $Y$ over $K_1$, and that
\[
 b=\min_i v_\pi(D_i(\operatorname{aug}A))<\infty,\qquad
                         \nu>\max(h,b).
\]
Write $\operatorname{aug}z=F D(\operatorname{aug}A)$
over the fraction field. Then $F\in\mathcal V$.
The degree-$h$ term of $\bar z$ is $\bar F$ times
the column of signed minors of the linear part of $\bar A$.
In particular these reductions determine $\bar F$.
\end{lemma}
\begin{proof}
Lift $A$ and $z$ to $S$. By induction using the binomial theorem,
the defining relations of $S_\nu$ lie in $\mathfrak n^{\nu+1}$,
so $Az\in\mathfrak n^{\nu+1}$. In the associated graded ring,
a linear change of variables fixing the initial form of $\pi$
makes the matrix of initial forms generic. Its signed minors
generate the kernel over the fraction field and have no
common factor. The minor omitting a given column is
independent of all entries in that column. A common irreducible
factor would therefore depend on none of the entries, nor
could it involve the extra variable. Unique factorisation
now gives the assertion over the polynomial ring.

If a solution has order $i<\nu$, its leading column lies in this graded
kernel, which is zero for $i<h$ and generated by the leading term of
$D(A)$ for $i\ge h$. Subtracting multiples of $D(A)$ recursively yields
\[
 z=G D(A)\pmod{\mathfrak n^\nu}\qquad(G\in S).
\]
Augmentation gives $v_\pi(F-\operatorname{aug}G)\ge\nu-b>0$,
so $F$ is integral and reduces to the constant term of $\bar G$.
Since $\nu>h$, the degree-$h$ term gives the stated formula.
\end{proof}

\subsubsection{Finding independent derivatives}

Fix an absolutely irreducible residual two-dimen\-sional system as in
Lemma~\ref{lem:positive} or Theorem~\ref{thm:twkato}. On a cyclotomic
branch with ring $R=\OO[[X]]$, the closed fibre $V_0$ is odd with
determinant a power of $\overline\omega$. Put
\[
 \mathcal V=\widehat{R_{(\varpi)}},\qquad
 K_1=\kk((X)),\qquad V=V_0\otimes_\kk K_1(\Psi),
\]
where $\Psi$ is the universal cyclotomic character (with inverse action
when required). Inverting $X$ in the residual Iwasawa complex computes
cohomology over $K_1$, by compactness. For duality, first
work over $\kk[[X]]$ with the contragredient action on the
Tate dual and Tate cochains at infinity. Cup products and the
invariant maps give the local and Poitou--Tate duality maps
between perfect complexes. Their reductions at $X=0$ are
the finite-coefficient dualities, so their cones vanish by
derived Nakayama. We can now invert $X$. The same argument
applies to extensions defined by continuous cocycles below,
since multiplying a cocycle by a power of $X$ makes it integral.
Because $\Psi$ is nonconstant on an open subgroup of inertia acting
trivially on $V_0$, neither $V$ nor $V^*(1)$ has local invariants at
$p$, and duality gives
\[
 H^2(\GG,V)^*\simeq\ker\bigl(H^1(\GG,V^*(1))\longrightarrow H^1(\Q_p,V^*(1))\bigr).
\]
Set $h=\dim_{K_1}H^2(\GG,V)$. By the Euler characteristic,
$\dim_{K_1}H^1(\GG,V)=h+1$.

\begin{lemma}\label{lem:twoaux}
Suppose $h>0$. For every $\nu\ge1$ there exist $h(h+1)$ distinct primes
$q_i\equiv1\pmod{p^\nu}$ outside any prescribed finite set such that
$V_0(F_{q_i})$ has no eigenvalue $1$ and the associated Bockstein maps
form a basis of $\Hom_{K_1}(H^1(\GG,V),H^2(\GG,V))$. Here the $i$th map
is obtained by allowing ramification at all $q_i$, twisting by the
tautological character of the order-$p^\nu$ quotient of
$(\Z/q_i\Z)^\times$ with parameter $1+Y_i$, and taking the Bockstein at
$Y_i=0$ with the other variables set to zero.
\end{lemma}
\begin{proof}
The image of $\ker\overline\omega$ on $V_0$ contains a nonidentity
element of order prime to $p$. Otherwise this image would be
a normal $p$-subgroup and hence trivial by irreducibility.
The representation would then factor through an abelian group.
Our element has determinant one and therefore no eigenvalue
one. Take the prime-to-$p$ part of a lift in $\ker\overline\omega$
inside the closed procyclic group it generates. The resulting
lift $g_0$ satisfies $\omega(g_0)=1$.

At primes whose Frobenius approximates $g_0$ on $(V_0,\omega)$,
the unramified and tame local cohomology of $V$ and $V^*(1)$
vanish. For both Frobenius tests it suffices to reduce at
$X=0$. Hence allowing ramification at these primes leaves the
groups in the statement unchanged.

Let $x\in H^1(\GG,V)$ and $\phi\in H^2(\GG,V)^*$.
Consider the extension $J=K_1\oplus V$ with action
\[
             g(u,v)=(u,gv+u x(g)).
\]
The Brauer sequence gives $H^2(\GG,K_1(1))=0$, so $\phi$
lifts to $\widetilde\phi\in H^1(\GG,J^*(1))$. Since $\phi$
restricts to zero at $p$ and $H^0(\Q_p,V^*(1))=0$, the
restriction of the lift comes from a unique class in
$H^1(\Q_p,K_1(1))$. Subtracting a multiple of the global
Kummer class of $p$ makes this local scalar class a unit class.

For a prime $q$ satisfying these conditions, the derivative of the character
is an additive class $\beta_q$ of conductor $q$, unramified
at $p$ and nonzero on tame inertia. Lifting $x$ modulo $Y^2$
shows that its Bockstein is $\beta_q\cup x$ up to sign. This
is also the obstruction to lifting $\beta_q$ to $J$, up to
sign. The unique $F_q$-fixed vector in $J$ above $1$ has
$V$-component $(1-F_q)^{-1}x(F_q)$. With a choice of tame
generator the pairing of the obstruction with $\phi$ is
proportional to
\begin{equation}\label{eq:scalarpair}
       \widetilde\phi(F_q)\bigl(1,(1-F_q)^{-1}x(F_q)\bigr).
\end{equation}
Fix a trivialisation of the local Tate line modulo $p$ at $q$.
At $p$ take for $J$ the derived inverse image of the unramified
cochains of $K_1$ under $J\to K_1$. The kernel $V$ therefore
has the full condition. At $q$ use unramified cochains for all
three modules, and at infinity use Tate cochains. These choices
give an exact triangle of Selmer complexes. Its scalar term has
zero $H^1$ by class field theory. Its $H^2$ vanishes by duality,
since the dual local conditions exclude the Kummer class of
$p$ at $p$ and that of $q$ at $q$. Thus $V\to J$ identifies
the obstruction groups in degree two. The adjusted lift
$\widetilde\phi$ satisfies the dual conditions.

On relaxing the condition at $q$, the singular local $H^1$
of $J$ maps isomorphically to that of $K_1$ by the local
acyclicity of $V$. Since $q\equiv1\bmod p$, the tame class
above $\beta_q$ sends a generator $\tau_q$ to
\[
 \beta_q(\tau_q)\bigl(1,(1-F_q)^{-1}x(F_q)\bigr).
\]
Its boundary is the required obstruction. Subtracting a global
cochain above $\beta_q$ leaves $x\cup\beta_q$ in $V$ up to sign.
There is no correction at $p$ since $\beta_q$ is unramified
there and the condition on $V$ is full. The local complex of
$V$ at $q$ is acyclic. By Poitou--Tate duality the boundary
pairs with the unramified lift by local Tate duality, giving
\eqref{eq:scalarpair} times $\beta_q(\tau_q)$ up to the common
choice of orientation. The factor is nonzero and independent
of $x$ and $\phi$.

Choose bases $x_i,\phi_j$ of the two spaces and carry out
the construction for each pair. On the kernel of $(V_0,\omega)$
the simultaneous additive values of the $x_i,\phi_j$ span
\[
              V^{h+1}\oplus (V^*(1))^h
\]
over $K_1$. To see this, first observe that restriction in
degree one is injective for each module. The quotient has a
central element acting on each by a nonidentity scalar, since
the cyclotomic image over the identity of $V_0$ is infinite.
The cocycle identity for this element kills first cohomology
of the quotient. The variable characters on this
central subgroup are inverse to each other, so the two
absolutely simple modules are inequivalent. A proper submodule
of the displayed semisimple module would give a linear
dependence in one of the two restricted lists. This proves
the spanning assertion.

At $g_0$ the expression \eqref{eq:scalarpair} vanishes by
averaging, since the scalar twist is trivial there. Replace
$g_0$ by $g_0[\sigma,\tau]$ with $\sigma,\tau$ in the kernel
of $(V_0,\omega)$. The $x_i,\phi_j$ vanish on the commutator.
In the lifted dual of the extension defined by $x_i$, the
extra scalar coordinate is, up to sign,
\[
            \phi_j(\tau)x_i(\sigma)-\phi_j(\sigma)x_i(\tau).
\]
Indeed, on this kernel the dual action subtracts evaluation
on $x_i$ from the scalar coordinate. The fixed vector is
unchanged. Bilinearity and the spanning assertion show that
these matrices span the space of $h\times(h+1)$ matrices.
Choose a basis among them. Linear independence is open in
the $X$-adic topology, so Chebotarev gives primes with
Frobenius representatives in the required neighbourhoods
and with the prescribed congruence on $\omega$. Changing a
tame generator rescales the corresponding test by a nonzero
scalar.
\end{proof}

\subsubsection{The vertical inequality}

\begin{proposition}\label{prop:verticaldirect}
For an absolutely irreducible residual system as in
Lemma~\ref{lem:positive}, or for the canonical lattice of $f$ with $M$
absolutely irreducible, the zeta coordinate is integral at the vertical
prime.
\end{proposition}
\begin{proof}
It suffices to treat each integral Euler system generator $z$ of
\cite[Theorem 12.6]{Kato}, as the finite quotient disappears on
localisation at $(\varpi)$. By Section~\ref{sec:arith}, the global
complex over $R$, initially unramified outside $p$, is perfect
and commutes with derived base change. After base change to
$\mathcal V$ there are no invariants, so the minimal complex has the
form $\mathcal V^{h+1}\to\mathcal V^h$ in degrees one and two. If $h=0$,
integrality of $z$ suffices. Otherwise the minimum valuation of the
maximal minors is the cokernel length, which is finite by
\cite[Theorem 12.4]{Kato}.

Choose $\nu$ larger than $h$ and this cokernel length, pick primes $q_i$
as in Lemma~\ref{lem:twoaux} outside the exceptional set of the Euler
system, and let $\mathcal D$ be the product of the order-$p^\nu$
quotients of $(\Z/q_i\Z)^\times$. Allow ramification at the $q_i$ with
inverse tautological action on $R[\mathcal D]$. By the residual
Frobenius test and Nakayama's lemma, the extra local terms are acyclic
over $R$, so augmentation recovers the original complex. Reducing to
$K_1$ shows that the minimal complex over $\mathcal V[\mathcal D]=S_\nu$
still has ranks $h+1$ and $h$, with reduced differential vanishing at
augmentation and linear terms equal to the Bocksteins of
Lemma~\ref{lem:twoaux}. Thus Lemma~\ref{lem:twrow} applies.

Projecting the classes of \cite[Example 13.3]{Kato} of conductor
$p^r\prod_i q_i$ to $\mathcal D$ and passing to the inverse limit in $r$
gives, via Shapiro's lemma and \cite[Propositions 8.10 and 8.12]{Kato},
an integral cycle whose augmentation is $z$ multiplied by the norm
factors at the $q_i$. Since $q_i\equiv1\pmod p$ and $V_0(F_{q_i})$ has
no eigenvalue $1$, each norm factor is a unit in $R$ (in either
reciprocal convention). Lemma~\ref{lem:twrow} then gives integrality of
the augmented determinant coordinate over $\mathcal V$. Since projection to a $\Delta$-character is integral,
we can cancel the norm factors on every branch.
\end{proof}

\subsection{From weight two to weight \texorpdfstring{$n$}{n}}\label{sec:moment}

Assume throughout this subsection that $M$ is absolutely
irreducible. We shall prove
\begin{equation}\label{eq:bk}
 \len_{\OO}H^1_f(\Q,(V_f^\vee/T_f^\vee)(-b))=L_\frakp.
\end{equation}
The link with the extension problem is the isomorphism
\begin{equation}\label{eq:sel}
 H^1_f(\Q,(V_f^\vee/T_f^\vee)(-b))[\varpi]\simeq U.
\end{equation}
$H^0(\GG,(V_f^\vee/T_f^\vee)(-b))=0$, so the long exact
sequence identifies residual $H^1$ with the indicated torsion
before we impose the finite condition. At $p$ the short weights
of $B$ and $M$ are disjoint. There is no map from $B$ to $M$
and hence no local invariant in $(V_f^\vee/T_f^\vee)(-b)$.

For the comparison in \cite[Section 7.1]{DFG}, twist both
graded pieces by $\omega^{-w}$. In their convention take
\[
 L_1=\OO(b-w)=\OO(-a),\qquad L_2=T_f^\vee(-w),\qquad
 \Hom_\OO(L_1,L_2)=T_f^\vee(-b).
\]
The filtration jumps are $a$ and $\{0,w\}$, all in
$[0,p-2]$. Thus $\operatorname{Fil}^0$ is the entire module
in both cases, and neither has a nonzero rational quotient becoming
unramified after twisting by $p-1$. At precision $h\ge1$ take
the extension over $\OO/\varpi^h$ with quotient $L_1/\varpi^hL_1$
and kernel $\varpi^{-h}L_2/L_2$. The preimage assertion after
(32) and Proposition 2.2 of the journal version of \cite{DFG}
identify the pullback of the finite condition with the short
extension condition. The common shift leaves the Hom module
unchanged.

Here is a direct check. Write $T=T_f^\vee(-b)$ and $V=T[1/p]$.
For a finite local class in $H^1(\Q_p,V/T)[\varpi]$ choose a
preimage $z\in H^1_f(\Q_p,V)$. The coefficient sequence lifts
$\varpi z$ to $y\in H^1(\Q_p,T)$. Undoing the Hom twist gives
an extension of $\OO(b)$ by $T_f^\vee$ inside a crystalline
extension with weights in $[0,w]$. Its reduction is short
and gives the original class under $v\mapsto v/\varpi$ from
$T/\varpi T$ to $V/T$, by the vanishing of local invariants.
Conversely, a short residual extension lifts with both graded
objects fixed by lifting the off-diagonal divided Frobenius
entries. Its rational class is crystalline, so division by
$\varpi$ gives a finite class on $V/T$. Away from $p$,
restriction to inertia is a homomorphism into the coefficient
module, hence unramifiedness pulls back as well. This proof
also applies to the nonsplit $M_x$ of Section~\ref{sec:result}
when the indicated invariants vanish and the weights are disjoint.

\begin{theorem}\label{thm:twkato}
For absolutely irreducible $M$, the cyclotomic zeta determinant of $f$
is a unit on every branch. Thus \eqref{eq:bk} holds and $L_\frakp>0$
implies $U\ne0$.
\end{theorem}

\subsubsection{The quotient in weight two}

Put $m=n-2$ and take $T_f$ to be the cohomological lattice of
\cite[Section 8.3]{Kato}. Thus $\overline\rho_f=M^\vee$. On the
cover of the modular curve parametrising a nonzero $p$-torsion
point $P$ of the universal elliptic curve, multiply by $P^m$
and take the trace to level one. On geometric cohomology this
gives the surjection
\begin{equation}\label{eq:moment}
 H^1(Y_1(p)_{\overline{\Q}},\kk)
       \longrightarrow H^1(Y(1)_{\overline{\Q}},
                            \Sym^{m}\mathcal E[p])
       \longrightarrow \overline\rho_f(m)=M(-1).
\end{equation}
We use the homological convention for the torsion sheaf, so
$\mathcal E[p]=\mathcal H^1(1)$ in the notation of
\cite[(8.4.1)]{Kato}. In both the Betti and the \'etale
realisations we use Kato's unnormalised trace to level one.
The permutation module on the modular stack uses all nonzero
vectors. For the trace on coarse curves take half this sum
in both
realisations, since $P$ and $-P$ have equal moments for
even $m$. The factor two is a unit. The first map comes
from the equivariant map
sending each nonzero vector in the permutation module to its
$m$th power. These powers span by the Vandermonde determinant
since $m<p-1$. Shapiro's lemma and the fact that $\SL_2(\Z)$
has $p$-cohomological dimension one give surjectivity on $H^1$.
The second map is the cohomological eigenquotient with its
image lattice. Tracing from a level of index prime to $p$
shows that this is also the $p$-lattice of
\cite[Section 8.3]{Kato}. The boundary vanishes at the
irreducible system.

To identify the quotient in \eqref{eq:moment}, twist both sides
by one and use Poincar\'e duality to pass to relative homology
with coefficients in the homological symmetric power. The map
then commutes with all covariant Hecke operators. Away from $p$
an isogeny transports $P$. At $p$ the level-one correspondence
sums over the $p+1$ kernels of order $p$. The kernel containing
$P$ contributes zero because $m>0$ and the other $p$ kernels
give $U_p$. The diamond operator $\langle u\rangle$ acts by
$u^m$. These eigenvalues, including the one at $p$, determine
the full maximal ideal of the weight-two homological Hecke
algebra at $\Gamma_1(p)$ attached to the weight-$n$ system.

The residual quotient at this ideal has dimension two.
Indeed, $2<n<p$ and the determinant of $M$ is ramified at $p$,
so Buzzard's multiplicity-one theorem applies
\cite[Appendix, Theorem 6.1]{RS}. The theorem concerns the
eigenspace in the torsion of the Jacobian. To pass to the
quotient, compose the second argument of the perfect homology
pairing with the Fricke involution. This makes the covariant
Hecke operators self-adjoint, since the transpose uses the
dual isogeny and Fricke conjugation interchanges the two
correspondences, including those for $U_p$. For this dimension
calculation we may work over the geometric field. The cusp
boundary in relative homology contributes only Eisenstein
systems.

Thus \eqref{eq:moment} agrees, up to isomorphism of the target,
with the reduction of a weight-two eigenquotient lifting the
full system. Such a lift exists as in
\cite[Appendix, Theorem 6.1]{RS}. To pass from the covariant
eigenvalues to Kato's cohomological convention we take the
conjugate newform, since the eigenvalues of $T'$ are the
conjugates of those of $T$ in \cite[Section 6.3]{Kato}.
We therefore choose $g$ with residual representation
\[
                    \overline\rho_g\simeq\overline\rho_f(m).
\]
Taking determinants shows that the nebentypus of $g$ reduces to
$\overline\omega^{-m}$. It is nontrivial, so the level is $p$. The form
$g$ cannot have CM. At prime level the discriminant-conductor
formula would force the CM character to have finite conductor
one, incompatible with infinity exponent one on the unit $-1$.
We may therefore apply Proposition~\ref{prop:weight2}.

\subsubsection{Compatibility of smoothed classes}\label{lem:moment}

Fix smoothing integers $c,d'>1$ prime to $6p$ with
$c\equiv d'\equiv1\pmod p$. For $\alpha\in\SL_2(\Z)$ and $S=\{p\}$, let
$Z_{c,d'}(k',r_0,j_0,\alpha)$ be the inverse system of
\cite[(8.1.2)--(8.1.3)]{Kato} before eigenprojection. On reduction, the
first map in \eqref{eq:moment} sends the level-$p$ class
$Z_{c,d'}(2,2,1,\alpha)$ to
\[
 \sum_{j_0=1}^{n-1} b_{j_0} Z_{c,d'}(n,2,j_0,\alpha)
\]
at level one, for coefficients $b_{j_0}\in\F_p$ independent of the
cyclotomic layer.

At each layer take the same full $p$-power level in the two
trace constructions of \cite[Sections 8.4, 8.9]{Kato}. In
the second map of \cite[(8.4.3)]{Kato} the tensor in weight
$n$ at $r_0=2$ is
\[
             e_1^{j_0-1}e_2^{n-j_0-1}\otimes\zeta^{-2}.
\]
In weight two the tensor is $\zeta^{-2}$. Write
$e=(e_1,e_2)^t$ for the reduced universal basis, with marked
point $P=e_2$, and define $C_\alpha$ by $\alpha^*e=C_\alpha e$.
In \cite[Sections 5.5 and 8.9]{Kato} pullback precedes trace.
For $(u,v)=(0,1)C_\alpha^{-1}$ we therefore have
\[
 P^m\alpha^*Z=\alpha^*\bigl((ue_1+ve_2)^m Z\bigr),\qquad
 b_{j_0}=\binom{m}{j_0-1}u^{j_0-1}v^{m-j_0+1}.
\]
Indeed, $\alpha^*(ue_1+ve_2)=e_2$. The same $K_2$ class
and Chern character occur on both sides, and $\det\alpha=1$
fixes the Tate tensor. Transitivity of trace, the projection
formula and naturality of the edge map give the claimed
identity without dividing by the degree of the full-level
cover. The same tensor formula identifies
the change from $r_0=n$ to $r_0=2$ with the cyclotomic twist
by $m$. These equalities hold after reduction of the inverse
systems, or equivalently in residual Iwasawa cohomology by
Shapiro's lemma.

After projection to the eigenquotients,
\cite[Lemma 13.10(2)]{Kato} identifies each term at $r_0=k'$
with the canonical zeta morphism evaluated on the integral
symbol $\delta(\cdot,j_0,\alpha)$ and multiplied by
\[
              (c^2-c^{k'+1-j_0}\sigma_c)
              ((d')^2-(d')^{j_0+1}\sigma_{d'}).
\]
There are no further Euler factors away from $p$. After
reduction and twisting, all these factors give the same
nonzero series $(1-\sigma_c)(1-\sigma_{d'})$ on the chosen
branch, since both integers lie in $1+p\Z_p$ and have
infinite order.

To check the twist, choose a full level divisible by the
conductor of the cyclotomic layer. Work modulo $p^t$ at
layers of exponent at least $t$. With the convention for the
constant field in \cite[Section 1.8]{Kato}, multiplication
by $\zeta_{p^t}^{\otimes m}$ comes from the cyclotomic base.
At full level $Lp^t$ the marked point of order $p$ is the
reduction of the corresponding linear combination of basis
points of order $p^t$. Thus the same choices give the twist
and the moment. Passing to the limit gives an integral change
of cyclotomic variable.

To specify the branches, let $\eta$ run over the characters
of $\Delta$ and let $\chi_X$ be trivial on $\Delta$ with
$\chi_X(\gamma_1)=1+X$. Compare
\[
  T_f(a)\otimes\eta\chi_X
      \qquad\text{and}\qquad
  T_\lambda(a-m)\otimes\eta\chi_X ,
\]
where $T_\lambda$ is the lattice of $g$, over common
coefficients. Their reductions agree by \eqref{eq:moment}.
Both use the untwisted Betti sign $(-1)^{a-1}\eta(-1)$,
since $m$ is even. For $g$ this amounts to
\[
 \tau=(\omega|_\Delta)^{a-m-1}\eta,\qquad
 1+U=\omega(\gamma_1)^{a-m-1}(1+X).
\]
For $u\in\{a,a-m\}$, Shapiro's convention
sends $[\gamma_1]$ to $\omega(\gamma_1)^{-u}(1+X)^{-1}$
on the branch $(\omega|_\Delta)^{-u}\eta^{-1}$.
These substitutions have integral inverses. Varying $\eta$
exhausts the branches, and $\eta=1$, $X=0$ gives the
specialisation at $a$ for $f$.

As $\alpha$ varies, the weight-two symbols span the image
lattice by integral Manin-symbol generation
\cite[Theorem 13.6 and the proof of Proposition 13.7]{Kato}.
This also follows from the description by relative paths at
$\Gamma_1(p)$.

\subsubsection{Congruence over the residue power series ring}

We now prove Theorem~\ref{thm:twkato}. Enlarging the coefficient ring if
needed, pair each branch of $f$ with the branch of $g$ matched by
\eqref{eq:moment}, identifying the residual complexes over $\kk[[X]]$.
Let $h$ be the common dimension of residual $H^2$ at the vertical prime.
If $h>0$, take $\nu$ larger than $h$ and both cokernel lengths in
Proposition~\ref{prop:verticaldirect}, and use the same auxiliary primes
$q_i$ avoiding $c,d'$ for both forms (for $h=0$ use no auxiliary primes).

We must compare the determinant bases before localisation.
By the base change of Section~\ref{sec:arith}, the isomorphism of the
residual quotients identifies the two complexes over
$R[\mathcal D]/\varpi$. We may choose minimal models with
identical reductions. A derived isomorphism between
minimal free complexes over a local ring is represented by an
isomorphism of complexes, as one sees by reducing to the
residue field. Changes of basis lift. Augmenting gives
compatible determinant bases over $R$.

Over $\mathcal V[\mathcal D]$ use Gaussian elimination with
lifts of the same invertible entries on both sides to split
off contractible summands with identical reductions. After
augmentation the changes of determinant bases have identical
reductions over $K_1$. Thus equality of the reduced coordinates
in the smaller minimal models implies equality in the original
bases, with no undetermined factor in $K_1^\times$.

The comparison of smoothed classes also holds at conductor
$p^r\prod_i q_i$. In \cite[Section 8.9]{Kato} use a common
full level divisible by this conductor and with the same
prime divisors. The
marked point and the tensor expansion modulo $p$ depend only
on the $p$-part and the common matrix $\alpha$. The projection
formula therefore identifies the reduced weight-two class
with the sum of reduced weight-$n$ classes over the common
group ring. The auxiliary extensions are disjoint from the
$p$-cyclotomic tower, so the twist at $r_0=2$ is unchanged.
There is no division by the order of $\mathcal D$.

The minimal models over $\mathcal V[\mathcal D]$ have no
degree-zero boundaries. Equality of the reduced classes
therefore gives equality of the reduced cycle vectors.
Lemma~\ref{lem:twrow} gives equal reductions of the augmented
determinant coordinates. For $h=0$ this follows directly from
freeness in rank one. The norm factors are units with the
same reduction after twisting, so we may cancel them.

Choose a weight-two symbol, or an integral linear combination
of symbols, generating the required Betti sign lattice.
By \cite[Lemma 13.10(2)]{Kato} the smoothing factors have
common nonzero reduction $(1-\sigma_c)(1-\sigma_{d'})$.
The remaining Betti coefficients in weight $n$ are integral.
Write $F_g,F_f$ for the determinant coordinates on generators
of the two Betti sign lines. Proposition~\ref{prop:weight2}
gives $F_g\in R^\times$. Proposition~\ref{prop:verticaldirect}
at the vertical prime and \cite[Theorem 12.5(3)]{Kato} at
horizontal primes give $F_f\in R$ by normality. Cancelling
the smoothing series in $K_1$ gives
\[
 u\,\bar F_g=v\,\bar F_f,\qquad u\in\kk[[X]]^\times,\quad v\in\kk[[X]].
\]
The choice of Betti generator and compatible bases before
localisation makes $u$ a unit already in $\kk[[X]]$. Hence
$F_f\in R^\times$.

\subsubsection{The finite Selmer group}

Specialise the unit determinant at $r=a<n/2$. The determinant
pairing identifies the lattice
\[
             T=T_f(a)\simeq T_f^\vee(-b).
\]
Since $n-a=b+1>(n+1)/2$, absolute convergence of the Euler
product gives $L(n-a,f)\ne0$. After inverting $p$ the only
cohomology is in degree one, with basis the specialised class
$z$ by \cite[Theorem 14.5(1),(2)]{Kato}. Integrally the unit
determinant gives
\[
             [H^1(\GG,T):z]=\#H^2(\GG,T).
\]
Thus $\mu=1$ in \cite[Proposition 14.16(2)]{Kato}. Residual
irreducibility kills both global invariant groups in that
formula. At level one its finite Selmer group is
$H^1_f(\Q,(V_f^\vee/T_f^\vee)(-b))$, since we impose the
finite condition at $p$ and unramifiedness elsewhere.

Apply \cite[Proposition 14.21(1)]{Kato} to the local index
$\nu$ of this same $T$. Here $p>n$, the level is one and
the conjugate newform is $f$. The valuation of
$(2\pi i)^{a-1}L(n-a,f)$ divided by the period on the Betti
line of sign $(-1)^{a-1}$ gives the corresponding length.
Choose generators in the rational spaces over $\Q(f)$
that generate the local lattices, as justified in
Section~\ref{sec:parabolic}. Since $n$ is even,
\cite[Section 2.3]{KT} gives
\[
 \operatorname{per}_f(\omega_f)^{(-1)^{a-1}}
   =(2\pi i)^{n-1}\Omega^{(-1)^{n-a}}(f)\gamma_f^{(-1)^{a-1}}.
\]
The quotient is therefore $L^{\alg}(n-a,f)$ up to a unit.
This gives \eqref{eq:bk}. Extending scalars multiplies
both the length and the normalised valuation
by the ramification index. Now \eqref{eq:sel} gives $U\ne0$
whenever $L_\frakp>0$.

\section{Deformation rings and a uniform Hecke bound}
\label{sec:weighted}

Our deformation conventions are common to both residual cases.
Coefficient rings are complete Noetherian local rings, and conditions on
them mean compatible conditions on Artinian quotients. We consider
framed deformations with fixed multiplier for symplectic similitudes and
fixed determinant for general linear groups. Since the dimensions are at
most four and $p\ge13$, the trace pairing on the derived Lie algebra is
perfect (using trace-zero matrices for fixed determinant).

\subsection{The local conditions}

At $p$ the framed symplectic deformation condition with short
weights $0,a,b,w$ and fixed multiplier is smooth of relative
dimension $14$ at the split system. The largest root
pairing is $w<p-1$, the derived group is simply connected and
the algebraic fundamental group of the adjoint group has order
two. Nonemptiness follows from the block-diagonal lift
$\omega^a\oplus\rho_f^\vee\oplus\omega^b$ when $M$ is
absolutely irreducible, and from the four character lifts of
weights $0,a,b,w$ in the split case. Both have multiplier
$\omega^w$. Thus \cite[Theorem A and Remark 1.1.2]{BL}
applies. Fixing the multiplier removes one unramified parameter.

We spell out which torsion points lie in this chart. Let
$A_0$ be a local Artinian coefficient algebra and $T$ a
free $A_0$-module whose underlying representation is short.
In the covariant convention let $D$ be its Fontaine--Laffaille
object. We reverse the weight signs of
\cite[Fact 4.10, Remark 4.11 and Lemma 4.15]{Booher}
to use $\HT(\omega)=\{1\}$. Full faithfulness transfers the
$A_0$-action to $D$. The module $D$ is free over $A_0$ and
its filtration steps are free direct summands. Strictness
identifies the reduction of each $\operatorname{gr}^i D$
with the corresponding graded piece for $T/\mm_{A_0}T$.
Tensor a composition series of $A_0$ with $T$ and use
exactness to obtain
\[
 \len_{A_0}(\operatorname{gr}^i D)=\len_{A_0}(A_0)
     \dim_{A_0/\mm_{A_0}}
          \operatorname{gr}^i D(T/\mm_{A_0}T).
\]
Thus the graded ranks are determined by the residual
composition factors. The general linear framed chart with
these ranks is formally smooth by lifting filtration
splittings, the invertible divided Frobenius matrix and
the frame.

For the symplectic condition consider the involution
\[
                   r\longmapsto\omega^w J^{-1}{}^t(r^{-1})J .
\]
It preserves integral characteristic-zero points of the
general linear chart because the twisted dual of a crystalline
lattice interchanges weights $i$ and $w-i$. These points
detect functions on the formally smooth chart. A power
series vanishing on every tuple in a sufficiently small
open polydisc is zero by the one-variable identity theorem
applied successively. Thus pullbacks of the defining ideal
vanish on the whole chart, including its Artinian points.
This avoids any tensor comparison in an interval of length
$2w$ \cite[Remark 1.1.9]{BL}. The lifts of a fixed point
over a square-zero kernel form an affine space on which the
involution acts. Averaging a lift with its image gives a
fixed lift since $2$ is a unit. Every symplectic short
truncation with the given multiplier belongs to this fixed
locus. The symplectic flag variety contributes four parameters
in addition to the ten group parameters. For $\GL_2$ with
fixed determinant and distinct short weights the dimension
is $3+1$. In both cases framing adds the usual coboundaries.

In characteristic $p$ we call a representation over
$\kk'[[u]]$ short if its reduction modulo $u^m$ is short for
every $m$. This property passes to subquotients and survives
extension of the coefficient field. It is independent of the
stable lattice. After scaling, each truncation of a second
lattice is a subquotient of a sufficiently long truncation of
the first. Comparing lattices over a common extension also
gives descent to a smaller field of definition, since the
original module is a direct summand after restriction of
scalars. The graded ranks just computed survive the lattice
change, and full faithfulness makes the filtered modules
compatible under truncation. Passing to the inverse limit
therefore gives a point of the same fixed-weight framed chart.

In particular a short extension of a higher Tate character by a
lower one splits locally. Lift the off-diagonal entries of
divided Frobenius as in \cite[Lemma 4.4]{KT}. The rational
finite cohomology group of the resulting strictly negative
twist vanishes, and the residual characters are distinct, so
there is no integral torsion.

At a crystalline lift in characteristic zero the tangent
condition on cohomology is the finite condition. For example,
a mixed tangent direction between crystalline planes gives a
crystalline extension on forgetting the dual numbers.
Conversely, placing the extension and its symplectic adjoint
in square-zero blocks gives the required infinitesimal lift.
Clearing denominators and applying integral comparison recovers
the same tangent space after inverting $p$. At finite places
away from $p$ we impose the unramified condition unless we
specify otherwise.

\subsection{The obstruction complex}

For a number field $L$, let $S$ be a finite set of places containing
all infinite places and all places above $p$. Write $G_S$ for the
Galois group of the maximal extension of $L$ unramified outside $S$.
For a Lie module $W$ with a framed local
condition at a finite place $v\in S$, set
\[
 U_v^\bullet=\bigl[\,C^0(\Gal_{L_v},W)\longrightarrow
 Z^1_{\mathcal L_v}(\Gal_{L_v},W)\,\bigr]
\]
in degrees zero and one, where $Z^1_{\mathcal L_v}$ is the tangent
image of a smooth chart and contains all coboundaries. Use the full
complex for an unrestricted place and the zero complex for a strict
condition remembering the local identification. With continuous cochains
put
\[
 C_{\mathcal L}(W)=
 \operatorname{fib}\left(
 C^\bullet(G_S,W)\oplus\bigoplus_{v\in S_f} U_v^\bullet
 \longrightarrow \bigoplus_{v\in S_f} C^\bullet(\Gal_{L_v},W)
 \right).
\]
The map is restriction minus the local entries. At infinity
we use the Tate convention for odd $p$. For smooth local
conditions invariant under conjugation, $H^1_{\mathcal L}$
is the Selmer group. More precisely, at smooth places put
$\mathcal L_v=H^1(U_v^\bullet)\subset H^1(\Gal_{L_v},W)$.
When all the finite local conditions are smooth, the long
exact sequence gives
\[
\begin{split}
 H^1(G_S,W)&\longrightarrow
  \bigoplus_{v\in S_f} H^1(\Gal_{L_v},W)/\mathcal L_v
       \longrightarrow H^2_{\mathcal L}(W)\\
 &\longrightarrow H^2(G_S,W)
       \longrightarrow\bigoplus_{v\in S_f} H^2(\Gal_{L_v},W).
\end{split}
\]
Thus the obstruction group is an extension of the kernel of
the last restriction map by the cokernel of the first.
Dualising the fibre and applying local Tate and Poitou--Tate
duality identifies its
dual, for finite coefficients, with the degree-one group for
the Tate dual with orthogonal local complexes. At a smooth
place this gives the orthogonal complement in local $H^1$.

Over $\Q$, when $H^0(G_S,W^\vee(1))=0$ and the local conditions are
smooth, the Euler characteristic formula gives
\begin{equation}\label{eq:ec}
 \begin{split}
 \dim H^1_{\mathcal L}(W)-\dim H^2_{\mathcal L}(W)
 ={}&\dim H^0(G_S,W)-\dim W^{c=1}\\
   &+\sum_{v\in S_f}
        \left(\dim\mathcal L_v-\dim H^0(\Gal_{\Q_v},W)\right).
 \end{split}
\end{equation}
Here $c$ is complex conjugation. Over a
number field we sum over the archimedean places. An unramified
condition contributes zero. For the short condition, subtracting
local coboundaries from the framed dimension leaves the
dimension of the flag variety in the sum. The ordinary
condition of Section~\ref{sec:wall} is not smooth. There we
compute its contribution using the full complex for one
simple root.

To calculate the obstruction over a small extension, lift
the global matrices with the prescribed multiplier and choose
lifts in the local charts. The defects of multiplicativity
and the differences from the local lifts form a degree-two
cocycle by associativity and restriction. Changing the lifts
adds a coboundary. If the class vanishes, correcting the
matrices and charts gives a lift. Conjugation invariance of
a chart absorbs any local change of frame. The calculation
also works relative to a prescribed base for the local conditions.

\subsection{Framing and equations}\label{sec:slice}

For the split system we retain the conjugation action of the
diagonal symplectic automorphism torus and choose a slice
transverse to the remaining changes of basis. For four
characters it suffices to diagonalise a fixed tame generator
at $p$ in the prescribed order. Its eigenvalues are distinct,
and the lines whose weights sum to $w$ pair with one another.
For absolutely irreducible $M$ we use the following slice.

\begin{lemma}\label{lem:slice}
At $A\oplus M\oplus B$, one may eliminate nine formal framing
coordinates while preserving the action of
$\lambda(q)=\mathrm{diag}(q,1,1,q^{-1})$. In the resulting basis, every
invariant subspace after mapping to a field (even after scalar
extension) is a sum of coordinate blocks.
\end{lemma}
\begin{proof}
Under the diagonal lift, the image of $\OO[\GG]$ is
$\OO\oplus\mathrm M_2(\OO)\oplus\OO$ by absolute irreducibility,
multiplicity one and Nakayama's lemma. Equip the group algebra
with the involution $g^*=\omega^w(g)g^{-1}$. Choose an element
with diagonal image $\mathrm{diag}(1,0,0,-1)$ and take
half its difference from its adjoint. In every deformation
the resulting matrix is skew-adjoint. Hensel factorisation at
the three residual eigenvalues gives spectral summands of
ranks $1,2,1$. The outer lines pair with each other and the
middle summand is their orthogonal complement. Requiring
these summands to be the coordinate blocks imposes six
conditions, since the smooth space of such decompositions
has stabiliser $\mathbb G_m\times\Sp_1$ and dimension six.

Compress a second group algebra element to the middle block,
choosing it to reduce there to $\mathrm{diag}(1,-1)$.
Set its two off-diagonal entries to zero. For a third element
fix the $(1,2)$ entry of the middle block at its residual
value one. These three conditions on the $\Sp_1$ basis are
independent. The first two diagonalise the compression and
the third determines a unique square root congruent to one.
All these operations commute with $\lambda$.

The differential of the nine conditions on $\mathfrak g$ is
therefore surjective with kernel $\mathrm{Lie}(\lambda)$.
Restrict conjugation to a formal complement of this kernel.
The formal implicit function theorem gives the required
product decomposition. For a representation already block
upper or lower triangular the invariant coordinate flags
agree with the corresponding spectral flags, so these choices
preserve triangularity.

The spectral projectors belong to the algebra generated by the
representation over the slice ring. Indeed, the factors of
the characteristic polynomial of the skew-adjoint matrix are
coprime, so the projectors are polynomials in that matrix by
B\'ezout's identity. By Nakayama's lemma the compression of this
algebra to the middle block is the full matrix algebra. Hence
every invariant subspace is a sum of coordinate blocks, even
after extension of scalars.
\end{proof}

Both slices eliminate exactly the global coboundaries. Over a fixed base
for the local conditions, choose homogeneous parameters lifting linear
coordinates on $H^1_{\mathcal L}$ (using linear combinations of matrix
entries minus lifted constants, plus any weight-zero unramified diagonal
parameters). Assign to each coordinate the weight by which its
\emph{value} transforms under conjugation. The $(i,j)$ entry for
characters $e_i,e_j$ has additive weight $e_i-e_j$.

Let $P$ be the power series ring over the base in these
variables, $\mathfrak n$ its maximal ideal and $I$ the ideal
defining the slice. Choose a homogeneous basis $(e_i')$ of
$H^2_{\mathcal L}$. The obstruction to lifting the universal
solution from $P/I$ to $P/\mathfrak n I$ has the form
\begin{equation*}
              \sum_i e_i'\otimes f_i\bmod\mathfrak n I .
\end{equation*}
The kernel is finite, so we may compute on sufficiently long
Artinian quotients. For example, an open ideal disjoint from
the kernel gives continuous set-theoretic lifts of the
matrices.

The coefficients span $I/\mathfrak n I$. Otherwise quotienting
by their span would leave a nonzero small extension over which
the universal solution lifts. After normalising the frame, the
new parameter values differ from the original ones by elements
of the small kernel. Every relation in $I$ has zero relative
linear part at the closed point, so its value is unchanged.
This contradicts the survival of a relation in the kernel.
Nakayama's lemma now gives generators of $I$. By equivariance
we may project to the individual weights at every truncation
and take the generators homogeneous of the weights of the
$e_i'$. This list may contain redundant or zero equations.
The argument applies over the local group algebras used below.

\subsection{Detecting a nonconstant family}

By an \emph{arc} we mean a homomorphism to the valuation ring of a
local field of characteristic $p$ with finite residue field, or the
associated representation. Let $C$ be a complete Noetherian
local $\OO$-algebra with finite residue field. Every nonempty
open subset of $\Spec(C/\varpi)$ avoiding the closed point
contains the generic point of an arc. Choose a nonempty
principal open $D(f)$ inside it. Pass to a domain quotient
of $C/\varpi$ on which $f$ survives and extend $f$ to a
system of parameters. Kill the other parameters and normalise
a one-dimensional component retaining $f$. This gives
$\kk'[[s]]$ for a finite extension $\kk'$ of the residue field.
For a nonempty $D(f)$ in $\Spec(C[1/p])$, clear denominators
and apply the same construction to $\varpi f$ in $C$. The
normalisation is a complete discrete valuation ring with
finite residue field in which $\varpi$ is nonzero, hence is
finite over $\OO$.

The invariant ring is the completed algebra of monomials of
weight zero modulo the invariant relations. By Dickson's lemma
the nonzero balanced exponents have only finitely many minimal
elements in the componentwise order. They generate the
semigroup. For any fixed weight the same argument gives
finitely many minimal exponents, so the weight space is a
finite module over the invariant ring. For power series,
assign each monomial to one of its minimal divisors. The
projections pass to quotients by closed homogeneous ideals.

Consequently, if every balanced monomial of positive degree
vanishes on every arc of the special fibre, the invariant
special fibre is Artinian. The preceding curve argument
makes each of its finitely many generators nilpotent.
Completeness then gives finiteness over the base for the
invariant ring and every weight space.

\begin{lemma}\label{cor:growth}
A short arc has a fixed upper ramification bound at $p$ across all its
truncations. An arc with virtually abelian image and bounded
ramification at the finitely many allowed places has finite image.
\end{lemma}
\begin{proof}
Each truncation, viewed over $\F_p$, is killed by $p$ and
is locally torsion crystalline in the same short interval.
After forgetting the coefficient action we can lift the
filtration and an invertible matrix of divided Frobenius over
$\Z_p$. The bound in \cite[Theorem 1.1]{CL} is independent
of the rank. Apply it with torsion exponent one and weight
bound $w$, taking the dual if the sign convention requires it.

For the second assertion pass to a finite extension over
which the image is abelian. Herbrand's restriction formula
preserves a finite upper bound, so class field theory makes
all the finite images factor through a fixed ray class group.
\end{proof}

\subsection{A Hecke bound independent of the auxiliary primes}
\label{sec:bern}

We shall exclude arcs on which the trace of the linear
representation varies. A change of frame alone can vary matrix
entries while fixing all the Hecke polynomials. We will choose
a place where the trace varies and keep it outside the auxiliary
level. At the new places two Frobenius eigenvalues may coincide
at the closed point. The estimate below records the cost of
their difference and uses cohomology in every degree, including
torsion.

\begin{lemma}\label{lem:heckebound}
Consider $\GL_h$ with $h=4$ over $\Q$, $h=2$ over a totally real field
or $h=3$ over an imaginary quadratic field, with $p>h$. Fix a
cohomological weight, a level away from a varying finite set $Q$ of
places (hyperspecial outside $Q$ and a fixed set), and an integral
spherical trace operator $T_r$ at a fixed place outside $Q$. At each
$q\in Q$, assume that the residue cardinality is $1\pmod p$ and that the
local representation is an irreducible principal series whose inducing
characters on units have $p$-power order and trivial product. In
unitary normalisation assume that their ordered values $t_{q,i}$
on a uniformiser are $p$-adic units. There is a monic polynomial
$P\in\Z_p[X]$, independent of $Q$, such that every cuspidal
cohomological system with these local data satisfies
\begin{equation}\label{eq:heckebound}
 v(P(T_r))+\sum_{q\in Q}\sum_{i<j} v(t_{q,i}-t_{q,j})
 \ \ge\ \min\bigl(\{v(p)\}\cup\{v(\delta-1)\}_\delta\bigr),
\end{equation}
where $\delta$ runs over all tame character values on units at $q\in Q$.
The bound allows permuting the $t_{q,i}$ and scaling them by a common
unit at each $q$.
\end{lemma}

\begin{proof}
The normal closure of the ground field is totally real
or imaginary quadratic and does not contain $\mu_p$, since
in the imaginary quadratic case $p>3$. By Chebotarev take
a rational prime $\ell_0>2$ splitting completely in that
closure with $\ell_0\not\equiv1\bmod p$, away from $r,p$
and the fixed exceptional set. No place above $\ell_0$
lies in any $Q$. Impose principal level at all these places.
This preserves the invariant vectors in question and makes
the level neat. Indeed every eigenvalue in the restriction
of scalars differs from one by an element of $\ell_0$-adic
valuation at least one, with $v_{\ell_0}(\ell_0)=1$. The
group of such units is torsion-free.

Write $F$ for the ground field. Choose a lattice in the
algebraic coefficient system over the integers of a fixed
finite extension of $\Q_p$, stable under the level at $p$.
At infinity divide by the identity component of a maximal
compact subgroup and by the positive real points of the
split centre over $\Q$ \cite[Section 2.2]{DR}. We use the
cohomological normalisation, so the character of this centre
cancels that of the coefficients. The change from unitary
normalisation is a fixed power of the norm.

The arithmetic stabilisers are trivial. An element fixing
a point has finite components in a conjugate of the level,
so its determinant is a unit at every finite place. At
infinity it lies in a conjugate of the maximal compact
subgroup times a common positive scalar $c$. The product
formula gives $c^{h[F:\Q]}=1$. Thus the stabiliser lies in
a compact adelic set. It is finite by discreteness of
$\GL_h(F)$ and trivial by neatness.

Restrict scalars on the lattice to $\Z_p$ throughout the
argument with covers. At the fixed level, hyperspecial also
at $Q$, the finite Borel--Serre model gives finite-dimensional
cohomology over $\F_p$, zero outside a finite range. Lift a
common monic annihilator of $T_r$ in all these degrees to
$P\in\Z_p[X]$. Both the model and $P$ are independent of $Q$.
In particular, we reduce a $\Z_p$-complex modulo $p$ even if
the original coefficient field is ramified.

First impose Iwahori level at $Q$. Because each residue cardinality is
$1$ modulo $p$, the mod-$p$ Bernstein presentation at each $q\in Q$ is
the skew group algebra of Laurent polynomials in $X_1,\ldots,X_h$ by
$S_h$ (taking the square root of the residue cardinality congruent to
$1$, as before \cite[Proposition 5.10]{Whit}). Writing
\[
 \prod_{i<j}(X_i-Y_j)=\sum_\alpha f_\alpha(X)g_\alpha(Y),
\]
every nonidentity $\sigma\in S_h$ satisfies $\sigma(j)<j$ for some $j$,
so substituting $Y_j=X_{\sigma(j)}$ kills the product. In the skew group
algebra this gives
\[
 \sum_\alpha f_\alpha\Bigl(\sum_{\sigma\in S_h}\sigma\Bigr)g_\alpha
  =\prod_{i<j}(X_i-X_j),
\]
placing the Vandermonde determinant in the two-sided ideal of the
hyperspecial averaging idempotent $(h!)^{-1}\sum_{\sigma\in S_h}\sigma$.
Since the actions at distinct places commute and the indices are prime
to $p$, the product of these idempotents factors through the fixed level by trace and
pullback, so $P(T_r)$ times the product of the Vandermonde determinants
annihilates the mod-$p$ Iwahori cohomology in every degree.

At each $q\in Q$, pass to the cover defined by the $p$-part of the
diagonal residue torus modulo scalars, and let $\Delta$ be the product
of these quotients. By triviality of the stabilisers the
cover is a $\Delta$-torsor over each component of the base.
Its cellular cochains form a bounded complex of
finite free $\Z_p[\Delta]$-modules. Lifting each cell identifies
the augmentation with the complex downstairs. Under this
identification, specialisation at a character is the
tensor product with the corresponding rank-one module.

Torus translations lift to commuting operators in the derived
category over this group ring. Let $I$ be the Iwahori and
$z$ a dominant diagonal translation. For $h\in I\cap zIz^{-1}$
the diagonal entries of $h$ and $z^{-1}hz$ agree. The two maps
to the diagonal residue quotient modulo scalars therefore
coincide, also on its $p$-part. This identifies the two
pullback torsors on the correspondence equivariantly.
The resulting operator on cochains with regular coefficients
has the same normalisation after augmentation. The
compact torus lies in both stabilisers of the representative
and maps onto the diamond quotient, so the index is unchanged.
These are the translations of \cite[Proposition 5.7]{Whit}.
Multiplying each determinant by a sufficiently dominant
monomial clears all inverses. Its value is a unit, so we may
work integrally with positive translations alone.

Represent the product operator by a chain map on the finite
free complex. After augmentation and reduction modulo $p$ this
map is null homotopic. Indeed, a complex of $\F_p$-vector spaces
splits, and the map is zero on cohomology in every degree.
Lift the homotopy entry by entry over $\Z_p[\Delta]$
and subtract its differential. The entries of the resulting
map lie in $(p,\delta-1:\delta\in\Delta)$, where $\delta$
here denotes a group element. After specialising to a character
and extending the ring of integers, divide the map by a scalar
of valuation equal to the minimum in \eqref{eq:heckebound}.
The terms are torsion-free, so the quotient is still a chain
map. Its characteristic-zero eigenvalues are integral, as one
sees by passing to cohomology modulo torsion.

After extension of scalars in characteristic zero, take the
summand corresponding to the chosen coefficient embedding.
By Borel's inclusion of cuspidal cohomology, each such system
contributes to ordinary cohomology, equivariantly for the
finite Hecke operators. Its contribution is the tensor
product of the nonzero relative Lie algebra cohomology at
infinity with the finite-level invariants
\cite[Section 2, (2.3)--(2.5)]{DR}. It remains to identify
the translation eigencharacter on those invariants.
The chosen ordering gives a character of the unit torus
trivial on scalars, hence a character of $\Delta$. Apply
\cite[Proposition 5.7 and Lemma 5.15]{Whit} for the Borel.

We record equivariance of the Jacquet identification, also
for the parabolic used in Section~\ref{sec:lower}. Write
$P=LN$ for the parabolic, $K$ for the kernel of the diamond
quotient of the parahoric, $L_1=K\cap L$ and $N_0=K\cap N$.
For a positive Levi torus element $z$, Iwahori decomposition
gives representatives $l_i n_j z$ for $KzK/K$, where $l_i$
represent $L_1/(L_1\cap zL_1z^{-1})$ and $n_j$ represent
$N_0/zN_0z^{-1}$. Indeed, the opposite unipotent part of $K$
lies in $zKz^{-1}$, and the intersection on the parabolic
projects onto $L_1\cap zL_1z^{-1}$ with kernel $zN_0z^{-1}$.
The normalised Jacquet projection kills the $N$-action
and introduces a factor $\delta_P(z)^{1/2}$. Since
$[N_0:zN_0z^{-1}]=\delta_P(z)^{-1}$, the operator
$\delta_P(z)^{1/2}[KzK]$ induces $[L_1zL_1]$. The equality
extends upon inverting a strongly positive central translation.

Before localisation, the normalised Jacquet module has the
permutations of the inducing character as its composition
factors, by the first calculation in the proof of
\cite[Lemma 5.16]{Whit}. Taking compact torus invariants
is exact in characteristic zero. The ordered character thus
occurs on this diamond component for the commuting translation
algebra, even if some residual eigenvalues coincide.
Inverting the diamond character leaves the minimum unchanged,
and the algebraic and
unitary normalisations of the uniformiser parameters differ
by common units. Applying the divisibility just proved to this
eigenvalue gives \eqref{eq:heckebound}.
\end{proof}

\begin{corollary}\label{cor:boundedarc}
Let $F$ be the ground field in Lemma~\ref{lem:heckebound},
and let $k'$ be a finite field of characteristic $p$.
Suppose that the continuous linear representation
$\rho:\Gal_F\to\GL_h(k'[[u]])$ is unramified outside a fixed
finite set and that
\[
                    \tr\rho(g)\notin k'
               \qquad\text{for some }g\in\Gal_F.
\]
Fix the cohomological weight and the level away from the new
places. There exist a good place $r$, outside any prescribed
finite set, and a finite precision $N$ with the following
property. Consider systems as in Lemma~\ref{lem:heckebound}
with $r\notin Q$ whose normalised trace at $r$ agrees with
that of the arc through precision $N$. If $\#Q\le B$ and
$v(t_{q,i}-t_{q,j})\le C$ for every $q\in Q$ and $i<j$, then
the right hand side of \eqref{eq:heckebound} is bounded in
the valuation scale of the arc. The choices of $r,N$ are
independent of $B,C$.
\end{corollary}
\begin{proof}
Truncate $\rho$ at a precision at which $\tr\rho(g)$ still
differs from its constant term. The resulting image is finite.
Chebotarev gives a good place $r$ with the same truncated
trace and avoids the prescribed places. Write $x_r$ for the
value on the arc of the integral trace operator at $r$.
A fixed normalising unit merely multiplies the trace by a
nonzero constant after reduction. We may enlarge $k'$.

Take $P$ from Lemma~\ref{lem:heckebound} for this $r$.
Its reduction $\overline P$ is monic. An element of $k'((u))$
algebraic over a finite field is constant, so
$m=v(\overline P(x_r))$ is finite. Choose $N>m$ in the same
scale. If the right hand side of \eqref{eq:heckebound} were
unbounded, we could take a sequence along which it tends to
infinity. Then $v(p)$ would tend to infinity as well. The
maximal ideal of the fixed coefficient ring would vanish
through precision $N$, since its absolute ramification index
is fixed. Under the truncated identifications of
Section~\ref{sec:pointlift}, agreement at $r$ would therefore
give $v(P(T_r))=m$ eventually. But \eqref{eq:heckebound} gives
\[
 \min\bigl(\{v(p)\}\cup\{v(\delta-1)\}_\delta\bigr)
       \le m+B\binom{h}{2}C,
\]
a contradiction.
\end{proof}

\section{The adjoint trace field and deformations of an arc}

\subsection{The adjoint image and continuous cocycles}\label{sec:dense}

Suppose the projective image of an arc is Zariski dense in an adjoint
group of type $A_1$ or $C_2$ over the arc's fraction field, with linear
group $\GL_2$ or $\GSp_2$ in characteristic $p$ and fixed determinant or
multiplier of finite prime-to-$p$ order. We treat one absolutely
simple adjoint group here. The two factors interchanged by
Galois conjugation are treated separately in
Lemma~\ref{lem:pairpink}. We assume that the source group
acts nontrivially on $\mu_p$. This holds over $\Q$ and over
each quadratic field used below because $p\ge13$.

\subsubsection{A field of definition}

By \cite[Main Theorem 0.2, Proposition 0.6 and Theorem 0.7]{Pink},
the projective image is open in $G(K)$ for an adjoint form
$G$ over the closed field $K=k_0((s))$ generated by the
adjoint traces (with $k_0$ finite). Indeed the adjoint module
is absolutely simple in these types for $p\ge13$, and Pink's
isogeny has nonzero differential, hence is an isomorphism.
The lifted commutator closure is open in the simply connected
cover. Its image is open since the covering is separable,
and lies in the compact projective image. In our arc
arguments $K$ denotes this field of characteristic $p$, and
$W=\mathrm{Lie}(G)$ has nondegenerate Killing form. Let $H$ be the joint
image of the projective representation and $\overline\omega$ (possibly
including a fixed finite cyclotomic quotient), and $\Delta_0$ its
kernel. The subgroup with trivial cyclotomic coordinate is open in
$G(K)$.

To differentiate the linear representation we first realise
it over a finite separable extension $L/K$, up to equivalence
over a common extension. The group splits over a finite
separable extension and these types have no diagram
automorphisms. After splitting, lifting a projective element
with prescribed multiplier requires at most a square root.
A local field of odd residue characteristic has finitely many
square classes. Thus a single conjugation puts all the matrices
over such an $L$. Their image is compact and preserves a lattice.

After a further tame extension we may take the lattice to be
self-dual. Start with a stable lattice and its dual. In
simultaneous elementary divisor coordinates take the midpoint
of their exponents, doubling the ramification index if needed.
The entrywise valuation inequalities for a matrix preserving
both lattices imply the inequalities for this intermediate
lattice. A symplectic elementary divisor basis shows that it
is self-dual.

If the original reduction is split, we can arrange split
reduction here too. Choose a composition flag in the reduction
of a stable lattice with multiplicity-free semisimplification.
Scale the graded pieces by strictly ordered, sufficiently small
rational valuations so that the strictly triangular entries
vanish modulo the new uniformiser. In the symplectic case use
opposite scalings on dual pieces of a stable isotropic flag
with semisimple middle quotient. To construct the flag, choose
a simple submodule. If it is nondegenerate, split it off
orthogonally. If it is isotropic, continue in its orthogonal
quotient.

The lattice and descent argument in Section~\ref{sec:weighted}
puts these compatible truncations on the short framed chart
with the original graded ranks. Separability gives a unique
extension of $s\,d/ds$ to $L$.
The derivative of the arc is an admissible tangent vector over
$L$. The smooth short local chart is given by convergent
series near the residual point. Differentiation on $L$ is
continuous with bounded loss of valuation, so differentiating
the matrices gives a vector in the tangent space of the chart.
Its class modulo coboundaries is nonzero, since otherwise
every adjoint trace would lie in $K^p$.

\subsubsection{The class of the derivation}

\begin{lemma}\label{lem:continuous}
In continuous cohomology over $K$,
\[
 \dim_K H^1(H,W)\le1,\qquad H^1(H,W(1))=0.
\]
After extension to $L$, $H^1(H,W)$ is generated by differentiating the
projective representation.
\end{lemma}
\begin{proof}
First take a compact open subgroup $J$ of $G(K)$. The
$\F_p$-span of the matrices $\operatorname{Ad}(g)$
for $g\in J$ is an open subring of $\mathrm{End}_K(W)$.
The images of the differentials of the adjoint map
span the matrix algebra over $K$. They span the matrices
$\operatorname{Ad}(g)\ad X$ for $X\in W$, and the assertion
follows from absolute irreducibility, Burnside's theorem and
the fact that the $\ad X$ have zero common kernel. Finitely
many points suffice. The sum of the adjoint maps on the
corresponding product of copies of $J$ is submersive there.
By the inverse function theorem its image contains an open
set on which the sum admits a continuous local section.

For a continuous $W$-valued cocycle $c$ on $J$, we claim that
\begin{equation}\label{eq:linearrelations}
 \sum_i b_i\operatorname{Ad}(g_i)=0\quad\Longrightarrow\quad
 \sum_i b_i\ad(c(g_i))\operatorname{Ad}(g_i)=0
 \qquad(b_i\in\F_p).
\end{equation}
Choose analytic coordinates at the identity with tangent
space $W$. For large $r$ let $J_r$ consist of elements of
coordinate valuation at least $r$. By continuity,
$e(r)=\inf_{u\in J_r}v_s(c(u))$ tends to infinity. We need
the stronger estimate
\[
                 e(2r-C)-r\longrightarrow\infty
                    \quad\text{for every fixed }C .
\]
For some fixed $C_0$ the closed commutator subgroup of $J_t$
contains $J_{2t+C_0}$ for all large $t$. The leading
term of the commutator is the Lie bracket. Since $W=[W,W]$,
brackets of a fixed lattice span a lattice containing $s^{C_0}$
times the original lattice. Thus a vector of valuation
$2t+C_0+i$ is a sum of brackets of vectors of valuations at
least $t$ and $t+i$. In the product of the corresponding
commutators the higher terms have valuation at least
$3t+i-O(1)$. For large $t$ each iteration raises the precision
by at least one, proving the inclusion. The cocycle identity
on commutators gives $e(2t+C_0)\ge t+e(t)-O(1)$. Taking
$t=r-O(1)$ proves the estimate.

For $X\in W$ choose $u_r$ with coordinate $s^rX$. In the
product of $g_i u_r g_i^{-1}$ with multiplicities representing
$b_i$, the linear terms cancel by the relation on the left of
\eqref{eq:linearrelations}. The product has coordinate valuation
at least $2r-O(1)$, so its cocycle value divided by $s^r$
tends to zero. In this limit we can add the cocycle values
of the factors without the action of the preceding factors.
Indeed, each action is $1+O(s^{r-O(1)})$ and each cocycle
value tends to zero. In the identity
\[
 c(g_i u_r g_i^{-1})=\operatorname{Ad}(g_i)c(u_r)
       +(1-\operatorname{Ad}(g_i u_r g_i^{-1}))c(g_i)
\]
the first terms sum to zero. Dividing the remaining terms
by $s^r$ and taking the limit gives the right side of
\eqref{eq:linearrelations} applied to $X$.

It follows that
$\operatorname{Ad}(g)\mapsto\ad(c(g))\operatorname{Ad}(g)$
extends additively to their $\F_p$-span. The cocycle
identity gives the Leibniz rule there and the local section
gives continuity. This ring contains an open matrix lattice,
so inverting some $s^N$ gives the full matrix algebra.
The derivation extends uniquely and continuously to this
algebra. Its restriction to the centre is a multiple of $d/ds$
by continuity. A derivation vanishing on the centre is inner,
as one sees on matrix units. In that case $\ad c$ is a
coboundary in $\mathrm{End}(W)$. The nondegenerate
Killing form splits off $\ad W$ as a $G$-summand by trace
orthogonality, so $c$ itself is a coboundary. This proves
the dimension bound for $J$.

For $H$ restrict to the open normal subgroup with trivial
cyclotomic coordinate. It has no invariants on $W$, so
restriction is injective. The map from its untwisted
cohomology to derivations of the centre is invariant under
conjugation. Conjugation by a fixed matrix changes
the transported derivation by an inner derivation. Thus
conjugation acts trivially on the untwisted cohomology, and
twisting by the nontrivial $\overline\omega$ leaves no invariants.
The nonzero derivative constructed above factors through $H$
on the adjoint representation and hence generates after
extension to $L$.
\end{proof}

Denote by $x_0$ the projective class normalised to act on
traces by $s\,d/ds$. The injection into derivations of the
centre in Lemma~\ref{lem:continuous} and scalar extension
show that this class is defined over $K$.

For an explicit construction, valid also for a nonsplit
$K$-form, choose a $K$-basis of $W$ and form the cocycle
\[
 \left(s\frac{d}{ds}\operatorname{Ad}(g)\right)
                           \operatorname{Ad}(g)^{-1}.
\]
Project to $\ad W$ by the trace pairing and apply the inverse
of $\ad$. Over $L$ we can use a split constant Lie basis, in
which the derivative already lies in $\ad W_L$. Changing the
basis adds, after transport, the coboundary of the logarithmic
derivative of the change-of-basis matrix. Equivariance of
the projection therefore gives the required class over $K$.

We shall also differentiate dual cocycles. In a split basis
differentiate the dual action and the cocycle together.
Transport back and adjust the splitting of the square-zero
extension to the chosen representative of $x_0$. The
connecting class vanishes over $L$ and hence over $K$. The
difference from a fixed $K$-lift contributes an ordinary dual
class evaluated on the base obstruction. All changes of basis
are fixed before the primes are chosen.

\subsubsection{Independent additive values}

Put $X^+=H^1(G_S,W)$ and $D^+=H^1(G_S,W^\vee(1))$, with no local
restrictions at the fixed finite places. We prove finite
dimensionality in Section~\ref{sec:banach}.

\begin{lemma}\label{lem:openvalues}
On $\Delta_0$, the simultaneous additive values of cocycles representing
a basis of $X^+/\langle x_0\rangle$ and a basis of $D^+$ contain an open
lattice in the corresponding direct sum of copies of $W$ and $W^\vee(1)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:continuous} and inflation--restriction, each
list remains linearly independent on $\Delta_0$. Changing
cocycle representatives does not affect the restrictions.
Their joint $K$-span is an $H$-submodule and equals the full
product. Indeed, the two modules are absolutely simple. Under
the Killing identification any isomorphism would be scalar
on the open kernel of $\overline\omega$, which is incompatible with
the action on the other cosets.

The $\F_p$-span of the simultaneous operators contains an
open lattice in the product of the two matrix algebras. On
the cyclotomic kernel the submersion argument of
Lemma~\ref{lem:continuous} gives such a lattice on the
diagonal. Multiplication by an element with $\overline\omega\ne1$ and
addition then give the product. The joint additive image is
stable under this span. Applying the operators to finitely
many vectors spanning the product gives the required lattice.
\end{proof}

\subsection{Deformation equations for an arc}
\label{sec:banach}\label{sec:regarc}

We construct characteristic-zero approximations to an arc
by allowing tame ramification at a bounded number of primes.
At these primes the Frobenius eigenvalues are distinct, but
their differences need not be units. We keep track of the
resulting loss of precision.

Keep $K=k_0((s))$ with $k_0$ finite of characteristic $p\ge13$,
normalise $v(s)=1$, and extend $v$ to a fixed finite separable extension
$L/K$ (enlarged separably as needed for eigenbases).

\subsubsection{Hypotheses for the lifting argument}

Let $\rho$ be an arc on $G_S$, unramified outside a fixed finite set $S$
containing the places above $p$ and $\infty$, with fixed determinant or
multiplier. The target group is $\GL_2$, $\GSp_2$, or $\SL_3\rtimes\langle\iota\rangle$
with fixed component character (where we consider the linear
representation on its index-two kernel). Let $W_L$ be the Lie algebra
for the fixed determinant or multiplier, and assume the following.

\begin{enumerate}
\item The linear representation is absolutely irreducible.
The global determinant or multiplier in characteristic $p$
is fixed by $\sigma_z$. We prescribe a global lift, unramified
outside $S$, agreeing with it uniformly through order $12E$
up to bounded loss in the truncated identifications of
Section~\ref{sec:pointlift}. At each fixed finite place
there is a smooth, conjugation-invariant framed chart near
$\rho$. Its coordinates parametrise the allowed local
representations themselves, with an analytic inverse on
the image, also on infinitesimal points. If a flag is used,
it must be recoverable locally from the representation or
one must take a section over the smooth image. On sufficiently
small balls the coefficients of degree $i$ of the coordinate
maps in both directions have valuation at least $-C(i+1)$.
The charts come from mixed-characteristic conditions with
the same bounds. Under identifications of truncated
coefficient rings the charts and their first derivatives
agree up to a fixed loss of precision. We use smooth integral
charts or the charts with spectral denominators described below.

At each fixed finite place we assume that coefficient
substitution $\sigma_z:s\mapsto s(1+z)$, extended to $L$
for sufficiently small $z$, preserves the entire germ of the
allowed representations in characteristic $p$. This includes
infinitesimal deformations transverse to the arc. It suffices
that the equations, including those for any auxiliary flags,
be defined over the finite field of constants and that the
chosen open branches be preserved on a smaller ball. The
centre and coordinates of the chart may depend on $s$.
Put
\[
 X=H^1_{\mathcal L}(G_S,W_L),\qquad
 D=H^1_{\mathcal L^\perp}(G_S,W_L^\vee(1)).
\]
Here $X$ is the subgroup of $H^1(G_S,W_L)$ cut out by the
local tangent conditions. Assume $\dim_L X=\dim_L D$ and
that both coefficient modules have zero global invariants.
\item There is a stable Lie subalgebra $V_L$ with a
stable complementary summand, and a form $V$ of it over
$K$ as Lie algebra with Galois action. We allow $V_L=W_L$.
Write $V=\bigoplus_\alpha V_\alpha$ for a decomposition
into simple Galois modules. Set
\[
 X^+=H^1(G_S,V),\qquad D^+=H^1(G_S,V^\vee(1)).
\]
We require $X\subset X^+_L$ in unrestricted cohomology and
injectivity of the projection $D\to D^+_L$. Differentiating
the arc by $\partial=s\,d/ds$ gives a nonzero class $x_0\in X$ defined
over $K$ on $V$ and belonging to a single summand. Choose a
representative factoring through the image of the arc.

We use a constant matrix basis for the ambient Lie algebra.
To differentiate on $V_L$ we may pass to a split constant
basis as in Section~\ref{sec:dense}. When $V_L$ is a proper
summand in our application, the arc is block diagonal up to a
fixed interchange and we change basis within each block.
\item Adjoin to the image of the arc a sufficiently large fixed
finite cyclotomic quotient and any component character. Denote
the kernel of this joint map by $\Delta_0$. We require the
conclusion of Lemma~\ref{lem:openvalues} simultaneously on all
summands, with bases adapted to them and $x_0$ omitted. The
$\F_p$-span of the actions on the $V_\alpha$ and
$V_\alpha^\vee(1)$ must contain an open lattice in the product
of their full matrix algebras over $K$.

One can start with a projective kernel if a fixed power prime
to $p$ kills the scalar image, since that power multiplies
additive values by a unit. Section~\ref{sec:dense} proves
these conditions in the simple dense case.
\item Choose a candidate $g$ for Frobenius with trivial
component and cyclotomic coordinates. Its linear matrix must
be as close to the identity as required, with eigenvalues
remaining distinct under every $p$-power iterate. In an
eigenbasis choose a cocharacter of the diagonal torus with
zero multiplier exponent and Lie element $I$. We allow a
fixed rescaling $I_0=\eta I\in V$ with $0\ne\eta\in L$ and
$v(\eta)\ge0$.

As the eigenlines of each iterate move in $V$-directions,
the differential of $I_0$ must be defined over $K$ with
values in $V$. In the direction of the derivation we
differentiate the eigenbasis holding $\eta$ fixed. For
every ordered pair of summands the map
\[
       V_\alpha\longrightarrow V_\beta,\qquad
                  Z\longmapsto\operatorname{pr}_\beta[Z,I_0]
\]
must be nonzero. Each projection of $I_0$ is nonzero,
and elements in the cyclotomic kernel arbitrarily close
to one move all projections simultaneously.
\end{enumerate}

In the simple dense case this differential vanishes on the
centraliser and equals $[Z,I_0]$ in the direction of
conjugation by $Z$, since conjugation carries the eigenlines
with it. For a semisimple element defined over $K$, the
decomposition into the centraliser and the image of
$\operatorname{Ad}(g)-1$ is defined over $K$. The same
description applies in a block Lie algebra when the
cocharacter and the projection are defined over $K$.

\begin{proposition}\label{prop:regulararc}
Fix a sufficiently large $\nu$ and an arc satisfying the four
hypotheses above. For each prescribed initial precision $N$
there are constants $B_N,C_N$ and a sequence of absolutely
irreducible characteristic-zero lifts agreeing with the arc
to precision $N$ in the truncated valuation rings of
Section~\ref{sec:pointlift}. They satisfy the prescribed
conditions at the fixed places. Each lift has at most $B_N$
new ramified places $q$, of norm $1\pmod{p^\nu}$. At each
such $q$, inertia acts tamely through the chosen cocharacter
on the Frobenius eigenlines by powers of a primitive
$p^\nu$-th root of unity. In the valuation scale of the
arc, the valuations of differences of distinct Frobenius
eigenvalues at these places are at most $C_N$. With $N$
fixed, $v(p)$ and the valuations of the nontrivial inertia
character values minus one tend uniformly to infinity along
the sequence. In particular,
if reciprocity gives cuspidal systems as in
Corollary~\ref{cor:boundedarc} of fixed weight and fixed level
away from the new places, no such arc exists.
\end{proposition}

First we verify that the trace required in
Corollary~\ref{cor:boundedarc} varies on the linear subgroup.
Write $A_g=\rho(g)$ there, and let $h$ be its dimension.
Suppose $\partial\tr A_g=0$ for every $g$. By absolute
irreducibility the $A_g$ span $M_h(L)$. If
$\sum_i c_iA_{g_i}=0$, then for each $g'$,
\[
 \sum_i c_i\tr\bigl((\partial A_{g_i})A_{g'}\bigr)
 = \sum_i c_i\partial\tr A_{g_i g'}
   -\tr\Bigl(\Bigl(\sum_i c_i A_{g_i}\Bigr)\partial A_{g'}\Bigr)
 =0.
\]
The trace pairing is nondegenerate. Thus the rule
$A_g\mapsto\partial A_g$ respects all $L$-linear relations
and defines an $L$-linear map on the matrix algebra. We did
not differentiate the $c_i$. The product rule for
$A_gA_{g'}=A_{gg'}$ makes this map a derivation, say $d$.
With $H=\sum_i d(E_{i1})E_{1i}$, applying the product rule
to $E_{jk}E_{i1}$ and summing after multiplication by
$E_{1i}$ gives $d(E_{jk})=[H,E_{jk}]$. Hence
\[
                 (\partial A_g)A_g^{-1}=H-A_gHA_g^{-1}.
\]

For fixed determinant project $H$ to $H-\tr(H)I_h/h$.
For fixed multiplier and constant form matrix $J$ use
$(H-J^{-1}{}^t HJ)/2$. Since $p>h$ is odd, these projections
are defined, commute with the group action and fix the
derivative cocycle. A change of basis depending on $s$
changes its class only by the natural identification, since
the derivative of the change of basis contributes a coboundary.
In the disconnected case restriction to the linear subgroup
of index two is injective on $H^1$ by corestriction.
Thus $x_0$ vanishes in $H^1(G_S,W_L)$ and hence in $X$,
contrary to hypothesis.

We prove the lifting assertion here and in
Section~\ref{sec:control}. Fix $\nu$ now with $p^\nu>50$ and
$(p-1)p^{\nu-1}>30$. Include $\omega\bmod p^\nu$ in the
finite cyclotomic coordinate. To see why this is allowed, put
\[
           \Delta_\nu=\Delta_0\cap\ker(\omega\bmod p^\nu).
\]
The joint additive image of $\Delta_\nu$ is compact and of
finite index in that of $\Delta_0$. It is closed, and its
complement is a finite union of closed cosets. Thus it is
open and still contains an open lattice. Normality allows
conjugation by the full group as before. The same finite-index
argument for the linear image of the kernel of the finite
coordinates leaves available all sufficiently small elements
used to move the projections of $I_0$. If necessary, take a
further fixed $p$-power of $g$ to kill its cyclotomic coordinate
in $1+p\Z_p$ modulo $p^\nu$. This preserves the eigenlines
and distinctness. All bounds below may depend on $\nu$.

In local formulae $q$ also denotes the residue cardinality
and $F_q$ a lift of arithmetic Frobenius. At the new places
we work near a fixed $p$-power of $\rho(g)$ and prescribe
tame inertia on its eigenlines by applying the cocharacter to
\begin{equation}\label{eq:tchar}
 (1+\eta t+\eta^2t^2/2)^{c_q},\qquad c_q\in\F_p
\end{equation}
(taking $0\le c_q<p$). Since $q\equiv1\pmod{p^\nu}$, the tame relation
holds in characteristic $p$ through $t$-degree $p^\nu-1$, with logarithm
$c_q\eta t$ through degree two. At $t=0$, Frobenius is free subject to
its multiplier, giving the unramified tangent condition.

\subsubsection{Uniform estimates}

A simple eigenvalue and its projector depend analytically
on the matrix near a fixed regular matrix. Solving the
characteristic equation with its nonzero derivative and
using the product formula for the projector give a lower
bound $-C(i+1)$ for the valuations of coefficients of degree
$i$. Both the radius and $C$ are uniform on a sufficiently
small ball.

Over truncated valuation rings the same derivative
denominators give a bounded loss of precision. More precisely,
if a polynomial vanishes to order $N$ at an approximate root
and the derivative there has valuation $c$ with $N>2c$,
Hensel's lemma gives a unique root congruent to it to order
$N-c$ for every sufficiently accurate lift of the matrix.
Identities between the eigenvalues and projectors thus pass
between truncated rings with a loss bounded in terms of the
eigenvalue gaps.

To obtain the inertia character, raise the common parameter
to the exponents of the cocharacter. At parameter zero this
is the unramified chart, so its integral linear complex has
the uniform bounds proved below. Denominators at fixed places
require only a fixed rescaling of coordinates. In degree two
with coefficients in $V$ we use the varying charts only at
the prescribed regular element or to arbitrary finite
precision near it.

For calculations over $V$ we use the strict complex.
At every fixed finite place we trivialise the change in the
representation. The local condition complex is therefore
zero, and a degree-one class includes local zero-cochains
identifying the restrictions with the original representations.
By Poitou--Tate duality the strict groups in degrees one and
two are dual to $H^2(G_S,V^\vee(1))$ and $D^+$ respectively.
The modified complexes at infinity are acyclic. To map strict
obstructions to $D^\vee$, extend scalars to $L$ and restrict
to the image of $D$ in $D^+_L$. We can therefore calculate
the first two degrees over $K$ even when the prescribed
local conditions are defined only over $L$.

For each of the three complexes fix a stable integral lattice
and give the cochains the supremum norm. Integral cohomology
is finitely generated over the valuation ring. At each finite
precision the cohomology groups are finite, so inverse limits
are exact on these systems. The cochains themselves are
inverse limits of discrete finite-coefficient cochains with
surjective transition maps. Thus cohomology commutes with
this inverse limit, and compact Nakayama gives finite
generation.

To justify duality over $K$, put $A=k_0[[s]]$ and
$A_n=A/(s^n)$. The trace to $\F_p$ of the coefficient of
$s^{n-1}$ identifies $A_n$ with its additive dual by
multiplication. Finite local duality and Poitou--Tate duality
therefore give perfect $A_n$-valued pairings. Indeed, testing
a cup product against every multiplier in $A_n$ recovers
all its coefficients from the scalar pairing. At the fixed
places the dual of the strict condition is unrestricted.
For a mapping fibre take the dual cone, including the dual
of the local condition complex.

Let $C,C'$ be the paired integral complexes with torsion-free
terms and let $i,j$ be complementary degrees. We have
\[
 0\longrightarrow H^i(C)/s^n\longrightarrow H^i(C/s^n)
 \longrightarrow H^{i+1}(C)[s^n]\longrightarrow0
\]
and similarly for $C'$. The rightmost terms have bounded
length. Comparing the coefficients of $n$ in the lengths
of the two middle terms gives equal free ranks. If the
pairing over $K$ had a radical, an integral class primitive
in the free quotient could be chosen in it. Its pairing with
all integral classes on the other side would vanish in $A$.
Its reductions would then generate submodules of length $n$
in the annihilator of the integral image on that side.
By finite perfectness this annihilator has length
$\len_A H^{j+1}(C')[s^n]$, which is bounded. This proves
perfectness over $K$. Taking the coefficients of $n$ in
the finite Euler characteristics gives the field-valued
formulae as well. The argument over $L$ uses its own
valuation ring and uniformiser.

For the prescribed local conditions use the complex of
Section~\ref{sec:weighted} on the full Lie algebra. Intersect
the tangent cocycles with the integral lattice. This changes
the chart lattices at the fixed places by bounded indices
and gives the required tangent and obstruction groups over $L$.

Adding the unramified condition at any number of new places
leaves cohomology unchanged, even integrally. The
coefficients on the arc are unramified at a new place $q$.
The extra term in the localisation sequence is the local
complex modulo unramified cochains, precisely the term
cancelled in the mapping fibre. In degrees one to three
the same identification follows by inflation and the local
residue maps. In particular, the torsion exponents of integral
cohomology in degrees two and three are bounded independently
of the new places. This holds for the strict complex and its
dual as well. At each finite precision the cup product
of two unramified classes vanishes by cohomological dimension
one of the residue field. For an unramified free $A_n$-module
$T_n$ the tame residue map identifies the quotient of $H^1$
by unramified classes with $T_n(-1)^{F_q=1}$. The dual
unramified group is $T_n^\vee(1)/(F_q-1)T_n^\vee(1)$.
These pair perfectly by the invariant--coinvariant pairing
and the self-duality of $A_n$, with no regularity assumption
on Frobenius. The same argument works over $K$. Integrally
we use the cancellation of the local complexes at each finite
precision and passage to the inverse limit. No perfect pairing
of the two integral cohomology groups is needed.

We call a quantity bounded if its valuation has a lower bound
independent of the new primes and of the requested precision.
An error of order $R$ has valuation at least $R$. A bounded
loss replaces $R$ by $R-O(1)$.

The cochain differentials over the field admit splittings
with these uniform bounds. To see this, the integral image
of $d^i$ is closed, since the inverse-limit description
detects a cocycle outside the image at some finite precision.
The saturation is the inverse image of this closed submodule
under multiplication by the torsion exponent of $H^{i+1}$.
It is therefore closed and primitive.

A closed primitive submodule of a complete torsion-free
module with its uniformiser topology splits topologically.
Lift a basis of its reduction and extend that basis in the
ambient reduction. Successive approximation gives expansions
with only finitely many nonzero terms at each precision.
Apply this construction to the saturated image. After
multiplication by the torsion exponent, each basis vector
has an integral preimage. The resulting sections in degrees
one and two lose at most the uniform torsion bounds above.

For the free part of cohomology we may inflate fixed
representatives from the old complexes. In degree two this
requires a local primitive at each new place if we truncate
the unramified complex in degree one. The restriction factors
through the Galois group of the residue field. This group has
$p$-cohomological dimension one, so an integral primitive
exists by the finite-coefficient calculation and passage
to the inverse limit. Taking the maximum norm over the new
places gives a bound independent of their number. We may
also pair against a fixed dual basis. The two coordinate
systems differ by bounded matrices with bounded inverses.
Thus an approximate
cocycle to order $R$ agrees with a cocycle to order $R-O(1)$.
If its cohomology coordinates vanish to that order, we can
solve the coboundary equation with a further bounded loss.
These estimates hold for any fixed finite direct sum with
the maximum norm.

\subsubsection{Equations and their differential}

Fix a complement $X'$ to $Lx_0$ in $X$. Allow the base parameter in
\eqref{eq:tchar} to be any series in $t$ with constant term $1$ and
bounded integral coefficients over $L[t]/t^{p^\nu}$. We may retain framing directions
as additional columns in the differentials without introducing
parameters for them.

\begin{lemma}\label{lem:charts}
At the arc there exist obstruction series in $D^\vee$,
\[
 \mathcal F(s;y,t),\qquad y\in X',\quad
 \mathcal F(s;0,0)=0,\quad \partial_y\mathcal F(s;0,0)=0,
\]
defined through $t$-degree $p^\nu-1$, whose total-degree-$i$
coefficients (and those of the reconstructed cochains) have valuation at
least $-C(i+1)$ for a constant independent of the new places. The first
$t$-derivatives of the reconstructed cochains may be translated by any
bounded tangent vectors. The series satisfy the following conditions.
\begin{enumerate}
\item Their linear and quadratic obstructions are the
usual lifting classes in the local-condition complex.
For an approximate first-order solution with linear
obstruction of order $R$, the quadratic calculation using
that solution gives the coefficients up to order
$R-O(1)$, provided the first derivatives are chosen to
agree to this precision.
\item Substitution by $\sigma_z$ in the coefficients of the
equations, the charts and the reconstructed cochains introduces
an additional variable $z$. At $y=t=0$ this varies the given
arc. The bounds remain linear in total degree.
\item Let the reference value of $t$ have valuation $E+O(1)$.
In the equations, charts and reconstructed cochains, keep
the prescribed tame characters fixed. For \eqref{eq:tchar} set
\[
 t_z=t\,\frac{\eta}{\sigma_z(\eta)},\qquad
 \widetilde{\mathcal F}(y,z)=(\sigma_z\mathcal F)(s;y,t_z).
\]
For other parametrisations we require a substitution with
the same bounds preserving the characters through the
working precision, including first derivatives. Suppose the
parameters lie in the domain of convergence and the equations
vanish to precision $R$ well below the order of the discarded
terms. We obtain a representation to that precision with
the prescribed local conditions. In its linearised complex
use the Jacobian of $\widetilde{\mathcal F}$ in $y,z$ at
fixed characters.
Precisely, if the inverse of this square matrix has entries
of valuation at least $-B$, then every degree-two cocycle
of order at least $B+C_1$ can be solved as a coboundary
up to order $R-O(1)$ by integral cochains, with a fixed
$C_1$. Here the parameters must be sufficiently small
for the bounded splittings and their perturbations, and
$R>B+C_1$.
\end{enumerate}
\end{lemma}
\begin{proof}
In a computation at finite precision we may begin with a
fixed number of extra digits. Vary the global matrices by
a continuous $1$-cochain and the local representations by
coordinates in the prescribed framed charts. The defects
measure failure of multiplication and the differences between
the restrictions and the chosen local lifts. For the
symplectic groups, including $\SL_2$, use the Cayley
coordinates $C(X)=(1+X/2)(1-X/2)^{-1}$ at the identity.
For $X\in\mathfrak{sl}_3$ expansion of the two determinants gives
\[
                 \det(1+X/2)-\det(1-X/2)=\det(X)/4.
\]
In rank three use $\det(C(X))^{-1/3}C(X)$, taking the cube
root congruent to one. Since $3$ is a unit, this scalar
correction is integral and starts in degree three. The new
matrix has determinant one. Conjugation preserves the scalar
and inverse transpose inverts it, so the chart commutes with
both actions. In each case the differential is the identity
and the chart has an integral formal inverse.

These maps have the linear coefficient bounds above. At the
new places this follows from the analytic spectral projectors
and the formulae on Frobenius and tame inertia. The binomial
series for a continuous tame power has integral coefficients.
For powers of unramified Frobenius, separate the finite
prime-to-$p$ part and take continuous powers of the part
congruent to one. Equivalently, use the compatible universal
unramified representations at all Artinian precisions. The
fixed charts satisfy the bounds by hypothesis. In every
degree the coefficients are continuous cochains.

The linearisation of the defect is $d^1$. Since the framed
charts admit all local coboundaries, they absorb the local
degree-zero variables, cancelling the identity pair of
zero-cochains in the mapping fibre. Associativity and
restriction give the next differential $d^2$. Multiplying
three matrices in the two possible orders and using the local
group laws shows that each term of $d^2$ applied to the
defect contains a defect factor and at least one further factor
from the changes of variables or the defect itself. These
identities hold on continuous cochains through the prescribed
degree in $t$.

Use the bounded splittings to decompose degree two into
boundaries, representatives of cohomology and a complement
to cocycles. The section of $d^1$ removes the boundary
component of the defect recursively in each degree. The
chosen cycles give the free parameters. The linear valuation
bounds follow from this implicit function construction.
Rescaling all variables by a sufficiently high fixed
power of the uniformiser gives a contraction on the unit ball.

Define $\mathcal F$ to be the cohomology component of the
remaining defect. When $\mathcal F=0$, the defect identities
and the bounded inverse of $d^2$ on the complement to cocycles
force that component to vanish too. At finite precision they
give the same estimate up to a bounded loss. The quadratic
boundary correction projects to zero in cohomology, so an
error of order $R$ in the defect identities affects the
quadratic calculation only to order $R-O(1)$. This proves
the first assertion. To translate the $t$-derivative, retain
all cycle coordinates, including the omitted direction and
conjugations, and then restrict to the translated affine
subspace.

Over $K$, substitution of $s(1+z)$ for $s$ uses the binomial
expansion and preserves the lower valuation bound on each
coefficient. Over the finite separable extension $L/K$, apply
the implicit function theorem to a primitive element and
expand in a fixed $K$-basis of $L$. The loss is at most linear
in the $z$-degree plus a constant. For the continuous
cochain spaces choose topological bases of locally constant
functions by lifting a residue basis via the field of
constants.
The matrix of a bounded operator has uniformly bounded
entries, tending to zero down each column. The same is
true after applying any given coefficient of $\sigma_z$,
by the preceding bound. This gives the substituted operators
on the completed spaces. For small $z$ this is just
conjugation by substitution on coefficients, since the
substitution fixes the constants and sends a uniformiser
to a uniformiser and hence acts as an automorphism by
completeness. It commutes
with the group operations and preserves the fixed local germs
by hypothesis. When the condition is defined over the constants,
apply $\sigma_z$ to the defining identities for the whole
family, including its flags. The local inverse of the chart
then expresses the substituted family in the original
coordinates. Shrinking the ball once suffices. This proves (2).

For (3), the identity $\sigma_z(\eta)t_z=\eta t$ fixes
\eqref{eq:tchar} and all its prescribed powers. At $z=0$ the
corrected column acts on the family by
\[
        \left.\partial_z\right|_{t\ \mathrm{fixed}}
                       -t\,\frac{\partial\eta}{\eta}\,\partial_t .
\]
The nonzero scalar $\eta$ is fixed independently of the
auxiliary primes. Analytic inversion on a fixed small ball
therefore gives the same linear bounds for
$\eta/\sigma_z(\eta)$. The derivatives of the reconstructed
cochains in $y,z$ now satisfy the linearised local conditions.

Transport the splittings and the projections by $\sigma_z$.
At the new solution, the differential in unscaled coordinates
is a small perturbation of the transported differential.
The composite of the transported section of $d^1$, the
new differential and the transported boundary projection
has bounded inverse by the geometric series. The new $d^2$
on the transported complement to cocycles remains bounded below.

Write $P,H$ for the transported projections to boundaries
and cohomology representatives, $J$ for the transported
section on boundaries, and $D_1,D_2$ for the new differentials.
Let $U$ denote the derivative of the reconstructed cochains
in $(y,z)$ with fixed tame characters. For a cocycle $b$ of
order at least $B+C_1$ put
\[
 b_1=b-D_1J(PD_1J)^{-1}Pb,\qquad
 u=(\partial_{y,z}\widetilde{\mathcal F})^{-1}H b_1 .
\]
Then $Pb_1=0$. The operators in the first correction are
bounded independently of $B$. After enlarging $C_1$ by a
fixed amount, $u$ is integral. The boundary projection of
the defect vanishes identically and its cohomology projection
is $\widetilde{\mathcal F}$. The derivatives of the projections
multiply the defect itself. Thus $PD_1U=0$ and
$HD_1U=\partial_{y,z}\widetilde{\mathcal F}$ to the working
precision up to bounded loss. Multiplying these errors by
$u$ costs no further digits. Both projections of
$b_1-D_1Uu$ now vanish to that precision. So does its image
under $D_2$, since $D_2D_1=0$ to that precision. The lower
bound on the complement to cocycles finishes the estimate.
For a cocycle known only to the working precision, apply the
same argument to integral lifts. The sole loss depending on
$B$ occurs in forming $u$.
\end{proof}

\section{Constructing the lift in characteristic zero}\label{sec:control}

We keep the notation of Section~\ref{sec:banach} and control the linear,
mixed and quadratic terms simultaneously using strict identifications at
the fixed finite places before passing back to the prescribed local
conditions.

Chebotarev allows us to specify Frobenius to any finite
precision by choosing the decomposition group. At the
prescribed element, $I_0$ and its differential in the
$V$-directions are defined over $K$. The first two terms of
the strict equations can therefore be computed over $K$ to
any given precision. Through degree two the group law
in logarithmic coordinates is addition plus half the bracket.
At the prime itself we impose the exact Taylor--Wiles condition.
Continuity of the spectral projectors makes the error in the
first two terms smaller than any prescribed power of $s$.
Thus at the actual prime we use $K$-valued approximations
to the inertia direction and its differential in fixed bases.
Their defects in the linearised identities have arbitrarily
high order. We project to cycles before applying the bounded
cochain sections, allowing the fixed loss in those sections.
Choose the tame generators and invariant maps compatibly, with
the sign for which inertia $I_0$ pairs with the value of the
dual cocycle at arithmetic Frobenius evaluated on $I_0$.

\subsection{A mixed coefficient with a variable local condition}

For the moment give each new prime its own parameter, with
logarithmic derivative $I_0$. The strict first-order
obstruction $g_i\in(D^+)^\vee$ at $q_i$ satisfies, for
$\phi\in D^+$,
\[
                         g_i(\phi)=\phi(F_i)(I_0)
\]
to the working precision. If $g_i$ is small, choose a bounded
strict first-order solution $Y_i$ to high precision with the
bounded loss of Lemma~\ref{lem:charts}. Its mixed obstruction
with $x\in X^+$ defines a bilinear form $B_i(x,\phi)$ on
$X^+\times D^+$. At each fixed finite place prescribe the
first-order variation $x$ and transport its frame by $Y_i$.
Only the linear term in $x$ and the mixed term are required,
so we need no second-order lift of $x$.

For two new derivatives let $H_{ij}\in(D^+)^\vee$ be the
strict coefficient of $t_it_j$ for $i\ne j$ and $H_{ii}$ that
of $t_i^2$. We count each unordered pair once. For a
coefficient involving two places we can work at just those
places and then inflate.

The cup products in Lemma~\ref{lem:cupfix} use the strict
complex on $V$. The resulting forms on $X^+\times D^+$ give
the mixed coefficients for the original problem by restricting
to $X$ and the image of $D$. Indeed, for $x\in X$ take a
representative in $V_L$ and transport its local frame by the
strict identification. This gives a permissible mixed lift
even if the local conditions do not split according to the
Lie summands. Both the bracket and the differential of $I_0$
on a $V_L$-variation at the prescribed element lie in $V_L$.

The same argument applies to the self and cross terms of
the strict solutions. The Taylor--Wiles charts use the moving
eigenlines of Frobenius at the actual prime, so continuity
gives agreement of the projected obstructions to any prescribed
precision. For a connected group acting on two blocks as a
product, Frobenius at the new primes preserves both blocks.
The local cocharacter and its variations then lie in the
block Lie algebra.

To describe the dependence of $B_i$ on $Y_i$, set
\[
  C:X^+\otimes_K D^+\longrightarrow H^2(G_S,V^\vee(1)),
       \qquad x\otimes\phi\longmapsto [x,\phi],
       \qquad \mathcal N=\ker C,
\]
where the bracket denotes cup product with the
infinitesimal coadjoint action. Using the Killing form
identifies this with the Lie bracket cup product up to sign.

\begin{lemma}\label{lem:cupfix}
Shifting $Y_i$ by a strict degree-one class alters $B_i$ by the
transpose of $C$ under strict duality, up to a common sign. For
$u=\sum_j x_j\otimes\phi_j\in\mathcal N$, form the module $J_u$ on
$(Y,(Z_j)_j)$ with action
\[
 g(Y,(Z_j))=\bigl(gY,(gZ_j+[x_j(g),gY])_j\bigr).
\]
Then $(\phi_j)$ lifts to a cocycle $\Phi_u$ of $G_S$ on
$J_u^\vee(1)$, and $B_i(u)$ is the local pairing at $q_i$ of $\Phi_u$
with $I_0$ and its differentials in the directions $x_j$ (independent of
the lift in a fixed basis up to the order of $g_i$ with bounded loss).
\end{lemma}
\begin{proof}
The action on $J_u$ is conjugation by the representation
varied in the square-zero directions $x_j$, all pairwise
products of the directions being zero. Fixing a local frame
at each fixed finite place gives the strict condition on
$J_u$. In the coefficient sequence
\[
        0\longrightarrow\bigoplus_j V\longrightarrow J_u
                           \longrightarrow V\longrightarrow0
\]
the dual connecting map sends the tuple $(\phi_j)$ to $C(u)$.
This follows by applying the cocycle differential to the lift
with zero first coordinate. Thus $\Phi_u$ exists on $\mathcal N$.
The connecting map on strict degree one measures the mixed
defect caused by adding an old strict class to the solution.
Poitou--Tate duality makes the two connecting maps adjoint,
proving the transpose formula. This calculation retains the
local zero-cochain at every fixed finite place, including its
variation by a local invariant.

At $q_i$ the boundary of the indicated tame inertia in $J_u$
has base component $g_i$. Subtract the differential of $Y_i$
and its local identifications in that component. The action
on $J_u$ shows that the remaining components are exactly the
mixed defects. Pairing with $\Phi_u$ sums their pairings with
the $\phi_j$, since the base component vanishes to the working
precision. The residue map for the unramified condition
computes the same pairing by local evaluation. Changing the
lift adds an old $V^\vee(1)$-cocycle, so the change in the
evaluation is its pairing with $g_i$. The bounded splittings
give the claimed estimates.
\end{proof}

Fix representatives of $X^+,D^+$ and choose the tuples and
lifts once for a basis of $\mathcal N$. By repeating entries
of a common basis in the tuples we make the construction
linear on $\mathcal N$. Once the restriction of $B_i$ to
$\mathcal N$ is prescribed, the difference from any desired
extension lies in the image of the transpose of $C$. We may
therefore obtain that extension by changing $Y_i$ by an old
strict class. A fixed splitting between finite-dimensional
$K$-spaces bounds the loss.

\begin{lemma}\label{lem:cross}
Fix integral representatives of a basis of $D^+$. Suppose
$g_i$ and the whole form $B_i$ vanish to order $R$ and,
for every such representative,
\[
 v\bigl(\phi(F_i)\bigr)\ge R+c_i+C_0,\qquad
 c_i=\max_{r\ne s}v\bigl(\lambda_r(F_i)-\lambda_s(F_i)\bigr).
\]
Here the $\lambda_r(F_i)$ are the Frobenius eigenvalues,
the valuation of a vector is the least coordinate valuation
and $C_0$ covers the fixed losses. Take the bounded strict solution $Y_i$ given
by the cochain sections and the fixed splitting of the
transpose of $C$, allowing the fixed extra digits in those
constructions.

Then $\phi$ lifts to order $R-O(1)$ to a dual cocycle
$\widetilde\phi_i$ for the first-order deformation defined
by $Y_i$. The lift annihilates the tangent condition at
$q_i$ for fixed character and is unrestricted at the fixed
finite places. These lifts for the chosen basis are bounded
independently of the preliminary powers of $g$. For
$j\ne i$ take $Y_j$ bounded and impose the same bounds
on $g_j$ and $\phi(F_j)$, allowing $B_j$ to be nonzero.
Then $H_{ij}(\phi)$ is given to that precision, up to bounded
loss, by the local pairing at $q_j$ with this lift, using
$I_0$ and its derivative along $Y_i$.
\end{lemma}
\begin{proof}
We calculate the connecting map at finite precision, since
$Y_i$ need only be an approximate cocycle. Fix a stable
lattice in $V$ over $A=k_0[[s]]$. Put
\[
   A_i(\gamma)=\ad(Y_i(\gamma)),\qquad
   A_i^*(\gamma)=-{}^t A_i(\gamma).
\]
The extra coordinate $\psi$ of $\phi+\epsilon\psi$ on the
twisted dual must satisfy
\[
 \psi(\gamma\gamma')=\psi(\gamma)+\gamma\psi(\gamma')
                 +A_i^*(\gamma)\,\gamma\phi(\gamma'),
 \qquad d\psi=-A_i^*\cup\phi .
\]
Choose $d_i=\lceil c_i\rceil+C$ with $C$ a fixed nonnegative
integer large enough to clear denominators in $Y_i$ and
in the differential of the inertia direction. The latter
costs at most $c_i+O(1)$ by the eigenbasis calculation below.
Take $C_0\ge C+1$ and let $M=R-O(1)$ be a precision
through which the unscaled first-order identities hold.
We can multiply $\phi$ by a fixed power of $s$ to make
$A_i^*\cup\phi$ integral, undoing this at the end with
bounded loss.

Over $A_{M+d_i}[\epsilon]/(\epsilon^2)$ the action
\[
                Z\longmapsto
          (1+\epsilon s^{d_i}A_i(\gamma))\,\gamma Z
\]
is a genuine action. Every error in the cocycle identity
has acquired the factor $s^{d_i}$. At $q_i$ write $D_i=\operatorname{Ad}(F_i)$
and $P_i(X)=dI_0(F_i)[XF_i]$ in the matrix representation,
using the $K$-approximations above. Equivariance under
conjugation and differentiation of $D_i I_0=I_0$ give,
respectively,
\[
            P_i(D_i-1)=\ad I_0=(D_i-1)P_i .
\]
The graph sending a Frobenius variation $X+\epsilon X'$
to the inertia variation $\epsilon s^{d_i}P_i(X)$ is
integral. The first identity puts all coboundaries in
this graph and the second gives the linearised tame
relation, since $q_i=1$ in $A$. We use the identities
to the same precision after scaling. Reduction modulo
$\epsilon$ and multiplication by $\epsilon$ thus give
an extension of the unramified local complex by itself.
At the fixed finite places we keep the strict identifications.

The restriction of $\phi$ to $q_i$ vanishes modulo
$s^{M+d_i}$, since it is unramified and its value at $F_i$
has that precision. Hence the lift with extra coordinate
zero satisfies the dual local condition there. Its connecting
class in the old dual complex has global entry
$s^{d_i} A_i^*\cup\phi$ and zero local error at $q_i$.
Pair this class with reductions of integral generators of
the free part of the old strict $H^1$. The connecting maps
are adjoint up to sign. Indeed, apply the cup-product
differential to lifts of the two cochains, including the
local terms of the mapping fibres
\cite[Sections 6.2--6.4]{Nek}. The two terms are the
pairings with the respective differentials, and their
sum with the cochain signs is a boundary.

For a strict class with global image $x$ the primal
connecting map pairs to $s^{d_i}B_i(x,\phi)$ up to the
same sign. At the fixed places one transports the frame
of $x$ by the strict identification for $Y_i$. If $x=0$
one can kill its global cochain by a coboundary, and the
remaining local invariants lift by that same conjugation.
Thus every tested pairing vanishes modulo $s^{M+d_i}$.

Cancel $s^{d_i}$ by passing to precision $M$. This leaves
the unscaled defect $A_i^*\cup\phi$ with zero local error,
whose pairings vanish to order $M$ up to fixed denominators.
It has bounded norm. Project to cycles and use the bounded
cochain sections of Section~\ref{sec:banach} for the old
complex, with the unramified condition at $q_i$. Its free
cohomology coordinates are zero to order $M-O(1)$ by the
pairings just computed, and its torsion costs only the
fixed bound of that section. We obtain a bounded $\psi$
solving the displayed equation, unramified at $q_i$ to
order $R-O(1)$. Since $\phi$ vanishes locally to the
additional order $c_i+C_0$, the graph term in the dual
condition still vanishes after removing the scaling.

For the cross term, first vary in $t_i=\epsilon$ and then
in $t_j$. Pair $Y+\epsilon Z$ with $\phi+\epsilon\psi$ by
taking the coefficient of $\epsilon$, namely
$\psi(Y)+\phi(Z)$. In this order the differential of the
cochain $Y_j+\epsilon 0$ has entries
$dY_j,A_i\cup Y_j$. This computes the mixed obstruction.
Passing to symmetric logarithmic coordinates just changes
the chosen mixed cochain by half a bracket. Apply the
cup-product differential with the lifted dual cocycle,
as above. The error from $dY_j$ and the dual cocycle error
have order $R-O(1)$, since the global cochains are bounded.
The strict identifications account for all fixed places.

At $q_i$ the variation in $t_j$ has fixed character, so its
graph pairs to zero. At $q_j$ the lifted dual is unramified
and the inertia entries are $I_0,P_j(Y_i(F_j))$. Thus the
residue calculation of Lemma~\ref{lem:cupfix} gives
\[
 H_{ij}(\phi)=\psi(F_j)(I_0)
          +\phi(F_j)\bigl(P_j(Y_i(F_j))\bigr)
          +O(s^{R-C'}).
\]
Here $C'$ is fixed and there is no factor of two. At either
prime $q_l$, $l=i,j$,
the only local terms with possible loss $c_l+O(1)$ involve
$P_l$ in the extra coordinate, paired with $\phi$. The bound
on the whole restriction of $\phi$ absorbs this loss. In
particular the second term displayed above vanishes to the
stated precision.
\end{proof}

\subsection{Successive choices of Frobenius}

Fix the precision $R$ for the mixed and quadratic coefficients.
Orders of vectors and cochains are the minima of the coordinate
orders in fixed lattices, with the infimum over arguments for
cochains. Bounds involving $\phi$ are for a fixed lattice of
dual classes and extend by linearity.
We prescribe the linear coefficients $g_i$ to the higher
precision $E+R$, taking $E$ arbitrarily large relative to $R$.
In intermediate calculations we allow a fixed number of
extra digits for the losses in Section~\ref{sec:banach}.
We shall choose primes of three types.
\begin{enumerate}
\item Given bounded $\xi\in(D^+)^\vee$, arrange $g_j=s^E\xi$ to order
$E+R$, $B_j=0$ to order $R$, and $H_{ij}=0$ to order $R$ for all earlier
primes with small $g_i$ and $B_i=0$.
\item Arrange $g_j=0$ to order $E+R$, $B_j=0$ to order $R$, and
$H_{ij}=0$ to order $R$ except for one prescribed earlier prime, where
$H_{ij}$ is arbitrary in a fixed open lattice of $(D^+)^\vee$.
\item At the final prime, arrange $g_j=0$ and $H_{ij}=0$ as above, with
$B_j$ prescribed in a fixed open lattice of forms on
$(X^+/Kx_0)\times D^+$.
\end{enumerate}
The two open lattices and the bounds on the unspecified diagonal terms
are independent of $R$, $E$ and the number of primes. For fixed $R$ and
a finite list of type (1), a lower bound on $E$ can be fixed in advance.

Pull the old classes back to the global group allowing
ramification at the earlier primes. Throughout these
constructions use the inverse image of $\Delta_\nu$ from
Section~\ref{sec:banach} as the joint kernel. The old cocycle
values there are additive, as are the $Y_i$ to the working
precision. If necessary take a fixed power prime to $p$ to
remove a central scalar, multiplying the additive values by
a unit.

Inertia at $q_i$ lies in this kernel since the old arc and
$\omega$ are unramified there. Its conjugates vanish on
the old classes and on every $Y_l$ with $l\ne i$. Indeed,
we construct each $Y_l$ using only its own prime and then
inflate. On $Y_i$ the conjugates give conjugates of $I_0$ to
working precision. Their additive span contains a fixed open
lattice in $V$, since all projections of $I_0$ are nonzero
and the operators span an open matrix lattice as in
Lemma~\ref{lem:openvalues}.

We can also prescribe the old additive values in a sufficiently
deep fixed lattice while making every $Y_i$ zero to working
precision. Lift the elements from Lemma~\ref{lem:openvalues}
to the enlarged group. By the open matrix lattice property
a fixed finite $\F_p$-linear combination of conjugation
operators acts on every module by the same sufficiently high
power of $s$. On additive values a product of powers of
conjugates realises this operator. Uniform boundedness puts
the resulting $Y_i$ values in their respective inertia
lattices. Cancel them independently as above. The old values
have lost at most a fixed depth.

\subsection{The initial Frobenius and the commutators}

Take the lift $g$ of the regular element in
Section~\ref{sec:banach} with linear matrix sufficiently close
to the identity. We may square to remove a central sign and
enlarge $L$ separably to contain the eigenvalues. All powers
use the same eigenbasis as a function of $s$. Hence the
differential of $I_0$ along $x_0$ is bounded independently of
the exponent. It comes from differentiating the conjugating
matrix, with a fixed extra commutator if we change the
representative of $x_0$.

Lift $g$ to the group allowing the earlier primes. Raising
this lift to a sufficiently large fixed power $p^l$ makes
the old cocycle values other than $x_0$, and all earlier
$Y_i$ values, arbitrarily small, uniformly in the list.
Indeed, in characteristic $p$ the sum of the translates of a
cocycle value is obtained by applying $(g-1)^{p^l-1}$ in the
coefficient module. This also holds up to the error of an
approximate cocycle.

Once the values lie in the open lattices, use the two
prescriptions above to cancel them by a kernel element, using
conjugates of the respective inertias for the $Y_i$. This
leaves the linear matrix, $x_0$ and the cyclotomic coordinate
modulo $p^\nu$ unchanged. The power depends only on the
bounds and the lattices. The cancellations can be made to
any requested precision.

The dual cocycles of Lemmas~\ref{lem:cupfix} and~\ref{lem:cross}
have extra components. Their base components now vanish to
working precision, so a further fixed power $p^{l'}$ makes
the extra components uniformly small by the same geometric
sum. The possibly nonzero $x_0$ in the triangular action
multiplies zero base components. Boundedness of the actions
on the two layers means that a fixed increase in initial
precision covers the loss under powers. We need only put the
extra values in the open lattices for the commutator
corrections. These lattices are independent of $l,l'$.

Every $x_0\otimes\phi$ belongs to $\mathcal N$. Indeed,
differentiating the dual cocycle equation for $\phi$ by
$\partial=s\,d/ds$ supplies the lift after a coboundary
correction for the representative of $x_0$. Its evaluation
on inertia and its variation at the chosen Frobenius is
\[
      \partial\bigl(\phi(F_i)(I_0)\bigr)
             -(\partial\eta/\eta)\phi(F_i)(I_0).
\]
The exponents of the cocharacter are constant integers, and
the second term removes the derivative of $\eta$, which we
hold fixed in the inertia differential. We may compute over
$L$ by the change of basis in Section~\ref{sec:dense}. Changing
the lift adds an old dual evaluation on the base obstruction.
Since differentiation loses only a bounded amount of precision,
the evaluation on this part of $\mathcal N$ vanishes to the
required order once the base values are small enough.

A complement in $\mathcal N$ injects into
$(X^+/Kx_0)\otimes D^+$. On it we use commutators to cancel
the small initial values and prescribe replacements. Other
commutators will correct the extra evaluations for the $Y_i$
independently. For $\sigma,\tau$ in the joint kernel, the
extra component of $\Phi_u$ evaluated on their commutator
gives, up to the common sign,
\begin{equation}\label{eq:twcomm}
 \sum_l\big\{
 \phi_l(\tau)([x_l(\sigma),I_0])-
 \phi_l(\sigma)([x_l(\tau),I_0])\big\}.
\end{equation}
For $\widetilde\phi_i$ use the single pair $Y_i,\phi$.
Both formulae follow from the two-step action of $J_u$.
Every commutator has trivial cyclotomic character, and its
base additive values vanish here. Its contribution adds to
the evaluation on the initial Frobenius. The same holds for
a product of these commutators.

Choose $\sigma$ with prescribed sufficiently small old primal
values and zero dual values. Choose $\tau$ with prescribed
sufficiently small dual values and zero primal values. Make
all previous $Y_i$ values zero on both. Then
\eqref{eq:twcomm} realises the restriction to $\mathcal N$
of any sufficiently small form on $(X^+/Kx_0)\times D^+$.
$x_0$ vanishes on the kernel. For each other basis
pair take a nonzero entry of the bracket against $I_0$ on the
corresponding ordered pair of summands. Fixing one vector at
a small nonzero multiple lets the other produce every scalar
in an open ideal. This cancels the initial values on the
complement and prescribes new ones without changing the cross
terms.

For a cross term take $\sigma$ in the normal subgroup
generated by inertia at $q_i$, with prescribed small value
of $Y_i$ and all other values zero. With $\tau$ as above
the commutator corrects the cross term to the desired
$H_{ij}$. It is trivial in the group before adjoining $q_i$,
so it leaves the forms on $\mathcal N$ in \eqref{eq:twcomm}
unchanged. After selecting the prime we shall use
Lemma~\ref{lem:cupfix} to set the full $B_j$ equal to zero
for the first two types and to the prescribed form for the
last.

For the first type we still need a small nonzero base value.
Before choosing the primes, take $\ell$ in the old group with
cyclotomic coordinate one, moving every projection of $I_0$.
We may take its adjoint action so close to the identity that
$\ell-1$ sends all bounded lifted dual values to zero modulo
order $R$ with the required extra digits. Lift $\ell$ to the
enlarged group. Choose $\tau$ in the kernel with old primal
values zero and all $Y_i$ zero to working precision. Prescribe
its old dual values by
\[
                  ((\ell-1)\phi(\tau))(I_0)=s^E\xi(\phi)
                              \qquad(\phi\in D^+).
\]
The functional on the left is nonzero on each dual summand.
A right inverse has finite loss depending on $\ell$. Take
$E$ large enough to absorb this loss and to put the whole
tuple $\bigl(\phi(\tau)\bigr)_\phi$ at the extra precision
required in Lemma~\ref{lem:cross}.

Multiply the corrected Frobenius on the left by $[\ell,\tau]$.
The additive base values of the commutator are
$(\ell-1)\phi(\tau)$. Its extra values in the two-step dual
modules vanish to working precision. Indeed, $\tau$ acts
trivially there to that precision because its primal values
vanish. The commutator value is therefore $\ell-1$ applied
to the lifted value at $\tau$. Its extra component is the
small linear difference arranged above plus a bounded operator
applied to the small base value. The adjustment of the strict
solution below then gives $B_j=0$.

\subsection{Independence of the bounds}

We distinguish bounds needed to choose the two powers of $g$
from bounds that can depend on those powers. First fix the
unramified complex, the strict splittings, $I_0$ and the matrix
lattices. The strict splittings and $I_0$ bound $Y_i$ before
adjustment. In the mixed terms the only new local derivative
is that of $I_0$ along the old class at Frobenius.

In an eigenbasis write $F=\operatorname{diag}(\lambda_r)$
and $I_0(F)=\operatorname{diag}(d_r)$. The $d_r$ are fixed.
Differentiating $[F,I_0(F)]=0$ in a matrix direction $H$ gives
\[
 \bigl(dI_0(F)[H]\bigr)_{rs}
       =\frac{d_r-d_s}{\lambda_r-\lambda_s}H_{rs}
                     \qquad(r\ne s).
\]
The diagonal entries vanish because only the eigenlines move.
The powers of the starting matrix share an eigenbasis. On
sufficiently small neighbourhoods of these powers, the bases
and their inverses retain the same bounds. The radii may
depend on the gaps. For the old primal representatives
other than $x_0$ we cancel the Frobenius values through
order $R+c_i+C_0$. The displayed derivative then vanishes
through order $R$. For $x_0$ it is bounded by the calculation
with the common eigenbasis. A change of local frame adds a
commutator with $I_0$. Since the corrections preserve the
primal values to the required precision, a fixed splitting
of the transpose of $C$ bounds the adjusted $Y_i$ uniformly.

In the dual calculation of Lemma~\ref{lem:cross}, a bound on
$g_i(\phi)=\phi(F_i)(I_0)$ alone would miss every off-diagonal
component. We use the bound on $\phi(F_i)$ itself. The
representative is unramified at $q_i$. Its values on positive
powers of Frobenius are sums of translates of $\phi(F_i)$
under the integral action. Continuity therefore gives the
same estimate for the entire local restriction up to a fixed
loss. Pairing this restriction with the displayed derivative
costs at most $c_i$ plus that fixed loss. Thus the differentiated
orthogonality condition on the extra coordinate reduces to
the unramified condition through order $R$. The inhomogeneous
equation now has bounded right hand side. The sections for
the original unramified complex give a bound on the dual
lifts independent of the powers.

These bounds determine $l,l'$ once and for all. The powers
only have to put the values in the open lattices. Fix the
resulting regular matrix $\rho(g)^{p^{l+l'}}$ and its maximum
gap valuation. Require all the selected Frobenius matrices
to be close enough to have these same gap valuations. Enlarge
the working precision by this common bound and the fixed
losses before making the finite-quotient approximations.
The kernel corrections give cancellation to the enlarged
precision. For the first type of prime, first choose $\ell$
to this precision and then increase $E$ as above. This also
allows the prescribed small nonzero value $s^E\xi$. The
bounds for $H_{ii}$ and the radii of the analytic charts
may now depend on the fixed gaps. They are independent of
$E,R$ and the list of primes.

We must also prevent a loss of precision at each successive
prime. Let $\pi_J:G_J\to G_S$ be the quotient after allowing
ramification at the primes already chosen, indexed by $J$.
The tests for $g_j$ and $B_j|_{\mathcal N}$ use the old
representatives, spectral data and lifts $\Phi_u$ of
Lemma~\ref{lem:cupfix}. All factor through $\pi_J$.
If $\sigma$ belongs to the normal subgroup generated by
inertia at $q_i$, then $\pi_J([\sigma,\tau])=1$ exactly.
Also every $Y_l$ with $l\ne i$ is inflated from a group
killing that subgroup. Hence a cross-term correction at
$q_i$ preserves the old tests at their full precision and
affects no other cross term to working precision. The same
holds for the earlier cancellations using inertia.

Choose $c$ to bound the fixed losses for the splittings,
spectral derivatives, lifts and evaluations, including the
bounded compositions in a single step. Take $c\ge C_0$ and
put $R_1=R+3c$. At each new prime proceed as follows.
\begin{enumerate}
\item Prescribe $g_j$ to order $E+R_1$ and $B_j|_{\mathcal N}$
to order $R_1$. Require the entire old dual value at $F_j$
to have order at least $R_1+c_j+c$. For the first type choose
$\ell$ at this higher precision and increase $E$ to absorb
the loss of the right inverse. The earlier $Y_i$ on lifts of
old words are needed only to the precision of the cross terms.
\item Correct the cross terms to order $R$, allowing $c$
extra digits for their evaluation. Apply Chebotarev once
to all these finite tests. Indeed, even an approximate cochain
is constant at fixed precision on sufficiently small cosets of
an open normal subgroup. Choose a place over the prime to
specify the Frobenius representative. We can avoid any fixed
finite set, including all places over the rational prime
below $r$ in Corollary~\ref{cor:boundedarc}.
\item Compute $Y_j$ using $q_j$ alone. The fixed splitting of
the transpose of $C$ sets the whole form $B_j$ to precision
at least $R_1-c$. Adding a bounded old strict class $x$ changes
$H_{ij}(\phi)$ by $B_i(x,\phi)$ up to the common sign and
working error, by bilinearity of the mixed obstruction.
All earlier $B_i$ vanish to the higher precision, since the
only prescribed nonzero form is last.
\item For a prime needed in later tests, lift the dual basis
along $Y_j$ to order at least $R_1-2c$ by Lemma~\ref{lem:cross}.
This uses only $g_j,B_j$ and the full old dual value. No
earlier $H_{ij}$ or $\widetilde\phi_i$ enters this step.
\end{enumerate}
Taking the maximum norm bounds the simultaneous errors
independently of the length of the list. The same precision
therefore suffices for each successive choice.

\subsection{The diagonal terms and a nonsingular Jacobian}

Choose a $K$-bilinear form $B_*$ in the open lattice for
the last type, and a vector $H_*$ in that for the second
type, such that the columns
\[
                B_*|_{X'\times D},\qquad H_*|_D
\]
give an invertible matrix in $D^\vee$ over $L$. Such
choices exist since $X'$ maps injectively to
$(X^+/Kx_0)_L$ and $D\subset D^+_L$. After extension
to $L$ the determinant condition is a nonzero polynomial,
and any open $K$-lattice is Zariski dense even over $L$.
When $\dim_L X=1$ there are no columns from $X'$.

After the type-(1) primes, reserve two primes with $g_i$ and
$B_i$ zero to the stated precisions. For the first use (1)
with $\xi=0$, so all earlier cross terms vanish. For the
second use (2) with the single cross term $H_*$ against
the first. Take a final type-(3) prime with form $B_*$ and
coefficient $1$. The primes are fixed before we vary the two
reserved coefficients in $\{0,1\}\subset\F_p$. The
alternating sum of the four resulting determinants cancels the unknown
diagonal terms and extracts, to the working precision, the fixed nonzero determinant of
$(B_*,H_*)$. Hence at least one choice gives a total quadratic vector
$H_{\rm tot}$ such that $(B_*,H_{\rm tot})$ has determinant of valuation
bounded above independently of $R$ and $E$. The entries have valuations bounded below, so
the inverse is bounded.

To prepare the type-(1) primes in advance, note that $H_{\rm tot}$ lies
in a fixed bounded lattice in $(D^+)^\vee$. Choose an $\F_p$-basis of
this lattice modulo order $R$. For each basis vector $\xi$, take a
type-(1) block large enough that five primes share the same $H_{ii}$
modulo order $R$. There are only finitely many residues at this precision.
For any $c\in\F_p$, give those five primes the
coefficients
\[
                    c,\ u,-u,\ v,-v,\qquad
                    u^2+v^2=-c^2/2 .
\]
This equation is soluble because the set of squares and its
translate after negation both have cardinality $(p+1)/2$.
The five coefficients sum to $c$ and their squares sum to
zero. Set all unused coefficients to zero. The blocks now
give any prescribed total linear coefficient $s^E\xi$ through
order $E+R$ without changing the quadratic vector through
order $R$. Their size may depend on $R$ but is fixed as $E$
grows. Take $\xi=-H_{\rm tot}$ to this precision.

In the analytic charts use the corresponding linear
combination of the bounded first-order solutions as the
$t$-derivative. Its differential has the required linear
boundary component to order $E-O(1)$. Correct that component
by the bounded section and then choose the free cycle part.
This makes the derivative agree to the same order with that
of the projected equations. Forgetting the strict frames
preserves the estimates in the full complex. Thus, in the
notation of Lemma~\ref{lem:charts} and with restrictions to
$X',D$ understood,
\begin{equation}\label{eq:jettarget}
 \begin{split}
    [t]\mathcal F(s;0,t)&=-s^E H_{\rm tot}+O(s^{E+R}),\\
    [t^2]\mathcal F(s;0,t)&=H_{\rm tot}+O(s^R),\\
    [t]\,\partial_y\mathcal F(s;0,t)&=B_*+O(s^R).
 \end{split}
\end{equation}
We write $O(s^u)$ for terms of valuation at least $u$ and
have allowed a fixed number of extra digits in the working
precision. The logarithm in \eqref{eq:tchar} has zero quadratic
term, so no further linear combination of quadratic terms
occurs. The first line follows from the linear boundary
formula for the actual obstruction, with no loss proportional
to $E$.

\subsection{Constructing the lift}\label{sec:pointlift}

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:regulararc}]
For Corollary~\ref{cor:boundedarc} first fix the weight and
the level outside the new places, including any supplementary
fixed primes of Section~\ref{sec:induced}. Choose the detecting
place $r$, its polynomial $P$ and the precision $N$ at this
level. Require the initial approximation to preserve that
precision and omit all places above the rational prime below
$r$ in Section~\ref{sec:control}. For the lifting assertion
alone the initial precision can be arbitrary.

We first solve in characteristic $p$. Put $t=s^E$ and use
the fixed-character substitution of Lemma~\ref{lem:charts}.
Through $t$-degree $p^\nu-1$ the scaled equations are
\[
 \mathcal G(Y,z)=s^{-2E}(\sigma_z\mathcal F)
                \bigl(s;s^E Y,s^E\eta/\sigma_z(\eta)\bigr),
\]
where $\sigma_z$ acts on the coefficients of $\mathcal F$. For
large $E$, the coefficients of $\mathcal G$
and its derivatives on a fixed smaller ball have lower
valuation bounds linear in the total degree, independent of $E$.
In degrees at least two in $(y,t)$ this follows by scaling
and Lemma~\ref{lem:charts}. There is no linear term in $y$ alone.
For the term in $t$ use \eqref{eq:jettarget}, the binomial
expansion of $(1+z)^E$ and bounded substitution on $L$.

For $E$ sufficiently large, $\mathcal G(0,0)$ has order at
least $R$. To compute the last column of the derivative write
$u_\eta(z)=\eta/\sigma_z(\eta)$. At $Y=0$ the first two terms of
\eqref{eq:jettarget} contribute, up to the working error,
\[
  (\sigma_z H_{\rm tot})\bigl(u_\eta(z)^2-(1+z)^E u_\eta(z)\bigr).
\]
The factor in parentheses vanishes at zero, so the derivative
of $\sigma_z H_{\rm tot}$ drops out. Since $u_\eta(0)=1$ and
$u_\eta'(0)=-\partial\eta/\eta$, the $Y$ and $z$ columns at the
origin are, up to order $R-O(1)$,
\[
          B_*,\qquad -\left(E+\frac{\partial\eta}{\eta}\right)
                              H_{\rm tot}.
\]
Choose a residue class for $E$ modulo $p$ on which the factor in
parentheses has bounded inverse. This is possible because
successive choices differ by one. The derivative then has
bounded inverse for all sufficiently large $R$.

Choose $R$ above these bounds and large enough to preserve
the prescribed initial precision. This fixes the number of
primes needed for the blocks in Section~\ref{sec:control}.
Now take $E$ sufficiently large in the chosen residue class.
Multiplying by the inverse
linear part gives a contraction on a ball where the terms
of degree at least two have Lipschitz constant less than one.
The uniform coefficient bounds allow us to fix this ball
before choosing $R,E$. We obtain a zero with $Y,z$ of order
at least $R-O(1)$. The inverse derivative remains bounded
at this zero.

We must still account for truncation. Recall that we fixed
$\nu$ with $p^\nu>50$ and $(p-1)p^{\nu-1}>30$. In the unscaled coordinates
the discarded terms and their first derivatives have order
at least $(p^\nu-1)(E-O(1))-O(1)$. Thus all identities through
the truncated degree hold modulo $s^{12E}$. The two column
scalings give a lower valuation bound of $-2E-O(1)$ on the
entries of the inverse unscaled Jacobian. Differentiation in
$z$ includes the compensation for $\eta$, so this is precisely
the Jacobian for fixed tame characters. Apply
Lemma~\ref{lem:charts}(3) with precision $12E$ up to bounded
loss. This precision concerns the approximate solution and
is independent of the symbol $R$ used above for the first
two Taylor coefficients. We obtain the required linear
estimate. By the substitution bounds, the orders of
the differences between the reconstructed cochains and the
original ones tend to infinity with $R$ and $E$.

To pass to mixed characteristic write $L=k'((u))$ and let $e$
be its ramification index over $K$. We use the common
constant ring $W(k')$ for the fixed charts. The residual
matrices are defined over $k'$ after enlarging it, and the
short and ordinary conditions and the cyclotomic lifts used
here are defined over $W(k')$. In general the truncation
hypothesis includes compatibility of the coefficients of the
fixed charts. If a further ramified field of coefficients is
needed for an automorphic realisation, take the compositum
after the lift and extend the valuation. Lift
\[
              \eta s^E+\eta^2s^{2E}/2\in k'[[u]]
\]
coefficient by coefficient to $V(U)$ over $W(k')$, starting
in degree $e(E+v(\eta))$. The distinguished factor of
\[
                        \Phi_{p^\nu}(1+V(U))
\]
is Eisenstein. Indeed, before preparation the constant term
is $p$ and the initial degree modulo $p$ is
$e(E+v(\eta))\varphi(p^\nu)$. By Weierstrass preparation a
root $\pi$ is a uniformiser of an extension of that degree,
and $1+V(\pi)$ has order $p^\nu$. Hence $u\mapsto\pi$
identifies the valuation rings modulo the $12eE$-th powers
of their uniformisers and the prescribed characters become
powers of a root of unity. The character comparison is uniform
on the global group in our applications. We use either the
trivial determinant or powers $\omega^j$ lifting
$\overline\omega^j$. For every $\gamma$ the difference
$\omega^j(\gamma)-[\overline\omega^j(\gamma)]$ from the
Teichm\"uller lift belongs to $p\Z_p$, and in the arc scale
\[
                  v(p)=(E+v(\eta))\varphi(p^\nu)>12E.
\]
Lift the finitely many values of the truncated cochain in
the ambient smooth group. In dimension two or for symplectic
similitudes, multiply each lift by the scalar square root
congruent to one of the ratio of prescribed to lifted
determinant or multiplier. In rank three correct the linear
factor by the corresponding cube root and keep the fixed
involution. These roots vary continuously and preserve the
truncations. The fixed-place hypotheses and the spectral
estimates of Section~\ref{sec:banach} now give a solution
in mixed characteristic to $12eE-O(1)$ digits in $\pi$.

It remains to correct the cochains integrally. At this
approximate point every linearised degree-two cocycle modulo
order $6eE$ of order at least $3eE$ is a coboundary to order
$6eE-O(1)$ with an integral solution. This follows from the
last assertion of Lemma~\ref{lem:charts} after the fixed
rescalings, running its argument on a cocycle given to
order $6E$ in the $s$-valuation. We transport only the
solvability of the integral linear equations at finite
precision across the truncated ring isomorphism. The
auxiliary splittings over the field are used solely to
prove this solvability. It persists at any point congruent
to the initial one modulo $\pi^{7eE}$. Indeed, after the
fixed rescalings, the uniform analytic bounds show that
both linearised differentials change by operators of order
at least $7eE-O(1)>6eE$. Their reductions to the precision
of the linear problem are therefore unchanged.

Suppose the defects have order at least $N$, initially
$N\ge11eE$. Lift the variables as cochains using the actual
local analytic charts. Divide the defects by $\pi^{N-3eE}$.
The associativity and restriction identities give a linearised
cocycle of order at least $3eE$ to precision $6eE$, since
after division the quadratic errors have order at least
$N+3eE-O(1)$. Solve the linearised equation, multiply the
correction by $\pi^{N-3eE}$ and subtract. The new quadratic
terms have order at least $2(N-3eE)-O(1)$ and the remaining
linear error has order at least $N+3eE-O(1)$. For large
$E$ both bounds exceed $N+2eE$. The correction itself has
order at least $N-3eE-O(1)\ge8eE-O(1)>7eE$. Thus the same
linear estimate applies at each step and the corrections
converge, also in the presence of the fixed denominators
above.

The approximation preserves the eigenvalue gaps at the new
primes. To check absolute irreducibility choose elements of
the linear subgroup whose matrices on the arc span the full
matrix algebra. Retaining sufficiently many initial digits
keeps a determinant witnessing this spanning property nonzero.

For the last assertion apply the stated reciprocity to the
dual of the lifted linear representation, say $\widetilde\rho^\vee$.
At the detecting place the corresponding polynomial is
\[
   \det(1-X\widetilde\rho^\vee(\Frob_r))
       =\det(1-X\widetilde\rho(F_r)),
\]
since the two matrices are transposes. Thus the trace used
in Corollary~\ref{cor:boundedarc} is the trace of the arc
at arithmetic Frobenius, up to the fixed normalising unit.
This also applies in rank three over the quadratic field.
At each new prime the prescribed inertia commutes with
Frobenius, the monodromy is zero and the torus characters
have trivial product on units. Fix $R$ and let $E$ tend to
infinity in the chosen residue class. Then $v(p)$ tends to
infinity, and every nontrivial inertia value $\delta$ satisfies
\[
          v(\delta-1)\ge v(p)/\varphi(p^\nu).
\]
Let $\beta_i$ be the eigenvalues for the chosen lift of
arithmetic Frobenius. With geometric reciprocity applied to
the dual, the values $t_{q,i}$ on a uniformiser are, after
ordering, $u_q\beta_i\delta_i$ for a common normalising unit
$u_q$ and inertia values $\delta_i$. Indeed, the reciprocity
image of a uniformiser and the inverse of our Frobenius lift
agree modulo inertia in the abelianisation. The $\beta_i$
are units and their pairwise differences have bounded
valuation. For large $E$ the ultrametric inequality thus gives
\[
             v(t_{q,i}-t_{q,j})=v(\beta_i-\beta_j)
                         \qquad (i\ne j).
\]
This also holds at the conjugate place in rank three, since
simultaneous inversion preserves these valuations.

Reducibility of the normalised $\GL_h$ principal series
would require two characters to have ratio $|\cdot|^{\pm1}$
by \cite[Theorem 4.2]{BZ}. This would give
\[
               v(t_{q,i}-t_{q,j})=v(q-1)\ge\nu\,v(p),
\]
contrary to the bound just proved. Thus the principal
series is irreducible at every new place for large $E$.
The number of primes stays bounded and the trace at $r$
agrees through precision $N$. This contradicts
Corollary~\ref{cor:boundedarc}.
\end{proof}

\section{An absolutely irreducible middle constituent}

Assume in this section that $M$ is absolutely irreducible.
We first prove finiteness of the invariant ring. We then
remove the auxiliary tame level and show that the space of
weight one cannot be supported entirely on sums of two planes.

\subsection{Images of arcs and finiteness}
\label{sec:finite}

We will also apply Proposition~\ref{prop:image} when the residual
representation is a sum of four characters.

\begin{proposition}\label{prop:image}
Suppose a four-dimensional symplectic arc of multiplier
$\overline\omega^w$ is short, unramified outside $p$, absolutely
irreducible over the fraction field, and has nonconstant trace. Over an
algebraic closure, either the image permutes two planes transitively, or
its connected Zariski closure is $\Sp_2$ or a principal $\SL_2$. In the
principal case, the representation is $(\det T)^{-1}\Sym^3T$ for a
two-dimensional representation $T$ of determinant $\overline\omega^w$.
\end{proposition}
\begin{proof}
Over an algebraic closure of the fraction field, let $H$ be the reduced
Zariski closure of the image. Its identity component $H^\circ$ lies in
$\Sp_2$ since the multiplier has finite order. It is infinite,
for the traces of a finite group are sums of roots of unity.
Its unipotent radical has a fixed vector and is normal in $H$,
so is trivial by irreducibility.

By Lemma~\ref{cor:growth} the image is not virtually abelian,
which rules out four permuted lines. Suppose it does not
permute two planes transitively either. Restriction to
$H^\circ$ is semisimple, since the sum of its simple submodules
is nonzero and $H$-stable. The isotypic decomposition now has
only one term. A single character with multiplicity four
would make $H^\circ$ scalar and hence trivial.

If an irreducible plane occurs twice, its determinant has
square one and hence is trivial on $H^\circ$. The symplectic
form is then the tensor product of the alternating form on
the simple plane and a symmetric form on the multiplicity
plane. The two isotropic lines of the latter give exactly two
totally isotropic simple $H^\circ$-submodules. The full image
would permute them transitively, contrary to assumption.
Thus $H^\circ$ acts irreducibly and is semisimple by Schur's
lemma.

In rank two a maximal torus of $H^\circ$ is maximal in
$\Sp_2$. The roots of $H^\circ$ form a symmetric subset of the
$C_2$ roots. Brackets of the two pairs of short roots give
the long roots, and a short root and an independent long
root give both short pairs. The bracket constants are units
since $p>3$. The only proper rank-two possibility therefore
consists of the long roots. Each opposite pair acts on its
own coordinate plane, as one sees by centralising the kernel
torus of that root. This contradicts irreducibility.

In rank one pull back to $\SL_2$. By Steinberg's tensor
product theorem, a simple four-dimensional module is either
a Frobenius twist of the symmetric cube or a tensor product
of two twists of the standard module. The tensor product has
a symmetric invariant form. Thus the image is the symmetric
cube group. It is its own normaliser in $\Sp_2$, since
automorphisms of $\SL_2$ are inner and the image contains
the symplectic scalars. Its normaliser in $\GSp_2$ is therefore
generated by the image and the scalars.

The map $T\mapsto(\det T)^{-1}\Sym^3T$ from
$\GL_2$ to this normaliser is an isomorphism. On $\SL_2$ it
is the faithful separable symmetric cube and on the centre
it is the identity. Its multiplier is $\det T$. In particular
the resulting representation $T$ is continuous over a finite
extension.
\end{proof}

\begin{lemma}\label{lem:smallimage}
For the residual system $A\oplus M\oplus B$, the connected group in
Proposition~\ref{prop:image} is $\Sp_2$. In the analogous
two-dimensional problem for $M$, it is $\SL_2$.
\end{lemma}
\begin{proof}
In dimension two the same fixed-vector argument gives
reductivity. A positive-dimensional connected reductive
subgroup of $\SL_2$ is either a torus or the whole group.
A torus would make the image virtually abelian.

In dimension four, suppose the image permutes two planes
transitively. Multiplication by opposite signs on the planes
intertwines the representation with its quadratic twist by
$\overline\omega^m$, where $m=(p-1)/2$, since this character is
unramified outside $p$. Comparing residual semisimplifications
gives $d=m$ and $M\simeq M(m)$. In the ordinary case the
inertia characters $1,\overline\omega^w$ force $w=m$. Otherwise the
characters are $\omega_2^w,\omega_2^{pw}$ for a fundamental
character $\omega_2$ of level two. Interchanging them by the
twist requires $(p-1)w\equiv(p^2-1)/2\bmod p^2-1$, so $w=m+1$.
Both possibilities contradict $w=d+2a$.

Now suppose the arc is $(\det T)^{-1}\Sym^3T$.
Choose a stable lattice for $T$. Its reduction $\overline T$
is absolutely irreducible, since otherwise every constituent
of the four-dimensional reduction would be a character.
On $\ker\overline\omega$ the eigenvalues of $\overline T$ are
$x,x^{-1}$. Among $x^3,x,x^{-1},x^{-3}$ at least two are
one, so $x^3=1$.

Put $J=\overline T(\ker\overline\omega)$. If $J$ contained a nontrivial
unipotent $1+N$, then for every $h\in J$ the traces of
$h(1+tN)$ as $t$ runs over $\F_p$ would lie in $\{2,-1\}$.
Hence $\tr(hN)=0$, so $J$ would preserve the unique fixed
line of $1+N$. Normality would make this line invariant
under the full image, a contradiction.

Every nonidentity element of $J$ thus has order three. By
Cauchy's theorem $J$ is a $3$-group. It is nontrivial since
the full image cannot be cyclic. A nonidentity central
element has distinct eigenvalues, so $J$ is diagonal of
order three. A tame generator at $p$ generates the quotient
of the full image by $J$ and must exchange the two eigenlines.
It has eigenvalues $y,-y$, each occurring twice in the
four-dimensional representation. Since $A,B$ are distinct,
their ratio on the generator is $-1$. The same holds for the
middle pair. The inertia calculation again gives $d=m$ and
$w=m$ or $m+1$, a contradiction.
\end{proof}

\subsubsection{Excluding the dense arc}

In both cases of Lemma~\ref{lem:smallimage} take $V_L=W_L$
and the short chart in Proposition~\ref{prop:regulararc}.
The short condition on Artinian quotients is defined over
the residue field. Coefficient substitution transports the
filtration and the divided Frobenius data, also over square-zero
extensions. It preserves the whole framed condition.
Section~\ref{sec:dense} supplies the derivative, the matrix
lattices and the independent additive values. The open subgroup
in the cyclotomic kernel kills global invariants on both
modules. The form pairs the two eigenspaces of complex
conjugation, which have equal dimensions. The fixed Lie
algebra has dimension $1$ or $4$, equal to the dimension of
the corresponding flag variety. Thus \eqref{eq:ec} gives
equality of the two dimensions in the proposition. We may
choose a lattice with split reduction as in
Section~\ref{sec:dense}.

For $\SL_2$ choose a maximal torus of the adjoint $K$-form.
It splits over an extension of degree at most two. Over the
splitting field take the cocharacter with exponents $(1,-1)$
in the linear representation. Its differential is invariant
or transforms by the quadratic sign. In the second case
choose $\eta$ of trace zero in the quadratic field and scale
by a power of $s$ to make its valuation nonnegative. This
gives $I_0\in V$.

For $\Sp_2$ we may take $\eta=1$. In odd characteristic the
adjoint group of type $C_2$ is the special orthogonal group
of a five-dimensional quadratic space. The split isomorphism
descends to forms since the automorphisms are inner. Every
such quadratic space over $k_0((s))$ is isotropic. Indeed,
after diagonalisation at least three coefficients have
valuations of the same parity. Scale the variables by powers
of $s$ and divide this subform by a common scalar to obtain
unit coefficients. A nontrivial zero over the finite residue
field is smooth and lifts by Hensel's lemma.

Choose a maximal torus over $K$ containing a nontrivial split
torus and a rational cocharacter with nonzero differential.
Its double lifts to the simply connected group because the
central kernel has order two. The differential still acts
nontrivially by brackets.

In both cases the open image of the cyclotomic kernel contains
regular torus elements arbitrarily close to one with distinct
eigenvalues in the defining representation. Indeed, after
splitting the equalities to be avoided define proper algebraic
subsets, and a small open subset of a smooth torus is Zariski
dense. Squaring if necessary gives lifts near the identity in
the linear representation. Positive $p$-powers preserve
distinctness. The description by centralisers and brackets
in Section~\ref{sec:banach} defines the projector derivative
over $K$. The Lie algebra is simple and the centraliser of
$I_0$ is proper, so every open subgroup contains elements
moving $I_0$.

This verifies the hypotheses of Proposition~\ref{prop:regulararc}.
Reciprocity gives the corresponding $\GL_2$ or $\GL_4$ systems
over $\Q$ of fixed regular weights, contradicting
Corollary~\ref{cor:boundedarc}. Thus no arc as in
Lemma~\ref{lem:smallimage} exists.

In particular the unframed minimal deformation ring of $M$ is
finite over $\OO$. An arc on its special fibre is
absolutely irreducible because $M$ is. If its traces are
constant, lift a basis of the residual matrix algebra made
up of image matrices. The nondegenerate trace pairing recovers
the multiplication constants and the coordinates of all
group elements from traces. It follows that an inner
conjugation identifies the representation with the constant
one. This conjugation reduces to a scalar and can be normalised
to reduce to the identity. A nonconstant arc would therefore
have nonconstant trace, which we have excluded. Finiteness
follows from the curve argument and completeness.

\subsubsection{Reducible arcs}

\begin{lemma}\label{lem:pureplane}
For a short plane of determinant $\omega^w$, unramified outside $p$,
with residual constituents $A$ and $B$, traces are constant on every arc
in the special fibre, and the irreducible characteristic-zero planes of
this type form a finite list up to isomorphism.
\end{lemma}
\begin{proof}
After extending coefficients choose a stable lattice with
split reduction. Twisting down by $a$ gives determinant
$\omega^d$ and residual representation $1\oplus\overline\omega^d$.
Every short deformation at $p$ through this point is ordinary
with unramified weight-zero character.

The two characters give the unit-root and higher-weight
lines on the residual filtered module. Across a small extension
choose a basis lifting the triangular filtration. A triangular
lift of fixed weights and determinant exists by lifting the
diagonal unramified parameters and the permitted off-diagonal
entry of divided Frobenius. After subtracting this lift, the
forbidden entry represents a local finite extension in
$\kk(-d)$. It vanishes by the negative-twist argument of
Section~\ref{sec:weighted}. An infinitesimal change of basis
therefore removes the entry. Since $H^0(\Q_p,\kk(-d))=0$
these choices are compatible on successive quotients. The
short condition in weight zero gives unramifiedness.

We fix the involution used to test ordinarity in
\cite[Sections 2.1.3--2.1.6 and 5.1.1]{Pan}. We give the
argument for any residual pair $1,\overline\omega^h$ with
$h$ odd, since we will use the same choice for families.
In the global group with the specified ramification let
$H=\ker\overline\omega^h$ and divide out the kernel of the
maximal pro-$p$ quotient $H\to H^{(p)}$. All the integral
representations in question factor through the resulting
group. Indeed, $H$ has unipotent residual image and the
congruence kernel is pro-$p$.

Let $c_0$ denote the image of complex conjugation. In the
image of inertia at $p$ choose $z$ with
$\overline\omega^h(z)=-1$. Since $z^2\in H^{(p)}$, the limit
\[
  j_0=\lim_{n\to\infty}z^{p^n}
     =\lim_{n\to\infty} z(z^2)^{(p^n-1)/2}
\]
exists and is an involution in the inertia image. Then
$g=j_0c_0\in H^{(p)}$ and $c_0gc_0=g^{-1}$. Let $y$ be the
square root of $g$ in its procyclic closure. Thus
$yc_0y^{-1}=y^2c_0=j_0$. Lift $y$ to the global group and
use the corresponding conjugate of complex conjugation
as $\sigma^*$. This choice works simultaneously for the
residual pair under consideration.

The local ordinary line is now stable under $\sigma^*$.
As the eigenvalues $1,-1$ have unit difference, the local
matrices are triangular in its eigenbasis. In Pan's notation
$x(\sigma,\tau)=b(\sigma)c(\tau)=0$ for every local pair.
The diagonal character indexed by the eigenvalue $1$ lifts
the trivial character and has the prescribed restriction to
inertia.

Apply \cite[Theorem 5.1.2(1)]{Pan} with $h=d$ over $\Q$,
determinant $\omega^d$ and ramification allowed only at
$p$. The determinant is odd and de Rham with nontrivial
reduction at $p$. The
ordinary pseudodeformation ring is finite over the Iwasawa
algebra of the inertia character lifting $1$. Here this
character is trivial, so the trace algebra is finite over the
coefficient ring. Its traces are therefore constant on every
arc in the special fibre. In characteristic zero finiteness
and Brauer--Nesbitt give the second assertion. Equivalently,
reciprocity gives level-one newforms of weight $d+1$ twisted
by $a$.
\end{proof}

\begin{proposition}\label{prop:absoluteinvariants}
The invariant algebra of the minimal symplectic slice
for $A\oplus M\oplus B$ is finite over $\OO$.
\end{proposition}
\begin{proof}
Consider an arc from the full slice in the special fibre.
We have excluded irreducible arcs with nonconstant trace.
For a reducible arc the semisimplification consists of two
planes, the outer one possibly a sum of characters. Indeed,
a stable line reduces to $A$ or $B$ and occurs with its
multiplier-dual line. The middle quotient then has the
required determinant. A stable plane has residual factors
$M$ or $A+B$ and is nondegenerate, since an isotropic plane
would repeat those factors. All subquotients are short by
Section~\ref{sec:weighted}. Two-dimensional finiteness and
Lemma~\ref{lem:pureplane} now give constant traces.

Since $p>4$, Newton's identities and Brauer--Nesbitt identify
the semisimplification with the constant split system.
By Lemma~\ref{lem:slice} a composition flag orders the three
coordinate blocks so that all matrices are block triangular.
Their diagonal blocks are constant. For the middle block
the trace argument gives conjugacy to its reduction, and
the normalisations of the middle basis remove conjugation
reducing to the identity. Triangularity ensures that the
spectral summands and compressions on this subquotient are
the diagonal blocks of the same group algebra elements.

A proper nonzero invariant subspace is an outer line, its
orthogonal or a nondegenerate plane. If the middle plane
splits off, the outer entries are triangular and all mixed
entries vanish. Otherwise the flag consists of an outer line
and its orthogonal. In either case all nonzero off-diagonal
coordinates have weights of the same sign. Thus every
nonconstant invariant monomial in the slice parameters
vanishes. Section~\ref{sec:weighted} gives finiteness.
\end{proof}

\subsection{Removing tame characters by middle cohomology}
\label{sec:small}\label{sec:lower}

One choice of Frobenius allows tame characters at auxiliary
primes. A second choice isolates the middle cohomology in
which we descend the level.

\subsubsection{Two choices of Frobenius}

The image $M(\ker\overline\omega)$ contains an element with eigenvalues
$\lambda,\lambda^{-1}$ for some $\lambda\ne\pm1$. Otherwise the projective image of this
kernel would be a $p$-group. If nontrivial it would fix a unique
line, stable under the whole group by normality. If trivial it would
make the full projective image cyclic. Both alternatives contradict
absolute irreducibility. Taking the prime-to-$p$ part of a lift inside its
procyclic closure gives cyclotomic value one, so Chebotarev realises this residual
matrix at primes $q\equiv1\pmod{p^\nu}$ for arbitrarily large $\nu$.

At such a prime $q$, fix a pro-$p$ tame inertia generator and a lift of
arithmetic Frobenius. Hensel factorisation splits off two paired simple
eigenlines lifting $\lambda,\lambda^{-1}$ and (in dimension four) a
complementary plane. Prescribing tame inertia eigenvalues
$1+T_q,(1+T_q)^{-1}$ on the two lines (with $(1+T_q)^{p^\nu}=1$) and the
identity on the complement, with Frobenius free subject to its
multiplier, yields a Taylor--Wiles condition relatively smooth over the
group algebra and specialising to unramifiedness at $T_q=0$.

\begin{lemma}\label{lem:genericall}
Outside any finite set there exists a prime $r_0$ such that the four
residual spin eigenvalues are distinct and no ratio of two is
$r_0^{\pm1}\pmod p$.
\end{lemma}
\begin{proof}
Suppose first that $p$ divides the order of the image of
$M$. Then $M(\ker\overline\omega)$ contains a nontrivial unipotent
$1+N$. By absolute irreducibility two conjugates have distinct
fixed lines. In the fibre over a primitive
$\theta\in\F_p^\times$ choose $h$ moving the fixed line of
$N$, multiplying by the other unipotent if necessary. The
traces $\tr(h(1+tN))$ for $t\in\F_p$ are distinct.

The outer ratio $\theta^d$ avoids $1,\theta,\theta^{-1}$.
A mixed coincidence or a mixed ratio $\theta^{\pm1}$ excludes
at most three traces, those with a middle eigenvalue
$\theta^{a+e}$ for $e=0,\pm1$, since the determinant determines
the other eigenvalue. Within the middle pair the same three
ratios exclude at most four further traces by the determinant
and symmetry under interchange. Since $p\ge13$, a trace
remains and Chebotarev gives the prime.

Suppose now that $p$ does not divide the image order. By the
classification of finite subgroups of $\mathrm{PGL}_2$ the
projective image is dihedral or one of $A_4,S_4,A_5$. Put
$m=(p-1)/2$. The normal closure of inertia at $p$ generates
the image, since $\Q$ has no nontrivial extension unramified
at every finite place. By the tame weights, a generator of
tame inertia has projective order
\[
  (p-1)/\gcd(p-1,w)\quad\text{or}\quad
  (p+1)/\gcd(p+1,w)
\]
according as the short local representation is reducible or
irreducible. The order is even. In a dihedral group the
generator must be a reflection, and in the remaining groups
every element of even order has order two or four. In the
locally irreducible case this generator already works. Its
middle eigenvalues lie outside $\F_p$, their ratio has order
two or four and the cyclotomic value is primitive.

In the locally reducible case the middle eigenvalues are
$1,\theta^w$ with $\theta$ primitive. For $a\ge2$ this suffices,
since $b=w-a$ and the differences of $a,b$ from $0,w$ avoid
$0,\pm1$ modulo $p-1$. If $a=1$ and projective inertia has
order four, the group must be $S_4$. Its derived group
contains involutions whose noncentral determinant-one lifts
square to $-1$. Hence $-1$ belongs to the image of $\ker\overline\omega$,
and we may use $-1,-\theta^w$ as middle eigenvalues. Since
$w=(p-1)/4$ or $3(p-1)/4$, neither $m$ nor $m+w$ is congruent
to $0,1,2$ modulo $p-1$. The determinant now rules out all
forbidden mixed equalities and ratios.

It remains to treat $a=1$ and $w=m$ odd. The square of the
inertia generator acts trivially on $M$, so we can choose
$\theta$ of order $m$ independently of the middle eigenvalues
$\lambda,\lambda^{-1}$ above. The outer eigenvalues are
$\theta,\theta^{-1}$. Exclude
$\theta=\lambda^{\pm1},\lambda^{\pm2}$ and
$\theta^2=\lambda^{\pm1}$. As $m$ is odd, this excludes at
most six generators. Here $m\ge11$ and $\varphi(m)>6$, since
every odd integer of totient at most six is at most nine.
The outer ratio is admissible. Chebotarev gives the required
prime in all cases.
\end{proof}

\subsubsection{Vanishing and the boundary}

On the Siegel threefold take the algebraic local system of highest
weight $(j+k-3,k-3)$ \cite[Section 3]{VH} and impose principal level $3$
for neatness, avoiding $2,3$ in the auxiliary choices. Since
$p\ge13$ we have $p\nmid|\GSp_2(\F_3)|$, so invariants are
exact over $\OO$ and after reduction \cite[Remark 8.2.5]{VH}.
Throughout, keep hyperspecial level at
$r_0$ and localise at the spherical maximal ideal of
Lemma~\ref{lem:genericall}.

Each root of the dual group on the unramified parameter at
$r_0$ is a ratio of spin weights. By the choice of $r_0$
the corresponding unramified root characters are neither
trivial nor cyclotomic. Their Weil cohomology vanishes by
the unramified and tame calculation. This proves genericity
in the sense of \cite[Definition 1.1]{HL}, also for duals
and central twists. The split Siegel datum satisfies
\cite[Table (1) and Assumption 1.8]{HL}. Since the adjoint
group is simple and the dimension is three, the boundary
condition follows from \cite[Remark 1.16]{HL}. With auxiliary
prime $r_0$ and coefficient prime $p$,
\cite[Theorem 1.10]{HL} gives vanishing after localisation
of ordinary cohomology below degree three and of compactly
supported cohomology above degree three, for constant
residue-field coefficients.

To pass to the algebraic local system, take a further principal
cover at $p$ deep enough to trivialise its reduction. Such a
cover exists because the action on the reduced lattice
factors through the residual algebraic representation. The
Cartan--Leray spectral sequence is equivariant for the Hecke
action away from $p$, in particular at $r_0$. Vanishing in
degrees below three therefore descends for ordinary
cohomology without exactness of invariants for the covering
group. Apply this argument to the dual with the adjoint
spherical ideal and use Poincar\'e duality to obtain the
upper bound for compact supports.

The coefficient sequences and Nakayama's lemma give integral
$H^4_c=0$. The vanishing of reduced $H^2$ makes integral
$H^3$ torsion-free, so its submodule $H^3_!$ is free. This
holds at every level used below.

With the dual relative Tate module of \cite[Section 3.1]{VH}
as the standard local system, the elliptic constituent in our
convention is $M^\vee$. Twist the cohomology throughout by
$w$. Then $M^\vee(w)\simeq M$ by the determinant pairing, and
its short weights are $0,w$.

We exclude $M$ from the boundary of the minimal
compactification with residue coefficients. The levels in
\cite[Sections 2 and 8.1]{MT} have full similitude image.
At principal level $3$ the similitudes are congruent to one
modulo $3$, so we must account for the components in the
calculation of \cite[Sections 8.2--8.4]{MT}. Return to hyperspecial level
at $p$. The deeper cover there served only to prove vanishing.
Take a common principal tame level $N$ inside the levels
under consideration, with $3\mid N$ and $p\nmid N$.

Over $E=\Q(\mu_N)$ a primitive value of the Weil pairing on
a level basis specifies a component. On it the cusp labels
are primitive isotropic summands modulo $\Gamma(N)$, and
the strata are lower-genus Siegel varieties of principal
level $N$ defined over $E$ \cite[Section 1.1]{LiuRosso}.
Let $L$ be the fixed field of the kernel of the residual
representation $M$. Since $L$ is unramified away from $p$
and $E$ is unramified at $p$, the intersection $L\cap E$
is unramified at every finite prime of $\Q$. Minkowski's
discriminant bound gives $L\cap E=\Q$. Consequently
\[
                     M(\Gal_E)=M(\Gal_\Q).
\]
In particular $M|_{\Gal_E}$ is absolutely simple. The same
argument applies to a dual and a common Tate twist.
The completions of $E$ above $p$ are unramified, so the
short weights $0,w$ persist.

Apply the finite-coefficient restriction formula
\cite[Theorem 4.2.1]{PinkBoundary} to each stratum before
localisation. Complete the primitive isotropic summand to
an integral symplectic basis locally at the primes dividing
$N$, allowing a unit similitude for the chosen component.
We may thus use integral adelic representatives trivial at
$p$. They normalise the principal level $K(N)$. Write $U$
for the unipotent radical and $D=\GL_r\times D_h$ for the
Levi, with $D_h$ the lower-genus factor. Put
$U_N=K(N)\cap U(\mathbb A_f)$ and define $K_h(N)$ similarly.
Intersecting the linear factor with rational points gives
\[
 \Gamma_\ell=\ker\bigl(\GL_r(\Z)\longrightarrow
                                  \GL_r(\Z/N\Z)\bigr).
\]
Thus the group whose cohomology is taken is
$U_N\rtimes\Gamma_\ell$, with $K_h(N)$ acting by
conjugation and on coefficients \cite[Section 8.3]{MT}.
In particular $K_h(N)$ centralises $\Gamma_\ell$. In
Hochschild--Serre first take cohomology of $U_N$ and then
of $\Gamma_\ell$. The compact unipotent factors
away from $p$ act trivially on the coefficients and have
finite quotients of order prime to $p$. The first step
thus gives continuous cohomology of $U(\Z_p)$.

For torsion-freeness alone we forget the Levi action.
With finite $p$-power coefficients restriction to
$\Gamma(N)\cap U$ computes the same cohomology. For an
additive factor use the Koszul complexes for the same
generators of $N\Z^r$ and its $p$-adic completion. For
the Heisenberg radical use the comparison for the centre
and the quotient in Hochschild--Serre. This also compares
levels $N$ and one. Inverse limits are exact here by
finiteness at every precision.

The largest coroot pairing with $\lambda+\rho$ is $w<p-1$,
where $\lambda$ is the highest weight of the coefficient
system. The filtration of \cite[Theorem C and Section 3.8]{PT}
gives torsion-freeness in every degree. For cohomology
apply the homological statement to the dual lattice and
use universal coefficients. In this alcove the dual Weyl
lattice is a Weyl lattice for the dual highest weight,
since the reduction is simple. Reduction therefore computes
cohomology with residue coefficients.

To determine the Tate twists we need the full
$D(\Z_p)$-action. The compact Levi need not preserve the
discrete arithmetic subgroup of $U$
\cite[Remark 11.4]{TaibiVE}. We therefore retain the
$D(\Z_p)$-stable lattice in continuous cohomology. Let
$T$ be the coefficient lattice and $V=T[1/p]$. Apply
\cite[Lemma 4.1(2) and Theorem 11.1]{TaibiVE} to $U\rtimes D$,
the compact open $U(\Z_p)\rtimes D(\Z_p)$ and the algebraic representation
$V$ in degree zero. Taking cohomology gives
\[
 H^i_{\rm cont}(U(\Z_p),T)[1/p]\ \simeq\
 H^i(\operatorname{Lie}U_{\Q_p},V)
 \qquad\text{as $D(\Z_p)$-modules}.
\]
Here the left side uses the inverse limit over finite
coefficients, as above. Rational Kostant decomposition
and Brauer--Nesbitt now give the same residual
semisimplification for the cohomology lattice and the
sum of the corresponding Levi Weyl lattices, including
the similitude character. These lattices have absolutely
simple reductions. Indeed, for a signed permutation $(v,u)$
of $(b,a)$ dominant for the Levi, the symmetric power on
its $\GL_2$ factor has degree $u-1$ in the Klingen case
and $v-u-1$ in the Siegel case. Both degrees lie between
$0$ and $w-1<p$. In degree $m<p$, interpolation on the
upper and lower unipotent subgroups of $\SL_2(\F_p)$
recovers every coefficient of the two polynomial actions.
From any nonzero binary form the top nonzero coefficient
for one action gives a pure power. The opposite action then
gives all monomials since each $\binom{m}{i}$ is a unit.

To pass from these factors to cohomology of the stratum,
filter the unipotent cohomology by its Levi composition
factors. On a factor $U_\ell\otimes U_h$ the arithmetic
subgroup $\Gamma_\ell$ of the linear factor acts trivially
on $U_h$. Hence
\[
 H^i(\Gamma_\ell,U_\ell\otimes U_h)
        =H^i(\Gamma_\ell,U_\ell)\otimes U_h.
\]
The first tensor factor on the right is a constant
multiplicity space. The long exact sequences and the
Hochschild--Serre spectral sequence give finite filtrations
with graded pieces that are subquotients of the displayed
terms. Each such term is a sum of copies of the simple
$K_h(N)$-module $U_h$, so its subquotients are also sums
of copies of $U_h$. The construction of local systems is
exact. The long exact sequences for compact supports and
the stratum spectral sequence thus place each simple
boundary constituent in the compactly supported cohomology
of a stratum with one of these $U_h$ as coefficients. We
give the weight calculation of \cite[Section 8.4]{MT} at
our principal level.

In genus two $\lambda+\rho=(b,a;w-3)$ in the positive
chamber. On the Klingen stratum take a signed permutation
$(v,u)$ of $(b,a)$ with $u>0$ on the genus-one factor.
Subtracting $\rho$ gives $(v-2,u-1;w-3)$. In the convention
where the standard local system is $H^1$ and the similitude
is $\omega^{-1}$, the genus-one factor is
$h\mapsto\operatorname{diag}(1,h,\det h)$. This is
the torus $T_h$ following \cite[Lemma 14]{MT}. Restriction
gives $(\Sym^{u-1}H^1)(-d_0)$, where
\[
  d_0=\frac{(w-3)-(v-2)-(u-1)}{2}
     =\frac{w-v-u}{2}\in\{0,w-u\}.
\]
Here is a direct check of the possible weights on the
principal modular curve. Before the twist by $-d_0$ take
$\mathcal L=\Sym^{u-1}R^1 f_*\Z_p$, where $f$ is the
universal elliptic curve. Since $H^0_c$ vanishes also
modulo $p$, integral $H^1_c$ is torsion-free. By duality
$H^2_c$ is the module of geometric coinvariants twisted
by $-1$. For $u>1$ these coinvariants vanish modulo $p$,
since $\Gamma(N)$ surjects onto $\SL_2(\F_p)$ and the
symmetric power is nontrivial and simple. They therefore
vanish integrally. For $u=1$ we get $H^2_c=\Z_p(-1)$.
Thus reduction computes compactly supported cohomology
in all degrees.

Apply \cite[Sections 2.2--2.4]{DFG} in weight $u+1$.
Here $p\nmid N$ and $u+1\le w<p-1$. The comparison for
$H^1_c$ restricts to each component over $E$. In the
filtered de Rham complex the intermediate graded maps
are the Kodaira--Spencer isomorphism multiplied by
$i$ for $1\le i\le u-1$. Hence the only possible jumps
are $0,u$. Including $H^2_c$ and both twists, the short
weights lie in $\{w-d_0-u,w-d_0\}$. Since $u$ is $a$ or
$b$, this is one of the pairs
\[
                  \{0,a\},\quad \{0,b\},\quad
                  \{a,w\},\quad \{b,w\}.
\]
On the zero-dimensional stratum the lower-genus factor
is the similitude torus. For the signed pair $(v,u)$
with $v>u$ its exponent $(w-v-u)/2$ belongs to
$\{0,a,b,w\}$, so each term has only one weight.
Since $w<p-1$, short comparison is exact on the
subquotients. If $M|_{\Gal_E}$ occurred, its simplicity
would force both $0$ and $w$ to occur in a single term.
This is impossible. An occurrence over $\Q$ would
persist on restriction to $\Gal_E$ by exactness.

For the other tame levels apply Cartan--Leray to the open
varieties, with and without compact supports, and hence to
the cone of the natural map between the two complexes. In
each bidegree the finite group cochains are sums of the
previous Galois modules. Passing to subquotients preserves
the exclusion. This argument uses all components and needs
no division by $[E:\Q]$ or by the order of the covering group.

To isolate $M$ choose a single idempotent $e_M$ on the finite
list of lattices and residual modules below. Include every
intermediate Iwahori level and the final hyperspecial level.
The image of the integral completed Galois group algebra
on their direct sum is finite over the valuation ring. After a finite
extension of coefficients its semisimple residue quotient
is split. Lift a primitive idempotent of the factor for $M$
by completeness. Its image, which we call the $M$-part, is
exact on residue modules and has dimension equal to the
multiplicity of $M$. The idempotent commutes with the level
maps and Hecke operators.

After spherical localisation at $r_0$ as in
Lemma~\ref{lem:genericall}, the vanishing of integral $H^4_c$
makes reduction surjective on $H^3_c$. On the $M$-part the
boundary calculation identifies compactly supported and
ordinary cohomology modulo the uniformiser. Hence every
ordinary class in this part with residue coefficients lifts
from compact supports to the free ordinary lattice. Conversely,
the reduction of the ordinary lattice injects into cohomology
with residue coefficients. Nakayama's lemma shows that compact
supports generate the integral $M$-part of ordinary $H^3$.
In particular the residual $M$-part comes from the lattice
in characteristic-zero inner cohomology.

\subsubsection{Descent from tame characters}

\begin{proposition}\label{prop:twlower}
Assume reciprocity as in Section~\ref{sec:breakthroughs}. If there
exists an absolutely irreducible geometric lift with the prescribed
short weights and multiplier, residual semisimplification
$A\oplus M\oplus B$, and ramification only at $p$ and finitely many
primes obeying the Taylor--Wiles conditions above, then \eqref{eq:harder}
holds.
\end{proposition}
\begin{proof}
At a Taylor--Wiles prime order the pair $\lambda,\lambda^{-1}$
in the first and last spin positions. Its centraliser in
the dual group is the Klingen Levi. Thus
\cite[Construction 5.12]{Whit} gives the Siegel parahoric
$\mathcal P$. Denote the kernel of its diamond quotient
by $\mathcal P_1$. For the ordered parameters
$\xi_1\xi_2\sigma,\xi_1\sigma,\xi_2\sigma,\sigma$ the inertia
characters are $\delta,1,1,\delta^{-1}$. Hence both $\xi_i$
restrict to $\delta$ and $\sigma$ restricts to $\delta^{-1}$.
On the compact Levi this gives $\delta(\det A/\nu)$, up to
simultaneous inversion, where $\nu$ is the similitude.
This character has $p$-power order and is trivial on the
derived group and on the central pairs $(z^2,z^2)$ in the
coordinates $(\det A,\nu)$. It therefore factors through
the prescribed diamond quotient. At each level localise
at the corresponding maximal ideal of the parabolic Hecke
algebra of \cite[Section 5]{Whit}.

For the initial lift use the packet of Section~\ref{sec:outline}.
At each chosen $q$, the tame characters have order dividing
$q-1$, so Frobenius preserves the inertia eigenspaces.
The parameter $\phi_q$ is a sum of four unitary characters
with zero monodromy, by Frobenius semisimplification and
the temperedness proved in Section~\ref{sec:outline}. The ordered characters above give exactly this
parameter and multiplier $\xi_1\xi_2\sigma^2=1$ by
\cite[Proposition 13.1(vi)]{GSpTheta}. The normalised
principal series is irreducible by \cite[Theorem 2.1]{Sorensen}.
The packet is a singleton and this member is generic by
\cite[Section 5.1 and observation (c) in the proof of
Proposition 13.2]{GSpTheta}. Here the parameter together
with its multiplier determines the symplectic conjugacy
class by \cite[Lemma 6.1]{GSpLL}. The same argument at
unramified places uses the unitary unramified induction.
It is irreducible also at $2$ by \cite[Section 5.1]{GSpTheta}
and has a hyperspecial fixed vector.

Choose $\sqrt q\equiv1\pmod{\frakP}$. On the diagonal
$(t_1,t_2,\nu/t_2,\nu/t_1)$ the half modulus of the upper
Borel is $|t_1|^2|t_2||\nu|^{-3/2}$. Changing the square
root by a sign $\epsilon$ multiplies both this half modulus
and $\sigma(\nu)$ by $\epsilon^{v_q(\nu)}$ since $w$ is odd.
The ratios $\xi_i$ and the resulting induction are unchanged.
The ordered spin values thus reduce to
$(\lambda,1,1,\lambda^{-1})$, interchanging the paired lines
if necessary. For $c=w-3$ the cohomological finite
representation is the unitary one twisted by $|\nu|^{-c/2}$
\cite[Section 1]{Weiss}. This twist preserves compact
invariants and contributes $q^{c/2}$ on a similitude of
valuation one, hence one modulo $\frakP$. In the spin
factor the further shift of $-3/2$ gives the exponent
$-w/2$, as in Section~\ref{sec:outline}.

The inducing character is trivial on the intersection of
the Borel with $\mathcal P_1$ by the diamond calculation
above. Its Frobenius values are $p$-adic units, since the
lift preserves a lattice and $q\ne p$. In the Jacquet
filtration in the proof of \cite[Lemma 5.16]{Whit}, the
identity Weyl coset contributes the induction to the Levi
of this ordered character. The section supported on the
identity double coset gives nonzero invariants under
$\mathcal P_1$ intersected with the Levi. By the Jacquet
calculation of Section~\ref{sec:bern} and
\cite[Proposition 5.6]{Whit}, their Hecke character reduces
to the one just prescribed. Taking compact
invariants in characteristic zero and localising are exact,
so \cite[Lemma 5.15]{Whit} gives nonzero localised
$\mathcal P_1$-invariants in the original representation.

Both discrete series at infinity occur with these same
finite components. By \cite[Sections 3.2--3.4]{VH} and
\cite[Theorem I and Corollary 1.3]{Weiss} their general-type
contribution in degree three contains the four-dimensional
spin representation. Its unramified polynomials identify
its semisimplification before the twist with $R^\vee$.
After twisting by $w$ this is $R$. Intersect the rational
inner summand with the free ordinary cohomology lattice,
extending scalars to isolate the indicated simultaneous
generalised eigenspace. This intersection is saturated,
so its reduction injects into the reduction of the free
lattice and hence into cohomology with residue coefficients.
By Brauer--Nesbitt it contains $M$ as a composition factor.
Thus its $e_M$-part is nonzero, and the integral Hecke
eigenvalues place it in the specified localisations.
Throughout the descent impose the spherical congruence
away from $p,3$ and the auxiliary places, keeping $r_0$
in this spherical algebra. Its image on the finite list of
cohomology modules is finite over $\OO$. By completeness
the idempotent of the prescribed residual local factor lifts
and commutes with $e_M$, the diamond groups and the level
maps.

Pass to residue coefficients. The product of the diamond
groups is a $p$-group, so its invariants on the nonzero
selected part are nonzero. By the vanishing below degree
three and Cartan--Leray these classes descend to ordinary
$H^3$ at the product of the parahorics $\mathcal P$.

We check compatibility with the parabolic operators directly
over the residue field, using the double-coset argument of
\cite[Lemma 5.2 and Proposition 5.9]{Whit}. For a positive
Levi torus representative $z$ the map
\[
   \mathcal P_1 z\mathcal P_1/\mathcal P_1
           \longrightarrow \mathcal P z\mathcal P/\mathcal P
\]
is surjective since the diamond group has compact torus
representatives commuting with $z$. For
$h\in\mathcal P\cap z\mathcal P z^{-1}$ the upper left
blocks of $h$ and $z^{-1}hz$ are conjugate over the local
field. Their determinants agree before reduction and the
similitudes coincide. Thus their diamond images agree even
when $z$ has denominators. It follows that
\[
  \mathcal P_1\cap z\mathcal P z^{-1}
       =\mathcal P_1\cap z\mathcal P_1z^{-1}.
\]
This gives injectivity. The intermediate cover is the
pullback along either leg of the correspondence, so base
change for the trace identifies the two sums on pullbacks.
The positive operators and diamonds give the parabolic algebra
after inverting a strongly positive central translation
\cite[Proposition 5.7]{Whit}. The compatibility extends to
this inverse. The diamond augmentation ideal is nilpotent
in residue characteristic, and augmentation identifies the
two localisations on invariants. The Cartan--Leray edge
map therefore retains the prescribed parabolic localisation.

We now remove the parahoric level while retaining $e_M$.
At one chosen prime write $I\subset\mathcal P\subset\mathcal K$
for the Iwahori, parahoric and hyperspecial subgroups.
Let $N_I$ be ordinary degree-three cohomology at level $I$
with residue coefficients, after applying $e_M$, taking
invariants at $3$ and imposing the commuting Hecke conditions
away from this prime, including the localisation at $r_0$.
It is a finite-dimensional module for the Iwahori Hecke
algebra. Use the same square root of $q$ as above.
The indices $[\mathcal P:I]$ and $[\mathcal K:I]$ reduce
to the orders of the Levi and full Weyl groups, respectively,
since $q\equiv1\pmod p$. Both are units. Pullback and trace
identify the cohomology at these levels with
$[\mathcal P]N_I$ and $[\mathcal K]N_I$, in the notation
and with the commuting actions of \cite[Section 5.3]{Whit}.

For the centraliser above, \cite[Lemma 5.13 and Corollary 5.14]{Whit}
apply to residue vector spaces. If $\mathfrak n_0$ is the
parabolic ideal and $\mathfrak q$ the spherical ideal below it,
multiplication by $[\mathcal K]$ gives an isomorphism
\[
   ([\mathcal P]N_I)_{\mathfrak n_0}
     \xrightarrow{\ \sim\ } ([\mathcal K]N_I)_{\mathfrak q}.
\]
In particular the $M$-part stays nonzero. Iterate over the
chosen primes, whose operators commute. The argument of
the boundary calculation lifts this part at the final
level to characteristic-zero inner cohomology. Indeed, the
simultaneous summand of the free inner lattice cut out by
the two idempotents has nonzero reduction. After extending
coefficients, some rational Hecke component in the prescribed
local factor therefore has nonzero $e_M$-image. Its
eigencharacter reduces to the specified one. Here we take
the full Hecke component as Galois module, since $e_M$ need
not be central. The characteristic-zero analogue of
the local comparison is \cite[Proposition 5.18]{Whit}.

At level one put $(A',B')=(b-2,a-1)=(j+k-3,k-3)$.
For a Yoshida packet only the smaller elliptic representation
$\rho_2(-B'-1)=\rho_2(-a)$ contributes in middle degree,
where $\rho_2$ has weight $A'-B'+2=d+1$
\cite[Proposition 3.5.3 and Corollary 3.5.5]{VH}.
After the twist by $w$ its short weights are $b-d=a,b$.
Exactness and strictness of the short filtration exclude $M$,
of weights $0,w$, from the reduction of every stable lattice
in this contribution. Hence $e_M$ kills its intersection
with the integral lattice by Nakayama's lemma.
The scalar CAP case requires $j=0$. The potential Soudry
case at $B'=0$ requires a nontrivial quadratic central
character unramified at every finite place, impossible
over $\Q$ \cite[Section 4, Types 2 and 4]{Petersen}.
Hence a general-type system survives.
The packet argument and the short crystalline comparison in
Section~\ref{sec:outline} give \eqref{eq:harder}.
\end{proof}

\subsection{Excluding support on two planes}
\label{sec:twsel}\label{sec:rankdrop}

\begin{theorem}\label{thm:twrank}
Assume geometric reciprocity \cite{gln}. If $M$ is absolutely
irreducible and $U\ne0$, then \eqref{eq:harder} holds.
\end{theorem}

\subsubsection{Algebras over a ring of characters}

Fix $v\ge1$ Taylor--Wiles primes (to be chosen later) with character
ring
\[
 \Lambda_\nu=\OO[[T_1,\ldots,T_v]]/
  \bigl((1+T_i)^{p^\nu}-1\bigr)_{1\le i\le v}.
\]
Over $\Lambda_\nu$, form the relative symplectic slice and the
fixed-determinant deformation ring $P_\nu$ of the middle plane with the
prescribed tame conditions. Relative tangent dimensions match the
minimal ones. Put
\[
 \begin{gathered}
 h_0=\dim H^1_{\FL}(\Q,\ad^0 M),\qquad
 h=\dim U,\qquad l=\dim H^1_{\FL}(\Q,M(-a)),\\
 r=\dim H^1_{\FL}(\Q,\kk(-d)),\qquad
 s=\dim H^1_{\FL}(\Q,\kk(d)).
 \end{gathered}
\]
In the definition of $h_0$ the local condition refers to
short self-extensions of $M$ with fixed determinant. It
does not require the weights of $\ad^0 M$ to lie in a short
interval. The presentation of Section~\ref{sec:weighted}
gives the following numbers in each weight.
\[
\begin{array}{c|rrrrr}
 \text{weight}&1&-1&2&-2&0\\ \hline
 \text{variables}&h&l&r&s&h_0\\
 \text{equations}&h&l&r&s-1&h_0
\end{array}
\]
The Lie summands of weights $1,-1$ are $M(-b),M(-a)$,
those of weights $2,-2$ are the indicated Tate twists, and
weight zero consists of $\ad^0 M$ and the outer diagonal
scalar. The global twisted dual invariants vanish by
$d\not\equiv\pm1\bmod p-1$ and the determinant for the
adjoint. Apply \eqref{eq:ec} in each weight. In the order
of the table the contributions at $p$ are $1,1,0,1,1$.
This follows from the tangent space of the symplectic flag
variety or by lifting the filtered extensions. In each of
the two adjacent directions one Hodge difference is positive
and the other negative. The fixed dimensions at infinity
are $1,1,0,0,2$. In weight zero there is one global invariant
and the scalar Selmer group vanishes by class field theory.
The relative tangent condition at each new prime is unramified.
Only the equations of weight zero may have constant terms
from the base.

\begin{proposition}\label{prop:koszul}
The invariant algebra is finite over $\Lambda_\nu$, its weight-one
module is finite free of rank at least $h$, and $P_\nu$ is finite free
over $\Lambda_\nu$.
\end{proposition}
\begin{proof}
Since the special fibre over the residue field of $\Lambda_\nu$ is
unchanged, Proposition~\ref{prop:absoluteinvariants} and
Section~\ref{sec:weighted} give finiteness of the invariant algebra and
of every weight module.

Let $m=h+l+r+s+h_0$. In the ambient power series ring over
the residue field, let $\mathfrak a$ be generated by the
variables of nonnegative weight and $\mathfrak b$ by those
of nonpositive weight. Form the Koszul complex $K^\bullet$
of the $m-1$ reduced equations in degrees $-(m-1)$ to zero,
giving each basis vector the weight of its equation. The
cohomology is supported on $V(\mathfrak a)\cup V(\mathfrak b)$,
since every invariant monomial of positive degree is nilpotent
on the quotient.

For a free term of $K^\bullet$, local cohomology supported
on $V(\mathfrak a)$ occurs only in degree $h+r+h_0$. The
exponents of the variables in $\mathfrak a$ are strictly
negative and all other exponents are nonnegative. The weight
is therefore at most $-h-2r$ before adding the Koszul vector,
which contributes at most $h+2r$. On $V(\mathfrak b)$ the
only degree is $l+s+h_0$ and the weight including the Koszul
vector is at least
\[
                     l+2s-l-2(s-1)=2 .
\]
Neither support contributes weight one.

These calculations also hold for completed power series.
In the \v Cech localisations at monomials, the exponent of
each inverted variable in a given fraction is bounded below.
Weight extraction is exact and commutes with the maps.
Equivalently the monomial description of top local cohomology
follows by taking the direct limit of the Koszul complexes
on powers of the coordinates.

Since $\mathfrak a+\mathfrak b=\mathfrak n$ is the maximal
ideal, Mayer--Vietoris and the support calculation give
\[
       (K^\bullet)_1 \simeq
            (R\Gamma_{\mathfrak n} K^\bullet)_1[1] .
\]
Local cohomology of a free term at $\mathfrak n$ occurs in
degree $m$. The lowest possible degree on the right is
$m-(m-1)-1=0$. In particular the first Koszul homology
vanishes in weight one.

Write $C^\bullet$ for the weight-one Koszul complex over
$\Lambda_\nu$, $L=\operatorname{im}d^{-1}$ and
$M_1=C^0/L$. Its terms are products of copies of the
Noetherian base and hence flat. With residue field $\kk$,
\[
 \operatorname{Tor}^{\Lambda_\nu}_1(M_1,\kk)
       =\ker(L\otimes\kk\longrightarrow C^0\otimes\kk).
\]
An element of this kernel lifts to a cycle in
$C^{-1}\otimes\kk$. By the preceding calculation this
cycle is a boundary and thus maps to zero in $L\otimes\kk$.
The Tor group vanishes. The kernel of a minimal finite
free surjection onto $M_1$ is therefore zero modulo the
maximal ideal. Nakayama's lemma gives freeness. By minimality
of the equations the reduction surjects onto the
$h$-dimensional cotangent space of weight one. This gives
the asserted rank bound over the possibly singular base.

For $P_\nu$ we use the same proof without weights. Keeping the
outer plane split in the minimal invariant problem gives a
finite special fibre. There are $h_0$ variables and at most
$h_0$ relations, so the reduced equations form a system of
parameters and hence a regular sequence. Augmentation to
the minimal ring $P_{\min}$ fixes the rank of $P_\nu$.
\end{proof}

\subsubsection{Realising a support point}

\begin{lemma}\label{lem:oddcriterion}
Every characteristic-zero point in the support of the weight-one module
over the finite invariant algebra lifts, after finite extension, to an
integral point of the slice that is either absolutely irreducible or a
direct sum $M_*\oplus E_*$ of a middle plane and a semisimple outer
plane. In the latter case, the odd differential is singular.
\end{lemma}
\begin{proof}
Since the residual invariant ring is local Artinian, every
invariant monomial of positive degree takes its value in
the maximal ideal of a finite extension. Call a variable
active if it occurs in an invariant monomial with nonzero
value. Set the other variables to zero. Every weight-zero
monomial in active variables has nonzero value. It
divides a sufficiently large product of nonvanishing invariant
monomials with invariant quotient.

The active set admits a weight-zero exponent vector with all
entries strictly positive. Hence weight-zero monomials span
the kernel of the weight map on the exponent lattice as a
group. Taking finitely many roots extends the assigned values
to the full lattice. Shift the valuations of the variables
by a common rational multiple of their weights. One can make
them all strictly positive, since for every pair of opposite
signs the balanced product has positive valuation. This is
exactly the strict inequality between the corresponding
lower and upper bounds on the multiple. Active variables
of weight zero already have positive valuation.

We can now evaluate the formal series. All equations of
weight zero hold by construction. To test an equation of
nonzero weight, multiply by an active monomial of the opposite
weight and use the invariant ring. If such a monomial does
not exist, every monomial of the equation vanishes. Otherwise
an active term would divide a high power of the strictly
positive invariant monomial, leaving a quotient of the
opposite weight. This also treats an empty active set.

If some odd variable is active, the resulting representation
is absolutely irreducible. A line or its orthogonal hyperplane
would give a triangular flag in the spectral basis and kill
every invariant monomial involving a variable of nonzero
weight. A stable plane would be one of the two complementary
coordinate planes, forcing a direct sum and killing all odd
variables. Here we use that the compressed middle algebra is
still the full matrix algebra, as in Lemma~\ref{lem:slice}.

If only even variables are active, the involution $\lambda(-1)$
gives $M_*\oplus E_*$. If a corner is active the outer plane
is irreducible, since triangularity kills every invariant
monomial involving a corner. With only weight-zero variables
active the outer plane splits as $\omega^a\oplus\omega^b$ by
crystallinity and class field theory.

Each odd monomial contains an odd variable. Thus the odd
equations factor as a square matrix times the column of odd
variables, with entries of weight equal to the row weight
minus the column weight. At a direct sum the matrix evaluates
to the odd differential. Its invariant determinant annihilates
all odd variables by the adjugate identity, hence the entire
weight-one module. It must therefore vanish at every direct
sum in the support.
\end{proof}

At a characteristic-zero direct sum $M_*\oplus E_*$ the
kernel of the odd differential is the mixed Selmer space
for $N_*=\Hom(E_*,M_*)$. We impose the finite condition
at $p$, the relative mixed tangent condition at the new
primes and unramifiedness elsewhere. At a new prime the
residual eigenvalues on $N_*$ are $\lambda,\lambda^{-1}$,
each twice, with $\lambda\ne\pm1$. Since $q\equiv1\bmod p$,
neither the module nor its twisted dual has invariants.
Thus $H^0$ and $H^2$ vanish by local duality, and $H^1$
vanishes by the local Euler characteristic. D\'evissage
and passage to the limit give the same vanishing on finite
reductions and rationally, also for the tame lifts.
Consequently every mixed cocycle there is a change of frame.

The even equations have zero odd differential, so a kernel
vector gives a first-order deformation. An odd coboundary
preserving the three spectral summands is zero, since its
generating matrix must commute with all three projectors.
Conversely, the map $X\mapsto(X,-X^\dagger)$ to the two
off-diagonal blocks preserves finite classes. At $p$ the
underlying vector space of the deformation over the dual
numbers is a crystalline extension of $M_*\oplus E_*$ by
itself, with each short weight repeated twice. Scale the
global cocycle to preserve the lattice. After twisting by
$-w$ the filtration lies in $[0,w]$ with $w\le p-2$.
The comparison for quotients of lattices in the journal
version of \cite[Section 1.1.2, p.~670]{DFG} applies to every
truncation, as in Section~\ref{sec:weighted}. Normalising
the frame in the slice now gives
a kernel vector. This identification is independent of the
lattices.

For each outer plane $E_*$ in the finite list of
Lemma~\ref{lem:pureplane}, including the split plane, choose
a lattice with split reduction after enlarging $K_\frakP$ once.
Evaluate the matrix in Lemma~\ref{lem:oddcriterion} on the
direct sum of the universal middle plane and $E_*$. This gives
the odd differential $A_{\nu,E_*}$ over $P_\nu$. We use the
same spectral slice after augmentation. The formal
change of frame in Lemma~\ref{lem:slice} normalises the direct
sum while preserving the two planes. At the new primes $E_*$
is unramified because it is the complementary spectral
summand.

Suppose \eqref{eq:harder} fails. Proposition~\ref{prop:twlower}
then excludes absolutely irreducible characteristic-zero
points. Since $h>0$, freeness gives a point in the support
of the weight-one module over every character.
Lemma~\ref{lem:oddcriterion} makes this point a direct sum
with singular odd differential. By the preceding identification,
singularity is independent of the lattice chosen on $E_*$.
Consequently
\begin{equation}\label{eq:twprod}
       \operatorname{Norm}_{P_\nu/\Lambda_\nu}
                 \left(\prod_{E_*}\det A_{\nu,E_*}\right)=0 .
\end{equation}
Indeed, after each characteristic-zero character of
$\Lambda_\nu$ the product vanishes in at least one residue
field. It is therefore a nonunit of the finite-dimensional
fibre algebra, even if that algebra has nilpotents. Its
multiplication operator has determinant zero. The characters
separate $\Lambda_\nu[1/p]$ and $\Lambda_\nu$ is torsion-free
over $\OO$, proving the integral identity.

\subsubsection{A nondegenerate derivative at each minimal pair}

By reciprocity the characteristic-zero points of $P_{\min}$
come from primitive elliptic cusp forms of level one.
None has CM. A quadratic self-twist would give a character in the endomorphism
representation, unramified at every finite place since a finite
crystalline character is unramified at $p$. The same argument
applies to an irreducible minimal outer plane. By
\cite[Theorem 5.4]{NT} the rational finite adjoint Selmer
group vanishes. The crystalline tangent space at each point
injects into that group. Thus $P_{\min}[1/p]$ is a product
of fields, split after a single extension of coefficients.
The Euler characteristic gives vanishing of the rational
adjoint obstruction space as well, since the determinant
excludes global twisted dual invariants.

Fix a minimal pair $M_*,E_*$ over $K_\frakP$, enlarging
the field as needed. Let $X_*$ and $D_*$ be the rational mixed
Selmer and dual Selmer spaces for $N_*=\Hom(E_*,M_*)$.
They have the same dimension by the Greenberg--Wiles formula,
which we may also apply to lattices and then take ranks.
At $p$ the four mixed Hodge differences are $-a,-b,b,a$,
so the finite tangent dimension minus the dimension of
invariants is two. This follows from the mixed part of the
smooth short framed chart, or from the two free filtration
parameters modulo coboundaries for the disjoint Hodge types.
At infinity the plus part has dimension two. The distinct
pairs of weights rule out global invariants on both sides
and the remaining local conditions are unramified.

If $E_*$ splits, \cite[Theorem 14.2(1)]{Kato} gives $X_*=0$
for the two noncentral critical twists. Their complex values
are nonzero by absolute convergence on one side and the
functional equation on the other. We may therefore suppose
that $E_*$ is irreducible and $X_*\ne0$.

\begin{lemma}\label{lem:rationaltest}
On $\ker(M_*,E_*,\omega)$, the joint additive values of bases of $X_*$
and $D_*$ span over $K_\frakP$ the full direct sum of the corresponding
copies of $N_*$ and $N_*^\vee(1)$.
\end{lemma}
\begin{proof}
Over an algebraic closure of $K_\frakP$ the connected derived group
of the algebraic image of $(M_*,E_*,\omega)$ is the product of
the two $\SL_2$ factors. Indeed, both projective images are
infinite, since a scalar restriction to an open subgroup
would contradict the distinct Hodge--Tate weights. By absolute
irreducibility, reductivity and the classification of connected
subgroups of $\mathrm{PGL}_2$, a projection failing to contain
$\SL_2$ would lie in a torus normaliser. The preceding
quadratic twist argument excludes this. A graph between the
two simple factors would make the projective representations
equivalent on an open subgroup. Their adjoint Hodge--Tate
weight differences would then agree, whereas $w\ne d$.
This proves the product assertion. Hence the two modules are
absolutely simple. The determinant pairings identify one
with a Tate twist by one of the other, so their determinants
differ and they are inequivalent.

To apply inflation--restriction we show that continuous
$H^1$ of the compact image vanishes on both modules. Regard
the image as a compact $p$-adic Lie group over $\Q_p$ by
restriction of scalars. Its Zariski closure in the restricted
group is reductive. After scalar extension the
faithful representation is a sum of semisimple coefficient
conjugates and characters. The analytic Lie algebra is an
ideal in the Lie algebra of this closure, since conjugation
by the dense image preserves it. Its projection onto each
simple factor is nonzero, for otherwise the corresponding
compact projective image would be finite. By the ideal
property its semisimple part therefore surjects jointly
onto the two $\mathfrak{sl}_2$ factors after scalar extension.

Neither coefficient module has invariants under this
semisimple part. Whitehead's first lemma and inflation--restriction
for the centre give vanishing of first Lie algebra cohomology.
Choose a stable $\Z_p$-lattice in each module and a small
uniform open subgroup acting trivially modulo $p$. Apply
\cite[Theorem 3.3.3 and Remark 3.3.4]{Lazard} and invert $p$.
Restriction and corestriction now give the required vanishing.
Equivalently, one may
differentiate the cocycle as a homomorphism to the affine
semidirect product, remove the differential by a coboundary
and use the local exponential.

Restriction is therefore injective on each space. The joint
span of the two independent lists is stable under the full
image, so simplicity and inequivalence give the full product.
Passing to any finite-index subgroup of the kernel leaves
the span unchanged, since we may take integer multiples of
the additive values.
\end{proof}

Represent $x\in X_*$ by the unique odd cocycle in the
spectral slice of Lemma~\ref{lem:slice}. The identification
with the kernel of the odd differential makes this choice
linear in $x$. For $\phi\in D_*$ choose a cocycle representative.
Consider the first-order representation
\[
           (1+\epsilon x)(M_*\oplus E_*),\qquad
                      \epsilon^2=0 ,
\]
using the embedding of $N_*$ as the odd symplectic part.
Under its adjoint action there is an exact sequence
\begin{equation}\label{eq:Jx}
           0\longrightarrow\epsilon N_*
           \longrightarrow J_x=\ad^0 M_*+\epsilon N_*
           \longrightarrow \ad^0 M_*\longrightarrow0 .
\end{equation}
For the local tangent conditions vary the middle lift and the
odd class together, keeping $E_*$ fixed. More precisely,
differentiate the framed local space at this deformation in a second
square-zero parameter. Retain the invariants under
$\lambda(-1)$ combined with $\epsilon\mapsto-\epsilon$ and
require zero variation of the outer plane in degree zero.

Fix the group algebra elements of Lemma~\ref{lem:slice}
on the minimal group, lifting their group elements once
to the group with the additional ramification. On the sum
of the varying middle plane and $E_*$ at $\epsilon=0$, the
two outer projectors of the skew-adjoint element depend
only on its restriction to $E_*$. The middle block has
a disjoint residual spectrum. We may therefore choose one
normalising basis of $E_*$ independently of $t$ and $\nu$.
The other two elements are compressed to the middle block.
Thus the outer variation vanishes as a cochain.

At $p$ the tangent module of the smooth framed chart at
this deformation is free over $\OO[\epsilon]/\epsilon^2$
after scaling $x$ to be integral. Write $\iota$ for the
combined involution above. The image of $(1+\iota)/2$
surjects at $\epsilon=0$ onto the even tangent space by
lifting and averaging. The fixed locus of $\lambda(-1)$ is
the product of the two plane problems. Projection onto the
outer tangent is therefore a split surjection onto a free
$\OO$-module. Its kernel is free and commutes with reduction
modulo $\varpi^l$. Thus the local variations with fixed
outer plane lift integrally. The middle variation is free
subject to its own local condition, with the odd tangent
coefficient free above it. This proves exactness of the
conditions on cocycles for \eqref{eq:Jx}.

The same exactness holds in degree zero and for the
unramified local conditions. Thus \eqref{eq:Jx} gives a
triangle of Selmer complexes. Both $H^1_{\mathcal L}$ and
$H^2_{\mathcal L}$ of $\ad^0 M_*$ vanish rationally. Hence
\[
 H^2_{\mathcal L}(N_*)\ \xrightarrow{\ \sim\ }\
 H^2_{\mathcal L}(J_x).
\]
By Poitou--Tate duality the dual map is the projection of
the corresponding dual Selmer groups. Indeed each framed
local complex has full $H^0$ and injects on $H^1$. By local
duality its orthogonal complex also has full $H^0$, with
$H^1$ the annihilator of the allowed tangent space. Thus
$\phi$ lifts uniquely as a global cohomology class with
these dual conditions. Choose a cocycle representative on
$J_x^\vee(1)$.
We may scale this lift to be integral and
orthogonal at every finite precision. Indeed, the allowed
framed local tangents lift integrally and the local invariant
map on the integral Tate module has torsion-free target.

For $\gamma'$ of cyclotomic value one with the prescribed
residual eigenvalues, let $I$ be the difference of its two
middle spectral projectors. Form this difference also on
the first-order representation, giving a fixed vector
$I+\epsilon\,dI$ in $J_x$. Write $B_{\gamma'}(x,\phi)$ for
the evaluation of the lifted cocycle at $\gamma'$ on this
vector, after fixing a generator of the Tate line. A coboundary
pairs to zero because the vector is fixed and $\omega(\gamma')=1$.

Here is the bilinearity argument, as in the first-order
calculation of Lemma~\ref{lem:cupfix}. Use simultaneous
parameters $\epsilon_j$ for a basis $x_j$ of $X_*$, with every
product $\epsilon_i\epsilon_j$ zero. In \eqref{eq:Jx} this
replaces the kernel by $\bigoplus_j\epsilon_j N_*$. For
$x=\sum_j c_jx_j$, the map
\[
           (Y,(Z_j)_j)\longmapsto (Y,\textstyle\sum_j c_jZ_j)
\]
to $J_x$ respects the actions, the local tangent conditions and
the differentiated projectors, by substitution
$\epsilon_j\mapsto c_j\epsilon$. The dual lift is unique
also for the simultaneous sequence, by the same adjoint
vanishing. Thus the pullback of the lift of $\phi$ is the
sum with coefficients $c_j$ of the pullbacks for $x_j$.
This gives linearity in $x$, and linearity in $\phi$ follows
from uniqueness.

These evaluations are defined at the limiting elements.
At a prime $q$ the tame relation for a fixed inertia direction
would require $I=qI$. We shall use it only modulo $\varpi^l$
with $q\equiv1\bmod\varpi^l$. The vanishing needed below is
for a sum of local pairings, obtained from a simultaneous
global deformation.

The $B_{\gamma'}$ span all bilinear forms over $K_\frakP$. Choose
a lift of the prescribed residual element of pro-order prime
to $p$ with zero initial evaluation. Multiply it on the left
by commutators in the kernel of Lemma~\ref{lem:rationaltest}.
The evaluation on such a commutator is
\[
        \phi(\tau)([x(\sigma),I])-
                         \phi(\sigma)([x(\tau),I])
\]
up to sign, where $I$ is the difference of the middle
projectors. Since $I$ acts nontrivially on $N_*$, bilinearity
and Lemma~\ref{lem:rationaltest} give every matrix entry in
the span. We can choose the initial prime-to-$p$ lift in the
joint image with the cocycles. The representations have the
specified split residual planes, and on a prime-to-$p$
procyclic group the evaluation on a fixed vector vanishes.

Choose finitely many such elements whose tests have a linear
combination giving a perfect pairing at the given pair.
We may take integer coefficients, since a nonzero determinant
polynomial cannot vanish on every integer tuple. Repeat this
for each of the finitely many minimal pairs with nonzero
mixed space. Let $v$ be the length of the combined list,
using zero coefficients on the other entries when testing
a particular pair. If the list is empty one auxiliary element
suffices.

For each $\nu$ Chebotarev gives $v$ distinct primes
$q_i\equiv1\bmod p^\nu$ with Frobenius converging to the
chosen elements in the minimal Galois group as $\nu$ grows.
We need convergence only for the finitely many actions,
cocycles and projectors in the tests. Fix a compatible
generator of $\Z_p(1)$ and choose the tame generators $\tau_i$
with that image, using the same convention at every prime.
The additive coordinates have a fixed common denominator,
so the evaluations converge at every finite precision.

\subsubsection{A limit of the finite group algebras}

Put $\Lambda=\OO[[T_1,\ldots,T_v]]$. Choosing bases of $P_\nu$ lifting a
fixed integral basis of $P_{\min}$ and lifting multiplication constants
and entries of the $A_{\nu,E_*}$ to $\Lambda$, we can pass by compactness to a
limit in the maximal-ideal topology. At any fixed precision the
defining relations of $\Lambda_\nu$ eventually vanish. We obtain
a finite free
$\Lambda$-algebra augmenting to $P_{\min}$ with matrices satisfying
\eqref{eq:twprod} in the limit.

Over $K_\frakP[[T_1,\ldots,T_v]]$ the algebra splits into rank-one
factors indexed by the middle points. Reduction modulo
the parameter ideal gives the split separable algebra above.
Its idempotents lift by completeness and every unital rank-one
factor is the base. Thus for at least one pair the limiting
determinant vanishes identically.

A finite character group has no nonzero rational tangent at
the trivial character, so we take the derivative on this
factor of the limit. Restrict to $T_i=a_i t$, with the
integer coefficients giving a perfect pairing for the
selected pair. If its mixed space is zero, take the zero
direction. The singular matrix has a nonzero kernel vector
over $K_\frakP[[t]]$. Divide by the common power of $t$ to make its
constant coefficient nonzero. Truncating gives a homomorphism
from the limiting algebra to $K_\frakP[t]/t^2$ and a kernel vector
over that ring. The constant coefficients of the homomorphism
are integral. Multiply the direction by a common nonzero power
of $p$ to make the derivatives of the integral basis elements
integral, and scale the vector for integrality. This preserves
nondegeneracy of the pairing. Write the resulting integral
vector as $v_0+t v_1$, with $v_0\ne0$, and keep the notation
$a_i$ for the rescaled coefficients.

Fix $l$. In $(\OO/\varpi^l)[t]/t^2$ the substitution
$T_i=a_i t$ kills every term of maximal-ideal order at least
$l+1$. It also kills
$(1+T_i)^{p^\nu}-1=p^\nu a_i t$ after substitution for
large $\nu$. Thus the multiplication constants and matrix
entries agree with their limits to this precision. We obtain
a homomorphism from $P_\nu$ to this ring and a kernel vector
reducing to $v_0$ at $t=0$. The even equations have zero odd
differential, so the kernel identity gives a simultaneous
lift over $(\OO/\varpi^l)[t,\epsilon]/(t^2,\epsilon^2)$.
Here $t\epsilon$ is retained.

We may use the same augmented coordinates on the minimal
problem for every $\nu$. Lift the spectral normalisation and
the finitely many group algebra elements defining the tangent
coordinates along the surjections onto the minimal Galois
group. Nakayama's lemma makes these relative parameters.
Their augmented coordinate map is independent of the
generators chosen for the relation ideals. At $t=0$ the
point is the same minimal pair $r=M_*\oplus E_*$ and the
vector is the reduction of the same $v_0$ for all $l$.
Differentiating the augmented coordinate map along $v_0$
therefore gives, by completeness, a single deformation
$r_x=(1+\epsilon x)r$. The slice removes all odd
coboundaries, so $x$ represents a nonzero rational class
in $X_*$. This already excludes zero mixed space. We need
no compatibility of the lifts of the coefficient of $t$.

Write the simultaneous lift as
$r_{t,\epsilon}(\gamma)=(1+tY(\gamma))r_x(\gamma)$.
The term of $Y$ independent of $\epsilon$ varies only the
middle plane and its $\epsilon$-coefficient is odd. The group
law makes $Y$ a cocycle in the reduction modulo $\varpi^l$
of the lattice in $J_x$ of \eqref{eq:Jx}. Write $F_i$ for
arithmetic Frobenius at $q_i$ and $I(F_i)$ for the difference
of the middle
projectors of $r(F_i)$. With our tame generators we have
\[
 Y(\tau_i)=a_i\bigl(I(F_i)+\epsilon\,
      dI_{r(F_i)}[x(F_i)r(F_i)]\bigr).
\]
Indeed a change in Frobenius of order $t$ is multiplied by
$t$ again, whereas the change of order $\epsilon$ contributes
to the mixed term.

For $\phi\in D_*$ clear a fixed denominator in its lift
$\widetilde\phi$ to $J_x^\vee(1)$. Pair the reduction of
this lift with $Y$ and sum the local cup-product invariants.
The sum is zero by global reciprocity. At $p$ smoothness of
the framed chart lifts the permitted variations integrally
with $r_x$ fixed. The pairing vanishes rationally by the dual
condition, hence integrally since $H^2(\Q_p,\OO(1))$ is
torsion-free. The other old terms vanish by unramifiedness
and by $p\ne2$ at infinity. At $q_i$ the dual lift is
unramified and $\omega(F_i)=1$ to this precision. By the
residue formula the contribution is $a_i$ times the value
of the reduced, scaled cocycle at $F_i$ on the differentiated
projector difference, up to a common sign. This vector is
fixed and $\omega(F_i)=1$ modulo $\varpi^l$, so this evaluation
is independent of the integral representative to that precision.
For fixed $l$ these evaluations eventually agree with the
reductions of the scaled $B_{\gamma'_i}(x,\phi)$ by continuity.
Letting first $\nu$ and then $l$ tend to infinity and cancelling
the common nonzero scalar, we get
\[
                \sum_i a_i B_{\gamma'_i}(x,\phi)=0
                                      \qquad(\phi\in D_*).
\]
This contradicts the perfect pairing and proves Theorem~\ref{thm:twrank}.

\begin{corollary}\label{cor:irrall}
Assume the results stated in Section~\ref{sec:breakthroughs}.
If $M$ is absolutely irreducible and $L_\frakp>0$, then
\eqref{eq:harder} holds.
\end{corollary}
\begin{proof}
Combine Theorems~\ref{thm:twkato} and~\ref{thm:twrank}.
\end{proof}

\section{Four residual characters and quadratic induction}

\subsection{Ordinary flags and two-dimensional constituents}
\label{sec:quartic}

Assume now that the split residual representation is a sum of four
characters of exponents $0,a,b,w$ (with $0<a<b<w<p-1$, $w=a+b$ odd, and
$m=(p-1)/2$). Saturating submodules of a stable lattice on an arc and
reducing gives a lattice whose residual semisimplification is the
corresponding subset of these characters, split after further
ramification as in Section~\ref{sec:dense}.

At $p$ the short condition gives an ordinary flag in decreasing
order of arithmetic Hodge--Tate weights, with inertia characters
the corresponding powers of $\overline\omega$. At every
truncation an extension of a higher weight by a lower one
splits over the local group. By d\'evissage the same holds
for disjoint intervals of weights. Equivalently one can
successively interchange out-of-order factors in a composition
series. Disjointness makes the submodule above each cut unique.
A single-weight quotient becomes unramified on twisting to
weight zero.

Uniqueness gives compatibility under reduction. To see that
each graded piece is free of rank one over the truncated
coefficient ring, apply the same filtration to the kernel of
reduction to the next shorter truncation. The image then has
the required length. Lifting a generator and comparing lengths
gives freeness. Passing to the limit proves the assertion,
also for subquotients. The eigenprojectors of a fixed tame
inertia generator split the flag as a vector space because
the inertia characters are distinct. In this basis the other
matrices need only be triangular.

\subsubsection{Two-dimensional constituents}

\begin{lemma}\label{lem:evenranktwo}
Every two-dimensional constituent of such an arc over $\Q$
has constant trace.
\end{lemma}
\begin{proof}
Class field theory and Lemma~\ref{cor:growth} give constancy of
one-dimensional constituents. Applied to the exterior square, the
same argument gives constancy of the determinant of each plane. Twisting down by the lower weight gives weights
$0,h$ with $0<h<p-1$. For odd $h$ take the involution
of Lemma~\ref{lem:pureplane} for this residual pair.
The determinant on the arc is $\overline\omega^h$. Use
$\omega^h$ as its lift in Pan's integral problem and specialise
the weight-zero inertia character to the trivial character.
Then \cite[Theorem 5.1.2(1)]{Pan} gives constant trace.

If $h=m$ (of either parity), a short extension of $\overline\omega^m$ by
$1$ splits locally and therefore gives an everywhere unramified additive
character of the quadratic field cut out by $\overline\omega^m$. This
field has absolute discriminant $p$. By Minkowski's bound every ideal
class contains an integral ideal of norm at most $(2/\pi)\sqrt p$, so
the class number is bounded by
\[
 \sum_{r\le (2/\pi)\sqrt p}\sum_{d\mid r}1
 \le \frac{2\sqrt p}{\pi}
     \left(1+\log\frac{2\sqrt p}{\pi}\right)<p
 \qquad(p\ge13).
\]
Inflation--restriction now gives vanishing. An irreducible
arc with these two constituents would yield a nonsplit
extension in this direction by Ribet's lattice argument,
contradicting independence of shortness from the lattice.

For even $h\ne m$ we use the three-dimensional adjoint over
an imaginary quadratic field, following the idea of
\cite[Sections 3--4]{MZ}. This avoids any further restriction
on the range of the ordinary support theorem. Choose an
imaginary quadratic field $E$ in which $p$ splits and which
ramifies at some prime away from $p$. As in the introduction,
$\chi_E$ denotes its quadratic character.

Suppose there is an absolutely irreducible two-dimensional
arc $R$ with nonconstant trace. Its projective image is open
over the adjoint trace field $K$ by Section~\ref{sec:dense}, since
the two-dimensional image argument used only bounded
ramification and irreducibility. Put $U=\ad^0 R$ and let
$J$ be its invariant trace pairing. Both are defined over $K$,
using the Killing form for $J$.

The group $\mathrm{SO}(J)$ is split. A tame inertia generator
has three distinct eigenvalues in $\F_p^\times$, given by
$\overline\omega^h,1,\overline\omega^{-h}$ on that generator. The outer two
eigenspaces are isotropic lines over $K$. Rescale the pairing
in a Witt basis to the standard split form. We use this basis
for the group argument and may conjugate over a finite
separable extension to obtain integral charts.

The image of $\Gal_E$ is still open in the adjoint group and
hence Zariski dense. Thus $U|_{\Gal_E}$ is absolutely
irreducible and its trace varies. Indeed, traces constant
in the series variable would lie in a finite field. On the
connected group the trace would then be constant, whereas on
a split maximal torus it is $z+1+z^{-1}$.

Deform the homomorphism on $\Gal_\Q$ with connected
part $U$ and component character $\chi_E$ into
\[
      \SL_3\rtimes\langle\iota\rangle,\qquad
      \iota(g)=J^{-1}{}^tg^{-1}J .
\]
This is a homomorphism because $\iota$ fixes $\mathrm{SO}(J)$.
Fix the component character. The Lie module decomposes as
\[
 W=\mathfrak{sl}_3=V\oplus N,\qquad
 V=\mathfrak{so}(J),\quad
 N=\{\text{$J$-symmetric trace-zero matrices}\}\otimes\overline\chi_E.
\]
On the connected projective image, $V$ and $N$ are the simple
$\SL_2$-modules of highest weights $2$ and $4$ by the alternating and symmetric squares of the adjoint
module since $p>5$, so global
invariants and twisted dual invariants vanish.

At $p$ impose the ordinary condition with ordered weights
$h,0,-h$. The flag of $R$ places the arc in this chart. The
three positive ratios have inertial exponents $h,h,2h$ modulo
$p-1$, none zero or one. Thus the successive triangular
extensions are unobstructed, and the three distinct inertia
eigenvalues separate the flag. This gives a smooth chart at
fixed determinant. Small opposite scalings on the two lines
of $R$, followed by passage to its adjoint, give a lattice
with split reduction. The positive gaps are at least two,
so the characteristic-zero points are crystalline.

At primes ramified in $E$ impose trivial inertia over $E$ and
the prescribed component on $\Gal_\Q$. The remaining
inertia quotient has order two and is central, also at a
dyadic place. Averaging gives a unique lift of its involution
up to conjugation. Choose a Frobenius lift with trivial
component, multiplying by the inertia involution if necessary.
Its image varies in the smooth centraliser $\mathrm{SO}(J)$
of dimension three. Varying the involution in its conjugacy
orbit contributes $8-3$ parameters. Thus the framed condition
is smooth of dimension eight and contributes zero after
subtracting the local invariants. At the remaining old
places impose unramifiedness.

The contribution at $p$ is three, the number of positive
roots. At infinity $R(c)$ is scalar and the invariants of
$\iota$ on $W$ have dimension three. Hence $X,D$ have equal
dimensions. The derivative $x_0$ lies in $V$ and is nonzero
by Section~\ref{sec:dense}.

For the strict complexes use the full Lie module $W$.
In Proposition~\ref{prop:regulararc} the role of $V$ is thus
played by $V\oplus N$ here, so the projection requirement on
the Selmer groups is automatic. In the joint image of the
projective arc, $\overline\chi_E$ and any finite cyclotomic quotient,
inertia at a ramified prime of $E$ gives a central element
with quadratic sign $-1$ and both other coordinates trivial.
It acts by $-1$ on $N$ and its dual twist. Inflation--restriction
therefore gives zero first cohomology of the image on both
modules. For $V$ and its dual twist apply
Lemma~\ref{lem:continuous}. All unrestricted old cocycles
other than $x_0$ thus restrict independently within each
summand to the common kernel.

For the operator lattice on $V,N,V^\vee(1),N^\vee(1)$ start
with the open subgroup of $\mathrm{SO}(J)(K)$ in the kernel
of both finite characters. Absolute simplicity and
inequivalence imply that the pair of representations spans
the product of the two matrix algebras over $K$. The
differentials of the pair of matrix maps also span this
product, since neither Lie action has a common kernel on
its vectors. The submersion argument of
Lemma~\ref{lem:continuous} gives an open additive lattice on
the pair. An element with $\overline\omega\ne1$ separates the twisted
copies. This proves the required direct sum version of
Lemma~\ref{lem:openvalues}.

Choose a regular matrix
$\mathrm{diag}(z,1,z^{-1})$ in the open subgroup
just used, as close to the identity as needed with
$z\ne1$. Its $p$-power iterates remain regular.
Use in its eigenbasis the single cocharacter
\[
                       I_0=\mathrm{diag}(1,2,-3).
\]
Its projections have diagonals $(2,0,-2)$ and $(-1,2,-1)$.
Both are nonzero, and the projector formula defines the
differential for moving eigenlines over $K$. By the operator
calculation the conjugates of the inertia derivative span
open lattices in both summands. For each ordered pair
$A,B\in\{V,N\}$ the map
\[
                   A\longrightarrow B,\qquad
                   Z\longmapsto\operatorname{pr}_B[Z,I_0]
\]
is nonzero. Indeed, in the basis where $J$ has ones on
the antidiagonal and zeros elsewhere, put
$X_1=E_{12}-E_{23}\in V$ and $Y_1=E_{12}+E_{23}\in N$.
Then
\[
 [X_1,I_0]=-2X_1+3Y_1,\qquad [Y_1,I_0]=3X_1-2Y_1 .
\]
The two stabilisers are proper closed algebraic subgroups,
so an element arbitrarily close to the identity can move
both projections at once.

We can now apply Proposition~\ref{prop:regulararc}. In rank
three we use the determinant-one chart of Lemma~\ref{lem:charts}.
It commutes with $\iota$ since $J$ is constant. The differential
of $\iota$ already enters the action on $W$. Coefficient
substitution transports the ordinary flag with its prescribed
inertia characters. At ramified places it preserves trivial
inertia over $E$ and the component character, and elsewhere
it preserves unramifiedness. These identities hold for the
full local families and their infinitesimal deformations.
The lifting argument therefore gives points in mixed
characteristic with the prescribed tame characters
at split primes.

Restrict to $\Gal_E$. The determinant is one, and a basis of
the matrix algebra from the image of $\Gal_E$ on the arc
ensures absolute irreducibility of the lifts. At both places
above $p$ the Hodge--Tate weights form the same regular triple,
since reversing their order and negating preserves the triple.
Reciprocity over $E$ gives cuspidal cohomological systems for
$\GL_3/E$ with fixed algebraic coefficients. In fact the
cuspidal parameters at infinity are $(h,0,-h)$ and its negative.
The highest weight at each embedding is $(h-1,0,1-h)$ by
\cite[Section 6.2.1.4 and Lemma 6.10]{DR}, and the central
character is trivial. Above a new
split prime the two principal series have tame characters
of product one on units. At the second place the parameters
are the inverses in reverse order. Since the eigenvalues
are units, the valuations of their differences stay bounded
at both places. The number of varying places is at most
doubled and remains bounded. This contradicts
Corollary~\ref{cor:boundedarc}.
\end{proof}

\subsubsection{The dense and principal possibilities}

Suppose an irreducible four-dimensional arc has nonconstant
trace and its image does not permute two planes. By
Proposition~\ref{prop:image} the connected group is $\Sp_2$
or a principal $\SL_2$. The argument of Section~\ref{sec:finite}
excludes $\Sp_2$, since it used only the connected group and
the short condition.

In the principal case let $T$ be the two-dimensional
representation of determinant $\overline\omega^w$. On each element
both its eigenvalues occur among the four eigenvalues of the
arc. On the residual cyclotomic kernel every element of the
reduction of $T$ is unipotent. The resulting normal $p$-group
acts trivially on the semisimplification, leaving two character
constituents with distinct inertia.

At $p$ the image over an algebraic closure preserves a full
flag on the symmetric cube. A tame generator with distinct
eigenvalues diagonalises the flag. A common eigenline is
therefore a monomial in the underlying two eigenvectors.
Its stabiliser preserves a line in dimension two, since
the two possible root multiplicities are distinct. Thus the
two-dimensional image lies in a Borel. The monomial weights
in the four-dimensional flag make the two inertia characters
constant. Twist by a power of $\overline\omega$ so that
the first residual character is trivial. The determinant
is still odd. With the involution chosen as in
Lemma~\ref{lem:pureplane}, \cite[Theorem 5.1.2(1)]{Pan}
makes the trace of $T$ constant. The trace of its symmetric
cube is then constant as well, a contradiction.

\subsection{Induction from a quadratic field}
\label{sec:induced}

By Proposition~\ref{prop:image} and Section~\ref{sec:quartic}, it
remains to exclude an irreducible arc with nonconstant trace whose image
permutes two planes transitively. The permutation character $\mu$ is
$\overline\omega^m$ (the unique quadratic character unramified outside
$p$), with quadratic field $F$. The operator $J$ acting by $1$ on the
first plane and $-1$ on the second satisfies
$J\rho(g)J^{-1}=\mu(g)\rho(g)$, so adding $m\pmod{p-1}$ permutes the
four residual exponents. Hence $b=m$, $w=m+a$ and $0<a<m$.
Over $F$ the representation $R$ on the first plane is absolutely
irreducible, and the other plane affords its conjugate.
Both planes have residual characters $1,\overline\omega^a$.

The trace of $R$ varies. Otherwise both conjugate traces would
be constant in the arc parameter. The trace of the induction
is their sum on $\Gal_F$ and zero outside $\Gal_F$, contrary
to our hypothesis. Also $R$ cannot be virtually abelian,
since then the induction would be virtually abelian and
Lemma~\ref{cor:growth} would give finite image.

We have $\det R=\overline\omega^a|_{\Gal_F}$. Bounded ramification
survives restriction and an abelian representation of bounded
conductor has finite image by class field theory. Finite-order
units of a local field of characteristic $p$ are determined
by their reductions. Since $\overline\omega^a=\overline\omega^w$ on $\Gal_F$, the
two planes are nondegenerate and orthogonal. A pairing
between them would identify them by their determinants,
whereas the conjugate constituents of an irreducible induction
from an index-two subgroup are nonisomorphic by Frobenius
reciprocity. Hence $J$ is a symplectic involution.

Let $F_p$ be the completion at the unique prime over $p$.
In the inertia eigenbasis of Section~\ref{sec:quartic}, $J$
interchanges the two lines labelled $0,m$ and the two labelled
$a,w$. Each plane therefore maps isomorphically to the
quotient of weights $0,a$ of the ordinary flag over $\Gal_{F_p}$.
Locally it is the restriction of a short extension of those
weights over $\Q_p$.

\subsubsection{The real quadratic case}

Suppose $m$ is even, so $a$ is odd and $\overline\omega^a$ is odd at
both real places of $F$. We apply the two-dimensional lifting argument
over $F$ with determinant $\omega^a$ and parallel ordinary crystalline
weights $0,a$ (including $a=1$).

Choose an unramified lift $\psi$ of the weight-zero quotient
character. Total ramification gives a unique unramified
extension of $\psi$ to $\Q_p$. At fixed determinant the
extension module over $F_p$ has coefficient $\omega^a\psi^{-2}$.
By induction and the two idempotents its $H^1$ is the direct
sum of the groups over $\Q_p$ for this character and for its
twist by $\mu$, lifted with values $\pm1$. The decomposition
holds over the coefficient rings as well.

On the first summand impose the ordinary short extension
condition over $\Q_p$. With diagonals fixed this is smooth of
relative dimension one by the filtered Frobenius calculation.
On the second allow all extensions. The inertia exponent
$a+m=w$ lies strictly between $1$ and $p-1$, so the residual
character is neither trivial nor cyclotomic on inertia.
Local duality and the Euler characteristic give vanishing of
$H^0,H^2$ and freeness of $H^1$ of rank one with base change.

In characteristic zero these latter classes become crystalline
over $F_p$. Indeed, over $\Q_p$ the twisted character is de
Rham of positive arithmetic weight with a nontrivial ramified
finite factor. The Bloch--Kato formula gives
$\dim H^1_f=1=\dim H^1$. Restricting the period-ring
trivialisation gives a crystalline extension over $F_p$,
where the coefficient is crystalline.

The original arc has zero second component and lies on this
smooth chart. The quadratic idempotents have constant
coefficients. Substitution preserves the short extension
condition in the first summand and the unrestricted extension
space in the second, also for infinitesimal variations.
Distinct inertia characters determine the flag.
Together with the two extension parameters, the unramified
parameter and the two framing directions for the line and
its splitting give dimension $5=\dim\mathfrak{sl}_2+[F_p:\Q_p]$.
This balances the two real places and uses the short extension
calculation only over $\Q_p$.

Since the image is not virtually abelian, the connected
projective group has type $A_1$. The residual cyclotomic
character $\overline\omega|_{\Gal_F}$ has order $m>1$, so
Lemmas~\ref{lem:continuous} and~\ref{lem:openvalues} apply.
In a maximal torus of the $K$-form take a noncentral element
of the open image close to the identity. The cocharacter
with exponents $(1,-1)$ in the linear torus is defined over
a splitting field of degree at most two. Its differential
is fixed up to sign, so a fixed scalar $\eta$ brings it
to $K$.

If the projective inertia ratio has order
$m/\gcd(m,a)>2$, it also gives a split torus directly, since
the ratio lies in the prime field and distinguishes the
ordered pair. If the order is two, use the preceding
construction with \eqref{eq:tchar}. The bracket formula for
the differential applies to $\eta I$, and the substitution
$s^E\eta/\sigma_z(\eta)$ of Section~\ref{sec:pointlift}
keeps the character fixed.

The trace variation on $\Gal_F$ now allows us to apply
Corollary~\ref{cor:boundedarc} over $F$. Proposition~\ref{prop:regulararc}
and reciprocity would supply the excluded cuspidal systems
for $\GL_2/F$. Indeed the lifts are crystalline of fixed
weight at $p$, so the local representations there have
hyperspecial vectors and the level off the new places is fixed.

\subsubsection{Two planes over an imaginary quadratic field}
\label{sec:imagpl}

Suppose now that $m$ is odd and $a$ is even. Put
\[
 W_L=\mathrm{Lie}(\Sp_2)(L)=V_L\oplus N_L,\qquad
 V_L=\mathfrak{sl}(R)\oplus\mathfrak{sl}(R^c),
\]
where complex conjugation $c$ swaps the two planes, $V_L$ and $N_L$ are
the $\pm1$-eigenspaces of $\operatorname{Ad}(J)$, and $N_L$ restricts on
the derived groups to the exterior tensor product of their natural
representations. We may initially work over an
algebraic closure of the field of the arc.

\begin{lemma}\label{lem:pairpink}
There exist a field $K=k_0((s))$, a $K$-form $V$ of $V_L$, and a linear
realisation over a finite separable extension $L/K$ as required in Proposition~\ref{prop:regulararc}. Writing $H$ for the
image of the projective arc and a finite cyclotomic coordinate
containing $\overline\omega$, we have
\[
 \dim_K H^1(H,V)=1,\quad H^1(H,V^\vee(1))=0,\quad
 H^1(H,N_L)=H^1(H,N_L^\vee(1))=0 .
\]
The first class is the derivative. The open matrix lattice
assertion of Proposition~\ref{prop:regulararc} holds for $V$,
and the torus in that proposition can be chosen with
a cocharacter on both planes. The four modules
$V_L,N_L,V_L^\vee(1),N_L^\vee(1)$ are absolutely simple
and pairwise nonisomorphic.
\end{lemma}
\begin{proof}
By the single-plane argument the connected projective image
on each plane has type $A_1$. Identify coordinates on the
planes by $c$. The closed field $K_1$ generated by the adjoint
traces over $F$ on one plane is also the field for the other,
since $c$ interchanges them. By
\cite[Proposition 0.6 and Theorem 0.7]{Pink} each compact
image is open in the points of its $K_1$-form. These forms
are split. Inertia over $F$ gives an element with
eigenvalue ratio in $\F_p^\times$ of order $m/\gcd(m,a)>2$,
since $m$ is odd and $0<a<m$. The nontrivial Galois action on
a nonsplit centralising torus would invert that ratio.

Apply \cite[Main Theorem 0.2]{Pink} to the joint image over
$F$, using the coefficient ring $K_1\times K_1$. The
density hypothesis is imposed on each projection, which
allows the possibility of a graph. Pink's isogenies on the adjoint factors have nowhere
vanishing differential, hence are isomorphisms in type $A_1$.
The simply connected covering is separable, so openness of
the lifted commutator closure gives openness in the descended
group.
Let $E$ be Pink's closed semisimple subring of $K_1\times K_1$.
The isomorphisms on the adjoint groups show that $E$ contains
the paired adjoint traces. These traces are integral by
compactness of the image. Thus the closed ring they generate
with $1$ in the two valuation rings is compact. Its projections
are precisely the closed trace rings of the individual images.
Their fraction fields are $K_1$ by \cite[Proposition 0.6(a)]{Pink}.
Each projection of $E$ is a field and hence equals $K_1$.

It follows that $E$ is the product or the graph of a field
automorphism $\tau$ of $K_1$. In the latter case each projection
is a continuous bijection from $E$ to $K_1$, open by the open
mapping theorem for locally compact $\sigma$-compact groups
applied to the additive groups. Thus the joint image is open
either in the product over $K_1$ or in the graph of an algebraic
isomorphism over a continuous $\tau$.

In the graph case interchange of the factors gives $\tau^2=1$,
as one can also see on traces. If $\tau=1$, the projective
representations are conjugate. Their linear lifts have the
same determinant and so differ by a quadratic character.
A nontrivial twist would give a quadratic extension of $F$
unramified outside $p$. Equality of the two twists and
triviality of the projective centraliser make the character
invariant under $c$. The resulting quartic extension of $\Q$
would be Galois and hence abelian. This is impossible since
$p$ is odd and $4\nmid p-1$. The trivial twist was already
excluded. Thus $\tau\ne1$.

Take $K=K_1$ in the product case and $K=K_1^\tau$ in the
graph case, where $K_1/K$ is separable quadratic. After
inner changes of coordinates an open subgroup of the image
is open in the $K$-points of the respective groups
\[
        \mathrm{PGL}_2\times\mathrm{PGL}_2,\qquad
                 \operatorname{Res}_{K_1/K}\mathrm{PGL}_2 .
\]
Their Lie algebra over $K$ gives $V$. Interchange by $c$ is
$K$-linear, acting in the graph case by the field automorphism
and an inner isomorphism. To realise the linear matrices over
a finite separable extension, lift the projective matrices
with their prescribed determinants and use the fixed exchange
matrix for $c$. Projection modulo the two individual signs
has finite central kernel on the connected part and is locally
an isomorphism. We may therefore work on small open subgroups
of the product of the simply connected covers.

On such a subgroup $N_L$ has a $K$-form. For restriction of
scalars, after the inner change of coordinates descend by
interchanging the tensor factors under the field involution.
After extension of scalars the algebraic representation is
the exterior tensor product of the two natural modules.
A small open subgroup of the $K$-group is Zariski dense even
after scalar extension. This proves simplicity on $N_L$ and,
on adjoining the interchange, on $V_L$. It also gives the
inequivalences. On $\Gal_F$ the two adjoints are distinct,
$\overline\omega|_{\Gal_F}$ is nontrivial and every connected-group
intertwiner on a simple summand is scalar.

For $V$ and $V^\vee(1)$ the simultaneous $\F_p$-span of the
actions contains an open lattice in the product of the full
matrix algebras. On an open subgroup of the connected
group in the cyclotomic kernel the submersion argument of
Lemma~\ref{lem:continuous} gives an open lattice in the block
endomorphism algebra on $V$. By scalar extension to the two
simple summands this algebra is
$\mathrm{End}(\mathfrak{sl}_2)^2$ over $K$ in the
first case and $\mathrm{End}_{K_1}(\mathfrak{sl}_2(K_1))$
in the second. An element of $\Gal_F$ with $\overline\omega$-value
different from one separates the twist. Interchange by $c$
then gives the off-diagonal operators. For restriction of
scalars, $K_1$-linear and $\tau$-semilinear endomorphisms
together give all $K$-linear endomorphisms.

To compute $H^1$ on $V$, restrict to a small normal open
subgroup in the connected and cyclotomic kernel. In the
product case each adjoint contributes at most one dimension
by Lemma~\ref{lem:continuous}. The other factor contributes
nothing since there are no invariants. In the graph case
apply the lemma to the single adjoint over $K_1$ and restrict
scalars. Conjugation exchanges the two directions in the
product case and acts semilinearly on the $K_1$-line in the
graph case, by the action on derivations of the centre. Thus the fixed dimension over $K$ is at most
one. The twist by $\overline\omega$ has no invariants already over $F$.

Differentiation gives a nonzero class, since $s\,d/ds$
extends to $K_1$ and cannot vanish on the adjoint traces
generating it. The class on $V$ is defined over $K$, as one
sees by differentiating the product or restriction of scalars
in a $K$-basis. The extended derivation $\partial=s\,d/ds$
commutes with $\tau$, and an inner change of coordinates
adds only a coboundary. To check descent on $c$ in the graph
case, write the second projective block as
$B\tau(A)B^{-1}$ in the basis in which $c$ interchanges the
two blocks. Applying the interchange twice and using density
gives $B\tau(B)=1$ in $\mathrm{PGL}_2$. For the basis
change choose a determinant-one lift of $B$, adjoining a
square root if necessary. The two alternating forms then
remain constant. The logarithmic derivative of this lift
is the trace-free logarithmic derivative of any representative
over $K_1$, so it belongs to $\mathfrak{sl}_2(K_1)$.
Change the second basis by $B^{-1}$. The two exchange
matrices are now $B$ and $B^{-1}$. Their trace-free
logarithmic derivatives are
$Z=(\partial B\,B^{-1})^0$ and $\tau(Z)$, respectively,
since $\tau(B)=B^{-1}$ projectively. This is the same
descent condition as on $\Gal_F$.

For cohomology on $N_L$ first work over $K$ on the small
open subgroup. Write $P(g)$ for the action on the tensor
module $N$ and $\partial P$ for its Lie action. The
simultaneous operator span contains an open lattice in the
product of the block algebra on $V$ with $\mathrm{End}_K(N)$.
Indeed, the submersion argument applies since the tensor
module and the two adjoints are pairwise inequivalent over
an algebraic closure. For a continuous $N$-valued cocycle
$u$ put
\[
         D_g(X)=-\partial P(\operatorname{Ad}(g)X)u(g),\qquad X\in V.
\]
Every $\F_p$-linear relation on the pairs
$(\operatorname{Ad}(g),P(g))$ is a relation on $D_g$. To see
this use the product of conjugates in
\eqref{eq:linearrelations}. The adjoint relation puts the
product in depth $2r-O(1)$ and the $P$-relation cancels the
translates of the original cocycle value. Dividing by $s^r$
gives the asserted relation. Perfectness of the Lie algebra
gives the same estimate for $e(2r-C)$ as before.

Let $\mathcal A$ be the $\F_p$-span of these pairs. Their
multiplication makes $\mathcal A$ an algebra, with projections
$P$ and $\operatorname{Ad}$ onto the two actions. Since
$D_{gh}=P(g)D_h+D_g\operatorname{Ad}(h)$, we obtain a
derivation $D$ into the bimodule $\Hom_K(V,N)$. By the open
lattice assertion, $\mathcal A$ contains
$e_b=(0,b\,\mathrm{id}_N)$ for some nonzero $b\in K$.
It acts by $b$ on the left of the bimodule and by zero on
the right. Comparing $D(e_bx)$ with $D(xe_b)$ gives
\[
 D(x)=P(x)C-C\operatorname{Ad}(x),\qquad C=b^{-1}D(e_b).
\]
Thus the map $u\mapsto(X\mapsto-\partial P(X)u)$ sends the
cocycle to a coboundary in $\Hom_K(V,N)$.

This map splits equivariantly. Contract with the dual Lie
basis for the sum of the trace forms and apply the Lie action
again. The Casimir for the trace form acts by $3/2$ on a
natural two-dimensional module, so the tensor module gives
the nonzero scalar $3$ up to sign. The contraction descends
in the restriction of scalars case. Hence $u$ is a coboundary.
Extending coefficients and restricting with zero invariants
gives both vanishings on $N_L$.

Finally, the two diagonal tori give regular elements near the
identity with four distinct linear eigenvalues. In the graph
case choose a pair disjoint from its conjugate. In the
identified coordinates take exponents $(1,-1)$ on each plane.
The cocharacter is defined on the product or by restriction of
scalars from the common cocharacter. The bracket formula over
$K$ gives its derivative on the two blocks.
\end{proof}

\subsubsection{Changing the order of the local characters}

Corollary~\ref{cor:boundedarc} requires a finite cohomology
complex at a fixed weight. To exclude the arc we may therefore
change that weight. The following order of the residual
characters will give the dimension inequality we need.

At $p$ impose the ordinary condition with increasing weights
$0,m,a+p-1,w+p-1$ and multiplier $\omega^{w+p-1}$. The
residual labels in this order are $0,m,a,w$. Let $T$
be the local quotient of weights $0,a$ described at the
beginning of the section. The restriction of the arc to
$\Gal_{\Q_p}$ is induced from $T|_{\Gal_{F_p}}$, so
\[
                   \rho|_{\Gal_{\Q_p}}\simeq T\oplus T\mu .
\]
Inertia separates the four lines and the only possible
off-diagonal entries are $0\to a$ and $m\to w$. The form
pairs $0$ with $w$ and $m$ with $a$, making the reordered
flag symplectic. The local induction isomorphism justifies the reordering.
In general adjacent steps of an ordinary flag need not be
interchangeable.

The new framed ordinary chart is smooth. From smaller to
larger weight the positive root characters have inertia
exponents $m,a-m,a,w$ modulo $p-1$. None is $0$ or $1$
modulo $p-1$, since $a\ge2$, $m-a=d\ge3$ and $w<p-1$.
Lift the diagonal unramified parameters freely and then lift
the unipotent radical by height. Each successive character
has $H^2=0$ and $H^1$ of rank one by local duality and the
Euler characteristic. Fixing the eigenbasis of the tame
generator in the flag removes the coboundaries in the four
root spaces. We obtain two diagonal parameters, four extension
parameters and eight frame parameters for the eigenlines,
giving framed dimension $14$. The differences of the inertia
characters are units, so the count holds on truncations.
In characteristic $p$ the ordered inertia labels are constant.
Substituting in the flag and its matrices preserves the
ordinary condition over every infinitesimal thickening.

In characteristic zero every such ordinary representation
is crystalline. Successively extend a lower character by the
higher graded pieces already constructed. The relative weights
are at least two, so the local dual invariants vanish and the
Bloch--Kato dimension formula and local duality give equal
dimensions for crystalline and unrestricted $H^1$. We use this
change of weights only to prove finiteness in characteristic
$p$.

Write $\mathcal L$ for the local tangent in $H^1(\Q_p,W_L)$,
$X,D$ for the associated global spaces, and $X_V,D_N$
for their intersections with the respective summands $V_L$
and $N_L^\vee(1)$. Then
\begin{equation}\label{eq:hallpair}
             \dim X_V\ \le\ \dim D-\dim D_N.
\end{equation}
In the new order the anti-invariant diagonal line for the
involution on the Lie algebra is generated by the diagonal
$(1,-1,1,-1)$. It commutes with the two permitted extension
entries. All invariants centralise the chosen inertia
generator, so this line is $H^0(\Q_p,N_L)$.

The sum of the root spaces $0\to w$ and $m\to a$, exchanged
by $J$, contains another anti-invariant line. It is stable
under the local representation. Indeed, the two unipotent
entries commute with both root spaces and the diagonal
characters on them agree by the decomposition $T\oplus T\mu$.
The line has inertia $\overline\omega^w$ and its $H^1$ has dimension
one. The image of this group and the unramified classes on
the anti-invariant diagonal line are independent in
$H^1(\Q_p,N_L)$, since the quotient by the two coefficient
lines has no inertia invariants, as one sees on the tame
generator. Both classes respect the new flag and its prescribed
inertial weights. Hence
\[
 \begin{split}
  \dim \mathcal L&=\dim H^0(\Q_p,W_L)+4,\\
  \dim\operatorname{pr}_V\mathcal L
        &\le\dim H^0(\Q_p,V_L)+3.
 \end{split}
\]
Use the projected condition on $V_L$ alone. Its dual
Selmer space is exactly the subspace of $D$ contained
in $V_L^\vee(1)$. Complex conjugation interchanges
the two adjoints and has invariant dimension three.
The global Euler characteristic comparison and absence
of global invariants therefore give
\[
 \dim X_V
 \le \dim H^1_{\operatorname{pr}_V\mathcal L}(\Q,V_L)
 \le \dim(D\cap H^1(\Q,V_L^\vee(1)))
 \le \dim D-\dim D_N .
\]
This proves \eqref{eq:hallpair}. On $W_L$ we have $\dim X=\dim D$ since
$\dim W_L^{c=1}=4$.

\subsubsection{Fixed auxiliary primes of norm congruent to minus one}

We now add finitely many fixed auxiliary primes to the level of
Lemma~\ref{lem:heckebound} so that $X=X_V$ and $D$ projects injectively
to $H^1(G_S,V_L^\vee(1))$.

For $q\equiv-1\bmod p$ Frobenius interchanges the planes,
since $m$ is odd. Its multiplier on the arc is
$\overline\omega^w(F_q)=-1$, as $w$ is odd. The four eigenvalues are
therefore
\[
                       z,\ -z,\ -1/z,\ 1/z .
\]
We can require them to be distinct. Multiplication in this
coset by the open subgroup of Lemma~\ref{lem:pairpink} gives
a Zariski dense subset of the algebraic coset. A block swap
composed with arbitrary determinant-one changes on the two
planes has distinct eigenvalues generically.

Use the ordered ratio from $z$ to $-z$ and the dual pair.
Near the arc require the Frobenius ratio to equal $q$ and
tame inertia to lie in the short root subgroup for this
ordered ratio. In characteristic zero the multiplier is
$\omega^{w+p-1}$. On the arc the ratio is identically $-1$,
so the condition holds for every such prime. It is smooth
and preserves the dimension. The ratio fixes one torus
parameter with nonzero derivative and the root subgroup
adds one parameter, since the two root entries give a
single symplectic parameter. Frobenius and tame inertia
then satisfy the tame relation, with trivial wild inertia.

For the mixed-characteristic chart separate the four
eigenlines by Hensel factorisation near the given point.
Lift the eigenbasis and vary it in the eight directions
transverse to the torus. With multiplier $\mu=q^{w+p-1}$
and free eigenvalue $u$, the ordered eigenvalues are
\[
                 u,\quad qu,\quad \mu/(qu),\quad \mu/u .
\]
The arrows $u\to qu$ and $\mu/(qu)\to\mu/u$ have the same
ratio $q$ and form a single symplectic root direction.
Conjugate a root matrix by this eigenbasis to obtain the
inertia generator.
Denominators depend only on the fixed eigenvalue gaps.
In characteristic $p$ the right hand side $q$ of the ratio
equation lies in the prime field. Substitution transports
the eigenlines and their root subgroup together. The labels
stay distinct on a sufficiently small ball. Thus the entire
local germ, including its transverse deformations, is preserved.

On the unramified tangent the logarithmic differential of
the ratio is a functional $\alpha_q$ on Frobenius values in
$N_L$ alone. Indeed $J$ anticommutes with Frobenius and
therefore exchanges the two selected eigenlines. The functional
on the Cartan is nonzero and changes sign under $J$. The new
tame direction $E_q$ projects nontrivially onto both $V_L$
and $N_L$, since $J$ takes the root line to its opposite.
The corresponding test on $D$ is
\[
                         \phi\mapsto \phi(F_q)(E_q).
\]
These tests are well defined on the unramified classes
by Frobenius invariance of the functional and twisted
invariance in the latter pairing.

Let $r=\dim X-\dim X_V$. By \eqref{eq:hallpair} we have
$r\ge\dim D_N$. We can choose $r$ primes so that the
$\alpha_q$ give an isomorphism on $X/X_V$, the dual tests
are independent on $D$ and their restrictions to $D_N$ have
rank $\dim D_N$.

Begin with a single element of the specified coset with
regular matrix. Multiplication on the left by elements of
$\Delta_0$ gives simultaneous additive shifts. The projections
to $N_L$ of a basis of $X/X_V$ restrict independently by
Lemma~\ref{lem:pairpink} and inflation--restriction. For the
dual tests choose bases of the spans of the two projections
of the dual classes. Within each module their restrictions
to the same kernel are independent.

We check Zariski density of the joint additive image, since
we are in positive characteristic. Simplicity and inequivalence
in Lemma~\ref{lem:pairpink} give the full $L$-linear span.
On a small open subgroup of the connected group with
trivial cyclotomic coordinate, the two adjoints and the
tensor module have the $K$-forms of
Lemma~\ref{lem:pairpink}. They are absolutely simple and
pairwise inequivalent after splitting the two factors.
The submersion argument applied to their direct sum gives
an open lattice in the corresponding product of matrix
algebras over $K$, with descent for the two adjoints if
they are interchanged. In particular the additive span of
the simultaneous operators contains $c\,\mathrm{id}$ on all
three modules for every sufficiently small $c\in K$. Such
an operator acts by the same scalar on the twists since
$\overline\omega$ is trivial on this subgroup. This uses no
field of definition for the tensor matrices on other cosets.

The additive image is stable under this span by normality
of the kernel. Choose additive values forming an $L$-basis.
All sums of their independently chosen sufficiently small
$K$-multiples belong to the image. A polynomial vanishing on
such a product of infinite subsets of $K$ is zero. This gives
Zariski density over $L$.

The nonzero projections of $E_q$ consequently give
arbitrary dual functionals in Zariski closure, independently
of the primal ones. The asserted rank conditions are
simultaneous nonempty open conditions on $r$ such sets
of values, since $r\ge\dim D_N$. Chebotarev gives actual
distinct primes by continuity, using the same local
choices of orderings near the selected element. The ratio
itself remains exactly $-1$ on the arc at every such prime.

First enlarge each unramified condition by its tame line.
By Poitou--Tate duality the image of the global residue map
lies in the kernel of the map from the sum of the tame lines
to $D^\vee$ defined by the dual tests. Independence makes
this kernel zero. Imposing the ratio equations now cuts $X$
down to $X_V$. The old dual classes passing the tests remain
admissible. Since the change preserves equality of the primal
and dual dimensions, these classes exhaust the new dual.
The rank condition on $D_N$ gives the required injectivity.
The derivative survives and lies in $V_L$ by differentiation
in the two blocks with fixed exchange.

Apply Proposition~\ref{prop:regulararc} and
Lemma~\ref{lem:pairpink} to the modified problem. Adding the
fixed primes leaves $H$ unchanged, so inflation--restriction
gives the open lattice of values as in
Lemma~\ref{lem:openvalues}. At the extra fixed primes the
Weil--Deligne representations have trivial inertial type
and possibly nonzero monodromy. By local compatibility the
$\GL_4$ representations have Iwahori invariants there. The
new weights $0,m,a+p-1,w+p-1$ are regular and cohomological,
and both these weights and the extra levels are fixed throughout
the sequence. The arc is still the original four-dimensional
one over $\Q$ with nonconstant trace. Hence
Corollary~\ref{cor:boundedarc} excludes this last induced case.

\begin{corollary}\label{cor:fourfinite}
Assume geometric reciprocity \cite{gln} over $\Q$ and quadratic fields
as in Lemma~\ref{lem:evenranktwo} and this section. In the split
symplectic slice for $1,\overline\omega^a,\overline\omega^b,\overline\omega^w$
with the \emph{original} short condition and no auxiliary level, the
invariant algebra modulo $p$ is Artinian.
\end{corollary}
\begin{proof}
Diagonalise the four distinct eigenlines of a fixed tame
inertia generator at $p$, leaving only the symplectic torus.
If the invariant special fibre had positive dimension, the
curve argument in Section~\ref{sec:weighted} would give an
arc with a nonconstant balanced monomial. The weight-zero
entries of the matrices in the slice are diagonal. We also
allow entries of their inverses.

Every nonzero product of off-diagonal entries of total weight
zero gives a nonzero closed path. Represent $g_{ij}$ by an
edge $j\to i$ and adjoin the reversed dual edge
$i^*\to j^*$ supplied by $(g^{-1})_{j^* i^*}$, where $i^*$
is the symplectically paired index. The new entries are
nonzero by the pairing. At each vertex the excess of arrivals
in the doubled graph is the original excess there minus that
at its dual. The weight equation makes this difference zero,
so the doubled graph is a union of directed cycles. Each
cycle product has strictly positive valuation, since the
off-diagonal entries vanish on reduction.

The closed products are traces with inertia projectors
inserted. These projectors are polynomials over the constants
in one inertia matrix. A nonconstant diagonal entry is
likewise a trace with one projector inserted. Expanding the
projectors expresses each of these traces as a linear
combination of ordinary traces with constant coefficients.
Thus some ordinary trace varies on the arc. By
Lemma~\ref{lem:evenranktwo} a semisimplification with only
character and plane factors
has constant traces. A simple factor of dimension three
would have no distinct dual partner and so would carry a
nondegenerate alternating form in odd dimension. The
irreducible case was excluded above.
\end{proof}

\section{Ordinary planes and variation of the two weights}

\subsection{Selmer vanishing for two ordinary planes}
\label{sec:bftest}

To rule out weight spaces supported on infinitesimal extensions of a sum
of two ordinary elliptic planes, we use ordinary Beilinson--Flach
classes (requiring only the unit-root refinement of each form).

\begin{lemma}\label{lem:bf}
Let $f_1,f_2$ be ordinary primitive elliptic cusp forms of level one and
weights $w_1+1,d_1+1$ with $w_1>d_1\ge3$ odd, and put
$a_1=(w_1-d_1)/2$, $b_1=(w_1+d_1)/2$. For $P=\rho_{f_1}^\vee$ and
$Q=\rho_{f_2}^\vee$, with $p\ge13$ and rational $p$-adic coefficients,
\[
 H^1_f(\Q,P\otimes Q(-b_1))=0.
\]
\end{lemma}

\begin{proof}
Enlarging $K_\frakP$ if necessary, set $N=P\otimes Q(-b_1)$ and
$W=N^\vee(1)=N(1)$. Because both forms have level one (hence no CM or
quadratic self-twist) and distinct weights, the connected derived group
of the algebraic image of $(P,Q,\omega)$ over $\overline{K_\frakP}$ is
$\SL_2\times\SL_2$ as in Lemma~\ref{lem:rationaltest}. Indeed, any
quadratic self-twist of a level-one form would be ramified
at a finite prime, and the distinct weights exclude an
identification of the two adjoints on an open subgroup. Thus $N$ and $W$
are absolutely simple with no invariants over $\Q^{\mathrm{ab}}$ and
determinants differing by $\omega^4$.

In the notation of \cite{LZ} take
\[
      k=w_1-1,\qquad k'=d_1-1,\qquad j=b_1-1=\frac{k+k'}2
\]
so that $M_{K_\frakP}(f_1\otimes f_2)^*(-j)=W$ and $k'+1\le j\le k$.
Write $\alpha_i$ for the unit root and $\beta_i$ for the
other root. A product of one root from each polynomial
has complex absolute value $p^{b_1}$ and $p$-adic valuation
in $\{0,d_1,w_1,2b_1\}$. Thus it equals neither $p^j$ nor
$p^{j+1}$, even for $a_1=1$.

We construct the classes at a fine tame level. Choose a
prime $\ell\ge5$ different from $p$ such that
$\det(1-N(F_\ell))\ne0$. This is an open conjugacy-invariant
condition met by the Galois image, since the pair $(-1,1)$
in the product of the derived groups acts as $-1$ on $N$.
Chebotarev supplies $\ell$. Write $\delta$ for the quadratic
character of conductor $\ell$ and put $g_i=f_i\otimes\delta$.
By \cite[Lemmas 11.2.1(a) and 11.2.3]{Best} the $g_i$ are
new of level $\ell^2$ with trivial nebentypus and
$a(\ell;g_i)=0$. Their roots at $p$ are obtained by
multiplication by $\delta(p)$. Since $\delta^2=1$, the
tensor representation $W$, its ordinary tensor filtration
and all pairwise products of the two sets of roots are
unchanged. We use the twists only to construct classes for
$W$ and retain $P,Q$ for the Galois arguments.

We use the first construction in the proof of
\cite[Theorem 8.1.4, pp.~44--45]{LZ}. The simultaneous
statement assumes nobility of both refinements of the second
form. We need only the two unit-root refinements of $g_1,g_2$,
which are noble. Both tame levels are now $\ell^2$, so the
curves in the construction carry the required torsion
sections.
Fix $c>1$ prime to $6p\ell$ and specialise the class of
\cite[Theorem 5.4.2]{LZ} for these two families. For $m=1$
or $m=q$ with $q$ prime to $cp\ell$ we obtain unmodified classes
\[
                  z_m\in H^1(\Q(\mu_m),W).
\]
By \cite[Proposition 2.4.4]{LZ} these classes are unramified
outside $p$ over the respective fields, in particular at
$\ell$. We check that the denominator in
\cite[Proposition 2.4.7]{LZ} is independent of $q$. Fix
a stable lattice $T_W$ in $W$. The field-dependent factor
annihilates $H^0(K_\infty,W/T_W)$ for a cyclotomic field
$K_\infty\subset\Q^{\mathrm{ab}}$. In fact
$H^0(\Q^{\mathrm{ab}},W/T_W)$ is finite. Otherwise, since
the subgroup of any bounded exponent is finite, we could
choose primitive $v_n\in T_W$ fixed modulo $\varpi^n$ by
$\Gal(\overline\Q/\Q^{\mathrm{ab}})$. A subsequence in the
compact set $T_W\setminus\varpi T_W$ would converge to a
nonzero invariant of $W$, a contradiction. Cyclotomic twists
do not affect this argument.

We also need uniformity in the tame conductor for the
growth bound of \cite[Proposition 5.4.1]{LZ}. Specialise
the two form weights. Both slopes are zero, so in the proof
of Theorem 5.4.2 we may take $h=0$. The moments at $r\ge1$ are
\[
 x_{r,0}=(\alpha_1\alpha_2)^{-r}
       \,{}_c\mathrm{BF}^{[\mathcal F,\mathcal G,0]}_{mp^r,1}
\]
for the two families $\mathcal F,\mathcal G$. By
\cite[Definition 3.2.2 and Propositions 5.3.3--5.3.4]{LZ}
they come from integral
classes on the fixed product $Y_1(\ell^2p)^2$ over the varying
cyclotomic fields. The moment maps, trace and
Hochschild--Serre edge map are integral. At index zero both
binomial factors are one. Only the two fixed rational
projections cost a denominator, since $\alpha_1\alpha_2$
is a unit. At $r=0$ use corestriction. The resulting bound
is independent of both $m$ and $r$. The distribution
constant of \cite[Proposition 2.3.3]{LZ} is independent of the field,
and the invariants argument above bounds the remaining
factor in Proposition 2.4.7. Values on residue classes
determine an order-zero distribution, and restriction to
the cyclotomic tower is injective by vanishing of invariants.
Thus the same bound applies on specialising at $j=b_1-1$,
even beyond the geometric interpolation range of the second
form. The norm relation in the proof of
\cite[Theorem 8.1.4]{LZ} gives
\[
 \operatorname{cor} z_q=u_q z_1,\qquad
 u_q=Q_q(q^{-b_1}),\qquad Q_q(X)\equiv-X^{-1}P_q(X)
              \pmod{q-1}
\]
where $P_q$ is the Rankin Euler polynomial. We need only this
congruence of Laurent polynomials.

Let $W^{--}$ be the tensor product of the two unramified
ordinary quotients twisted by $1-b_1$. At each place above
$p$ the image of $z_m$ in the cohomology of $W^{--}$ vanishes.
In the ordinary case the quotient of \cite[Theorem 7.1.2]{LZ}
is this Galois quotient after twisting. The assertion follows
by specialisation as in the first diagram on page 45.

To show $\exp^*(\operatorname{loc}_p z_1)\ne0$ we must take
account of the interpolation range. Our $j$ lies just below
the interval in \cite[Theorem 9.3.2]{LZ}. For the ordinary
second family apply \cite[Theorems 6.1 and 6.3, Proposition 2.10]{Loe}
with
\[
 (k_1,k_2,s)=(w_1+1,d_1+1,b_1),\quad
 s-k_2=a_1-1\ge0,\quad k_1-1-s=a_1\ge1 .
\]
Restrict the ordinary family to a neighbourhood of the
chosen unit-root point. To include $a_1=1$ use the
$\spadesuit$ specialisation in property $(\dagger)$ of
Theorem 6.1 with $t=k_1-1-s=a_1>0$. In
\cite[Proposition 4.1]{Loe} we have $k_2\le k_1-1-t=s$
and $k_1-2t=k_2>0$. Thus the projector is defined even at
$s=k_2$. The smoothing factor is
$c^2-c^{2s+2-k_1-k_2}=c^2-1\ne0$. The root calculation above
and $v_p(\beta_1)=w_1>1$ give nonvanishing of the Euler
factors in Proposition 2.10.

Both twists have vanishing Fourier coefficients at all
multiples of $\ell$. The Dirichlet factor in
\cite[Definition 2.1]{Loe} omits $\ell$. The two twists
cancel at all other primes. Consequently, by continuation,
\[
 L^{\rm imp}(g_1,g_2,s)
   =P_\ell(\ell^{-s}) L(f_1\otimes f_2,s),
 \qquad
 P_\ell(\ell^{-b_1})=\det(1-N(F_\ell))\ne0 .
\]
For the original forms $s=b_1$ corresponds to zero in unitary
normalisation. The archimedean factors have positive arguments
$b_1$
and $a_1$. Since the weights differ, the functional equation
and nonvanishing at one \cite[Theorem 5]{Brumley} give
$L(b_1,f_1\otimes f_2)\ne0$. This proves nonvanishing of
the imprimitive value for $g_1,g_2$ as well.

The regulator pairing is therefore nonzero. By
\cite[Theorem 7.1.4]{LZ} its specialisation on the ordinary
$-+$ term uses $(j-k'-1)!\exp^*$ with the nonzero factor
\[
     (1-p^j/(\alpha_1\beta_2))
                 (1-\alpha_1\beta_2/p^{j+1})^{-1}.
\]
This term maps injectively on crystalline modules into
the quotient by the positive line of the first form.
Functoriality of $\exp^*$, as in the second diagram on
page 45 of \cite{LZ}, gives the required nonvanishing.

Over $\Q_p$ put
\[
  \mathcal B=\ker\big(H^1(\Q_p,W)\longrightarrow
                                  H^1(\Q_p,W^{--})\big).
\]
This kernel has dimension three. Indeed, $H^1(\Q_p,W)$ has
dimension four and the map is onto a line because the kernel
of $W\to W^{--}$ has no local twisted dual invariants.
Its graded characters have weights $1-a_1,1+a_1,1+b_1$,
none equal to one. When $a_1=1$ the Euler factor condition
above makes the weight-zero character nontrivial. The
two-dimensional finite subspace maps to zero. Together with
$\operatorname{loc}_p z_1$ it therefore spans $\mathcal B$.

For $x\in H^1_f(\Q,N)$, local duality makes $\operatorname{loc}_p x$
annihilate the finite subspace. Global reciprocity makes it
annihilate $\operatorname{loc}_p z_1$, hence all of $\mathcal B$.

Suppose $x\ne0$. Before differentiating in a tame character,
clear the common denominator of the $z_q$ and $z_1$. Over
the cyclotomic fields the integral representatives are
unramified outside $p$, since inertia acts trivially on $T_W$
there and continuous homomorphisms from inertia to $T_W$
form a torsion-free module. In particular the corestriction
at $q$ is unramified. On restriction to inertia the double-coset
formula expresses it as a sum of transfers of zero restrictions
above $q$. Thus all errors in the integral norm relations
belong to the fixed finite torsion subgroup of $H^1(\GG,T_W)$.
Multiplying the entire system by a common nonzero scalar
kills these errors. This scaling preserves the local span
just calculated.

Now let $J$ be the extension of $K_\frakP$ by $W$ defined
by this $z_1$, so $g(y,t)=(gy+t z_1(g),t)$. There is a lift
\[
                  \widetilde x\in H^1(\GG,J^\vee(1))
\]
of $x$ since the Brauer sequence over $\Z[1/p]$ gives
$H^2(\GG,K_\frakP(1))=0$. Scale $x$ and $\widetilde x$
together to make their representatives integral in compatible
lattices. Induction may introduce ramification at $q$, so
we use the group allowing $q$ when differentiating. Inflation
on $H^1$ is injective.

Require $q\equiv1\bmod p^\nu$ and that $p$ be a $p^\nu$-th
power modulo $q$. Let $\theta_q$ be the additive character
of conductor $q$ to $\Z/p^\nu$ sending a fixed tame
generator to one. It is trivial on $\Gal_{\Q_p}$.
Apply Shapiro's lemma to $z_q$ and specialise the group ring
by $g\mapsto1+\epsilon\theta_q(g)$, with $\epsilon^2=0$.
This gives a cocycle with constant term $u_q z_1$ and
derivative $z'$ satisfying
\[
                   dz'=-u_q\,\theta_q\smile z_1 .
\]
These equations hold modulo $p^\nu$. We may invert the
diamond character to fix the sign convention and add a
coboundary to obtain the chosen constant cocycle.

On $\Gal_{\Q_p}$ the derivative is a cocycle. Its class lifts
integrally to a class whose rational image belongs to
$\mathcal B$. $\theta_q$ vanishes on every local
decomposition group at $p$, so on the regular representation
the derivative is a linear combination over $\Z/p^\nu$ of
the augmentations on the separate local orbits. Lift the
coefficients to $\Z_p$ and take the corresponding combination
of corestrictions of local classes to $\Q_p$. By Shapiro's
lemma this gives the local derivative and preserves the
rational projection condition. Changing the global
representative adds only a local coboundary.

The pair
\[
                 (z'-u_q\theta_q z_1,\,-u_q\theta_q)
\]
is a $J$-cocycle modulo $p^\nu$. Here $\theta_q z_1$ denotes
pointwise multiplication, and
$d(\theta_q z_1)=-\theta_q\smile z_1-z_1\smile\theta_q$.
Pair this cocycle with $\widetilde x$. At $p$ its scalar
coordinate is zero and its $W$-coordinate has the integral
lift just constructed. Its pairing with $x$ vanishes
rationally and hence integrally, since local degree two for
the Tate lattice is torsion-free. The pairing therefore
vanishes after reduction.

Only the prime $q$ remains. Put $A_q=1-W(F_q)$ and
$D_q=\det A_q$. Write $Y$ for the $J$-cocycle above and
choose the trivialisation of the Tate factor modulo $p^\nu$
compatible with the tame generator $\tau_q$. In the coordinates
of $J$ and their dual write
\[
       Y(\tau_q)=(y_q,-u_q),\qquad
       \widetilde x(F_q)=(x_q,r_q).
\]
The representation $J$ is unramified at $q$. Applying the
cocycle identity to $F_q\tau_qF_q^{-1}=\tau_q^q$ gives
$A_qy_q=-u_qz_1(F_q)$ modulo $p^\nu$. Global reciprocity and
the unramified--tame pairing give $x_q(y_q)-u_qr_q=0$
to the same precision. Multiply the latter identity by
$D_q$ and apply the adjugate to the former. We obtain
\begin{equation}\label{eq:bfzero}
 u_q\bigl(x_q(\operatorname{adj}(A_q)z_1(F_q))+D_qr_q\bigr)
           \equiv0\pmod{p^\nu}.
\end{equation}
Here $P_q(q^{-b_1})=\det(1-N(F_q))$ and $W(F_q)=qN(F_q)$
under the self-dual identification. Thus the norm congruence
gives $u_q\equiv-D_q\bmod p^\nu$.

Choose $\gamma$ fixing $\mu_{p^\infty}$ and all $p$-power
roots of $p$ with $D=\det(1-W(\gamma))\ne0$. This is
possible since the field cut out by these roots is solvable
over $\Q$, so the image of its absolute Galois group is
Zariski dense in the product of the two derived groups.
On this kernel $N$ and $W$ agree. Approximate $\gamma$ by
Frobenius elements as above for arbitrarily large $\nu$.
Put $e(\gamma)=((1-W(\gamma))^{-1}z_1(\gamma),1)$.
The expression in parentheses in \eqref{eq:bfzero} tends to
$D\,\widetilde x(\gamma)(e(\gamma))$. Since $u_q\to-D$,
we obtain
\[
 D^2\,\widetilde x(\gamma)(e(\gamma))=0,\qquad
      \widetilde x(\gamma)(e(\gamma))=0 .
\]
No Euler factor has been inverted at finite precision.

On the common kernel of $P,Q,\omega$ and the Kummer coordinate
of $p$, the additive values of $(x,z_1)$ span $N\oplus W$
over $K_\frakP$. Indeed, on the image of $(P,Q,\omega)$ the first
cohomology of both modules vanishes by the Lie algebra
argument of Lemma~\ref{lem:rationaltest}. On a sufficiently
small open subgroup continuous $H^1$ injects into Lie algebra
$H^1$. The semisimple derived Lie algebra has no invariants
on either tensor product. Whitehead's lemma and
inflation--restriction give vanishing even for the module
of central weight zero. Adding the Kummer coordinate extends
the image by a subgroup of $\Z_p(1)$ with no equivariant
map to either module. Thus both restrictions are nonzero.
Simplicity and inequivalence for the full group give the
claimed span. In particular there are $\sigma,\tau$ in the
common kernel with
\[
          \langle x(\sigma),z_1(\tau)\rangle
                -\langle x(\tau),z_1(\sigma)\rangle\ne0 .
\]
Otherwise their span would be isotropic for the nondegenerate
alternating pairing. Replacing $\gamma$ by $[\sigma,\tau]\gamma$
preserves its matrix on $J$. On the kernel, the action on the dual
extension is the inverse transpose of
$(y,t)\mapsto(y+t z_1(g),t)$. Hence the value at $e(\gamma)$
changes by the displayed quantity up to sign. This contradicts
the vanishing just deduced from \eqref{eq:bfzero}.
\end{proof}

\subsection{A weight in the two-dimensional torus}
\label{sec:twotorus}

Assume $a\ge2$ and $w\le p-4$. At the split point of
Section~\ref{sec:quartic}, fix an eigenbasis of a tame
generator. In the order $0,a,b,w$ the frame characters are
$e_1,e_2,-e_2,-e_1$. Put
\[
 \beta_w=2e_1,\qquad \beta_d=2e_2,\qquad
 \beta_b=e_1+e_2,\qquad \beta_a=e_1-e_2,\qquad
                              \lambda=3e_1+e_2 .
\]
The four $\beta_i$ are distinct roots. We keep the four
labels $a,b,d,w$ separate even if $a=d$. The weight
$\lambda$ is not a root. For each root label $i$ put
\[
         r_i=\dim H^1_{\FL}(\Q,\kk(-i)),\qquad
         s_i=\dim H^1_{\FL}(\Q,\kk(i)).
\]
Since $2\le i\le p-4$, the local condition at $p$ is split for $\kk(-i)$
and full $H^1$ for $\kk(i)$ by the
filtered Frobenius calculation and the local Euler characteristic.

Vary $a,b$ to integers $A,B$ in the same respective classes
modulo $p-1$, with $A\ge2$ and $B-A\ge3$. Use the ordinary
local chart with ordered inertial powers $0,A,B,A+B$ and
multiplier $\omega^{A+B}$. Let $\mathscr R$ denote the complete
symplectic slice with no tame level.

Its special fibre is independent of $A,B$. All
positive ratios avoid $1,\overline\omega$ residually. Lifting the
unipotent radical by height as in Section~\ref{sec:imagpl}
proves smoothness and shows that the reduced ordinary
condition depends only on the inertial powers modulo $p-1$.
At the original weights the filtration argument of
Section~\ref{sec:quartic} embeds the short chart into the
ordinary chart. On the special fibre both framed charts are
smooth of the same dimension with the same tangent space.
The formal inverse function theorem makes the closed immersion
an isomorphism. Thus Corollary~\ref{cor:fourfinite} applies
throughout this range. In characteristic zero the positive
gaps give crystallinity as above.

\begin{proposition}\label{prop:ranktwofree}
Assume Corollary~\ref{cor:fourfinite}. Then $\mathscr R_\lambda$ is
finite free over $\OO$, and is
nonzero if $r_w>0$ and one of the following conditions holds.
\begin{enumerate}
\item $r_b>0$.
\item There are nonzero $x\in H^1_{\FL}(\Q,\kk(-w))$
and $y\in H^1_{\FL}(\Q,\kk(a))$ such that $y$ lifts
to a short class for $M_x(-b)$, where
$0\to1\to M_x\to\kk(w)\to0$ is the extension given by $x$.
\end{enumerate}
In particular, (2) holds automatically whenever $r_b=0$ and
$H^1_{\FL}(\Q,M_x(-b))\ne0$ for some $x\ne0$.
\end{proposition}

\begin{proof}
In a minimal homogeneous presentation (Proposition~\ref{prop:koszul}),
the Euler characteristic gives variable and equation counts depending on
the parity of $i$ as follows.
\[
\begin{array}{c|c|cc}
  & &\multicolumn{2}{c}{\text{equations}}\\
 \text{weight}&\text{variables}&i\text{ odd}&i\text{ even}\\ \hline
 \beta_i&r_i&r_i&r_i+1\\
 -\beta_i&s_i&s_i-1&s_i
\end{array}
\]
Each root gives one character. The tangent
contribution at $p$ is zero for $\kk(-i)$ and one for
$\kk(i)$. At infinity we subtract one for even $i$ and zero
for odd $i$. Both global invariants and twisted dual invariants
vanish on the root spaces. In the two diagonal directions
class field theory and the same Euler calculation, including
global invariants, give zero tangent and obstruction spaces.
Fixing the inertia eigenbasis removes the nontorus changes
of frame. Thus with $n_0$ variables we have $n_0-2$ equations,
allowing redundant ones.

By the Artinian property of the invariant special fibre,
each weight module is finite as in Proposition~\ref{prop:koszul}.
The componentwise minimal exponents in $\mathbb N^{n_0}$
generate the monomials of that weight over the invariant
monomials, and Dickson's lemma gives finiteness.

Let $K^\bullet$ be the Koszul complex of the equations over
the ambient power series ring of the special fibre in
nonpositive degrees, and $\mathfrak n$ its maximal ideal.
For a real covector $h$ let $I_h$ be the ideal generated by
variables of strictly positive $h$-value. Consider the eight
rays
\[
                   (\pm1,0),\quad(0,\pm1),\quad(\pm1,\pm1)
\]
and the eight open sectors they bound. The ideal is constant
in each sector. With the ray column in horizontal degree zero,
$K^\bullet$ is the total complex of
\[
 R\Gamma_{\mathfrak n}K^\bullet
 \ \longrightarrow\
 \bigoplus_{\text{sectors}} R\Gamma_{I_h}K^\bullet
 \ \longrightarrow\
 \bigoplus_{\text{rays}} R\Gamma_{I_h}K^\bullet .
\]
The arrows are the oriented cellular boundary maps of a disk
with subdivided boundary, using the natural maps of supports.
Augmentation from the last column is summation.

To verify the description, take a prime in the support of
the Koszul cohomology. Every invariant monomial of positive
degree is nilpotent on the quotient. Hence the weights of
the variables outside the prime lie in an open half-plane.
Otherwise separation for finite rational cones would give a
nontrivial nonnegative rational combination equal to zero.
If some variable lies outside the prime, the directions $h$
on the unit circle that are nonpositive on all these weights
form a nonempty closed arc. It is a subcomplex of the
subdivided circle. If all variables lie in the prime we
include the disk as well. In either case the augmented
cellular chains are exact.

For derived supports, first take a minimal injective
resolution of a single cohomology module. By localisation
the indecomposable injectives occur only at primes in its
support. Sections supported on $V(I_h)$ give the whole
injective if the prime contains $I_h$ and zero otherwise.
The cellular argument therefore applies to the resolution.
Truncation triangles give the assertion for $K^\bullet$.
To extract weight $\lambda$, use the functorial coordinate
\v Cech models. The differentials respect monomial weights,
so projection to this weight commutes with the diagram.
The argument allows some root spaces to have no variables.

Fix $h$ and call a weight positive if its value on $h$ is
strictly positive. In the top local cohomology of a free
term every positive variable has exponent at most $-1$.
Including the Koszul basis vector, the largest possible
$h$-value is $h\cdot S_h$, where
\[
            S_h=\sum_{h\cdot\beta>0}
                  (\#\mathrm{eq}_\beta-\#\mathrm{var}_\beta)\beta .
\]
Equality requires exponent $-1$ at every positive variable
and zero at every negative one. The Koszul vector must use
all positive equations and no negative ones. This leaves
the Koszul complex of the neutral equations on the neutral
variables in weight $\lambda-S_h$. Its degree increases by
the number of positive variables minus the number of positive
equations. Indeed, in the monomial basis of local cohomology
any term raising an inverted exponent from $-1$ to zero
vanishes.

The values of $h\cdot(\lambda-S_h)$ on the eight rays are
\[
\begin{array}{c|rrrrrrrr}
 h&(1,0)&(-1,0)&(0,1)&(0,-1)&(1,1)&(-1,-1)&(1,-1)&(-1,1)\\ \hline
 a\text{ even}&2&0&1&1&4&2&2&0\\
 b\text{ even}&2&0&1&1&2&0&4&2
\end{array}
\]
For instance, at $(-1,0)$ the two negative odd roots give
$S_h=\beta_w+\beta_b$ for even $a$ and $S_h=\beta_w+\beta_a$
for even $b$. A positive entry excludes weight $\lambda$.
Within a sector the difference is linear with the indicated
endpoint values, so only the sector between the two zero
rays can contribute. There $S_h=\lambda$ and the degree
increase is two for even $a$ and three for even $b$. The
sector column shifts the degree down by one.

On the ray $(-1,0)$ the neutral roots are $\pm\beta_d$.
The degree increases by two and the remaining weight is
zero for even $a$ and $\beta_d$ for even $b$. On the second
zero ray the neutral roots are $\pm\beta_b$ for even $a$
and $\pm\beta_a$ for even $b$. The remaining weight is the
positive neutral root in each case, and the respective
degree increases are one and two.

For each neutral problem the invariant special fibre is
still Artinian, since setting the nonneutral variables to
zero gives a quotient. Measuring weights in units of the
positive neutral root $\beta_i$, we have $r_i$ variables
and $r_i$ equations of weight one, and $s_i$ variables and
$s_i-1$ equations of weight minus one. In weights zero and
one the Koszul complex has no negative cohomology. Indeed,
use the two supports of Proposition~\ref{prop:koszul}.
At the positive support the maximal weight is zero, attained
in degree zero. At the negative support the minimal weight
is one, attained in degree one. At the origin the intersection
term has minimum degree $(r_i+s_i)-(r_i+s_i-1)-1=0$ after
the shift. This treats both rays.

The disk column shifts the degree down by two, leaving
minimum degree $n_0-(n_0-2)-2=0$. Thus
$H^{-1}(K^\bullet)_\lambda=0$, and reduction of the integral
Koszul complex proves freeness as in Proposition~\ref{prop:koszul}.

For nonvanishing take a nonzero tangent direction $x$ of
weight $\beta_w$. In the first case multiply its coordinate
by one of weight $\beta_b$. The resulting quadratic monomial
of weight $\lambda$ survives, since every reduced equation
has order at least two and none has weight $\lambda$.

In the second case restrict the ambient ring to the lines
$x,y$ of weights $\beta_w,-\beta_a$. The only nonlinear
divisor of $x^2y$ of root weight is $xy$, of weight $\beta_b$.
The coefficient of $xy$ vanishes in every equation. To see
this, pair basis vectors $1,4$ and $2,3$ in the indicated
order, with pairing one. For each group element write
$A_0,B_0,W_0$ for the values of $\overline\omega^a$,
$\overline\omega^b$ and $\overline\omega^w$, respectively.
Let $X$ be the upper entry of $M_x$ in the basis $0,w$ and
let $Y$ represent $y$. A short lift of $-y$ gives a
representation on the ordered labels $0,w,b$ of the form
\[
 \begin{pmatrix}
 1&X&C\\
 0&W_0&-B_0Y\\
 0&0&B_0
 \end{pmatrix}.
\]
Over $\kk[t,u]/(t^2,u^2)$ take the simultaneous lift
\[
 \begin{pmatrix}
 1&0&tuC&tX\\
 uY&A_0&0&tu(A_0C+XY)\\
 0&0&B_0&0\\
 0&0&-uB_0Y&W_0
 \end{pmatrix}.
\]
The columns have the required pairings since $W_0=A_0B_0$.
The group law in entry $(1,3)$ is the equation for $C$ in
the three-dimensional representation. The pairings then
force the law in entry $(2,4)$.

Choose the basis so that $X,Y,C$ vanish on the fixed tame
generator at $p$. This is possible since its eigenvalues
are distinct. Local splitness gives $X|_{\Gal_{\Q_p}}=0$.
In this splitting the projection of the short lift onto
the weight-zero line is an extension of weight $b$ by
weight zero, hence split. The normalisation therefore
gives $C|_{\Gal_{\Q_p}}=0$ as well. The displayed lift is
ordinary at $p$ and satisfies the special fibre condition
proved above. Since there are no linear terms, the
coefficient of $tu$ in each equation is exactly the
coefficient of $xy$ on the two tangent lines.

The other possible root monomial $xy^2$ does not divide
$x^2y$. Thus $x^2y$ survives in weight $2\beta_w-\beta_a=\lambda$.
For the last assertion, the projection to
$H^1_{\FL}(\Q,\kk(a))$ has zero kernel by $r_b=0$ and
exactness of the short category on subquotients.
\end{proof}

\subsection{Choosing weights with vanishing Selmer groups}
\label{sec:varying}

In the split case we first vary the even weight to control
an adjoint Selmer group. We then translate both weights
equally, keeping their difference fixed. This will exclude
reducible points outside the critical range.

\begin{lemma}\label{lem:genericvan}
Suppose $a\ge2$ and $w\le p-4$. There exist pairs $(A,B)$ as in
Section~\ref{sec:twotorus}, arbitrarily close to $(a,b)$ in $\Z_p^2$ and
with $A,B,B-A$ exceeding any prescribed real bound, satisfying the
following conditions (setting $D=B-A$, and letting $O$ and $E_0$ be the
odd and even members of $\{A,B\}$).
\begin{enumerate}
\item For every ordinary primitive level-one elliptic cusp form with
representation $Q$ of weights $0,D$ and residual semisimplification
$1+\overline\omega^d$,
\[
 \ker\bigl(H^1(\GG,Q(-B))\longrightarrow H^1(\Q_p,Q(-B))\bigr)=0.
\]
\item For every ordinary primitive level-one elliptic cusp form with
representation $P$ of weights $0,O$ and residual semisimplification
$1+\overline\omega^O$, let $\mathfrak u$ be the line of
endomorphisms sending the unramified quotient into the positive-weight
submodule and killing that submodule. Then
\[
 \ker\bigl(H^1(\GG,\ad^0(P)(-E_0))\longrightarrow
  H^1(\Q_p,(\ad^0(P)/\mathfrak u)(-E_0))\bigr)=0.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Fix the representation in either part of the lemma. In the
twist $-t$ write $\omega=\widetilde\omega\langle\omega\rangle$,
where $\widetilde\omega$ is the Teichm\"uller lift, and replace
$\omega^{-t}$ by
$\widetilde\omega^{-t}\langle\omega\rangle^{-z}$ for $z\in\Z_p$.
The first factor depends only on $t$ modulo $p-1$.
The global module and the local target have no invariants
throughout this family. Indeed, the residual inertia exponents
of the local target are $-b,-a$ in (1) and $-E_0,-w$ in (2).
The omitted line in (2) has exponent
$O-E_0\equiv\pm d\not\equiv0\bmod p-1$. Thus the full
modules have no inertia invariants either, and a local
zero-cochain trivialising a restriction in the target is unique.

We claim that if the kernel vanishes at one $z$, it vanishes
outside a finite subset of $\Z_p$. We also need openness
under uniform convergence of the representations and their
ordinary lines.

Use the values of a cocycle on finitely many generators
and the local zero-cochain as unknowns. To see that finitely
many generators suffice, include the residual characters in
the residual representation and replace its kernel by its
maximal pro-$p$ quotient. This quotient is topologically
finitely generated by the pro-$p$ basis theorem and finiteness
of degree-one cohomology with the given ramification
restrictions over a number field. After choosing lattices
and scaling the cocycle, both the original matrices and the
block triangular matrices of the cocycle have pro-$p$ image
on the kernel. Hence the cocycle factors through the resulting
extension of the residual image.

Relations and local restrictions give linear equations with
analytic coefficients on the closed $z$-disk. On the
free profinite group evaluate words in the block triangular
matrices with indeterminates for the cocycle entries. These
entries occur linearly. Modulo each power of the uniformiser
the twists factor through a common finite cyclotomic quotient,
and the linear combinations use a finite ring of operators.
Thus the evaluation is continuous with values in the ring of
integral restricted power series, and we may pass to limits
of words.

The space of coboundaries has constant dimension, namely the
dimension of the global coefficient module. Where the kernel
vanishes, finitely many equations already cut out this space.
A maximal minor witnessing their rank is a nonzero restricted
power series and has only finitely many zeros. This proves
the claim. The same minor proves openness, since the entries
for these finitely many relations and restrictions vary
continuously under uniform convergence with a common finite
residual quotient.

For (1), fix $D$ and take $z=D-1$. The resulting module is
the cohomological representation of the form twisted by $1$
and a finite character. Over $\Q(\mu_p)$ the finite character
disappears and a locally trivial class belongs to the finite
Selmer group. This group vanishes rationally by
\cite[Theorem 14.2(1)]{Kato}, since $1\ne (D+1)/2$. Restriction
is injective on rational cohomology.

For (2), fix $O$ and take $z=0$. The remaining tame twist is
even and becomes trivial over $\Q(\mu_p)^+$. The coefficient
sequence for $\mathfrak u$ shows that a class in the kernel
lies locally in the image of the upper root. After restriction
this root is crystalline of weight $O\ge3$. By the local
Euler characteristic all its degree-one classes are finite.
The adjoint vanishing theorem of \cite{NT} therefore applies
after totally real base change. Indeed, a level-one form has
no quadratic self-twist, so the projective image argument
of Lemma~\ref{lem:rationaltest} shows that the connected
algebraic image contains $\SL_2$. The representation stays
irreducible on every open subgroup, and cyclic base change
is cuspidal and non-CM as required in \cite[Theorem 5.4]{NT}.
This choice of $z$ imposes no ordering on $O,E_0$.

We need openness in the weight and the twist together.
Fix a classical $O_0\ge3$ in the prescribed residue class.
Suppose every eligible form of weight parameter $O_0$ passes
(2) at $E_0$. If no product neighbourhood works, there are
classical $O_i\to O_0$, twist parameters $z_i\to E_0$ and
eligible representations $P_i$ for which (2) fails at
$(O_i,z_i)$.

The fields of traces of the $P_i$ at $p$ have bounded degree.
Indeed, twist $P_i$ by $\langle\omega\rangle^{(O_0-O_i)/2}$.
Since $O_i\equiv O_0\pmod{p-1}$ the determinant becomes
$\omega^{O_0}$. It is odd and de Rham, and the two residual
characters are distinct at $p$. The choice of involution
in Lemma~\ref{lem:pureplane} for $h=O_0$ applies to all
these twists. By \cite[Theorem 5.1.2(1)]{Pan} the ordinary
pseudodeformation ring is finite over the ordinary character
algebra. The residual trace is defined over $\F_p$ and the
twisted inertial characters over $\Q_p$, so the number of
module generators bounds the degrees of the specialised
trace fields.
Undoing the twists preserves the fields. This argument is
independent of $z_i$.
Since there are only finitely many local extensions of bounded
degree, a subsequence is defined over a common finite extension.
For the linear representations one may enlarge this field
by bounded degree, using the trace algebra and the two
distinct inertia eigenlines.

By Ribet's lemma choose stable lattices reducing to nonsplit
extensions of $\overline\omega^{O_i}$ by $1$. Diagonalise
a tame generator. Its two distinct eigenvalues separate the
ordinary lines integrally. Pass first to a subsequence with
constant residual matrices, then use finite generation and
compactness to obtain uniform convergence. The inertia
projectors give the limiting positive line and unramified
quotient, so the limit $P_0$ is ordinary of weight parameter
$O_0$.

If $P_0$ were reducible, an invariant line over the coefficient
field would meet the lattice in a saturated line. Its
reduction would be the unique residual subline, of character
$1$. The two inertia labels then force the line to be
unramified at $p$ and hence trivial by class field theory.
The ordinary positive line would split the extension locally.
A global splitting would split the lattice by the distinct
inertia projectors, contradicting nonsplitting on reduction.
A nonsplit limit would give a nonzero class in
$H^1_f(\Q,\Q_p(-O_0))$ after extension of scalars. For every
$t>0$ the finite local condition on $\Q_p(-t)$ at $p$ is zero.
Poitou--Tate duality identifies the dual of this locally
trivial degree-one group with the locally trivial subgroup of
$H^2(\GG,\Q_p(1+t))$, which vanishes by
\cite[Section 6.1]{Soule}. Thus $P_0$ is irreducible.
It is crystalline since $O_0\ge3$,
and reciprocity gives a level-one cusp form. In particular,
such a sequence is impossible if no eligible form exists at
$O_0$.

At $(P_0,E_0)$ choose a finite minor of the relation and
restriction rows witnessing the vanishing in (2). Its entries
converge along $(P_i,z_i)$. Indeed, at each fixed coefficient
precision the matrices and ordinary projectors eventually
agree with their limits. The twists agree uniformly on the
group since $\langle\omega\rangle$ takes values in $1+p\Z_p$.
The same finite quotient therefore computes the rows to that
precision, including evaluations on profinite words. The
coboundary dimension is fixed by the invariant calculation
above. The minor stays nonzero, contrary to failure of (2).

Now take $O_0$ to be the odd member of $\{a,b\}$. Choose
$E_0$ arbitrarily close to the even member in $\Z_p$ and
in its class modulo $p-1$. At $O_0$ there are only finitely
many forms, so we can avoid their finitely many exceptional
parameters for (2). By uniform openness, (2) holds throughout
a product neighbourhood of this pair. Each allowed residue
class in such a neighbourhood contains arbitrarily large
positive integers. Choose $A,B$ there with $A$ and $D=B-A$
as large as desired. Translate both by the same positive
multiple of $p-1$, sufficiently small $p$-adically to stay
in the neighbourhood. For this fixed $D$ only finitely many
$B$ are excluded by (1), which proves the lemma.
\end{proof}

\subsection{Irreducible points in the specialised slice}

\begin{proposition}\label{prop:irrgeneric}
Under either nonvanishing criterion of
Proposition~\ref{prop:ranktwofree} and assuming reciprocity as in
Corollary~\ref{cor:fourfinite}, the slice at every pair $(A,B)$ from
Lemma~\ref{lem:genericvan} has an absolutely irreducible
characteristic-zero point.
\end{proposition}
\begin{proof}
Specialise at the chosen weight pair and extend $K_\frakP$
to a finite field extension $K'$ splitting the finite
algebra of invariants. Put
\[
 \mathcal A=\mathscr R_0\otimes_{\OO}K',\qquad
 \mathcal B=\bigoplus_\theta(\mathscr R_\theta\otimes_{\OO}K').
\]
The monomial argument of Proposition~\ref{prop:ranktwofree}
makes $\mathcal B$ a finite type algebra over $\mathcal A$.
Choose a local factor of $\mathcal A$ in the support of
$\mathscr R_\lambda\otimes_{\OO}K'$ and let $e$ be its
idempotent. By Nakayama's lemma the fibre over its residue
field contains a nonzero element of weight $\lambda$.
We shall also need to detect elements of $e\mathcal B$
before passing to that field.

First we explain why the closed orbit gives an evaluation
of the completed ring. As in Lemma~\ref{lem:oddcriterion},
call a variable active if it occurs in an invariant monomial
with nonzero value. Set the other variables to zero. On the
active set the product of witnessing monomials has strictly
positive exponent vector. Hence the nonzero invariant values
define a character of the kernel lattice of the weight map,
which we extend to the full lattice on that set.

A rational covector on the weights can shift all the active
valuations to strictly positive values. By linear separation
the required strict inequalities are feasible precisely when
every nonzero nonnegative balanced combination has positive
valuation. The cones are rational, so it suffices to check
integral combinations. Their monomials take values in the
maximal ideal by the local Artinian special fibre. This gives
convergent evaluations after finite extension. If a homogeneous
relation failed, multiplying by a monomial of opposite weight
on the active set would contradict the invariant assignment.
Such a monomial exists by the positive invariant vector.

At any point in this fibre a one-parameter subgroup fixes
the active coordinates and sends all the remaining nonzero
coordinates to zero in the limit. Otherwise separation modulo
the span of the active weights gives a nontrivial nonnegative
integral combination of the latter weights in that span.
Clear denominators and add a sufficiently large multiple of
the positive invariant vector on the active set. This gives
a nonvanishing invariant monomial involving an inactive
coordinate, a contradiction. The nonzero active coordinates
with the prescribed balanced products form a single torus
orbit, which is therefore the unique closed orbit.

Let $x$ be the representative just constructed, extending
$K'$ again to make it rational. For any nonzero homogeneous
$c\in e\mathcal B$ its annihilator is a proper homogeneous
ideal. The resulting nonempty closed stable subset contains
the closed orbit, since every closed point lies above the
unique point of $e\mathcal A$. Thus $c$ survives localisation
at $x$. By Krull intersection it has nonzero image in some
\[
 Q_j=(e\mathcal B)_{\mm_x}/\mm_x^j(e\mathcal B)_{\mm_x}.
\]
This applies to nilpotent elements as well. The same
argument over the residue field detects the element of
weight $\lambda$ chosen above.

Each $Q_j$ gives a genuine lift of the representation.
A variable has image $a_i+n_i$ with $|a_i|_p<1$ and
$n_i\in\mm_x Q_j$. In a monomial expansion at most $j-1$
nilpotent factors can contribute. The values thus tend
uniformly to zero with total degree. All the defining
matrix series and relations converge. On invariant series
evaluation agrees with the graded map by continuity on the
finite $\OO$-module $\mathscr R_0$, whose maximal-ideal
and $\varpi$-adic topologies agree. Every homogeneous
series is a finite sum of minimal monomials times invariant
series, so agreement holds in every weight. We will use
this argument also for the fixed weight ring $R$ and its
one-plane quotients at the boundary.

The representation at the closed-orbit point $x$ over
$Q_1$ is semisimple. Every submodule
is a sum of inertia eigenlines. A nondegenerate simple
submodule splits off. An isotropic simple submodule and
its orthogonal complement give a flag. Scaling the isotropic
piece and its dual by opposite powers gives the associated
graded in the limit, so a nonsplit flag contradicts closedness.
After removing its lower weight each irreducible plane comes
by reciprocity from an ordinary level-one elliptic cusp form.
Its weight gap is odd, since trivial nebentypus forces even
classical weight. The characters are the indicated powers of
the cyclotomic character by class field theory.

Restrict $\lambda$ to any subtorus or finite subgroup of
the diagonal torus fixing the point. It must be a sum,
possibly empty, of cotangent weights on the fibre. Indeed,
by Krull intersection our element has a first nonzero term
in the maximal ideal filtration, and each graded piece is
a quotient of a symmetric power of the cotangent space.
We label a coordinate by the exponent with which its value
transforms under change of frame. With this pullback
convention we may read the exponents on first-order matrix
perturbations. The parts of nontrivial stabiliser weight
inject into Galois cohomology with the prescribed local
conditions. A coboundary preserving the chosen inertia
matrix comes from a diagonal change of basis and has trivial
stabiliser weight.

Taking $j=2$ in the preceding calculation shows that
these tangent vectors satisfy the ordinary local conditions.

In particular a mixed block gives a crystalline extension.
Regard the ordinary deformation over the dual numbers as a
representation over the coefficient field. Its equal-weight
graded pieces become unramified after untwisting. Build the
filtration from the highest weight down. At each step the
Hom from the next graded piece to the part already constructed
is crystalline by induction and has weights at least two.
Its twisted dual has no invariants, so local duality and
the dimension formula give $H^1=H^1_f$. This proves the
crystallinity of the underlying extension.

We now exclude each proper decomposition.
\begin{enumerate}
\item At the four characters the only possible nondiagonal
directions have weights $-\beta_i$ with $i$ odd, by the
rational Tate Selmer calculations. We proved the vanishing for
negative twists above. For even $t\ge2$, both
$H^0(\GG,\Q_p(t))$ and $H^2(\GG,\Q_p(t))$ vanish, the latter
by \cite[Section 6.1]{Soule}. Complex conjugation acts trivially,
so the global Euler characteristic is zero and $H^1$ vanishes
as well. No sum has positive first coordinate.
\item If the plane on $0,A+B$ is irreducible and the other
two factors are characters, use the second frame coordinate.
A positive direction is either $\omega^{-D}$ or belongs
to $P_0(-B)$, where $P_0$ is this plane. The first Selmer
group vanishes by the negative Tate twist calculation in (1).
For the second use
\cite[Theorem 14.2(1)]{Kato}, since the cohomological twist
is $A$ and $B-A\ge3$. Thus $\lambda$ cannot occur.
\item If the plane on $A,B$ is irreducible with the two
outer characters, use the first frame coordinate.
The possibilities are $\omega^{-A-B}$ and $Q(-B)$ with
$Q$ of weights $0,D$. Both weights of $Q(-B)$ are negative,
so its local finite condition is zero. Part (1) of
Lemma~\ref{lem:genericvan} therefore excludes it.
\item With two nondegenerate irreducible planes, the sign
changing one plane and fixing the other acts nontrivially
on $\lambda$. Its only nontrivial tangent part belongs
to $P_0\otimes Q(-B)$, which vanishes by
Lemma~\ref{lem:bf}.
\item With two isotropic irreducible planes, their weights
are $0,O$ and $E_0,A+B$. Use the torus acting by $t$ on
the first and $t^{-1}$ on the second. Its cocharacter
is $(1,1)$ for $O=A$ and $(1,-1)$ for $O=B$, so
$\lambda$ takes value four or two. The positive
direction has module
\[
           \Sym^2(P)(-A-B)
                        =\ad^0(P)(-E_0).
\]
Locally its image modulo $\mathfrak u(-E_0)$ is zero.
Indeed, in the inertia eigenbasis an ordinary entry can go
only from a smaller to a larger Hodge--Tate weight. The
only possibility is the upper root from $E_0$ to $O$ when
$O>E_0$. Part (2) of Lemma~\ref{lem:genericvan} now excludes
this direction.
\end{enumerate}
No three-dimensional simple summand can occur (no dual partner, and odd
dimension precludes a nondegenerate alternating form). Thus the point is
absolutely irreducible.
\end{proof}

\subsection{Specialising a cuspidal system}

\begin{lemma}\label{lem:BP}
Consider holomorphic level-one Siegel Hecke cusp eigenforms
of general type, Borel-ordinary at $p$ in the sense of
\cite[Definition 6.2.4]{LZspin}. Suppose that $A_i\ge1$,
$B_i-A_i\ge3$ and that their weights $(B_i+1,A_i+2)$
tend to $(b+1,a+2)$ in $p$-adic weight
space, with $a\ge1$ and $b-a\ge3$. Their systems of spinor
$L$-polynomials have a simultaneous convergent subsequence
away from $p$. Fix a finite set of primes containing
$p$. Every simultaneous $p$-adic limit outside this set is
realised there by a holomorphic cuspidal system of weight
$(b+1,a+2)$, tame level one and
Iwahori level at $p$. If $a\ge2$, the same system away
from $p$ occurs with hyperspecial invariants at $p$.
\end{lemma}
\begin{proof}
We first specify the chamber and the central character in
the conventions of \cite[Sections 1.3.3 and 3.1]{BP}.
For weight $(B+1,A+2)$ put $W=A+B$. The Hodge bundle
has label $(1,0;-1)$ by \cite[Remark 4.3.3]{BP}, so the
holomorphic bundle starts with central entry $-(W+3)$.
Tensoring by the $W$-th power of the similitude character
adds $2W$ to this entry. We use
$\kappa=(B+1,A+2;W-3)$ and the identity Kostant representative.
The positive roots have derived coordinates
$e_1-e_2,-2e_1,-e_1-e_2,-2e_2$, so
$\rho_{\rm BP}=(-1,-2;0)$. The longest Levi element
$w_{0,M}$ interchanges the first two coordinates. Hence
\[
 \nu=-w_{0,M}(\kappa+\rho_{\rm BP})-\rho_{\rm BP}
                  =(1-A,2-B;3-W).
\]
This is dominant in the chamber $0\ge\nu_1\ge\nu_2$.
The derived coordinates of $\nu+\rho_{\rm BP}$ are
$(-A,-B)$, regular even when $A=1$. At the target, negative
reversal of the derived coordinates of $\nu$ gives the
usual positive pair $(k+j-3,k-3)$, where $k=a+2$ and
$j=b-a-1$.

On $\operatorname{diag}(x_1,x_2,c/x_2,c/x_1)$ the weight
$(u_1,u_2;u_0)$ acts by $x_1^{u_1}x_2^{u_2}c^{(u_0-u_1-u_2)/2}$.
The exponent of $c$ is $-3$ for $\kappa$ and zero for
$-\nu$. Thus specialisation at $-\nu$ with trivial finite
character uses exactly $x_1^{A-1}x_2^{B-2}$ on the compact
torus. Convergence of $A_i,B_i$ in their fixed residue
classes gives convergence on the full torus.

For the indices $(B-2,A-1)$ the bundle is $L_0=N^3$ in
\cite[Definition 17.1.3, Notation 17.1.4 and Note 17.1.5]{LZspin}.
On its degree-zero cuspidal cohomology the scalar $xI_4$
for $x\in\Q_{>0}$ acts by $x^{(B-2)+(A-1)}=x^{W-3}$. Passing
from this finite part to arithmetic spin weight $W$ shifts
each spin valuation by $3/2$
\cite[Remark 6.1.3 and Definition 6.2.1]{LZspin}.

We verify how a crystalline ordinary flag gives the ordinary
character required for control. For a contracting translation
$t$ at Iwahori level $I$, all the representatives of $ItI/I$
give the same term on unipotent coinvariants, with multiplicity
$\delta_B(t)^{-1}$ for the Borel modulus $\delta_B$.
A normalised Jacquet character $\xi_{\rm n}$ gives torus
action $\delta_B^{1/2}\xi_{\rm n}$ on the unnormalised
coinvariants. Hence the unscaled double cosets $[ItI]$
act through $\xi_{\rm H}=\delta_B^{-1/2}\xi_{\rm n}$. With
$v_p(p)=1$ the first factor contributes $\rho_{\rm BP}$
to the valuation on cocharacters. It is this character
of the double cosets that must satisfy $v_p(\xi_{\rm H})=-\nu$
by \cite[Definition 1.3.5 and Section 1.3.4]{BP}.

The approximating forms have arithmetic spin slopes
$0,A,B,W$. In both applications this follows from the
crystalline ordinary flag. Its graded pieces have rank one,
so exactness of the crystalline functor on crystalline
representations and local compatibility give these slopes.
If $r_1,r_2$ are the derived valuations of the normalised
inducing character, then
\[
  \left\{\frac{W\pm r_1\pm r_2}{2}\right\}=\{0,A,B,W\},
 \quad |r_1|+|r_2|=W,\quad
 \bigl||r_1|-|r_2|\bigr|=B-A.
\]
The last two identities compare the extremes and the middle
pair. Thus $(A,B)$ lies in the Weyl orbit. To see that this
exponent occurs in the Jacquet module, use purity of the
general-type forms. Ratios of spin parameters have complex
absolute value one and are nontrivial since their slopes
differ. The irreducibility criterion of
\cite[Theorem 2.1]{Sorensen} therefore applies. Realise the
spherical representation as the normalised induction from
the unramified character $\xi_{\rm n}$ in the ordering
$(A,B)$. Evaluation at the identity is nonzero on the
$I$-invariants, as seen on the section supported on the
product of the Borel and $I$. For the unipotent radical
$U$ put $U_0=U\cap I$. Then
\[
 ([ItI]f)(1)=\sum_{u\in U_0/tU_0t^{-1}} f(ut)
             =\delta_B(t)^{-1/2}\xi_{\rm n}(t)f(1).
\]
Thus this simultaneous character occurs as a quotient
for the commuting translations. It also occurs on a vector
in the socle of the corresponding finite-dimensional local
summand. Its translation valuation is
\[
        (A,B;W-3)+(-1,-2;0)=(A-1,B-2;W-3)=-\nu.
\]
For $t=\operatorname{diag}(x_1,x_2,c/x_2,c/x_1)$ the
normalising factor of \cite[Proposition 4.3.11]{BP} has
valuation
\[
       v_p(\nu(t))=(1-A)v_p(x_1)+(2-B)v_p(x_2).
\]
It cancels the raw translation valuation, so the normalised
operators act by units.

The bundle weight $\kappa$ is Levi dominant and
$H=w_{0,M}(\kappa+\rho_{\rm BP})=(A,B;W-3)$ is strictly
antidominant. Thus $C(\kappa)=\{1\}$. We use the cuspidal
case of \cite[Theorem 1.4.3(2),(4) and Proposition 1.4.7]{BP}
at Iwahori level, first at principal tame level three. We
give the support argument for this case, since the two
inequalities printed in \cite[Section 4.4.1]{BP} use the
same threshold. Whenever both divisors are defined, opposite
strict inequalities at one threshold give disjoint supports
by \cite[Proposition 4.1.13]{BP}.

Use the toroidal model $S$ of \cite[Section 4.1]{BP} with
$g=2$ and depth one, and write $S_s=S\bmod p^s$.
For the identity the indices are $w_i=i$. In the notation
of that section put
\[
 Z_i=\sum_{j=1}^i D_{2+j},\qquad Z=Z_1+Z_2,\qquad
 D_+=\sum_{i=1}^2 Z_{i,<i}=3V(p)-Z,\qquad D_-=0 .
\]
Indeed $0\le Z_i\le iV(p)$, so $Z_{i,>i}=0$. The identity
open is $U_s=S_s\setminus |D_+|$ by
\cite[Corollary 4.1.14]{BP}. Its closure is supported on
$\bigcap_i |Z_{i,>i-1}|$, since $Z_i=iV(p)$ on the identity
chart. This closed set meets no other ordinary chart. On a
chart of type $v\ne1$ some $v_i\le i-1$ and
$Z_i=v_iV(p)$ there.

Fix a strictly contracting translation $t$. On its
correspondence with projections $p_1,p_2$ we have
\[
 \Delta_t=p_2^*Z-p_1^*Z=p_1^*D_+-p_2^*D_+\ge0 .
\]
Off $|\Delta_t|$ in the special fibre both flags are ordinary
of the same type by \cite[Corollary 4.2.10 and
Proposition 4.2.15(1)]{BP}.

We give the degree argument at the toroidal boundary,
where the entire generic flag need not have finite flat
closure in the semiabelian scheme. Take $D_j$ to be the
divisor of the determinant on invariant differentials of
the $j$th arrow of the chain. These divisors are vertical
since the composite is $[p]$. They agree with the degree
divisors in the interior by the conormal sequence. Before
the vertical blow-up all generic points of the special
fibre are in the interior by \cite[Theorem 3.2.7.1]{Stroh}.
Thus $D_j+D_{5-j}=V(p)$ by Cartier duality and normality.
Pull back these identities to the modified model.

Work over a complete discrete valuation ring $V$ of mixed
characteristic with $v(p)=1$ and generic point in the
abelian interior of the correspondence. Such traits test
the inequalities at vertical prime divisors. They also
exist through any special point, by completing at a
divisorial valuation centred there on the normalised
blow-up of its local ring. Let $G$ be the connected $p$-divisible
group attached to the completion at the closed identity
by Tate's equivalence for divisible formal groups.
Indeed, $[p]$ is finite flat on the formal group, since
its special kernel is finite and a system of parameters
in the completed target local ring pulls back to a system
of parameters in the complete regular source. The same holds for
each arrow in a factorisation of a power of $[p]$.

For a finite subgroup $H$ of the generic $p$-power torsion
write $H^\circ$ for the flat closure in $G$ of its intersection
with the generic fibre of $G$. For a kernel in the chain this
is the formal kernel by flatness. Completion preserves the
conormal at the identity. Thus the value of $Z_i$ on the trait
is $\deg H^\circ$ for the corresponding flag group of order
$p^i$. We use Fargues's degree as in
\cite[Sections 4.2.7--4.2.8]{BP}. It is additive in exact
sequences, and a generic isomorphism of finite flat groups
can only increase degree, with equality precisely for an
isomorphism.

Use the successive isogenies of \cite[Section 4.2.5]{BP},
multiplying $t$ by a central power of $p$ to clear denominators.
At a step with kernel $L\subset A[p]$ of order $p^r$ on the
generic abelian variety $A$, put $G'=G/L^\circ$. Its
$p^n$-torsion is $[p^n]^{-1}L^\circ/L^\circ$, so its
generic torsion embeds into that of $A'=A/L$. After iterating, we obtain the formal group of the
other endpoint. Indeed the endpoint isogeny and an isogeny
in the reverse direction with composite a power of $p$
extend along the trait by \cite[Lemma 4.2.2]{BP}, clearing
denominators as above. The successive quotients and the
endpoint formal isogeny have the same generic kernel
on the initial group and hence the same flat kernel.
We have $\deg G[p]=2$ initially, and the exact sequence
\[
 0\longrightarrow G[p]/L^\circ\longrightarrow G'[p]
        \xrightarrow{\bar p}L^\circ\longrightarrow0
\]
preserves this equality. The last arrow sends the class
of a lift to its $p$-multiple.

To check the flag rule, take a geometric Tate basis in
the order $e_3,e_4,e_1,e_2$ of \cite[Section 3.1]{BP} and
call its entries $u_j$. In this order the negative valuations
of the diagonal entries of the adjusted $t$ satisfy
$0\le m_1<m_2<m_3<m_4$. The successive Tate lattices are
\[
        \bigoplus_{j=1}^4\Z_p\,p^{-\min(h,m_j)}u_j
                             \qquad (0\le h\le m_4).
\]
At the step from $h$ to $h+1$, $L$ is spanned modulo $p$
by the last $r$ current basis vectors, those with $m_j>h$.
The level flag uses the first $i$ current vectors at each
stage, identifying $p$-torsion with the Tate lattice modulo
$p$. Thus $H$ and $L$ meet in dimension $\max(0,i+r-4)$.

Write $H'$ for the transported flag group. If $i+r\le4$,
$H^\circ$ maps generically injectively into $(H')^\circ$,
so $\deg H^\circ\le\deg((H')^\circ)$ by taking the flat
closure of the image. If $i+r\ge4$, $H'$ is the preimage
of $H\cap L$ under $A'[p]\to L$ induced by $[p]$. Thus
$(H')^\circ$ is the preimage of $(H\cap L)^\circ$ under
$\bar p$. This preimage has the required generic fibre
and is flat since $\bar p$ is faithfully flat. Hence
\[
 \deg((H')^\circ)=2-\deg L^\circ+\deg((H\cap L)^\circ)
                        \ \ge\ \deg H^\circ .
\]
Indeed, the quotient of $H^\circ\oplus L^\circ$ by
the anti-diagonal $(H\cap L)^\circ$ maps by addition
generically isomorphically to the flat closure of its
image in $G[p]$, of degree at most two.

If $i+r=4$, then $H\cap L=0$. Equality of the two flag
degrees makes $H^\circ\oplus L^\circ$ isomorphic to its
image of degree two. The quotient of $G[p]$ by that image
is \'etale, hence trivial since the special fibre of $G[p]$
is connected. The conormal module of $H^\circ$ is then a
direct summand of $(V/pV)^2$, so $\deg H^\circ$ is an
integer. For $i=1,2$ strict contraction supplies a step with
$r=4-i$ by \cite[Remark 4.2.6]{BP}. Off $|\Delta_t|$ neither
flag degree can increase at any step. Their successive
differences at the two ends thus agree and belong to
$\{0,1\}$. Exactly one of each pair $D_j,D_{5-j}$ contains
the special point, with the same choice at both ends. An arrow
of degree one has formal kernel of rank $p$ and multiplicative
type, by the degree criterion. This accounts for the whole
generic kernel of that arrow. No extra component can appear
on the special fibre, since the arrow is flat along the trait
by translation and the same parameter criterion. Thus the
selected graded groups are multiplicative, as required by
the ordinary chart criterion of \cite[Lemma 4.1.9]{BP}.

Let $\overline U_s$ be the schematic closure of $U_s$ in
$S_s$. Take the fibre product of the correspondence over
$S_s\times S_s$ with $\overline U_s\times\overline U_s$.
Both projections are proper. Over $U_s\times U_s$ we recover
the given correspondence, as required by
\cite[Definitions 2.1.9 and 2.1.26]{BP}. On this fibre product
write
$u_1=\delta u_2$ for compatible local equations of
$p_1^*D_+,\Delta_t,p_2^*D_+$. There $V(u_1)\subseteq V(\delta)$,
so $\delta^N=c u_1$ locally with a uniform $N=N_s\ge1$ by
quasi-compactness. Hence $u_1^N=c\delta u_2^{N+1}$.
This proves strict expansion with factor $N/(N+1)$ in
\cite[Definitions 2.1.15 and 2.1.19]{BP}, including on the
thickenings, without cancelling a local equation. The
contracted locus is empty. Also $p_1^{-1}U_s\subset
p_2^{-1}U_s$ by $u_1=\delta u_2$, so the first projection
on the open correspondence remains proper.

To compare ordinary cohomology on $S_1$ and $U_1$, choose
compatible smooth cone decompositions. At Iwahori level the
toroidal boundary before the vertical blow-up is a relative
normal-crossing divisor \cite[Theorem 3.2.7.1]{Stroh},
\cite[Remark 4.1.2]{BP}. We need only the reduced boundary
ideal on the generic fibre and the ordinary charts, where
the vertical blow-up is an isomorphism. We may extend this
ideal to a line bundle on $S$, blowing up its coherent
ideal closure if necessary \cite[Lemma 2.1.6 and Remark
4.1.15]{BP}. After such a modification take the schematic
closure of the generic correspondence in the pullback
along the two projections. These models remain flat over
$\Z_p$ and the correspondence is unchanged off $|\Delta_t|$.
All the divisor identities pull back. Write
$\mathcal O(-\partial)$ for the extended line and set
$\mathcal F_h=\omega^\kappa(-\partial-hZ)$.

We check that the normalised correspondence of
\cite[Propositions 4.3.9 and 4.3.11]{BP} off $|\Delta_t|$
respects the cusp twist. At a horizontal prime divisor $E'$
put $c_i=\operatorname{ord}_{E'}p_i^*\partial$. If $c_1>0$
then $c_2\ge1$ since the quasi-isogeny of
\cite[Lemma 4.2.2]{BP} preserves toric rank.
The fundamental class for $p_1$ has order at least $c_1-1$
by the logarithmic differential calculation in
\cite[proof of Proposition 2.7]{FP}.
Indeed, in normal-crossing coordinates the boundary parameters
pull back to $z^{e_j}v_j$ for a local parameter $z$ at $E'$
and units $v_j$, with $\sum e_j=c_1$. In the exterior product
of their differentials at most one term can use $dz$.
The order after the cusp twist is thus at least
$c_1-1+c_2-c_1\ge0$. For $c_1=0$ there is no denominator.
The generic points of the vertical components off $|\Delta_t|$
are in the interior of the ordinary charts by
\cite[Section 3.4.15, Lemma 4.1.7 and Proposition 4.2.4]{BP}.
Here the cusp twist does not change the divisibility of the
local operator. Normality and local freeness give the assertion.

Now apply the extension argument of \cite[Proposition 4.3.13
and Lemma 4.3.14]{BP} to this cuspidal bundle. For $h$ large
we obtain a correspondence
$\Phi_h:p_2^*\mathcal F_h\to p_1^!\mathcal F_h$ on the whole
model. Reduce modulo $p$. Increasing $h$ by
$m$ multiplies this map by the canonical section $\delta^m$
of $\mathcal O(m\Delta_t)$ after identifying the twists.
Off $|\Delta_t|$ its restriction to type $v$ differs from
the local normalisation by a scalar of valuation
\[
 \langle v^{-1}H-H,v_p(t)\rangle.
\]
Indeed the common $-\rho_{\rm BP}$ cancels in the two
normalising characters. The valuation is positive for
$v\ne1$ by strict antidominance of $H$ and strict contraction.
Thus the map is zero there modulo $p$.

Put $P=p_2^*\mathcal F_h$, $E=p_1^!\mathcal F_h$ and
$L=p_2^*\mathcal O(D_+)$. The composite
\[
 \operatorname{fib}(P\xrightarrow{u_2}P\otimes L)
       \longrightarrow P\xrightarrow{\Phi_h}E
\]
vanishes off $|\Delta_t|$, since on the remaining identity
chart $u_2$ is invertible. The fibre is perfect. Localisation
away from $\delta$, as in the proof of
\cite[Proposition 2.3.13]{BP}, therefore kills the composite
already in $E(m\Delta_t)$ for some $m$. Increasing $h$ by
this $m$ and relabelling gives $\Phi_h=\Psi\circ u_2$ by
the exact triangle.

Let $M_r=R\Gamma(S_1,\mathcal F_h(rD_+))$ and let
$i_r:M_r\to M_{r+1}$ multiply by the section of $D_+$.
The maps $\delta^r\Phi_h$ and $\delta^r\Psi$ induce
$T_r:M_r\to M_r$ and $J_r:M_{r+1}\to M_r$. Since
$u_1=\delta u_2$, we have $J_ri_r=T_r$ and
$i_rJ_r=T_{r+1}$. Thus $i_r$ is an isomorphism on ordinary
parts. Taking the filtered colimit gives the comparison on
$U_1$ by \cite[Corollaries 2.3.9 and 2.3.14,
Lemmas 2.4.3--2.4.4]{BP}. For every $s$, proper base change
for $p_1$ and its trace makes restriction equivariant, since
$p_1^{-1}U_s\subseteq p_2^{-1}U_s$. On the identity chart one
trivialises $\mathcal O(-hZ)$ by $p^{3h}$ before reduction.
On $S_s$ and $U_s$ the coefficient bundles are flat over
$\Z/p^s\Z$. The models are flat over the same ring. Thus
\cite[Theorem 2.6.8 and Proposition 2.6.13]{BP} give
perfect ordinary complexes commuting with reduction, using
empty support divisors on the proper model. The cone of
restriction reduces to zero, so derived Nakayama gives
the comparison for every $s$. Taking the inverse limit
and inverting $p$ gives the classical comparison, since
$Z$ is vertical.
On the generic fibre the chosen trivialisation changes
restriction only by a scalar. The comparison therefore
commutes with the spherical Hecke operators away from the
level.

It suffices here to take the ordinary part for this one $t$.
For any strictly contracting $t'$ the same integral construction
gives integral eigenvalues for $T(t')=\nu(t')[It'I]$ on
classical sections \cite[Remark 4.3.19]{BP}. Choose $m$ large
enough that $t^m(t')^{-1}$ is strictly contracting too.
By multiplicativity of translations \cite[Section 4.2]{BP},
\[
      T(t)^m=T(t')\,T(t^m(t')^{-1}).
\]
On each simultaneous character for which $T(t)$ is a unit,
both factors on the right are therefore units.

The same compactifications suffice for the tower in the
proof of \cite[Theorem 5.1.4]{BP}. Indeed, take the cofinal
decomposable levels contained in the identity Igusa level
of \cite[Lemma 4.1.7 and Proposition 4.2.4]{BP}. At each
thickness the forgetful maps on the spaces and on the
correspondences are proper. For the same cones the quotients
are finite over the ordinary base by
\cite[Section 3.4.15 and Proposition 3.4.16]{BP}, and cone
refinements are proper. Apply \cite[Lemma 2.1.34]{BP}.
Explicitly, take the graph closure for the finer space and
then the graph closure for its correspondence, including
both maps to the finer compactification. Properness recovers
the original opens over the corresponding opens downstairs.
The relation $u_1^N=c\delta u_2^{N+1}$ pulls back, so strict
expansion persists at these levels.

Now apply \cite[Theorem 5.3.5 and Remark 5.4.3]{BP} at the
character $-\nu$. Averaging over the tame deck group commutes
with specialisation in characteristic zero, so we take the
level-one summand as in \cite[Remark 8.3.1]{AIP}.
By \cite[Lemma 5.4.1 and Proposition 5.6.3]{BP} the cuspidal
complex is perfect with amplitude $[0,0]$ for the identity.
Thus on an affinoid neighbourhood of the target the resulting
module $M_{\rm ord}$ is finite projective. Let $C$ be the
image on it of the spherical Hecke algebra away from $3,p$,
including the weight algebra. Thus $C$ is finite over the
weight algebra.
If the algebra has $d_0$ module generators, its fibre at
an integral weight rational over the fixed base field has
dimension at most $d_0$. Each character field is a quotient
of this fibre, so its full extension degree, including the
ramification index, is at most $d_0$. Only finitely many
extensions of bounded degree occur in a fixed algebraic
closure of a $p$-adic field. In their compositum the values
of finitely many integral generators are bounded. Passing to
a subsequence gives a limiting character at the target weight.

The finite faithful $C$-module $M_{\rm ord}$ has nonzero
localisation at the maximal ideal of this character.
Nakayama's lemma gives a nonzero local summand in the
weight fibre after a splitting extension. Apply successive
powers of the radical of the local Hecke algebra to this
summand. Every nonzero vector in the last nonzero image is
an eigenvector for the limiting character. Degree-zero
cuspidal control gives a holomorphic cusp eigenform.
At $\ell\ne3,p$ keep the central exponent $W_i-3$ in the
finite part. The arithmetic spin normalisation rescales
the variable by the fixed factor $\ell^{3/2}$. We may
therefore pass to the limit without choosing a square
root that depends on the weight.

Repeating the construction at principal tame level four on
a further subsequence gives convergence also at $3$. Now
fix prescribed limits outside the finite set $S$ in the
lemma. For each of infinitely many auxiliary primes $r\ge3$
outside $S$, use principal tame level $r$ in the same
argument. After descent the resulting ordinary eigensystem
realises the prescribed limits outside $S\cup\{r\}$.
In its eigenspace choose a simultaneous eigenvector for
the remaining spherical operators and the commuting ordinary
translations at $p$. Projection to a nonzero cuspidal
summand preserves this character. The target space of tame
level one and Iwahori level at $p$ is finite dimensional,
so it admits only finitely many such systems. One occurs
for two different $r$ and hence realises all the limits
outside $S$.

At $p$ there is no such continuity argument.
For example, the leading coefficient $p^{2(A_i+B_i)}$
tends to zero $p$-adically when $A_i+B_i$ tends to infinity,
whereas its value at a spherical target is $p^{2w}$.

At the target choose a simultaneous translation eigenvector
$v$ in the ordinary part of the limiting system. It has
nonzero image in the unipotent coinvariants. Indeed, take
$t$ strictly contracting. If this image were zero,
we could write $v=\sum_j(\pi(u_j)-1)v_j$ with $u_j\in U$.
For large $n$ the group $t^{-n}U_0t^n$ contains every $u_j$,
so averaging over it kills $v$. The coset formula gives
\[
 [It^n I]v=\delta_B(t)^{-n}\pi(t^n)
       \operatorname{av}_{t^{-n}U_0t^n}v=0,
\]
contrary to the nonzero translation eigenvalue. Contracting
translations generate the cocharacter lattice as a group,
since every cocharacter is a difference of two sufficiently
dominant ones. Hence they determine the full character, which
is unramified because $I$ contains the compact torus. In the
normalised Jacquet module it occurs as a quotient of its
generalised character space. Frobenius
reciprocity embeds the local constituent into the corresponding
normalised induction. In the two derived coordinates we have
\[
          v_p(\xi_{\rm n})+\rho_{\rm BP}=-\nu,\qquad
          v_p(\xi_{\rm n})=(a,b).
\]
With the central shift fixed by the multiplier, the spin
valuations are
\[
               \left\{\frac{w\pm a\pm b}{2}\right\}
                          =\{0,a,b,w\},
\]
where the signs vary independently.

The absolute values of the valuations in the
reducibility tests are $a,b,b-a,a+b$. For $a\ge2$ all exceed
one since $b-a\ge3$. Thus neither inducing character in the
derived coordinates has order two, and the forbidden norm
ratios cannot occur. By \cite[Theorem 2.1]{Sorensen} the
normalised induction is irreducible. The embedding above is
then an isomorphism, and the unramified induction has a
hyperspecial fixed vector. Its holomorphic infinity type is
unchanged. For $a=1$ the first valuation is one and we retain
only the Iwahori conclusion.
\end{proof}

\begin{theorem}\label{thm:splitlarge}
Let $a\ge2$ and $M^{\ssr}=1+\kk(w)$ with $p>n$, and assume geometric
reciprocity \cite{gln}. If there exists a nonsplit short
extension $M_x$ of $\kk(w)$ by $1$, unramified outside $p$,
with $H^1_{\FL}(\Q,M_x(-b))\ne0$ or, more generally, if
either criterion of Proposition~\ref{prop:ranktwofree} holds with
$r_w>0$, then \eqref{eq:harder} holds.
\end{theorem}
\begin{proof}
The lattice lemma applied to the elliptic representation
gives $r_w>0$. If $w=p-2$, a short extension in this
direction splits locally and gives an everywhere unramified
$\overline\omega$-class over $\Q(\mu_p)$. The $\overline\omega$-part of the
cyclotomic class group vanishes. Equivalently, the Kummer
classes over $\Z[1/p]$ are generated by $p$ and restrict
injectively at $p$. Hence $w\le p-4$.

Apply Propositions~\ref{prop:ranktwofree}
and~\ref{prop:irrgeneric} to a sequence given by
Lemma~\ref{lem:genericvan}. Reciprocity and the level-one
holomorphic packet give Siegel cusp systems at these weights.
At $p$ their crystalline flags give the four spin slopes.
The Jacquet calculation in Lemma~\ref{lem:BP} gives Borel
ordinarity and then a full-level system at the target weight.

At primes away from $p$ the residual semisimple polynomial
is constant along the sequence, since the weight exponents
are fixed modulo $p-1$. Using a common place above $p$ gives
the congruence in the limit at good primes. Chebotarev and
the attached representations extend it to every prime away
from $p$. For the spinor $L$-polynomial at $p$ apply the short
comparison of Section~\ref{sec:outline}.
\end{proof}

\section{Ordinary deformations and the unit root at the boundary}
\label{sec:wall}

Assume $a=1$, $b=w-1$ and $w\le p-4$, allowing finite extensions of the
coefficient ring throughout the remainder of the split case. We now
permit all extensions in the positive ordinary direction of gap one at
$p$. At the target weights these extensions can have nonzero
monodromy. We compute their contribution to the length formula.

\subsection{The ordinary deformation problem}

Let $\Lambda$ be a two-variable power series ring over $\OO$.
Take the universal characters
\[
 \delta_1,\delta_2:\Gal_\Q\longrightarrow\Lambda^\times
\]
factoring through $\omega$ with tame parts
$\widetilde\omega,\widetilde\omega^b$, respectively.
Their values on a fixed generator of $1+p\Z_p$, less one,
are the two variables of $\Lambda$. Prescribe multiplier
$\delta_1\delta_2$ and ordinary inertial characters, in
increasing order of labels,
\[
                    1,\ \delta_1,\ \delta_2,\ \delta_1\delta_2.
\]
Let $\mathscr R$ be the full ordinary slice over $\Lambda$
with the tame generator diagonalised. At a specialisation
$(\delta_1,\delta_2)=(\omega^A,\omega^B)$ write $D=B-A$ as before.
Denote the specialisation at $(1,b)$ by $R$. For the gap-one
roots only, we now write $r_a,s_a$ for the dimensions with
the ordinary conditions just specified. In particular the
condition defining $s_a$ at $p$ is full. The finite flat
condition would exclude the Kummer class of $p$.

\begin{lemma}\label{lem:ordinarywall}
The invariant algebra of $\mathscr R$ is finite over $\Lambda$, and the
equation table of Proposition~\ref{prop:ranktwofree} holds over
$\Lambda$ with $r_a=0$, $s_a=1$ for $a=1$.
\end{lemma}
\begin{proof}
Only the roots of gap one require a new calculation. In the
order $0,1,b,w$ the frame weights are $e_1,e_2,-e_2,-e_1$.
Thus the positive ordinary direction $0\to1$ and its
symplectic partner $b\to w$ form one root space, of torus
weight $-\beta_a=e_2-e_1$ and coefficient $\kk(1)$.
Its local tangent space is the two-dimensional space
$H^1(\Q_p,\kk(1))$.
Globally the Kummer class of $p$ spans the tangent space
and $H^2(\GG,\kk(1))=0$ by the Brauer sequence. For the
opposite root the local condition is zero. To see that
$H^1(\GG,\kk(2))=0$, restrict to $\Q(\mu_p)$ and take
the $\overline\omega^{-1}$-part of the Kummer sequence.
Descent is exact since $p\nmid p-1$. The valuation at the
unique prime above $p$ contributes only to the trivial
character. For a unit $u$, the quotient $u/\overline u$
is a root of unity by Kronecker's theorem. Thus the only
odd character of the units modulo $p$ is $\overline\omega$,
distinct from $\overline\omega^{-1}$ since $p>3$.
The required class group part vanishes by Herbrand's
theorem for $B_2$. The Euler characteristic then
gives $H^2(\GG,\kk(2))=0$. Duality gives zero tangent and
obstruction spaces for the opposite root.

The local problem can be singular in the first root, so
we explain why its obstruction group is the global $H^2$.
A local Borel reduction with prescribed inertia on its torus
uses the full local cochain complex for this root, including
degree two. Over a small extension lift the unramified diagonal
characters and take arbitrary triangular cochains above
the local representation. Retain their multiplication
defects in the simple root. The global defect, the local
triangular defects and the differences on restriction form
a cocycle in the mapping fibre. If it is a coboundary, the
corresponding changes of cochains and identifications give
a lift. On this root the map of local complexes is the
identity, so its two copies cancel and leave the global
complex.

All other positive roots have vanishing local degree two.
The diagonal unramified condition is smooth. The opposite
roots have zero local condition with the local identification
of frames. The equivariant presentation argument now gives
the stated table relative to $\Lambda$, since the diagonal
lifts over the two weight variables. The same equations
specialise at every weight.

For finiteness it suffices to work modulo the maximal ideal
of $\Lambda$. Allowing every extension in gap one changes
the ordinary flag arguments of Sections~\ref{sec:quartic}
and \ref{sec:induced} in three places.
\begin{enumerate}
\item We need an upper ramification bound independent of
the truncation of an ordinary arc. A fixed extension kills
the tame characters. Inertia then acts through an upper
unipotent group in characteristic $p$, of nilpotency class
at most three and exponent $p$ since $p>4$. The successive
quotients of the lower central series are elementary
abelian, of possibly unbounded rank.

Suppose a finite Galois extension of $\Q_p$ of ramification
index $e$ has no upper ramification above $u\ge0$. Over it,
a totally ramified cyclic extension of degree $p$ with break
$t$ and uniformiser $\pi$ has different exponent
\[
 (p-1)(t+1)=v_\pi(P'(\pi))\le pe+p-1,
\]
where $P$ is the Eisenstein polynomial of $\pi$. Indeed, the
nonzero terms of $P'(\pi)$ have distinct valuations modulo
$p$, and $p\pi^{p-1}$ has valuation $pe+p-1$. Hence
$t\le pe/(p-1)$. Compatibility of upper numbering with
quotients gives the same bound for elementary abelian
extensions. The inverse Herbrand function of the first
extension has slope $e$ beyond $u$, so the next upper break
over $\Q_p$ is at most $u+p/(p-1)$.
In each finite quotient start with the maximal unramified
extension and the bounded tame part, then apply this estimate
at most three times. The resulting bound suffices for the
virtual abelianity and one-dimensional arguments. Pan's
theorem still applies to an odd two-dimensional constituent.
An even one has no gap of one and has the flag of
Lemma~\ref{lem:evenranktwo}. For any stable lattice the
intersection with the higher ordinary line is saturated.
Its reduction still has the higher inertia character. Thus
a residual extension with the lower character as submodule
splits locally, also in the case $h=m$ of that lemma.
\item At weights $(1,b)$ write the first simple-root ratio as
$\omega\psi$, with $\psi$ unramified. On the characteristic-$p$
arc the ratio is $\overline\omega\,\overline\psi$. Suppose
first that $\overline\psi$ is nontrivial there. Let $A_0$ be
the valuation ring of the arc, $s$ its uniformiser and
$L=A_0(\overline\omega\,\overline\psi)$. Put
$c=v_s(\overline\psi(\Frob_p)-1)<\infty$ and $L_n=L/s^nL$.
Then $L_n$ has no invariants. Its Tate dual has invariants
of length $\min(n,c)$, since the dual unramified parameter
acts by $\overline\psi(\Frob_p)^{-1}$. Local duality and
the finite Euler characteristic formula give
\[
       \len_{A_0}H^1(\Q_p,L_n)=n+\min(n,c).
\]
Here $A_0/s^n$ is self-dual over $\F_p$ by taking the
residue-field trace of the coefficient of $s^{n-1}$.

The inverse limit $H^1(\Q_p,L)$ is compact, and the
$s^n$-sequence shows that it is torsion-free with quotient
modulo $s^n$ injecting into $H^1(\Q_p,L_n)$. Compact
Nakayama makes it finite free. The length bound for all
$n$ gives rank at most one. The finite-flat extension
module is free of rank one, and its generator has nonzero
reduction by full faithfulness of short modules. It is
therefore primitive, so the two modules coincide. The
other roots lift smoothly. The ordinary chart with this
finite-flat condition agrees with the short chart, since
the ordinary filtration gives an inclusion of smooth
subfunctors of the same tangent dimension. Coefficient
substitution preserves this finite-flat condition by the
short calculation of Section~\ref{sec:finite}.

If $\overline\psi=1$ along the arc, fix $\psi=1$ in mixed
characteristic. We lose one unramified diagonal parameter
and replace one finite-flat parameter by the two Kummer
parameters of $H^1(\Q_p,\Z_p(1))$. The other roots have
vanishing degree two, so this chart is again smooth and
balanced. After an unramified twist the quotient on labels
$0,1$ is an extension of the trivial character by $\omega$,
hence semistable by Kummer theory. Its multiplier-dual,
the submodule on labels $b,w$, is semistable too. The Hom
space $V$ for extensions between these blocks is semistable
with all weights at least $d\ge3$. Hence $H^0(\Q_p,V)$
and $H^0(\Q_p,V^\vee(1))$ vanish, and the quotient by
$\operatorname{Fil}^0$ has the full de Rham dimension.
The Bloch--Kato dimension formula and the local Euler
characteristic give
\[
 \dim H^1_f(\Q_p,V)=\dim V=\dim H^1(\Q_p,V).
\]
Every extension therefore splits over $B_{\rm cris}$,
hence over $B_{\rm st}$. Since both blocks are semistable,
the extension is semistable as well.
In Corollary~\ref{cor:boundedarc} we can now use fixed
Iwahori level at $p$. The compact subgroup still preserves
the integral coefficient lattice and the correspondences
in Lemma~\ref{lem:heckebound} are away from $p$.
\item The sole possible quadratic induction has $m=b$ even.
In the real quadratic argument the quotient with labels
$0,1$ over $\Q_p$ may fail to be finite flat. If the
unramified factor of the ratio is nontrivial on the arc,
the rank-one argument in (2) gives the chart of
Section~\ref{sec:induced}. Otherwise fix the ratio to be
$\omega$ and replace the unramified parameter and two extension
parameters by all three Kummer parameters over $F_p$.
This gives a balanced semistable chart, with fixed Iwahori
level at $p$ on $\GL_2/F$. In both Kummer charts the
unramified factor is fixed to one and all extension classes
are allowed. Thus substitution preserves the entire local
condition, also over $F_p$ and for infinitesimal variations.
\end{enumerate}
On the fixed residual weight fibre the inertia projectors
still have constant coefficients. As in the proof of
Corollary~\ref{cor:fourfinite}, a varying invariant monomial
would give a varying trace. The preceding arguments exclude
this, so the invariant algebra is finite modulo the maximal
ideal of $\Lambda$. Completeness gives finiteness over $\Lambda$.
\end{proof}

\subsection{A determinant for the second torus coordinate}

Work now in weight $\xi=2e_1$. At the target, restrict to the
$(0,w)$-plane slice $R^w$ or the $(1,b)$-plane slice by setting
the other variables to zero. Equations of a different root
weight then vanish. For $i\in\{w,d\}$, write the positive
equations of that plane as a square matrix times its positive
variables. Denote its determinant by $C_i$, taking an empty
determinant to be one. Thus $C_d(0)$ is the determinant of the
linear upper-corner matrix at the split character pair.

Choose the equations so that modulo the mixed variables
the two lists of plane equations lift separately. We justify
this choice in the proof of Proposition~\ref{prop:unitbound},
where we evaluate the determinant on the two planes.
Let $x_+$ be the column of variables of strictly positive
second coordinate. By Lemma~\ref{lem:ordinarywall} there are
equally many equations of strictly positive second coordinate.
Factoring a positive variable from each monomial writes
these equations as $B_+x_+$, where each entry of $B_+$ has
weight equal to its row weight minus its column weight.
Put $C_+=\det B_+$. The extra row at
$\beta_b$ and missing row at $-\beta_a$ give $\operatorname{wt}(C_+)=\xi$,
and the adjugate identity gives $C_+x_+=0$ in the quotient.

\begin{proposition}\label{prop:wallfree}
The module $\mathscr R_\xi$ is finite free over $\Lambda$ and commutes
with weight specialisations. At the target, the map
\begin{equation}\label{eq:gysin}
              R^w_0/\OO C_w\ \longrightarrow\ R_\xi,
                         \qquad h\longmapsto C_+\,h
\end{equation}
(lifting $h$ in the $w$-plane variables) is injective with saturated
image. Over the fraction field, its image is precisely the part
supported at points with a cuspidal $(0,w)$-plane and two characters on
$1,b$.
\end{proposition}
\begin{proof}
In the special fibre use the support diagram of
Proposition~\ref{prop:ranktwofree}. In the same order of
rays, the values of $h\cdot(\xi-S_h)$ are
\[
                         1,\ 1,\ 0,\ 2,\ 0,\ 2,\ 4,\ 2.
\]
At $(1,1)$ the remaining neutral weight is $\beta_a$.
It cannot occur, since there are no positive $a$-variables
or equations and only one negative $a$-variable. At $(0,1)$
we have $S_h=\xi$ and the degree does not change. The term
is the Koszul complex of the $w$-plane in weight zero. In
the intervening sector the shift is $\xi$, the degree again
does not change and there are no neutral variables. Thus
the sector contributes one copy of the field in horizontal
degree $-1$. The disk contributes only in total degrees
at least zero.

We compute the boundary map from this sector. Suppose a
square system of positive equations has the form $f=Bx$
in the corresponding positive variables. Forgetting supports
takes the top local cohomology class
\[
              \frac{\bigwedge_i e_{f_i}}{\prod_i x_i}
\]
to $\det B$ in the quotient, up to orientation. Here $e_{f_i}$
is the Koszul basis vector of the equation $f_i$. Indeed,
$B$ gives a chain map $K(f)\to K(x)$. Dualising with the
volume forms gives $K(x)\to K(f)$, the identity in top
exterior degree and multiplication by $\det B$ in degree
zero. The corresponding class for $x$ maps to one by the
coordinate \v Cech calculation. Tensoring with the Koszul
complexes of the other equations preserves this comparison.

The order of the two support maps matters here. Let $I$
be generated by $x_+$ and $J$ by the positive $w$-plane
variables. The intervening sector has ideal $I+J$.
Use the tensor product of the two coordinate \v Cech
complexes to write the maps as
\[
 R\Gamma_{I+J}K^\bullet
 \simeq R\Gamma_J R\Gamma_I K^\bullet
 \longrightarrow R\Gamma_I K^\bullet
 \longrightarrow K^\bullet .
\]
Take top $I$-local cohomology first. Inverting generators
of $J$ leaves the second coordinate unchanged. Equality
in that coordinate forces exponent $-1$ on every variable
of strictly positive second coordinate and zero on every
one of negative second coordinate. Among the nonneutral
Koszul factors precisely the positive ones occur. Every
mixed monomial in a neutral equation contains a generator
of $I$, so it kills the top fraction. The remaining
differential uses the equations restricted to the $w$-plane.
Only at this stage do we factor its positive equations
through the generators of $J$.

Forgetting $J$-support therefore gives $C_w$ in the neutral
quotient. Forgetting $I$-support uses the full equations
$f_+=B_+x_+$ and multiplies by $C_+$. Thus the composite
takes the sector class to $\pm C_+C_w$.

In the weight-zero complex for one plane, positive support
contributes one copy of the field in degree zero and negative
support contributes nothing. The term at the origin starts
in degree zero after the shift by one. Hence the support
sequence injects the field into the weight-zero quotient
as the span of $C_w$. Reduction of this Koszul complex gives
freeness of the one-plane invariant algebra over $\OO$ and
primitivity of $C_w$. Its invariant multiples are scalar
multiples because it kills the positive variables.

Thus in the two-dimensional diagram the only negative term
in cohomology maps injectively to the ray term. A further
differential into the ray in degree zero would have to
start in total degree $-1$ in the disk, which is impossible.
We obtain vanishing of negative cohomology and an injection
of the neutral weight-zero quotient modulo $C_w$ into the
weight-$\xi$ quotient in the special fibre.

The same comparison applies over $\OO$. Every monomial
of second coordinate zero that involves a variable with
nonzero second coordinate contains a generator of $I$.
Thus a lifted neutral equation differs from its restriction
by a term in $I$, which $C_+$ kills by the adjugate identity.
This proves independence of the lift of $h$ modulo the
restricted equations. Forgetting supports in the opposite
order through the other equality ray gives zero, since that
ray has no term of weight $\xi$ even over $\OO$. Hence
$C_+C_w=0$ and \eqref{eq:gysin} is well defined.

To prove freeness over $\Lambda$ lift successively through
its three regular parameters. In each Koszul term the
ambient module of a fixed weight is a product of copies of
the base indexed by monomials. Reduction is therefore exact
term by term. At each step Koszul cohomology is finite over
the ambient Noetherian power series ring and annihilated by
the equations. A homogeneous basis modulo its maximal ideal
lifts to homogeneous generators by taking the corresponding
weight components and applying Nakayama's lemma. In any
fixed weight, the monomial argument of
Proposition~\ref{prop:ranktwofree} now gives finiteness over
the invariant quotient, hence over the current base.

By the long exact sequence and Nakayama's lemma the negative
cohomology continues to vanish and multiplication by the
parameter is injective on degree zero. The three parameters
therefore form a regular sequence on the finite module,
which is consequently free over the regular base. Projection
onto the monomials of a given weight commutes with each
specialisation. In particular the target $R_\xi$ of
\eqref{eq:gysin} is free over $\OO$. The source is free by
primitivity of $C_w$ in $R^w_0$. Since the map is injective
on reduction, a minor of full column rank is a unit.
Consequently it is injective with saturated image over $\OO$.

We next identify the rational image. The semisimple points
on the $w$-plane are the split point and ordinary elliptic
cusp points. At the split point the Tate calculation allows
only the negative root in the tangent space. Its invariant
local algebra is therefore a field by the weight-zero
case of the detection argument in
Proposition~\ref{prop:irrgeneric}. At a cuspidal point the
adjoint Selmer group vanishes by \cite{NT}, leaving only
a change of frame in the slice tangent space. Fix a nonzero
active coordinate to its value by taking a square root with
constant term one in the completed local ring. The transverse
tangent space vanishes, so Nakayama's lemma identifies the
transverse ring with the coefficient field. Invariant
elements are constant along the frame change. Detection
in weight zero now gives a product of fields after a
splitting extension, with $C_w$ supported only at the split
point. Thus the dimension
of the source of \eqref{eq:gysin} equals the number of
geometric cuspidal points on the $w$-plane.

At each such point with the two other characters split,
the mixed tangent classes are ordinary. We check that these
classes are crystalline. In gap one the local ratio is
$\omega$ times an unramified character whose Frobenius value
is the unit root of the elliptic form or its inverse. Purity
excludes the value one. All other positive gaps exceed one.

View the fixed-weight ordinary deformation over the dual
numbers as a representation over the coefficient field.
Its equal-weight graded pieces are unramified after untwisting.
Build the ordinary filtration from the largest weight down.
At each step let $H$ be the Hom from the new graded piece
to the higher steps already constructed. By induction $H$
is crystalline with strictly positive weights. The gap-one
calculation shows that $H^0(\Q_p,H^\vee(1))=0$, since none
of its graded characters is trivial. Local duality and the
Euler characteristic formula give
\[
        \dim H^1(\Q_p,H)=\dim H=\dim H^1_f(\Q_p,H),
\]
where the second equality is the crystalline dimension
formula. The extension at this step is therefore crystalline.
This proves the assertion for the ordinary tangent classes.
The two mixed twists are noncentral and critical, so
\cite[Theorem 14.2(1)]{Kato} kills their Selmer groups. Only the
negative $d$ direction remains transverse to the orbit.

The weight $\xi$ is trivial on the second torus, which
stabilises the point. Fix a nonzero active $w$-coordinate
by the first torus, extracting a square root with prescribed
constant term in the completed local ring. Equivariant
lifts of a cotangent basis present the resulting transverse
ring as a quotient of a power series ring in variables of
strictly negative second weight. Its weight-zero part for
the second torus consists of scalars. A monomial in active
$w$-coordinates supplies the required first weight. A
homogeneous element is determined along the frame change
by its restriction to the transverse ring. Detection in
the quotients $Q_j$ of Proposition~\ref{prop:irrgeneric}
therefore gives exactly one dimension on the entire local
factor.

Finally $C_+$ kills the positive variables for the second
torus. Its image vanishes wherever one of these is active.
At the four characters there is no positive first-coordinate
tangent, since the extra Kummer direction has weight
$-\beta_a$. The dimension count proves the assertion.
\end{proof}

\subsection{Excluding the inner cuspidal plane}
\label{sec:walllength}

We first exclude support of $R_\xi$ on the inner cuspidal
plane. This will allow us to bound the ordinary Selmer group
when no level-one Siegel congruence exists.

\begin{lemma}\label{lem:noEonly}
At boundary weights $(1,b)$, $R_\xi$ has no characteristic-zero support
at a point consisting of a cuspidal $(1,b)$-plane and two characters of
weights $0,w$.
\end{lemma}
\begin{proof}
In this weight space an isotropic irreducible pair would
require an elliptic representation of weights $0,A$ with
residual characters $1,\overline\omega$, since the even gap $B$ is
impossible for an elliptic form. A stable lattice would give
a nonsplit extension of $\overline\omega$ by $1$ split locally by the
ordinary flag. Its class vanishes as in
Lemma~\ref{lem:ordinarywall}. This excludes isotropic pairs
both at classical weights $A\ge2$ and at $A=1$ with the
unrestricted ordinary condition.

It therefore suffices to use (1) of Lemma~\ref{lem:genericvan}.
Fix $D=d$ and take $A\ge2$ tending $p$-adically to one,
with $B=A+d$. All but finitely many of these pairs satisfy
(1), since its proof uses only the fixed list of forms at
$d$ and applies on this residue class. At these characteristic-zero
points all gaps are at least two, so the ordinary tangent
calculation of Proposition~\ref{prop:irrgeneric} applies
despite the singular residual condition. The first torus
coordinate excludes both a lone inner cuspidal plane and
the four characters from the support of weight $\xi$.

Every point of support at the target is a limit of points
of support at these nearby weights, after passage to a
subsequence. Consider the image of the finite
invariant algebra in
$\mathrm{End}_\Lambda(\mathscr R_\xi)$. After extending
scalars, separate the points of its Artinian fibre by one
element. On a sufficiently small affinoid neighbourhood of
the target, Hensel factorisation of the characteristic
polynomial on the free module separates its distinct roots
into different factors. The resulting idempotents lift those
of the fibre. The summand for the chosen point is nonzero
and locally free, so its support is nonempty at nearby
weights. As in Lemma~\ref{lem:BP}, a subsequence converges
to the chosen point, in particular on invariant traces.

Pass to a subsequence on which either a cuspidal plane of
weights $0,A+B$ occurs throughout or every point is absolutely
irreducible. In the first case the compactness and lattice
argument for $O_i\to O_0$ in Lemma~\ref{lem:genericvan}
applies to $A_i+B_i\to w$. The limit retains a cuspidal
$0,w$ plane and cannot have two separate characters there.

In the second case reciprocity and the holomorphic packet
give Siegel cusp systems. The crystalline flags give the
ordinary refinements by the Jacquet calculation of
Lemma~\ref{lem:BP}. Applying the lemma gives a classical
cuspidal system with the limiting spin traces
in algebraic normalisation. Continuity of the traces of
powers gives the entire spinor $L$-polynomials. We exclude the
proposed inner plane using just the spherical Hecke operator
at a good prime $\ell$. Put $K_\ell=\GSp_2(\Z_\ell)$.
In the unitary normalisation the operator
\[
 [K_\ell\operatorname{diag}(\ell,\ell,1,1)K_\ell]
\]
has norm at most $(\ell+1)(\ell^2+1)$. Indeed, the right
cosets correspond to Lagrangian planes in $\F_\ell^4$.
Each line lies in $\ell+1$ such planes and each plane
contains $\ell+1$ lines. Each coset representative acts
unitarily. By \cite[Section 2.4.7, (2.4.8)]{BCGP} its
Hecke eigenvalue is $\ell^{3/2}$ times the unitary spin
trace. Thus the arithmetic spin trace has absolute value
at most
\[
             \ell^{(w-3)/2}(\ell+1)(\ell^2+1).
\]
At the proposed point the trace equals
$1+\ell^w+\ell\,a(\ell;Q)$ for a primitive elliptic form
$Q$ of weight $d+1=w-1$. By \cite[Theorem 8.2]{Deligne},
$|\ell\,a(\ell;Q)|\le2\ell^{w/2}$. This contradicts the
bound for sufficiently large $\ell$, since $w>3$.
Thus neither limit can occur.
\end{proof}

\subsection{The ordinary Selmer group and the unit root}

In $R$, let $1+g\in R_0$ be the value at $\Frob_p^{-1}$ of the
unramified part of the ordinary character on label $1$ divided by that
on label $0$. The multiplier gives the same ratio on labels $w,b$.

Fix a primitive
level-one elliptic cusp form $f$ with the prescribed residual semisimplification
and ordinary unit root $\alpha_f$. By Ribet's lemma choose an arithmetic lattice $T_f^\vee$
with nonsplit reduction
\[
                         0\longrightarrow1
             \longrightarrow \overline{T_f^\vee}
             \longrightarrow\kk(w)\longrightarrow0 .
\]
Put
\[
 T=T_f^\vee(-b),\quad V=T\otimes_{\OO}K_\frakP,
 \qquad \mathcal D=V/T,\qquad
  \mathcal D'=T^\vee(1)\otimes_{\OO}(K_\frakP/\OO).
\]
At $p$ let $\psi_f$ be unramified with
$\psi_f(\Frob_p^{-1})=\alpha_f$. The line
$V^+=\omega\psi_f^{-1}$ in $V$ has quotient $\omega^{-b}\psi_f$.
Denote the induced sequence by
\[
         0\longrightarrow\mathcal D^+\longrightarrow\mathcal D
                \longrightarrow\mathcal D^-\longrightarrow0.
\]
We define $\Sel_{\rm ord}(\mathcal D)$ by unramifiedness
away from $p$ and zero projection at $p$ to
$H^1(\Q_p,\mathcal D^-)$.

\begin{proposition}\label{prop:unitbound}
If no degree-two Siegel Hecke cusp eigenform of level one
satisfies the Harder-type congruence for this residual
system at $a=1$, then
\[
               \len_\OO\Sel_{\rm ord}(\mathcal D)
                              \le v_\varpi(\alpha_f-1).
\]
\end{proposition}
\begin{proof}
We first show that $g$ annihilates the part of $R_\xi[1/p]$
at every absolutely irreducible invariant point, including
nilpotents. Lemma~\ref{lem:ordinarywall} gives semistability
at $p$. If the representation were crystalline, reciprocity
and the packet argument would give the required full-level
form. At least one gap-one block must be noncrystalline,
since all extensions between the two blocks have gaps at
least three. By the dimension formula, a ratio of $\omega$
times a nontrivial unramified character admits only crystalline
extensions. The two gap-one ratios agree, so $g=0$ at the point.

We prove the same vanishing on the formal neighbourhood.
Take a small extension $A'\twoheadrightarrow A$ of local
Artin algebras in this weight fibre, with kernel $I$ killed
by the maximal ideal. Suppose by induction that the ratio
over $A$ is $\omega$. Over $A'$ it has the form
$\omega(1+\eta)$ with $\eta$ an unramified additive
character valued in $I$. At fixed ratio $\omega$ the
two Kummer coordinates lift freely. If $z$ is the
noncrystalline class at the residue field point, changing
the ratio changes the cocycle differential on $(s,t)$ by
$\eta(s)\omega(s)z(t)$, because the maximal ideal kills
$I$. Thus the existence of the given lift forces
$\eta\cup z=0$ in $H^2(\Q_p,I(1))$. Under local duality
this cup product is, up to sign, the Frobenius value of
$\eta$ times the valuation of the Kummer class. The latter
is nonzero, so $\eta=0$ at every step. In
particular $g$ vanishes in all the rings $Q_j$ constructed
in Proposition~\ref{prop:irrgeneric} for this weight. Hence
$eg=0$ in the local factor of $R_0[1/p]$ and $g$ annihilates
$eR_\xi[1/p]$. This only uses lifts from the graded algebra.

At a point with two cuspidal planes both planes are
crystalline, since their gaps exceed one. In a mixed
direction a gap-one ratio with trivial unramified part
would force the two unit roots to agree, contrary to their
distinct complex absolute values. Applying the filtration
argument in the proof of Proposition~\ref{prop:wallfree}
shows that every mixed ordinary tangent class is crystalline.
Lemma~\ref{lem:bf} therefore rules out mixed deformations.
The adjoint Selmer groups vanish by
\cite{NT}. Fix one nonzero active coordinate of each of
the weights $\pm2e_1$ and $\pm2e_2$, choosing one sign
in each plane. The two frame changes exist in the completed
local ring by taking square roots with constant term one.
The transverse tangent space is zero, so the transverse
ring is the coefficient field by Nakayama's lemma. Invariants
are constant along both frame changes. Detection in weight
zero gives the same conclusion for the whole local factor
of the invariant algebra.

Lift $C_d$ homogeneously in the variables of the $d$-plane.
It vanishes here by the adjugate identity, since a positive
$d$-variable is active. Matrix coordinates in the
slice restrict on a direct sum to the plane coordinates.
After a homogeneous change of parameters we may lift the
determinant from the quotient by the mixed variables.
Lemma~\ref{lem:noEonly} excludes the lone inner plane.
The tangent weights exclude the four characters, and the
ordinary lattice argument excludes the isotropic pair.

It follows that for every positive $w$-plane coordinate $u$,
the element
\[
                             g\,C_d\,u\in R_\xi
\]
is supported rationally on the one-plane locus of
Proposition~\ref{prop:wallfree}. Saturation therefore gives
$g C_d u=C_+h$ for some integral $h\in R^w_0$.

Evaluate at $f$ and the two characters. The nonsplit reduction
in the chosen direction makes at least one $u$ a unit in the
eigenbasis on $T_f^\vee$. Although this value lies outside the
open ball of the slice, we can still evaluate homogeneous
series. Scale the two eigenlines by opposite small rational
powers of a uniformiser to get split reduction. Undo the
scaling on each homogeneous piece according to its weight.
Equivalently, every balanced product has positive valuation
and finitely many monomials generate each weight. All monomials
have integral value on the original lattice.

For uniform convergence, differentiate a degree-$N$ monomial
of weight $\theta$ in a variable of weight $\gamma$. A term
surviving evaluation has $r$ positive and $s$ negative
$w$-plane factors and possibly $z$ factors of weight zero.
Thus
\[
          r+s+z=N-1,\qquad 2(r-s)e_1=\theta-\gamma.
\]
The negative and weight-zero coordinates lie in $\varpi\OO$,
so the term is divisible by $\varpi^{s+z}$. For fixed
$\theta,\gamma$ this exponent tends uniformly to infinity
with $N$. The same argument with $N$ factors and $\gamma=0$
treats the undifferentiated series. Evaluation is therefore
continuous also for square-zero perturbations over a finite
module. Thus
$h$ has integral value, $v_\varpi(u)=0$ and
$v_\varpi(g)=v_\varpi(\alpha_f-1)$.

Only variables with second weight zero can be nonzero here,
so $B_+$ splits into blocks of second weight one and two.
Write $B_f$ for the first block, the linear matrix of the
mixed equations. The second is the linear upper-corner
matrix with determinant $C_d(0)\ne0$ by rational vanishing
for $\omega^{-d}$. Cancelling $C_d(0)$ in the equality above
gives
\[
        C_+(f)=\pm C_d(0)\det B_f,\qquad
       v_\varpi(\alpha_f-1)\ \ge\ v_\varpi(\det B_f).
\]
We justify the use of the same determinant in both places.
Modulo the mixed variables the problem is the product of
the plane problems. In the product ambient ring the two
lists of plane equations generate the kernel. Lift these
equations homogeneously to the full kernel. By right
exactness modulo the maximal ideal a minimal basis in each
root weight downstairs lifts to part of a basis of relations
upstairs. Extend by a basis of the kernel on relation spaces
and pad with zero equations to reach the obstruction counts.
In weight $\beta_d$ the $r_d$ positive plane equations
already have independent linear parts over the fraction
field at the split point by the same Tate vanishing. There
is no room for an extra generator or zero row. This gives
the required upper-corner block when the $w$-plane is fixed
and the other plane split.

It remains to identify the group measured by $\det B_f$.
For a finite coefficient module $I$ regarded as a square-zero
ideal, the solutions of $B_f v=0$ over $I$ give the mixed
upper perturbations of the fixed direct sum. Symplecticity
determines the dual entry, leaving Galois module $T\otimes I$.
At $p$ the ordinary order allows only the map $b\to w$
and its symplectic partner. This is precisely the condition
of zero projection in cohomology to the weight-$-b$ quotient.
To see this on the given lattice, let $t$ be the chosen
tame inertia generator. On $T\otimes I$ the two residual
inertia exponents are $1,-b$, both nonzero modulo $p-1$.
Hence $t-1$ is invertible and every class has a unique
representative vanishing at $t$. If its local projection
is a coboundary, evaluation at $t$ forces the corresponding
zero-cochain to vanish. The projected cocycle is therefore
identically zero, exactly the ordinary flag condition.
Thus the kernel gives the full ordinary Selmer group for
$T\otimes I$.

To check this identification integrally on the nonsplit
lattice, present the slice by matrix entries in the tame
eigenbasis. Take finitely many generators of the extension
of the split residual image by the maximal pro-$p$ quotient
of its kernel. The split image is cyclic of order prime to
$p$. On the kernel the extra residual image of the nonsplit
representation is unipotent, hence a $p$-group. Thus the
representation and its infinitesimal lifts still factor
through this extension.

The relations for the group, symplectic form, ordinary flag,
inertia and frame are homogeneous. Elimination by the formal
inverse function theorem respects their weights. We can
therefore evaluate both the series and their linear terms
on the unscaled lattice. Indeed the bound $s+z$ above is
uniform in all monomials of a fixed weight, as well as
in the indicated first derivatives. At each finite precision
only finitely many degrees can contribute. Evaluation thus
commutes with the coefficientwise limits of group words and
with homogeneous elimination. Equivalently,
rescale the frame and change the lattices of the square-zero
coordinates by their weights. Undoing the conjugacy and the
formal eliminations recovers the original homogeneous linear
equations. Thus the change of lattice introduces no index
in $B_f$.

Taking the direct limit over $I=\OO/\varpi^r$ gives
$\Sel_{\rm ord}(\mathcal D)$. By the critical vanishing
above the square matrix $B_f$ is invertible rationally.
Elementary divisors give kernel length $v_\varpi(\det B_f)$
on the divisible module, proving the bound.
\end{proof}

\begin{lemma}\label{lem:ordinarycorrection}
With the notation above,
\[
 \len_\OO\Sel_{\rm ord}(\mathcal D)
    =\len_\OO H^1_f(\Q,\mathcal D)
          +v_\varpi(\alpha_f-1)-\len_\OO H^0(\Q,\mathcal D').
\]
\end{lemma}
\begin{proof}
Nontrivial residual inertia gives $H^0(\Q_p,\mathcal D^-)=0$,
so the ordinary local condition identifies with
$H^1(\Q_p,\mathcal D^+)$. The rational finite condition
is the image of $H^1(\Q_p,V^+)$, since the line is $\omega$
times a nontrivial unramified character and the quotient has
negative weight. Thus the quotient of the ordinary by the
finite condition is $H^2(\Q_p,T\cap V^+)$. Its dual consists
of the invariants of the unramified quotient of $\mathcal D'$
on which $\Frob_p^{-1}$ acts by $\alpha_f$. Its length is
$v_\varpi(\alpha_f-1)$.

By Poitou--Tate duality the image of the global ordinary
group in this quotient annihilates exactly the localisation
of the integral finite Selmer group for $T^\vee(1)$. Indeed,
the image of the rational finite condition on the divisible
module and the inverse image on the integral dual are exact
annihilators by local duality. By \cite[Theorem 14.2(1)]{Kato}
the rational dual group vanishes. The integral group is
therefore torsion and the connecting map identifies it with
$H^0(\Q,\mathcal D')$. Compatibility of connecting maps with
duality identifies localisation in the quotient pairing
with projection to the unramified quotient. This is injective
because the other line has nontrivial residual inertia.
Subtracting the length of this image gives the formula.
\end{proof}

\begin{corollary}\label{cor:wallBK}
Assume geometric reciprocity as in Section~\ref{sec:breakthroughs}. If
the arithmetic lattice $T_f^\vee$ satisfies
\begin{equation}\label{eq:wallBK}
        \len_\OO H^1_f(\Q,\mathcal D)
          > \len_\OO H^0(\Q,\mathcal D'),
\end{equation}
then the Harder-type congruence holds at $k=3$ for the split character
residual system.
\end{corollary}
\begin{proof}
In the absence of a full-level system, \eqref{eq:wallBK} and
Lemma~\ref{lem:ordinarycorrection} would contradict
Proposition~\ref{prop:unitbound}.
\end{proof}

For $T=T_f(a)\simeq T_f^\vee(-b)$ the difference of lengths
in \eqref{eq:wallBK} occurs in the global formula of
\cite[Proposition 14.16(2)]{Kato}. Its local index is computed
by \cite[Proposition 14.21(1)]{Kato}. We next compare the
difference, including the torsion correction, with the
critical value for the integral periods.

\section{Critical values and the proof of the main theorem}

\subsection{The parabolic lattice at an Eisenstein system}
\label{sec:parabolic}

We now compare critical values and Selmer groups when
$M^{\ssr}=1+\kk(w)$. Ribet's lemma applied to $V_f^\vee$
gives a nonsplit short extension of $\kk(w)$ by $1$, hence
$r_w>0$. If $w=p-2$ its class in $H^1(\GG,\kk(1))$ would
vanish at $p$, since the short extension in this direction
splits locally. But Kummer theory identifies this group with
the line generated by $p$, whose localisation is nonzero.
As $w$ is odd, $w\le p-4$ for all $a$, including $a=1$.
Recall that $m=n-2$. Enlarge the coefficient ring to split
the characteristic-zero Hecke systems.

Let $P_n\subset U_n$ denote parabolic and open cohomology
of $Y(1)$ with coefficients in the sheaf
$\Sym^{m}\mathcal H^1$ of
\cite[Section 4.5]{Kato}. Take the simultaneous generalised
eigenspace for the residual Eisenstein system of weight $n$.
In weight two take the analogous pair $P_2\subset U_2$ on
$Y_1(p)$ with constant coefficients. We use dual Hecke
operators on cohomology, or equivalently the covariant action
on relative paths in Section~\ref{sec:moment}. In weight two
we have $U'_p\equiv1$ and $T'_\ell\equiv1+\ell^w$ for $\ell\ne p$.
On paths $P\mapsto uP$ acts by the lift of $u^m$.

Thus in the convention of \cite[Section 3]{WWE} we take
$\theta=\widetilde\omega^{-m}$. Indeed, their determinant
is $\omega^{-1}\langle-\rangle^{-1}$ and ours in weight two
reduces to $\overline\omega^{m-1}$. The character $\theta$ is primitive
of conductor $p$ and differs from $\widetilde\omega^2$.
The results we use on the modules and the reducibility
ideal require no class group vanishing.

The system of $f$ lies in this component. Away from $p$
this follows from the traces. At $p$ the two distinct short
characters force ordinarity and the unramified quotient
of $V_f^\vee$ has residual Frobenius one. Equivalently the reduced
crystalline filtration has a unit-root constituent, so
$a(p;f)\equiv1$.

All positive Fourier coefficients of the normalised Eisenstein
series thus agree with those of $f$ modulo $\frakp$. Its constant
term $-B_n/(2n)$ also vanishes modulo $\frakp$. If the
difference had nonzero constant expansion, scale it to have
expansion one. By the $q$-expansion principle its $(p-1)$st
power would equal the $n$th power of the Hasse invariant.
At a simple supersingular zero on a fine modular curve the
order of the left side is divisible by $p-1$, whereas that
of the right side is $n$ with $0<n<p-1$. This contradiction
also establishes that the Eisenstein component is nontrivial.

We verify also the non-unit hypothesis in
\cite[Section 1.1]{WWE}. Put $\psi=\widetilde\omega^{-1}\theta
=\widetilde\omega^{-w}$, an odd character distinct from
$\widetilde\omega$. For $K_r=\Q(\mu_{p^{r+1}})$ write
$C_r=\mathrm{Cl}(K_r)[p^\infty]^\psi$. The class giving
$r_w>0$ restricts nontrivially to $K_0$, by the prime-to-$p$
degree, and is split at $p$. It thus gives a nonzero
$\overline\psi$-quotient of the class group by unramified
class field theory. In particular $C_0\ne0$.

Norms $C_{r+1}\to C_r$ are surjective by the argument of
Section~\ref{sec:arith}. Extension of ideals $C_r\to C_{r+1}$
is injective. Indeed, if an ideal becomes principal, a
generator of its extension gives, by taking Galois quotients,
an injection of the capitulation kernel into
\[
 H^1\bigl(\Gal(K_{r+1}/K_r),\mathcal O_{K_{r+1}}^\times\bigr).
\]
The odd part of the $p$-completed units comes from roots of
unity, as in Lemma~\ref{lem:ordinarywall}. The tower is
abelian, so its odd cohomology summand here has only the
possible character $\widetilde\omega$, and the $\psi$-part
vanishes. If $X_\psi=\varprojlim_r C_r$ were finite, the
norms would eventually be isomorphisms. Extension followed
by norm would then give injective multiplication by $p$ on
a nonzero finite $p$-group. Thus $X_\psi(1)$ is infinite.
By the structure theorem a finitely generated torsion module
over $\Z_p[[Y]]$ with unit characteristic series is finite.
Consequently $\xi_\psi$ is a non-unit.

\begin{lemma}\label{lem:fullmoment}
The moment of Section~\ref{sec:moment} induces
isomorphisms
\[
          U_2/\varpi\xrightarrow{\sim}(U_n/\varpi)(m),
 \qquad   P_2/\varpi\xrightarrow{\sim}(P_n/\varpi)(m).
\]
The twists $P_n(m)$ and $U_n(m)$ are the
corresponding integral ordinary specialisations of
the two cohomology modules of \cite[Section 3]{WWE}.
\end{lemma}

\begin{proof}
Consider the permutation sheaf on nonzero vectors in the
geometric $p$-torsion. In the chosen diamond component its
fibre has generators $[v]$ with $[uv]=u^m[v]$. The moment
$[v]\mapsto v^m$ is surjective in degree one by
Section~\ref{sec:moment}. We show that $U'_p$ kills the
image in degree one of its kernel sheaf.

Group the terms of the correspondence on the pointed curve
by the isogeny $\psi$ obtained after forgetting the marked
point. On permutation coefficients the map takes $[v]$ to
$[\psi v]$ for $v\notin\ker\psi$ and to zero otherwise.
Its image lies on the coefficient line supported on
$\psi(\mathcal E[p])$, where the moment is injective.
Applying the moment to the image gives
$\Sym^m\psi$ applied to the original moment,
also for $v\in\ker\psi$ since $m>0$. Thus the kernel sheaf
maps to zero even before the trace from the correspondence.
This gives injectivity on the ordinary part. The other
Hecke correspondences commute directly with the moment.
For open curves the group calculation of
Section~\ref{sec:moment} identifies reduced cohomology
with cohomology of the reduced sheaves.

The boundary of $U_n$ is a free line. At the unique cusp
the coinvariants of the unipotent translation on the symmetric
power are free of rank one, since $1,\ldots,m$ are units.
Surjectivity onto them follows from vanishing of compactly
supported second cohomology, by duality and the absence of
dual invariants modulo $\varpi$. The boundary of $U_2$ on
our component is also a free line by
\cite[Theorem 3.2.1]{WWE} and ordinary control
\cite[Proposition 7.2.1]{KLZ}. Pullback of coefficients and
trace are defined with compact supports, so the moment sends
parabolic classes to parabolic classes. The induced surjection
of one-dimensional boundaries is an isomorphism. Taking
kernels gives the second assertion modulo $\varpi$.

For the integral assertion we control the open and parabolic
modules separately, retaining the boundary line. Cuspidality
of the specialisations alone would only identify the two
modules over the branch fraction field
\cite[Section 13]{KLZ}. Pass to inverse limits on the
pointed curves and specialise at $u\mapsto u^m$ with the
inverse diamond convention of \cite[Proposition 7.2.1]{KLZ}.
Cancel the common Tate twist by one. The map to level one
is the moment followed by trace. Modulo $p^r$ it takes the
trace with the $m$th tensor power of the marked point.
These maps are compatible because the transition sends a
point to its $p$-multiple. Divided and symmetric powers
agree here.

The map respects the Galois action and Hecke operators away
from $p$. Project to the ordinary component at level one.
The two tower modules are finite free on the branch
\cite[Section 3]{WWE}. Their specialisations in weights
two and $n$ therefore have the same respective ranks.
Control in weight two identifies their reductions with
$U_2/\varpi$ and $P_2/\varpi$. The two weight characters
coincide modulo $\varpi$. The reduction of the trace moment
is the preceding map on the marked point of order $p$,
since on level $p^r$ this point is the $p^{r-1}$-multiple
of the marked point. The residual isomorphisms therefore
give the ranks of the two target lattices and surjectivity
by Nakayama. Each integral map is an isomorphism between
free modules of equal rank.
On the cuspidal specialisation $U'_p$ acts by the ordinary
root of the level-one polynomial. On rational eigenspaces
this follows from the two degeneracy maps, or from the
unramified quotient after twisting by one in
\cite[Theorem 7.2.3]{KLZ}. Torsion-freeness gives the
integral identity.
\end{proof}

From now on, let $T_f$ be the image lattice in the cohomological
$f$-eigenquotient of $P_n$. Its dual $T_f^\vee$ is our arithmetic
lattice.

\begin{lemma}\label{lem:direction}
The simultaneous residue eigenspace in
$P_n^-/\varpi$ has dimension one, where the sign
refers to complex conjugation. There is a nonsplit
exact sequence of global modules
\[
        0\longrightarrow1\longrightarrow\overline{T_f^\vee}
                \longrightarrow\kk(w)\longrightarrow0 .
\]
The periods of \cite[Section 2.3]{KT} may be computed using either $T_f$
or the intersection of $P_n$ with the rational $f$-summand, with their
corresponding strongly divisible lattices.
\end{lemma}
\begin{proof}
Let $H$ and $h$ be the ordinary cuspidal cohomology and cuspidal Hecke
algebra over the weight ring $\Lambda_D$ on this component.
By \cite[Theorem 3.4.1, Corollary 3.4.2 and Theorem 7.1.2]{WWE},
\[
 H^+\simeq h,\qquad H^-\simeq\Hom_{\Lambda_D}(h,\Lambda_D),
 \qquad (H^-/IH^-)\subset H/IH
           \text{ is Galois stable}.
\]
Here the Eisenstein ideal $I$ is the reducibility ideal
of the trace and determinant on $H$. Finite freeness over
$\Lambda_D$ makes both descriptions of the underlying Hecke
modules compatible with weight specialisation. At the residual
weight the subspace of the reduction of $H^-$ killed by the
Hecke maximal ideal is therefore the dual of the residue
field. Lemma~\ref{lem:fullmoment} identifies this line with
the required eigenspace. By Hensel's lemma the ordinary root
is an integral power series in $T_p$ on this component, so
including it does not change the eigenspace.

We determine the direction of the extension without assuming
that $f$ is the only form in its congruence class. Specialising
$h$ at $f$ gives the image lattice $T_f(m)$ from $H$.
Since $m$ is even, its sign lines are the images of $H^+$
and $H^-$. In the order $+,-$ let $C_f,B_f$ denote the
ideals generated by the upper right and lower left entries
of the Galois matrices, respectively. Stability of the minus
line modulo $I$ gives $C_f\subseteq I\OO$, where $I\OO$ is
the specialised ideal. We claim
\[
                        C_f B_f=I\OO .
\]

For complex conjugation $c$ the diagonal entries of $\rho(g)$
are $(\tr\rho(g)\pm\tr\rho(cg))/2$. In any quotient a
decomposition of the trace into two characters must give
these entries, since their signs differ. Conversely these
entries give the decomposition exactly when they are
multiplicative. Their defects of multiplicativity on pairs
of elements are precisely the products of opposite entries.
The same description over $h$ uses the rational matrices,
the integral traces and the idempotents of $c$. It commutes
with specialisation, proving the equality.

Rational irreducibility makes the common ideal nonzero and
the residual characters make it proper. Since $C_f\subseteq
I\OO$, the equality forces $B_f=\OO$. A splitting modulo
$\varpi$ would preserve the two sign lines, contradicting
this equality. Thus the minus line is the submodule. Its
character after undoing the twist is $\overline\omega^{-w}$.
Dualising gives the asserted nonsplit sequence.

We justify the integral comparison used for the periods in
\cite[Section 7 and Appendix A]{HII} and
\cite[Sections 14.20--14.22]{Kato}. Before projecting to the
$f$-summand, take full level four on all components. For the
smooth proper Kuga--Sato model use
\cite[Lemma A.2 and Theorem A.3]{Conrad} over $\Z[1/4]$.
The centres are invariant under the level translations, signs
and permutations. The blowups commute with base change by
property (iv) in the proof of that theorem. Thus the map
is birational on each geometric fibre and is an isomorphism
over the open product. In particular the open product is
dense in every special fibre. Write $U$ for open degree-one
cohomology with coefficients in
$\Sym^m\mathcal H^1$, $P$ for the image from compact supports
and $I_{\rm KS}$ for the image in $U$ of the Kuga--Sato
summand. The projector of \cite[Sections 11.2--11.3]{Kato}
averages over translations by level-four torsion. These
act trivially on the relative cohomology of the open
$m$-fold fibre product. The sign in each elliptic factor
selects degree one, and permutation of the factors gives
the symmetric power with the Koszul signs for degree-one
classes. The denominators are units since $p\nmid 2\cdot4\cdot m!$.
Only relative degree $m$ remains in Leray, both with and
without compact supports. The map from compact supports to
open cohomology factors through the smooth proper
compactification. Thus
\[
             P\subseteq I_{\rm KS}\subseteq U\cap P[1/p].
\]
The second inclusion follows from purity. The proper
cohomology has weight $m+1$ and the cusp quotient has weight
$2(m+1)$ up to finite characters.

In fact $P$ is saturated. The reduction of $\Gamma(4)$
surjects onto $\SL_2(\F_p)$, and the symmetric power has
no invariants since $0<m<p-1$. Thus $U$ has no
$\varpi$-torsion. The quotient $U/P$ embeds in the sum of
the cusp coinvariants. At a cusp of width $d$ the first
off-diagonal entries of the translation minus one are
$d,2d,\ldots,md$ in the polynomial basis. They are units at
level four, so the coinvariants are a free line. This proves
$I_{\rm KS}=P$. Descent to level one by invariants is exact
since the degree is prime to $p$.

Integral Poincar\'e duality identifies compactly supported
degree one with the dual of $U$ up to a common Tate twist.
The kernel of the map to $U$ is the annihilator of $P$ by
adjointness. Every linear form on $P$ extends to $U$ by
saturation, so the induced alternating pairing on $P$ is
perfect. This property descends to level one and survives
localisation by Hecke self-adjointness.

Now write $P$ for the descended lattice and
$J=P\cap V_f$ for its intersection with the rational
$f$-summand. Orthogonality of the distinct summands identifies
$T_f=\operatorname{pr}_f(P)$ with the alternating dual of
$J$. Indeed, a form on $J$ extends to $P$ and is represented
by an element of $P$ whose projection gives the same form.
In dimension two this dual is $cJ$ for some scalar $c$,
as is seen by dividing a basis by its off-diagonal pairing.
This argument does not require an integral Hecke projector
onto an individual eigenform.

Write $D(\cdot)$ for the strongly divisible lattice in the
cohomological convention. In the maps from Kuga--Sato
cohomology to $P$ and from $P$ to $T_f$ take torsion-free
images, so both kernels are saturated. The model is smooth
and proper at $p$, and its middle degree is $m+1=n-1\le p-2$.
Thus the integral comparison of \cite[Section 14.22]{Kato}
identifies the image of top forms with the top filtration.
Exactness and strictness in $[0,n-1]$ give
\begin{align*}
 \operatorname{Fil}^{n-1}D(P)&\twoheadrightarrow
                                  \operatorname{Fil}^{n-1}D(T_f),\\
 \operatorname{Fil}^{n-1}D(J)&=\operatorname{Fil}^{n-1}D(P)
              \cap\operatorname{Fil}^{n-1}D_{\rm cris}(V_f).
\end{align*}
For strictness on a torsion-free image $D'$, first forget the
coefficient action. Let $F^i$ be the image filtration and put
$G^i=D'\cap\operatorname{Fil}^i(D'[1/p])$. Write
\[
 A'=\sum_i p^{-i}F^i\ \subseteq\ B'=\sum_i p^{-i}G^i .
\]
Strong divisibility of the source gives $\varphi(A')=D'$.
Thus the determinant valuation of $A'$ relative to $D'$ is
$-t_N$. For $B'$ it is $-t_H$ by a basis adapted to the
saturated filtration. Weak admissibility of the rational
image gives $t_N=t_H$, hence $A'=B'$. For $x\in G^i$ express
$p^{-i}x$ as a sum in $A'$ and multiply by $p^i$. Terms of
index less than $i$ lie in $pD'$. The sum of the higher
terms is integral by subtraction, so it belongs to $G^{i+1}$.
Since $G^i$ is saturated we obtain
$G^i=F^i+G^{i+1}+pG^i$. Descending induction and Nakayama's
lemma give $G^i=F^i$. Exactness of the short comparison
identifies these images and their saturated kernels with
the corresponding Galois lattices, compatibly with
coefficients.

To identify the integral forms, write $\mathcal L$ for the
Hodge line on the modular curve $Y$ of full level four.
On the open fibre product, wedging relative invariant
differentials with a base differential identifies the
canonical bundle with the pullback of
$\mathcal L^{\otimes m}\otimes\Omega^1_Y$. Kodaira--Spencer
identifies this line with $\mathcal L^{\otimes n}$.
Rational proper forms in the summand correspond to cusp
forms by \cite[(11.2.5) and Section 11.3]{Kato}. An integral
cusp form thus gives a rational form regular on the generic
fibre and on the open product. By the fibrewise density above
this covers every point of codimension one, so normality gives
integral extension. Conversely apply the same argument on the
compactified modular curve to $\mathcal L^{\otimes n}(-\mathrm{cusps})$.
Equivalently, the descended parabolic top filtration consists
of cusp forms with integral $q$-expansion by
\cite[Sections 2.2, 2.4 and Lemma 4.12]{DFG}, with $N=1$,
trivial character and auxiliary level four. Here $p\nmid 4n!$.

By \cite[Proposition A.3]{HII} and $a(1;f)=1$, the normalised
form $f$ generates the intersection on the second line.
The top image line $D_f$ is therefore generated by $cf$ up
to a unit. The same $c$ scales both signed Betti lattices
and cancels from the periods.

Make these choices first over $\Q(f)_\frakp$. In each line
the local generators form an open orbit under the units,
so density supplies a generator in the space over $\Q(f)$
as required in \cite[Proposition 14.21(1)]{Kato}. This
period comparison also applies in Section~\ref{sec:moment}.
When the reduction is absolutely irreducible, any other
stable lattice is homothetic to the chosen one. Scale an
inclusion to have nonzero reduction, then use irreducibility
and Nakayama's lemma. Images, intersections and sign lines
commute with finite flat extension of coefficients. Both
lengths and normalised valuations scale by the ramification index.
\end{proof}

\subsection{Even critical integers}
\label{sec:evenperiod}

\begin{proposition}\label{prop:evenperiod}
Let $a$ be even and $M^{\ssr}=1+\kk(w)$. If $L_{\frakp}>0$, then
$p\mid\operatorname{num}(B_a B_{b+1})$, so the hypothesis of
Proposition~\ref{prop:ranktwofree} holds.
\end{proposition}
\begin{proof}
Identify $(z,1)$ with $zX+Y$ in homogeneous polynomials of degree $m$,
and let $S,T\in\SL_2(\Z)$ be inversion and translation by $1$. For a
modular form $g$ of weight $n$ with constant term $A_0$,
take the primitive
\[
 \mathcal{F}_g(z)=
     A_0\int_0^z(tX+Y)^m dt+
           \int_{i\infty}^z(g(t)-A_0)(tX+Y)^m dt .
\]
By the transformation law,
$\gamma\mapsto\mathcal{F}_g(\gamma z)-\gamma\mathcal{F}_g(z)$
is a cocycle independent of $z$. Up to overall sign and
the usual identification with the dual standard representation
it gives the Betti period of $g$ divided by $(2\pi i)^w$.
In the Tate uniformisation, $dt/t$ has periods
$2\pi i(z,1)$, and Kodaira--Spencer sends $(dt/t)^{\otimes2}$
to $dq/q=2\pi i\,dz$ by \cite[Sections 3.8 and 4.10]{Kato}.
Together these give $m+1=w$ factors of $2\pi i$. The change
of symmetric coefficients is integral since $m!$ is a unit.

Real conjugation acts by $\mathrm{diag}(-1,1)$ on
coefficients and by conjugation by this matrix on the group.
It sends $S$ to $-S$, and $-I$ acts trivially. Thus the minus
projection at $S$ picks out the odd powers of $X$. At $T$
the value is
\[
                  A_0\int_0^1(tX+Y)^m dt
\]
and comparison with the value at $T^{-1}$ shows that it
already belongs to the minus projection.

Let $1\le h\le m-1$, with $h$ odd if $g$ is not cuspidal.
The coefficient of $X^hY^{m-h}$ at $S$ is
\begin{equation}\label{eq:oddperiod}
     -\binom mh\,\frac{h!}{(-2\pi i)^{h+1}}
                         L(h+1,g)
\end{equation}
for our orientation of the path. For a cusp form let
$z\to i\infty$ and integrate from infinity to zero. For
an Eisenstein series split the Mellin integral of $g(iy)-A_0$
at one and subtract $A_0 i^{-n}y^{-n}-A_0$ on $(0,1)$.
Adding back
\[
                    \frac{A_0 i^{-n}}{s-n}-\frac{A_0}{s}
\]
continues $\Gamma(s)(2\pi)^{-s}L(s,g)$ from $\Re s>n$ to
$s=h+1$. This is exactly the removal of the divergent power
at zero in the primitive, since $S\int_0^z(tX+Y)^m dt$ is a
polynomial in $z$ with zero constant term. The path contributes
$-i^{h+1}$, proving \eqref{eq:oddperiod}.

For $g=E_n$ with first Fourier coefficient one, the
$L$-series is $\zeta(s)\zeta(s-n+1)$. At the even integers
$s=h+1$ in this range, Euler's formula and
$\zeta(1-u)=-B_u/u$ for positive even $u$ make
\eqref{eq:oddperiod} a $p$-unit times $B_sB_{n-s}$. These
products are $p$-integral since $n<p-1$. The value at $T$
vanishes modulo $\frakp$ because $p\mid B_n$. Since $S,T$
generate, the minus cocycle is integral and its reduction
is parabolic. Equivariance of the period map makes its
class a Hecke eigenclass, also at $p$.

For $\epsilon=\pm1$, the $\epsilon$-projection of the
cocycle for $f$ divided by $\Omega^{-\epsilon}(f)$ in the convention of
\cite[Section 2.3]{KT} represents
a primitive class in the intersection lattice by
Lemma~\ref{lem:direction}. It remains primitive in parabolic
cohomology by saturation. Choose an integral representative.
Its restriction to the cusp is a coboundary, so we may arrange
that it vanishes at $T$. Projecting again to sign $\epsilon$
preserves this property since real conjugation sends $T$ to
$T^{-1}$.

The period cocycle also vanishes at $T$. The two representatives
differ by a coboundary from a $T$-fixed vector, a multiple of
$X^m$. Its value at $S$ is a multiple of $Y^m-X^m$. The same
description of $T$-invariants holds modulo $\frakp$ since $m<p$.
Thus each mixed coefficient at $S$ defines an integral functional
on parabolic classes. For $(-1)^h=\epsilon$ its value on our class
is a unit times $L^{\alg}(h+1,f)$ by \eqref{eq:oddperiod}, since
$\binom mh h!$ is a unit and $(-1)^{h+1}=-\epsilon$.

These interior values are integral and at least one in each
parity is a unit. Otherwise the reduced cocycle $z$ of that
sign would have only endpoint terms at $S$. As $(1+S)z(S)=0$,
they would be a multiple of $Y^m-X^m$. Subtracting the
corresponding coboundary would kill the cocycle on both
generators, contradicting primitivity. This argument concerns
$2\le s\le n-2$ and makes no assertion of integrality at
$s=1,n-1$.

Now suppose $B_aB_{b+1}$ is a unit. Since $n-(b+1)=a$,
the functional with $h=b$ is nonzero modulo $\frakp$ on the
minus Eisenstein class. By Lemma~\ref{lem:direction} this
class is proportional to the reduction of the primitive minus
class of $f$. Hence $L^{\alg}(b+1,f)$ is a unit, contrary to
$L_{\frakp}>0$.

If $p\mid B_{b+1}$, Herbrand--Ribet gives $r_b>0$.
Indeed the $\overline\omega^{-b}$ component of the cyclotomic class
group gives an unramified extension split at the principal
prime above $p$. If $p\mid B_a$, the $\overline\omega^{1-a}$ component
is nonzero. Kummer theory over $\Q(\mu_p)$ and descent give
$H^2(\GG,\kk(a))\ne0$, since the unique prime above $p$
has trivial class and the Brauer term vanishes. The global
Euler characteristic for the even character gives $s_a>0$.

In the latter case we may assume $r_b=0$. Since $b$ is odd,
the obstruction group in the $\beta_b$ direction of
Proposition~\ref{prop:ranktwofree} then has dimension
$r_b+1-1=0$. To see that this is the required obstruction,
take nonzero directions $x,y$ of weights $\beta_w,-\beta_a$.
Locally at $p$ the extension $x$ splits. Thus $M_x(-b)$ is
locally $\kk(-b)\oplus\kk(a)$ and the short condition is
$0\oplus H^1(\Q_p,\kk(a))$. The obstruction to lifting $y$
with this condition lies in degree two of
\[
 \operatorname{fib}\bigl(R\Gamma(\GG,\kk(-b))
                         \longrightarrow R\Gamma(\Q_p,\kk(-b))\bigr).
\]
Indeed the kernel has the strict local condition and has
no local invariants. This is precisely the vanishing
$\beta_b$ obstruction group. Hence $y$ lifts to a short
class for $M_x(-b)$, giving (2) of Proposition~\ref{prop:ranktwofree}.
\end{proof}

\subsection{Odd critical integers and the two determinants}
\label{sec:oddperiod}

Assume $a$ is odd and retain the Eisenstein residual system.
For $i=n,2$ use the cyclotomic branch at $a_i=a+i-n$.
Thus $a_n=a$ and $a_2=a-m$. Over $R=\OO[[X]]$ twist the
coefficients by $\omega^{a_i}$ and by the same universal
pro-$p$ character in both weights. We use the inversion
in Shapiro's lemma as in Section~\ref{sec:arith}.

Write $\mathcal V=R_{(\varpi)}$, with residue field
$\kk((X))$. For a lattice $J$ on the $i$th branch let
$C_i(J)$ denote the global cochain complex of the twisted
coefficients, unramified outside $p$. This complex omits
the real boundary of $C^+$.

\begin{lemma}\label{lem:vertpar}
The inclusion $P_i\to U_i$ induces a quasi-isomorphism
$C_i(P_i)\to C_i(U_i)$ over $\mathcal V$. Both complexes are
concentrated in degree $1$ with free cohomology, and $P_i^+=U_i^+$ on
untwisted Betti modules.
\end{lemma}
\begin{proof}
In weight $n$ the boundary has negative sign by the action
of real conjugation at the cusp, or by its character
$\omega^{-w}$. The same holds in weight two by
Lemma~\ref{lem:fullmoment}, since $m$ is even and $p$ is
odd. This proves the Betti assertion. Twisting by
$\omega^{a_i}$ makes the boundary even.

The traces and determinants on cuspidal summands, the
boundary calculation and Brauer--Nesbitt show that every
residual constituent is a character. Over $\kk((X))$ the
second cyclotomic cohomology of each constituent vanishes
by the Ferrero--Washington calculation in
Lemma~\ref{lem:positive}. The varying character still has
infinite order modulo $\varpi$, so degree zero vanishes too.

By the global Euler characteristic, degree one over $\kk((X))$
has dimension one for an odd twisted character and zero for
an even one. To compute this rank at finite level, reduce
the residual complex modulo $X^{p^r}$. The filtration by
powers of $X$ multiplies the Euler characteristic by $p^r$.
After division by $p^r$ the contribution of torsion cohomology
tends to zero. D\'evissage gives the assertions over
$\kk((X))$ and perfectness lifts them to $\mathcal V$.
In particular the boundary complex is acyclic there.
\end{proof}

Since $a_i$ is odd, Kato's rational zeta maps use the plus
Betti sign on each cuspidal eigenspace. Denote their direct
sum by $\mathfrak z_i$. The cuspidal systems are new of level
$p$ in weight two and of level one in weight $n$. In weight two
we use the conjugate newforms for the covariant Hecke
eigenvalues as in Section~\ref{sec:moment}.

\begin{lemma}\label{lem:zetacompare}
Each $\mathfrak z_i$ restricts to an integral map
\[
 P_i^+\otimes\mathcal V \longrightarrow
 H^1(C_i(P_i))\otimes_R\mathcal V .
\]
Over $\kk((X))$ the moment isomorphisms on Betti classes
and on global cohomology intertwine their reductions.
\end{lemma}

\begin{proof}
We first work over $\mathcal V$ and postpone the order
calculation at $X=0$. Lemma~\ref{lem:vertpar} lets us use
open cohomology for both the source and the target. Project
each integral class $\delta_{1,N}(i,j_0,\alpha)$ of
\cite[Section 5.5]{Kato} to the chosen Hecke component and
the plus sign. On the cohomology side project the smoothed
class of Section~\ref{sec:moment} to the same Hecke component
on coefficients and to the chosen cyclotomic branch.
Divide by the two smoothing factors of
\cite[Lemma 13.10(2)]{Kato} in the corresponding variable.
When both smoothing integers are one modulo $p$, the factors
have nonzero reductions and are units of $\mathcal V$.
There are no Euler factors at other primes.

On each rational cuspidal summand this gives Kato's formula,
and the boundary has zero cohomology here. The target over
$\mathcal V$ is torsion-free, so every integral relation
among the Betti classes is respected. These classes span.
Indeed, paths between rational cusps are sums of unimodular
paths, and along each such path the transported monomials
of degree $i-2$ span the coefficient lattice. In weight $n$
one may also use the weight-two spanning result and the
moment isomorphism modulo $\varpi$. This proves integrality
even when the Hecke eigenspaces do not split integrally.

For compatibility, the congruence before division by the
smoothing factors in Section~\ref{sec:moment} acts on Betti
classes by
\[
 \delta_{1,p}(2,1,\alpha)\longmapsto
           \sum_{j_0=1}^{n-1} b_{j_0}
                          \delta_{1,1}(n,j_0,\alpha).
\]
On the standard path $z=iy$ the homology basis of
\cite[Section 4.7]{Kato} is $(iy,1)$. By
\cite[Section 1.8]{Kato} the $p$-torsion basis used for
the Chern character comes from dividing this basis by $p$
and reducing modulo the lattice. Capping the Betti path with
the pulled-back coefficient therefore gives the same row
$(0,1)C_\alpha^{-1}$ and the same binomial coefficients
$b_{j_0}$ as in Section~\ref{sec:moment}. Both traces use
the convention there for the pair $P,-P$. The compatible
roots of unity identify the Tate generators simultaneously.

The moment commutes with the residual Hecke projections by
Lemma~\ref{lem:fullmoment}, preserves the sign since $m$ is
even and incorporates the change from $a_2$ to $a_n$. The
smoothing factors reduce to the same units of $\kk((X))$
by Section~\ref{sec:moment}. Thus the reductions agree on
a spanning set.
\end{proof}

\begin{theorem}\label{thm:oddperiod}
Assume the rank-zero formula \cite[Theorem 1.1]{BSD}. For odd $a$ and
$M^{\ssr}=1+\kk(w)$, put $\mathcal D=(V_f^\vee/T_f^\vee)(-b)$ (with the
lattice of Lemma~\ref{lem:direction}) and
$\mathcal D'=T_f(b+1)\otimes_{\OO}(K_\frakP/\OO)$. Then
\[
       \len_\OO H^1_f(\Q,\mathcal D)
          -\len_\OO H^0(\Q,\mathcal D')=L_{\frakp}.
\]
\end{theorem}

\begin{proof}
Form the integral line
\[
 \mathscr L_i=
   \det\nolimits_R^{-1} C_i(P_i)
       \otimes_R\det\nolimits_R^{-1}(P_i^+\otimes R)
\]
with the second determinant in degree zero. Denote by $F_i$
the coordinate of the top exterior power of $\mathfrak z_i$
in a basis of this line. Initially $F_i\in\operatorname{Frac}(R)$.
Cancelling the real boundary gives the coordinate of
Section~\ref{sec:arith}.

Changing the lattice in both the complex and the Betti line
changes $F_i$ by a unit. For an inclusion of commensurable
Galois lattices the only possible divisor of change is
$(\varpi)$. At this prime, d\'evissage on the finite quotient
and the Euler characteristic in Lemma~\ref{lem:vertpar}
give cohomology only in degree one, of length equal to
that of the untwisted plus part. The determinant changes
therefore cancel. Normality of $R$ gives the assertion for
an inclusion, and taking the intersection treats two
arbitrary lattices in the same rational space.

Since coordinates multiply on direct sums up to a unit,
$F_i$ is the product, up to a unit, of the individual
cuspidal coordinates with the canonical lattices of
\cite[Section 8.3]{Kato}. This remains true for any number
of congruent systems, even when the open and parabolic
image lattices of one form differ.

All the weight-two forms have nontrivial nebentypus and
are non-CM by the conductor and unit argument of
Section~\ref{sec:moment}. Thus $F_2\in R^\times$ by
Proposition~\ref{prop:weight2}. Each weight-$n$ factor lies
in $R$. Its horizontal orders are nonnegative by
\cite[Theorem 12.5(3)]{Kato}. For the vertical order use
\cite[Theorem 12.6]{Kato} and the vanishing over $\mathcal V$
in Lemma~\ref{lem:vertpar}, as in Lemma~\ref{lem:positive}.
This applies to the individual canonical lattices because
their residual constituents are characters.

To determine the order of the reduced determinant at $X=0$
we must compare the lines over $\kk[[X]]$. The moment
isomorphism of Lemma~\ref{lem:fullmoment} gives, by the derived
base change of Section~\ref{sec:arith},
\[
     \mathscr L_2/\varpi \ \xrightarrow{\sim}\
                                  \mathscr L_n/\varpi
              \qquad\text{over }\kk[[X]].
\]
The moment identifies both the residual coefficient
modules with their prescribed twists and the Betti lattices
modulo $\varpi$. Taking determinants therefore gives an
isomorphism even at $X=0$. Over $\kk((X))$ the determinant
elements agree under it by Lemma~\ref{lem:zetacompare} and
compatibility with cohomology. Thus their reduced coordinates
differ by a unit of $\kk[[X]]$. As the reduction of $F_2$
has order zero, $F_n$ is a unit of $R$. All its factors
are integral, so each is a unit, in particular the one
for $f$ on $T_f$.

Specialise at $r=a<n/2$, so $n-a=b+1$. Rational
nonvanishing and specialisation follow as in
Theorem~\ref{thm:twkato} from \cite[Theorem 14.5(1),(2)]{Kato}.
Since the determinant character of $T_f$ is $\omega^{-w}$,
choose a Galois-equivariant isomorphism
$\bigwedge^2_{\OO}T_f\simeq\OO(-w)$. Exterior product
then gives a perfect pairing, unique up to a unit, even
when the ambient parabolic pairing fails to be perfect
on an individual eigensummand. Thus
\[
 T=T_f(a)\simeq T_f^\vee(-b),\qquad
 T^\vee(1)\simeq T_f(b+1).
\]
Apply \cite[Proposition 14.16(2)]{Kato} to this lattice.
The unit just proved gives $\mu=1$. For this same lattice,
\cite[Proposition 14.21(1)]{Kato} evaluates the local index.
Its length is $L_\frakp$ by Lemma~\ref{lem:direction} and
the period comparison in Section~\ref{sec:moment}.

The two global invariant groups in the first formula are
$H^0(\Q,\mathcal D)$ and $H^0(\Q,\mathcal D')$. The first
vanishes because the residual characters
$\overline\omega^{-b},\overline\omega^a$ are both nontrivial.
The second multiplies the local index, so its length enters
with positive sign in $\len_\OO H^1_f(\Q,\mathcal D)$.
Subtracting it gives the asserted difference.
\end{proof}

\subsection{Conclusion}
\label{sec:result}

\begin{proof}[Proof of Theorem~\ref{thm:proposed}]
If $M$ is absolutely irreducible, Corollary~\ref{cor:irrall}
proves the theorem. Otherwise, after extending the residue field,
both constituents are powers of $\overline\omega$ by class
field theory. The short weights give the inertia characters
$1,\overline\omega^w$, which determine the characters over
$\Q$. Thus $M^{\ssr}=1+\kk(w)$.

If $a$ is even, Proposition~\ref{prop:evenperiod} supplies the
hypothesis of Theorem~\ref{thm:splitlarge}. If $a$ is odd, take the
lattice $T_f^\vee$ of Lemma~\ref{lem:direction}.
Theorem~\ref{thm:oddperiod} yields
\[
 \len_\OO H^1_f(\Q,\mathcal D)
       =L_{\frakp}+\len_\OO H^0(\Q,\mathcal D').
\]
When $a>1$, $L_\frakp>0$ gives nonzero $\varpi$-torsion
in this Selmer group. The lattice of Lemma~\ref{lem:direction}
has nonsplit reduction $M_x$. The inertia exponents of
$M_x(-b)$ are $-b,a$, both nonzero modulo $p-1$. Thus
$\mathcal D$ has no local invariants at $p$ and no global
invariants. The weights $0,w$ of $M_x$ are disjoint from
the weight $b$ of $B$. Consequently the direct argument
following \eqref{eq:sel} in Section~\ref{sec:moment} applies
to this lattice and gives $H^1_{\FL}(\Q,M_x(-b))\ne0$.
Theorem~\ref{thm:splitlarge} applies.

When $a=1$, Lemma~\ref{lem:ordinarycorrection} gives
\[
          \len_\OO\Sel_{\rm ord}(\mathcal D)
                     = v_\varpi(\alpha_f-1)+L_{\frakp}.
\]
Since $L_\frakp>0$, this contradicts the bound of
Proposition~\ref{prop:unitbound} in the absence of a congruence.
The global invariant terms have cancelled, so this is precisely
the situation of Corollary~\ref{cor:wallBK}. We obtain a full-level Siegel eigenform satisfying the prescribed
congruence. In every case the short crystalline
comparison of Section~\ref{sec:outline} extends
\eqref{eq:harder} to $\ell=p$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:harder}]
Setting $k=n-t+2$ and $j=2t-n-2$ gives $k\ge3$, $j\ge2$ even,
$2k+j-2=n$ and $k+j=t$. Theorem~\ref{thm:proposed} applies, and
comparing coefficients of $-X$ in \eqref{eq:harder} yields
\eqref{eq:original} for every $\ell$, including $\ell=p$.
\end{proof}

\bibliographystyle{amsplain}

\end{document}